\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,microtype,booktabs,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Rank reduction and finite-field reconstruction for refined Donaldson-Thomas invariants of local surfaces},
  pdfauthor={Yexu Xing}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{prop}{Proposition}[section]
\newtheorem{mainthm}{Theorem}
\newtheorem{thm}[prop]{Theorem}
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[prop]{Definition}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\M}{\mathfrak M}
\newcommand{\cE}{\mathcal E}
\newcommand{\cP}{\mathcal P}
\newcommand{\cU}{\mathcal U}
\newcommand{\cL}{\mathcal L}

\newcommand{\RHom}{\mathbf R\operatorname{Hom}}
\newcommand{\Om}{\overline{\Omega}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Log}{Log}
\DeclareMathOperator{\Exp}{Exp}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\wt}{wt}
\DeclareMathOperator{\LCM}{lcm}
\DeclareMathOperator{\ord}{ord}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\stag}[1]{\href{https://stacks.math.columbia.edu/tag/#1}{#1}}
\newcommand{\B}{\mathfrak B}
\newcommand{\EE}{\mathcal E\!xt}
\newcommand{\kk}{\mathcal K}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Fitt}{Fitt}
\title{Rank reduction and finite-field reconstruction for\\
refined Donaldson--Thomas invariants of local surfaces}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study refined Donaldson--Thomas invariants of sheaves with proper support on the total space of the canonical bundle of a smooth projective complex surface. Cutting the Harder--Narasimhan filtration at the reduced Hilbert polynomial of the given type expresses the invariants in terms of bounded stacks of surface sheaves. In positive rank we identify their weights, up to explicit powers of the weight variable, with those of loci of pure curve sheaves defined by conditions on evaluation. On birationally ruled surfaces we obtain a numerical recursion. On relatively minimal elliptic surfaces with a section, integral fibers and positive holomorphic Euler characteristic, ordinary curve invariants suffice. In dimensions one and two we recover the required weights from stack counts over a single finite extension of a common good reduction. Presentation bounds determine a sufficient extension degree before counting. For a fixed marked weak del Pezzo surface we also give an exact algorithm for curve invariants with bit cost polynomial in the degree and the bit length of the Euler characteristic.
\end{abstract}

\section{Introduction}\label{sec:intro}
Let $S$ be a smooth connected projective surface over $\C$, let $A$ be an integral ample divisor and let $K=K_S$ be the canonical class. We call a coherent sheaf with proper support on the total space of $K$ a local sheaf. Write
\[
 \pi:X=\Tot_S(K)\longrightarrow S .
\]
The rank of a local sheaf $E$ means the rank of $F=\pi_*E$ on $S$. Two questions arise in computing its refined Donaldson--Thomas (DT) invariants. Can we eliminate positive rank from the geometric input? Can we recover the required complex weights by counting over finite fields?

The obstacle to both calculations is stability. The sheaf $E$ corresponds to $F$ with a map $\phi:F\to F(K)$, where $F(D)=F\otimes\OO_S(D)$ for a divisor $D$. A destabilizing subsheaf of $F$ need not be preserved by $\phi$. On a quintic surface containing a line, for example, the surface moduli space for cycle twice the line and Euler characteristic one is empty for the hyperplane polarization, yet the local invariant is nonzero (Section~\ref{sub:line}). We allow unstable pushforwards, impose a lower bound on their quotient slopes and integrate over all maps above this larger family. The same finite list of surface stacks underlies rank reduction and reconstruction.

\subsection{Local invariants and the surface stacks}
For a surface sheaf $F$ write
\[
 e(F)=\sum_i(-1)^i\dim H^i(S,F),\qquad [F]=(\rk F,c_1(F),e(F)).
\]
Let $\Lambda$ be the lattice of divisor classes modulo numerical equivalence, so $D\equiv D'$ if $(D-D')\cdot C=0$ for every integral curve $C$. The dot denotes intersection. Write $[E]=[\pi_*E]$ for a local sheaf and
\[
 u=(r_u,c_u,e_u)\in\Z\oplus\Lambda\oplus\Z,\qquad
 P_u(j)=\tfrac12 r_u A^2j^2+(A\cdot c_u-\tfrac12 r_u A\cdot K)j+e_u .
\]
Thus $P_{[F]}(j)=e(F(jA))$. We take $r_u>0$ in dimension two and $r_u=0$, $A\cdot c_u>0$ in dimension one. Put $p_u=P_u/\operatorname{lc}(P_u)$, where $\operatorname{lc}$ takes the leading coefficient, and write $p_F=p_{[F]}$. A sheaf is pure if every nonzero subsheaf has the same support dimension. The stack $\mathfrak X_A(u)$ parametrizes pure local sheaves of type $u$ that are Gieseker semistable, meaning that
\[
 p_G(j)\le p_F(j)\quad(j\gg0,\quad 0\ne G\subsetneq F,\quad\phi(G)\subseteq G(K)).
\]
On the surface the same test without the condition on $\phi$ defines the stack $\M_A(u)$ of semistable sheaves. We fix neither a determinant nor a trace.

For a complex variety $Y$ write $\Gr_j^W=W_j/W_{j-1}$ for the graded pieces of the weight filtration on compactly supported cohomology. For an indeterminate $y$ and an action of the general linear group $\GL_h$ on $Y$, put
\[
 P(Y;y)=\sum_{i,j}(-1)^iy^j\dim_\Q\Gr_j^W H_c^i(Y,\Q),
 \qquad P([Y/\GL_h];y)=\frac{P(Y;y)}{P(\GL_h;y)}.
\]
We extend the quotient rule to constructible partitions by additivity. For local sheaves use the DT vanishing-cycle complex $\varphi$ with the cotangent orientation~\cite[\S6.2]{Sym}. With $V^i=H^i(\mathfrak X_A(u),\varphi)$ and $V^i_1,V^i_{\ne1}$ the generalized eigenspace of monodromy of eigenvalue one and the sum of the remaining generalized eigenspaces, respectively, the local stack weight is
\[
 J_A(u;y)=\sum_{i,j}(-1)^iy^{-j}
 \bigl(\dim\Gr_j^W V^i_1+y^{-1}\dim\Gr_j^W V^i_{\ne1}\bigr).
\]
This character uses ordinary cohomology and expansion at $y=\infty$. Set $t=-y$, $q=y^2$ and $\epsilon(y)=t-t^{-1}$. For types $v,w$ define
\[
 \omega(v,w)=K\cdot(r_wc_v-r_vc_w).
\]
The rational refined DT invariant is the following ordered sum over nonzero types of the same reduced polynomial.
\[
 \Om_{X,A}(u;y)=\epsilon(y)\sum_{j\ge1}\frac{(-1)^{j-1}}{j}
 \sum_{\substack{v_1+\cdots+v_j=u\\ p_{v_i}=p_u\ (1\le i\le j)}}
 t^{\sum_{i<k}\omega(v_i,v_k)}
 \prod_{i=1}^j J_A(v_i;y).
\]
For $h\in\Z_{>0}$ write $h\mid u$ if $u/h\in\Z\oplus\Lambda\oplus\Z$. The invariant with multiple covers removed is defined recursively by
\[
 \Omega_{X,A}(u;y)=\Om_{X,A}(u;y)-
 \sum_{\substack{h\mid u\\h>1}}\frac{\epsilon(y)}{h\epsilon(y^h)}
 \Omega_{X,A}(u/h;y^h).
\]
Section~\ref{sub:local} identifies these operations with a logarithm and a divisor inversion. The bounds in Section~\ref{sec:surface} ensure that only finitely many terms contribute.

\paragraph{The common input.}
For a type $v=(r,c,e)$ let
\[
 \lambda(v)=
 \begin{cases}
 A\cdot c/r & r>0,\\
 e/(A\cdot c)& r=0,\ A\cdot c>0.
 \end{cases}
\]
For $b\in\Q$ let $\cU_b(v)$ be the stack of pure sheaves $F$ on $S$ of type $v$ such that $\lambda([T])\ge b$ for every nonzero pure quotient $T$ of the same dimension. For a target $u$ take
\[
 b\le\lambda(u)-(R-1)\ell/2,\qquad
 (R,\ell)=
 \begin{cases}
 (r_u,\max\{0,A\cdot K\})&r_u>0,\\
 (A\cdot c_u,L)&r_u=0,
 \end{cases}
\]
where $L\in\Q_{\ge0}$ satisfies $(LA-K)\cdot C\ge0$ for every integral curve $C$. Such an $L$ exists by ampleness. The common list contains every entry of every ordered decomposition
\[
 u=v_1+\cdots+v_j,\qquad
 \cU_b(v_i)\ne\varnothing,\quad v_i\text{ of the same dimension as }u.
\]
This list is finite even before imposing stability inequalities on the partial sums (Proposition~\ref{prop:vcut}). Theorem~\ref{thm:geo} replaces each positive-rank input by a locus of curve sheaves. Theorem~\ref{thm:reconstruction} recovers the weights of the inputs directly from finite-field counts.

\subsection{Rank reduction}
Fix $v=(r,c,e)$ with $r>0$ and $b\le\lambda(v)$. Put $\chi_0=e(\OO_S)$. For an integer $m$ set
\[
 \beta=c+rmA,\quad
 N=e+mA\cdot c+r(m^2A^2-mA\cdot K)/2,\quad b'=b+mA^2 .
\]
For $[F]=v$ this gives $N=e(F(mA))$. Fix distinct points $x_1,\ldots,x_{n_*}$ of $S$. For a pure curve sheaf $U$ define its evaluation map, kernel and cokernel by
\[
 V=H^0(S,U),\qquad
 \mathrm{ev}_U:V\otimes\OO_S\longrightarrow U,\qquad
 \kk=\ker(\mathrm{ev}_U),\qquad Z=\coker(\mathrm{ev}_U).
\]
Write $\Supp T=\{x\in S:T_x\ne0\}$ for the support of a sheaf $T$. Let $\B_m(v,b)$ be the locus of pure curve sheaves $U$ satisfying
\begin{equation}\label{eq:mainlocus}
 \begin{aligned}
 &[U]=(0,\beta,r\chi_0-K\cdot\beta-N),\qquad \dim V=r,\qquad \dim\Supp Z\le0,\\
 &x_j\notin\Supp U,\qquad x_i\in\Supp Z\ (1\le i<j)
       \quad\text{for some }1\le j\le n_*,\\
 & A\cdot c_1(G)\le-b'\rk G\qquad(0\ne G\subseteq\kk).
 \end{aligned}
\end{equation}
We set $\dim\varnothing=-\infty$ to include $Z=0$. The sections in this definition are all the sections of $U$. No choice of a subspace is part of the data.

\bookmark[level=3,dest=mainthm.1]{Theorem 1}
\begin{mainthm}\label{thm:geo}
For any smooth connected projective complex surface and type $u$ of positive rank, the three functions $J_A(u;y)$, $\Om_{X,A}(u;y)$ and $\Omega_{X,A}(u;y)$ are determined by finitely many ordinary weights of loci of pure curve sheaves. More precisely, for each nonempty surface input $\cU_b(v)$, for all sufficiently large $m,n_*$ and any choice of $n_*$ distinct points, $\B_m(v,b)$ is bounded and constructible and
\begin{equation}\label{eq:answer}
 P(\cU_b(v);y)=q^{-r(N-r)}P(\B_m(v,b);y).
\end{equation}
\end{mainthm}

For $F\in\cU_b(v)$ choose a space $W$ of $r$ sections of $F(mA)$ giving a basis at the first point of local freeness. In the exact sequence
\[
 0\longrightarrow W\otimes\OO_S\longrightarrow F(mA)\longrightarrow T\longrightarrow0
\]
the quotient $T$ is pure of dimension one. The sheaf $U=\EE^1_S(T,\OO_S)$, where $\EE^1$ denotes sheaf Ext, satisfies $H^0(S,U)\simeq W^\vee=\Hom_{\C}(W,\C)$. The cokernel of evaluation detects the singularities of $F$. The factor in~\eqref{eq:answer} removes the freedom to split evaluation at the chosen point. Section~\ref{sec:geocurve} gives explicit conditions on $m,n_*$ and replaces the last line of~\eqref{eq:mainlocus} by linear tests on the divisor.

Feyzbakhsh and Thomas reduce numerical DT invariants on projective Calabi--Yau threefolds to rank zero~\cite[Theorem 1]{FT0} or rank one~\cite[Theorems 1--2]{FT1} under their respective hypotheses. Here all sheaves have rank zero on the threefold. The surface rank can be eliminated at the cost of retaining the incidence conditions in~\eqref{eq:mainlocus}.

\paragraph{Birationally ruled surfaces.}
For two classes of surfaces we can dispense with the incidence conditions. First suppose $S$ is birational to $C_g\times\PP^1$, where $C_g$ is a smooth projective curve of genus $g$. Choose a common resolution by sequences of point blowups
\[
 S\xleftarrow{\ p\ } Z\xrightarrow{\ q_R\ } R,\qquad
 R=C_g\times\PP^1 \quad\text{or, if } g=0,\quad R=\PP^2.
\]
Its numerical data consist of the intersection lattices, canonical classes, pullback maps, ordered exceptional classes and ample classes on the intermediate surfaces.

\bookmark[level=3,dest=mainthm.2]{Theorem 2}
\begin{mainthm}\label{thm:reduce}
Given these data, for every $u=(r,c,e)$ with $r>0$ and every integral ample $A$, the functions
\[
 J_A(u;y),\qquad \Om_{X,A}(u;y),\qquad\Omega_{X,A}(u;y)
\]
are computable by finite arithmetic in $\Q(y)$ without any sheaf counts as input. There is no restriction on divisibility or on the sign of $K\cdot A$.
\end{mainthm}

The recursion in Section~\ref{sec:reduction} uses point blowups and changes of polarization. At a wall, the correction at rank $r$ involves only smaller ranks. For rational surfaces the recursion starts on the plane and ends at rank one. For $g>0$ it also uses a product formula determined by $g=1-\chi_0$.

\paragraph{Elliptic surfaces.}
Suppose instead that $\rho:S\to C$ is a fibration over a smooth projective curve with smooth generic fiber of genus one. Assume that it admits a section, every geometric fiber is integral, no fiber contains a smooth rational curve of square $-1$, and $\chi_0>0$. Write $f$ for the class of a fiber. For a rational ample class we use any integral ample multiple, since scaling the polynomial variable preserves the eventual order.

Call a class effective if it is a nonnegative integral sum of curve classes. A transformed class can have nonpositive degree for the chosen polarization. For every ample $A'$ and $e'\in\Z$ we extend the convention by
\[
 \Om_{X,A'}((0,\gamma,e');y)=\Omega_{X,A'}((0,\gamma,e');y)=0
 \qquad(\gamma\text{ noneffective}).
\]

\bookmark[level=3,dest=mainthm.3]{Theorem 3}
\begin{mainthm}\label{thm:ell}
For each $u=(r,c,e)$ with $r>0$ there are a numerical class $u'=(0,\gamma,e')$ on $S$ with $f\cdot\gamma=\gcd(r,f\cdot c)$ and a rational ample class $B_1$ with $B_1\cdot f=1$ such that
\[
 \begin{aligned}
 \Om_{X,B_1+nf}(u;y)&=\Om_{X,A'}(u';y),\\
 \Omega_{X,B_1+nf}(u;y)&=\Omega_{X,A'}(u';y)
 \end{aligned}
\]
for all sufficiently large rational $n$ and every ample $A'$ on $S$. For every ample $A$, the three positive-rank functions in Theorem~\ref{thm:reduce} are determined by ordinary rank-zero local DT invariants and the numerical data of the transforms and changes of polarization.
\end{mainthm}

Here ordinary curve invariants count semistable local sheaves without any condition on their sections. The comparison in Section~\ref{sec:ell} constructs $u'$ on a relative moduli surface isomorphic to $S$ over $C$. It identifies the invariants near the fiber ray. Passing to an arbitrary polarization on the positive-rank side requires a further recursion.

\subsection{Finite-field reconstruction}
For a prime power $Q$ let $\F_Q$ be the field with $Q$ elements. On a model over this field the mass of a stack $\mathcal C$ is the sum over isomorphism classes
\[
 m_{\mathcal C}(Q)=\sum_{F\in\mathcal C(\F_Q)/\simeq}|\Aut_{\F_Q}(F)|^{-1}.
\]
Over a field $k$, a frame of~$F$ is a basis of~$H^0(S,F(jA))$ for a sufficiently large uniform~$j$. Its length $a=P_v(j)$ gives a presentation
\begin{equation*}
 \cU_b(v)\simeq[Y/\GL_a],\qquad
 Y(k)=\{(F,\iota):F\in\cU_b(v),\ \iota:k^a\xrightarrow{\sim} H^0(S,F(jA))\}/\simeq .
\end{equation*}
Here $Y$ is the scheme of framed sheaves. A spread consists of models over a finitely generated integral subring of~$\C$ recovering the data over~$\C$. A \emph{good reduction} of a finite list of frames is a common closed fiber with residue field~$\F_{q_0}$ on which the presentations hold for the prescribed stacks and
\begin{equation}\label{eq:good}
 \#Y_{\F_{q_0}}(\F_{q_0^m})=\sum_\alpha c_\alpha\alpha^m\quad(m\ge1),
 \qquad P(Y_{\C};y)=\sum_\alpha c_\alpha y^{\wt(\alpha)}
\end{equation}
for each frame. Here $m$ is a positive integer, and $q_0$ is a prime power. The first sum is the Frobenius trace formula with equal terms collected. The list is finite and~$c_\alpha\in\Z$. The~$\alpha$ are nonzero algebraic integers, and every Galois conjugate of~$\alpha$ in~$\mathbb C$ has absolute value~$q_0^{\wt(\alpha)/2}$. The number $\wt(\alpha)$ is the weight of $\alpha$. The second equality is the comparison required of the reduction. By \emph{presentation bounds} we mean upper bounds on the number of affine pieces in disjoint decompositions of the finite-field frames and on their ambient dimensions, numbers of equations and degrees.

\bookmark[level=3,dest=mainthm.4]{Theorem 4}
\begin{mainthm}\label{thm:reconstruction}
Fix a type $u$ of dimension one or two. The finite list of surface inputs $\cU_b(v)$ for $u$ admits a common good reduction. Given such a reduction over $\F_{q_0}$ with the frame sizes and presentation bounds, one can choose a positive integer $n$ before counting so that the masses
\[
 m_{\cU_b(v)}(q_0^n)\qquad\text{for the listed types }v
\]
determine all the weights $P(\cU_b(v);y)$, hence $J_A(u;y)$ and both refined DT invariants. The choice of $n$ is uniform for frames over $\F_{q_0}$ with the given bounds.
\end{mainthm}

The point count of a frame is a signed sum of powers as in~\eqref{eq:good}. The proof in Section~\ref{sec:field} chooses an exponent that separates the possible sums up to a common field extension. This determines the weights even when the original eigenvalues cannot be distinguished. Good reduction is essential. So is the choice of exponent, as the examples in Section~\ref{sec:limits} show.

\paragraph{The cost of computing curve invariants.}
Reconstructing a weight from masses and computing the masses themselves are different problems. For curve sheaves on a weak del Pezzo surface, we can bound the cost of both calculations. Such a surface is rational and its anticanonical class $H=-K$ satisfies
\[
 H^2>0,\qquad H\cdot C\ge0\quad\text{for every integral curve }C.
\]
With $\PP_T(\mathcal V)=\operatorname{Proj}_T(\operatorname{Sym}\mathcal V)$ for a vector bundle $\mathcal V$ on $T$, fix a presentation by successive point blowups of the plane or of a Hirzebruch surface $\PP_{\PP^1}(\OO\oplus\OO(a))$, $a\ge0$. The marking consists of the pullbacks of a line, or of a section of square $-a$ and a fiber, together with the total pullbacks of the successive exceptional divisors. A split model starts with the same split surface and uses rational centers. Fix $A$ and the list
\[
 \{\delta\in\Lambda:\delta\text{ effective},\ H\cdot\delta=0,\ \delta^2=-2\}.
\]
Write $0<\gamma\le\beta$ when $\gamma\ne0$ and $\gamma,\beta-\gamma$ are effective, tested over the algebraic closure.

\bookmark[level=3,dest=mainthm.5]{Theorem 5}
\begin{mainthm}\label{thm:allweak}
On a fixed weak del Pezzo surface with these data, take $u=(0,\beta,e)$ with $\beta$ nonzero effective and $e\in\Z$. Put $d=A\cdot\beta$. The functions
\[
 P(\M_A(u);y),\qquad \Om_{X,A}(u;y),\qquad \Omega_{X,A}(u;y)
\]
are computable exactly in bit complexity polynomial in $d+\log(2+|e|)$. On a split model over $\F_Q$ with $A$ ample, the same holds for $m_{\M_A(u)}(Q)$ with $\log Q$ added, provided that on both surfaces
\[
 0<\gamma\le\beta\quad\Longrightarrow\quad
 H\cdot\gamma>0\quad\text{or}\quad
 \bigl(H\cdot\gamma=0\ \text{and}\ e(A\cdot\gamma)/d\notin\Z\bigr).
\]
\end{mainthm}

The degree $d$ enters by value. The polynomial depends on the fixed surface data. When $H$ is ample on both surfaces the extra condition is automatic. This includes split del Pezzo surfaces of degrees $H^2=1$ and $2$. The proof in Section~\ref{sec:aux} introduces copies of $\OO_S$ to turn a curve calculation into one of positive rank, then applies Theorem~\ref{thm:reduce}.

\section{From local sheaves to bounded surface stacks}\label{sec:surface}
Theorems~\ref{thm:geo} and~\ref{thm:reconstruction} have a common starting point. We express $J_A(u;y)$ as a finite sum of products of the weights $P(\cU_b(v);y)$. The coefficients depend on the order of the factors. We derive them by integrating extensions on the total space and cutting each filtration at the reduced polynomial of the target.
 
\subsection{Sheaves and their two weights}\label{sub:common}
\paragraph{Numerical types.}
Let $S$ be a smooth geometrically connected projective surface over a field $k$. We use $\C$ for the local invariants and finite fields for the counts. Let $\bar k$ be an algebraic closure, $S_{\bar k}=S\times_k\bar k$, and write
\begin{equation*}
 K=K_S,\quad H=-K,\quad
 \Lambda=\operatorname{Div}(S_{\bar k})/{\equiv},\qquad
 D\equiv D'\ \Longleftrightarrow\ (D-D')\cdot C=0\ \ (\forall\, C\text{ integral}).
\end{equation*}
Here $K$ is the canonical divisor class, $D,D'$ are divisors, $C$ ranges over integral curves on $S_{\bar k}$ and the dot denotes intersection. We denote the class of a divisor $D$ by $[D]$ or simply $D$. For any class $D$ write $D^\perp=\{x\in\Lambda\otimes_\Z\mathbb R:x\cdot D=0\}$. Write $D^2=D\cdot D$ and $\Lambda_L=\Lambda\otimes_\Z L$ for $L=\Q,\mathbb R$. An ample rational class is one with a positive integral ample multiple. Stability for such a class is defined using any such multiple. The change of scale replaces the polynomial variable by a positive multiple and preserves all comparisons. The Picard scheme $\Pic(S)$ parametrizes line bundles up to isomorphism on geometric points. A class in $\Lambda$ is effective if it is represented by a nonnegative integral sum of curves. A rational divisor $B$ is nef if $B\cdot C\ge0$ for every such $C$. A nef divisor $B$ is big precisely when $B^2>0$. Fix an integral ample divisor $A$. For a vector bundle $\mathcal V$ on a base $T$ we use the quotient convention
\[
 \PP_T(\mathcal V)=\operatorname{Proj}_T(\operatorname{Sym}\mathcal V),
 \qquad \mathcal V|_t\twoheadrightarrow L,\quad \dim L=1
\]
on geometric fibers over $t\in T$. For a polarization $B$, the canonical degree means $K\cdot B$. Over a nonclosed field we prescribe a numerical class by a line bundle on the given model. In a family we distinguish the classes that are specified by line bundles on the family from any additional classes on individual fibers.

We write $\Supp E$ for the support of a sheaf $E$, the closed set of points with nonzero stalk. For a coherent sheaf $E$ and an integral divisor $D$, write $E(D)=E\otimes\OO_S(D)$. Use~$h^i(E)=\dim_k H^i(S,E)$ and~$e(E)=\sum_i(-1)^i h^i(E)$. Set~$\chi_0=e(\OO_S)$. Write $\rk E$ for its rank and $c_1(E)$ for its numerical first Chern class. Put $\mathcal N=\Z\oplus\Lambda\oplus\Z$. The numerical type of $E$ and the degree of its second Chern character are
\begin{equation*}
 [E]=u=(r,c,e)=(\rk E,c_1(E),e(E))\in\mathcal N,\qquad
 a(u)=e-r\chi_0-H\cdot c/2 .
\end{equation*}
We also write $u=(r_u,c_u,e_u)$. For a sheaf of dimension one, $c$ is the class of the support cycle $\sum_C\operatorname{length}_{\OO_{S,\eta_C}}(E_{\eta_C})\,C$, summed over components with generic points $\eta_C$. Purity means that every nonzero subsheaf has the same support dimension as the sheaf. We use
\begin{equation*}
 a(u)=\deg\ch_2(E),\qquad c_2=\deg c_2(E)=c^2/2-a(u),\qquad
 \Delta(u)=c^2-2r a(u)\quad(r>0).
\end{equation*}
The last number is the discriminant. For a second sheaf~$F$ of type~$v=(r',c',e')$ define~$\chi(u,v)$ by the Euler pairing. Surface Riemann--Roch gives
\begin{align}
 P_u(j)&=e(E(jA))=r A^2j^2/2+(A\cdot c+r A\cdot H/2)j+e,\label{eq:hilb}\\
 \chi(u,v)&=rr'\chi_0+(rc'-r'c)\cdot H/2+ra(v)+r'a(u)-c\cdot c',\label{eq:euler}\\
 C(u)&=\chi(u,u)=r^2\chi_0+2ra(u)-c^2.\notag
\end{align}
Thus~$\chi(u,v)=\sum_{i=0}^2(-1)^i\dim_k\Ext^i_S(E,F)$ for sheaves of types~$u,v$.

Write $\Pic^\tau(S)=\{L\in\Pic(S):c_1(L)\equiv0\}$ for the scheme of numerically trivial line bundles. For $j\ge0$ let $S^{[j]}=\operatorname{Hilb}^j(S)$ be the Hilbert scheme of length-$j$ subschemes, with $S^{[0]}$ a point. For a finite subscheme $Z\subset S$ write $I_Z=\ker(\OO_S\to\OO_Z)$.

\paragraph{Stability.}
We consider nonzero pure sheaves of support dimension $d\in\{1,2\}$. Write~$p_u=P_u/\operatorname{lc}(P_u)$ for the reduced polynomial, where~$\operatorname{lc}$ takes the leading coefficient. A pure sheaf is Gieseker semistable if on the geometric surface
\begin{equation*}
 p_{[G]}(j)\le p_u(j)\quad(j\gg0,\quad 0\ne G\subsetneq E),
\end{equation*}
where~$[G]$ denotes the numerical type. All comparisons of reduced polynomials use this eventual order. Stability requires strict inequality. For positive rank, purity means torsion freeness. For a torsion-free $F$ write $F^\vee=\mathcal{H}om_S(F,\OO_S)$ and $F^{\vee\vee}=(F^\vee)^\vee$. For $G\subset F$ the saturation $G^{\rm sat}$ is determined by
\begin{equation*}
 G^{\rm sat}/G=\operatorname{tors}(F/G),\qquad
 G=G^{\rm sat}\ \Longleftrightarrow\ F/G\text{ is torsion free}.
\end{equation*}
Here $\operatorname{tors}$ is the largest subsheaf of rank zero.

A semistable sheaf that fails stability is strictly semistable. For calculations with a fixed dimension, use the following additive size $s$ and the slope $\lambda$ on types. The slope names $\mu$ and $\tau$ distinguish the two dimensions.
\begin{equation}\label{eq:types}
 \begin{array}{c|c|c|c}
 d&\text{admissible types }\mathcal N_d\subset\mathcal N&s(u)&\lambda(u)\\ \hline
 2&r>0&r&\mu(u)=A\cdot c/r\\
 1&r=0,\ A\cdot c>0&A\cdot c&\tau(u)=e/(A\cdot c)
 \end{array}
 \qquad
 \Gamma=\Gamma_{A,p}=\{v\in\mathcal N_d:p_v=p\}.
\end{equation}
Here $p$ is a fixed reduced polynomial of degree $d$. The zero type is $0=(0,0,0)$ and has size zero. We fix $d$ whenever we add types in $\mathcal N_d$ or compare their sizes. We allow types without sheaves. For $v$ in $\Gamma$, the slope is fixed, as is $e_v/r_v$ when $d=2$. For a sheaf $E$ we abbreviate $p_E=p_{[E]}$ and $\mu(E)=\mu([E])$, and use the same convention for the other functions of a type. Slope semistability of a torsion-free sheaf requires~$\mu(G)\le\mu(E)$ for every subsheaf of smaller positive rank. Slope stability requires strict inequality. Gieseker semistability implies slope semistability by~\eqref{eq:hilb}. In dimension one the two tests coincide, with slope~$\tau$.

\paragraph{Weights and masses.}
Write $\M(u)=\M_A(u)$ for the stack of Gieseker semistable sheaves on $S$ of type $u$. Its objects over a base are finitely presented sheaves flat over the base with the indicated geometric fibers. Its arrows are isomorphisms. Use the signed weight $P(Y;y)$ and quotient rule of Section~\ref{sec:intro}, writing $P(Y)=P(Y;y)$. We work on reductions. A constructible locus is a finite union of locally closed pieces. A family of sheaves is called bounded if all its members occur among the geometric fibers of a flat family over a scheme of finite type. For a bounded constructible locus in a stack we apply the quotient rule on a finite stratification by frame presentations and add the resulting weights. This virtual Poincar\'e polynomial is additive on constructible partitions and multiplicative for Zariski locally trivial fibrations. In particular~$P(\mathbb A^1;y)=y^2$. The quotient rule follows by comparing the frame bundles of two presentations, since general linear torsors are locally trivial. Such presentations for~$\M(u)$ are described in Section~\ref{sec:frames}.

Over $\F_Q$ we specify the model of~$(S,A)$ and the class~$c$. The mass is the finite sum over ground-field isomorphism classes
\begin{equation}\label{eq:massdef}
 m_u(Q)=\sum_{E\in\M(u)(\F_Q)/\simeq}\frac{1}{|\Aut_{\F_Q}(E)|}.
\end{equation}
Thus a quotient presentation gives~$\#Y(\F_Q)/|\GL_h(\F_Q)|$ by orbit counting and the existence of bases over~$\F_Q$. In either setting the empty stack has weight zero.

\subsection{The local stack and its logarithm}\label{sub:local}
\paragraph{Local sheaves.}
From now on take $k=\C$ unless a reduction is specified. The canonical line bundle has total space and projection
\begin{equation*}
 X=\Tot_S(K)=\operatorname{Spec}_S\!\left(\bigoplus_{n\ge0}\OO_S(-nK)\right),
 \qquad \pi:X\longrightarrow S .
\end{equation*}
By a local sheaf we mean a coherent sheaf~$E$ on~$X$ with proper support. Equivalently, it is a pair
\begin{equation}\label{eq:field}
 (F,\phi),\qquad F=\pi_* E,\qquad \phi:F\longrightarrow F(K).
\end{equation}
We call~$\phi$ the field. This is the spectral correspondence for a line bundle~\cite[Proposition 2.2 and Lemma 2.9]{TT}. Indeed the support is finite over~$S$ since it is proper and affine over~$S$. An action of~$\operatorname{Sym}\OO_S(-K)$ is specified by the action of its degree-one part, equivalently by~$\phi$. Conversely the image algebra in~$\mathcal{E}nd_{\OO_S}(F)$ is finite as an~$\OO_S$-module, giving proper support. The largest lower-dimensional subsheaf of~$F$ is preserved by~$\phi$, since a line bundle twist preserves dimension. Thus purity is equivalent on the two sides. We set $[E]=[\pi_*E]$ and $P_E=P_{[\pi_*E]}$. In particular, rank always refers to the rank on $S$. A pure local sheaf is Gieseker semistable if
\begin{equation*}
 p_{[G]}\le p_{[F]}\quad
 \text{for all }0\ne G\subsetneq F\text{ with }\phi(G)\subseteq G(K).
\end{equation*}
Strict inequality defines stability. These invariant subsheaves correspond exactly to the local subsheaves. In particular semistability of~$F$ suffices. We allow all determinants of the prescribed numerical class and impose no trace condition.

\paragraph{The local weight.}
We keep the counting field size $Q$ separate from the formal variables
\begin{equation*}
 t=-y,\qquad q=y^2,\qquad \epsilon(y)=t-t^{-1}=(q-1)/t .
\end{equation*}
Let $\mathfrak X_A(u)$ be the stack of pure semistable local sheaves of type $u$. For a complex $C^\bullet$ write $\mathcal H^j$ for the $j$th cohomology sheaf and use the cohomological shift
\[
 \mathcal H^j(C^\bullet[i])=\mathcal H^{j+i}(C^\bullet).
\]
On the ambient stack of local sheaves let $\varphi$ denote the Donaldson--Thomas (DT) vanishing-cycle complex with the standard cotangent orientation~\cite[\S6.2]{Sym}. More precisely, if $\mathfrak Y$ is the corresponding derived surface stack, the derived local stack is the shifted cotangent stack $T^*[-1]\mathfrak Y$ with projection $\varpi$ given by pushforward~\cite[Theorem 5.1]{Kin}. The orientation line is $\varpi^*K_{\mathfrak Y}$, where $\mathbb T_{\mathfrak Y}$ denotes the tangent complex and $K_{\mathfrak Y}=\det(\mathbb T_{\mathfrak Y}^{\vee})$ is the determinant of the dual tangent complex. Its square is the virtual canonical line upstairs.

For a cohomologically graded monodromic mixed Hodge structure $V$, write $V^i_1$ for the generalized eigenspace of monodromy with eigenvalue one, and $V^i_{\ne1}$ for the sum of the other generalized eigenspaces in degree $i$. With the underlying Hodge structure of~\cite[Proposition 2.5]{Dav}, define
\begin{equation}\label{eq:monwt}
 w_y(V)=\sum_{i,j}(-1)^i y^j
 \left(\dim\Gr_j^W V^i_1+y\dim\Gr_j^W V^i_{\ne1}\right).
\end{equation}
Both indices range over $\Z$. The Tate structure $\Q(-1)$ has Hodge type $(1,1)$ and weight two. Write $\mathbb L=H_c^*(\mathbb A^1,\Q)=\Q(-1)[-2]$ for the Lefschetz object, the compactly supported cohomology of the affine line. Its half twist $\mathbb L^{1/2}$ has character $w_y(\mathbb L^{1/2})=t$~\cite[\S5.2.6]{Sym}. We use ordinary cohomology with the inverse variable for the local weight, so $w_{y^{-1}}(\mathbb L^{-1/2})=t$.

\paragraph{The ordered product.}
Use formal basis elements $z^v$ of fixed support dimension with unit $z^0=1$. For types $u,v$ define
\begin{equation}\label{eq:star}
 \omega(u,v)=\chi(u,v)-\chi(v,u),\qquad
 z^u\star z^v=t^{\omega(u,v)}z^{u+v}.
\end{equation}
The first type is the subobject in an extension. For the motivic quantum torus see~\cite[pp.~93--94]{KS}. We fix the order and sign by~\eqref{eq:star}. In particular, \eqref{eq:euler} gives
\begin{equation*}
 \omega(u,v)=K\cdot(r_v c_u-r_u c_v),\qquad
 z^{v_1}\star\cdots\star z^{v_m}
 =t^{\sum_{1\le i<j\le m}\omega(v_i,v_j)}z^{v_1+\cdots+v_m}.
\end{equation*}
Bilinearity gives associativity. On curve types~$\omega=0$, and~$\star$ is ordinary multiplication. In the algebra of the $z^v$ we work over~$\Q(y)$ with series having finite support up to each bound on size. For stack cohomology $H^*$ denotes ordinary hypercohomology. Its character at $y^{-1}$ is read at infinity, in $\Q((y^{-1}))$, the field of series $\sum_{i\le i_0}a_i y^i$ with $a_i\in\Q$ and $i_0\in\Z$. In this notation the local weight and the series at fixed $p$ are
\begin{equation}\label{eq:intrinsic}
 J_A(u;y)=w_{y^{-1}}\big(H^*(\mathfrak X_A(u),\varphi)\big),
 \qquad J_{A,p}=1+\sum_{v\in\Gamma} J_A(v;y)z^v .
\end{equation}
We restrict $\varphi$ to the semistable open. Section~\ref{sec:integration} gives the evaluation on frames and the finiteness at fixed~$p$ and bounded size.

\paragraph{Logarithm and multiple covers.}
For a series $U$ with zero constant coefficient set
\begin{equation*}
 \log_\star(1+U)=\sum_{m\ge1}\frac{(-1)^{m-1}}m U^{\star m},
 \qquad [z^u]\sum_v f_v z^v=f_u .
\end{equation*}
For $h\in\Z_{>0}$ write $h\mid u$ if $u/h\in\mathcal N$. Call $u$ primitive if $h\mid u$ implies $h=1$. Define the arithmetic M\"obius function $\mu_{\rm ar}$ and the cover factor $\ell_h$ by
\begin{equation*}
 \mu_{\rm ar}(h)=
 \begin{cases}
  1 & h=1,\\
  0 & p_0^2\mid h\text{ for some prime }p_0,\\
  (-1)^j & h\text{ is a product of }j\text{ distinct primes},
 \end{cases}
 \qquad \ell_h(y)=\frac{\epsilon(y)}{h\epsilon(y^h)}.
\end{equation*}
In the third case $j\ge1$. We have $\ell_1(y)=1$ and $\mu_{\rm ar}(2)=-1$. For $p=p_u$ we define the refined DT invariants of sheaves on~$X$ with respect to the polarization~$A$ on~$S$ by
\begin{equation}\label{eq:localDT}
 \begin{aligned}
 \Om_{X,A}(u;y)&=\epsilon(y)[z^u]\log_\star J_{A,p},\\
 \Omega_{X,A}(u;y)
 &=\sum_{h\mid u}\mu_{\rm ar}(h)\ell_h(y)\Om_{X,A}(u/h;y^h).
 \end{aligned}
\end{equation}
The bar denotes the rational invariant. Removing multiple covers gives the unbarred invariant. The substitution~$y\mapsto y^h$ takes~$t$ to~$-y^h$ and is made \emph{after} taking the ordered logarithm. Indeed $\ell_i(y)\ell_j(y^i)=\ell_{ij}(y)$ and $\sum_{j\mid h}\mu_{\rm ar}(j)=\mathbf 1_{h=1}$, where the indicator is one exactly for $h=1$. Thus the inverse relation is
\begin{equation*}
 \Om_{X,A}(u;y)=\sum_{h\mid u}\ell_h(y)\Omega_{X,A}(u/h;y^h).
\end{equation*}
At $y=1$ the factor has limit $1/h^2$, the numerical multiple-cover coefficient of Joyce and Song~\cite[Definition 6.10]{JS}. This comparison concerns the coefficients only. We assume no identification with a coarse moduli space. For example, if $v$ is primitive the only divisors of $2v$ are one and two, so
\begin{equation*}
 \Omega_{X,A}(2v;y)=\Om_{X,A}(2v;y)
 -\frac{\epsilon(y)}{2\epsilon(y^2)}\Om_{X,A}(v;y^2).
\end{equation*}

\subsection{The surface inputs}\label{sub:cut}
We bound the slopes of quotients of the pushforward. For fixed support dimension $d$, associate to the slope in~\eqref{eq:types} a rational bound $\ell$ for the increase under twisting by $K$.
\begin{equation}\label{eq:cutdata}
 \begin{array}{c|cc}
 d & \lambda(v) & \ell\\ \hline
 2 & A\cdot c_v/r_v & \max\{0,A\cdot K\}\\
 1 & e_v/(A\cdot c_v) & \text{any }\ell\ge0\text{ with }\ell A-K\text{ nef}.
 \end{array}
\end{equation}
Here~$v=(r_v,c_v,e_v)$ has positive size in the chosen dimension. In the second row a sufficiently large integer works by ampleness. We use~$\lambda(F)=\lambda([F])$. For a pure sheaf~$F$ on~$S$ put
\begin{equation*}
 \lambda_{\min}(F)=
 \min_{F\twoheadrightarrow T}\lambda(T),\qquad
 \lambda_{\max}(F)=\max_{0\ne G\subseteq F}\lambda(G).
\end{equation*}
Here $T$ ranges over nonzero pure quotients of dimension $d$, including $F$. Write $\mu_{\min},\mu_{\max}$ when $d=2$ and $\tau_{\min},\tau_{\max}$ when $d=1$. The maximum is the first slope and the minimum is the last slope in the Harder--Narasimhan filtration for slope stability. We use the convention of increasing subsheaves, with pure semistable factors in strictly decreasing order of slope. In symbols, the factors~$F_i/F_{i-1}$ of~$0=F_0\subsetneq\cdots\subsetneq F_m=F$ satisfy~$\lambda(F_i/F_{i-1})>\lambda(F_{i+1}/F_i)$ for~$1\le i<m$. For Gieseker stability the analogous filtration has semistable factors $G_i=F_i/F_{i-1}$ with $p_{[G_1]}>\cdots>p_{[G_m]}$~\cite[Theorem 1.3.4]{HL}. Equality stays inside a single factor.

Fix the target~$u$ and write~$R=s(u)$, $p=p_u$. Choose one rational number~$b$ with
\begin{equation}\label{eq:bcut}
 b\le\lambda(u)-(R-1)\ell/2 .
\end{equation}
Use this same~$b$ throughout the calculation. Our inputs concern only sheaves on the surface. Define
\begin{equation}\label{eq:cutstack}
 \begin{aligned}
 \cU_b(v)&=\{F\text{ pure on }S:[F]=v,\ \lambda_{\min}(F)\ge b\},\\
 D_b(v)&=t^{C(v)}P(\cU_b(v);y),
 \end{aligned}
 \qquad D_b(0)=1 .
\end{equation}
We view~$\cU_b(v)$ as a stack with isomorphisms and impose its condition on geometric fibers. On a finite-field model the corresponding mass is
\begin{equation*}
 m_{b,v}(Q)=\sum_{F\in\cU_b(v)(\F_Q)/\simeq}\frac{1}{|\Aut_{\F_Q}(F)|}.
\end{equation*}

\label{sub:reconstruct}
\begin{prop}[The filtration formula]\label{prop:vcut}
Let~$S$ be any smooth connected projective complex surface and~$A$ any integral ample divisor. Fix a type~$u$ of support dimension~$d=1$ or~$2$ and positive size~$R=s(u)$. Set~$p=p_u$ and take~$b$ as in~\eqref{eq:bcut}. For~$X=\Tot_S(K)$ one has
\begin{equation}\label{eq:strictprefix}
 J_A(u;y)=
 \sum_{\substack{1\le m\le R,\ v_1+\cdots+v_m=u\\
                  p_{v_1+\cdots+v_j}>p\ (1\le j<m)}}
 (-1)^{m-1}t^{\sum_{1\le i<j\le m}\omega(v_i,v_j)}
 \prod_{i=1}^m D_b(v_i).
\end{equation}
The sum runs over ordered tuples of nonzero types of dimension~$d$ with nonempty~$\cU_b(v_i)$. Only finitely many occur. A finite list containing them can be formed from the numerical lattice, $A,K,\chi_0,u$ and~$b$.

The same finite list suffices for~$\Om_{X,A}(u;y)$ and~$\Omega_{X,A}(u;y)$ if all decompositions are included before imposing the strict inequalities.
\end{prop}

The finite list can contain empty stacks, whose contribution is zero. Its construction in Section~\ref{sub:finitecut} uses intersection numbers and requires no decision about effectivity.

The surface inputs may include unstable sheaves. No maps~$F\to F(K)$ enter these surface counts. To see why a lower slope bound suffices, take a local sheaf of size at most $R$ with pushforward in $\cU_b(v)$ for its type $v$. Cut its Gieseker filtration on $X$ just before the first factor with reduced polynomial at most $p$. If all factors lie above $p$, take the whole filtration. Every factor already taken satisfies the bound on its pushforward. The remaining quotient satisfies it as a whole. The strict prefix inequalities come from inverting the series for the part already taken. For instance, at size two the only subtraction has two entries of size one and~$p_{v_1}>p_{v_2}$. A tie must remain in the semistable coefficient. It enters the logarithm only afterwards.

For the two factors of a Hall product associated to a cut in a phase interval, see Bridgeland~\cite[Proposition 6.4]{Bri} in the quiver setting. Our formula adapts the lower slope bound for twisted bundles on curves in~\cite[Lemmas 2.8--2.9]{MS}. The alternating signs and strict prefix comparisons are familiar from Reineke's inversion~\cite[Theorem 5.1]{Rei}. Here a single cut in the ambient local category suffices. In particular, we never have to construct a Harder--Narasimhan filtration inside a category restricted by the surface slope bound.

\subsection{Two local integration identities}\label{sec:integration}\label{sub:nu}
Over a fixed surface locus, integrating over \emph{all} fields gives the ordinary weight of that locus with the shift~$t^{C(u)}$. For an extension with prescribed local ends of types $a$ (subobject) and $v$ (quotient), integrating over \emph{all} extensions gives the product of their weights with the factor~$t^{\omega(a,v)}$. The proof of Proposition~\ref{prop:vcut} combines these identities.

Keep~$S,A,K,X$ as in Proposition~\ref{prop:vcut}. Fix a support dimension in~$\{1,2\}$. Let~$\mathcal X$ be a finite type open of the stack of local sheaves and set~$\varphi_{\mathcal X}=\varphi|_{\mathcal X}$ with the orientation of~\eqref{eq:intrinsic}. For a finite type map~$f:Z\to\mathcal X$ we use exceptional pullback, characterized by the adjunction
\begin{equation*}
 \Hom(\mathbf R f_!\mathcal A,\mathcal B)
 \simeq\Hom(\mathcal A,f^!\mathcal B),
\end{equation*}
where~$\mathbf R f_!$ is derived pushforward with compact supports and~$\mathcal A,\mathcal B$ are coefficient complexes on~$Z,\mathcal X$, respectively. For the stacks admitting the frame presentations described below, put
\begin{equation}\label{eq:nu}
 \nu(f)=w_{y^{-1}}\big(H^*(Z,f^!\varphi_{\mathcal X})\big),\qquad
 \nu(U)=\nu(i)\quad(i:U\hookrightarrow\mathcal X\text{ locally closed}).
\end{equation}
Here $H^*$ denotes ordinary hypercohomology. We use the ambient complex even for singular~$U$. Shrinking~$\mathcal X$ around the image of~$f$ leaves the formula unchanged since exceptional and ordinary restriction agree on opens. For a constructible locus we sum over a disjoint stratification into locally closed pieces.

We recall the character convention. The monodromic tensor product uses convolution under addition in the geometric model of monodromic mixed Hodge modules~\cite[\S\S5.2.3--5.2.5]{Sym}. Formula~\eqref{eq:monwt} is additive in triangles and multiplicative for this product by~\cite[\S2.2, (6)--(7), Example 2.4 and Proposition 2.5]{Dav}. In particular
\begin{equation*}
 w_y(\mathbb L^{1/2})=-y,\qquad w_y(\mathbb L)=q,\qquad
 w_y(H_c^*(Y,\Q))=P(Y;y).
\end{equation*}
The extra factor~$y$ on the second summand of~\eqref{eq:monwt} is essential. We apply this character at~$y^{-1}$ to ordinary cohomology. In particular~$\mathbb L^{-1/2}$ contributes~$t$. This avoids any identification of ordinary and monodromic duals after forgetting monodromy.

The bounded stacks used for local integration admit presentations~$U=[Y/\GL_h]$ or finite stratifications by such presentations. For coefficients~$\mathcal K$ on~$U$ and the frame map~$f:Y\to U$ the evaluation is
\begin{equation}\label{eq:coeffframe}
 w_{y^{-1}}(H^*(U,\mathcal K))=
 \frac{w_{y^{-1}}(H^*(Y,f^!\mathcal K))}{P(\GL_h;y)}\,.
\end{equation}
Indeed the next vector of a partial frame of length~$k$ lies in the complement of a rank~$k$ subbundle in a rank~$h$ bundle. For a rank~$h$ vector bundle with projection~$f$, smooth purity gives~$f^!\mathcal K=f^*\mathcal K\otimes\mathbb L^{-h}$ and homotopy invariance gives~$\mathbf R f_*f^*\mathcal K=\mathcal K$. Thus the bundle contributes~$q^h$. The triangle for a closed immersion~$i$ and its open complement~$j$,
\begin{equation*}
 i_*i^!\mathcal K\longrightarrow\mathcal K\longrightarrow
 \mathbf Rj_*j^*\mathcal K\longrightarrow i_*i^!\mathcal K[1],
\end{equation*}
gives the factor~$q^h-q^k$ at the frame step of length~$k$. This proves the quotient rule and independence of frames by taking their fiber product.

The denominator in~\eqref{eq:coeffframe} is $\prod_{k=0}^{h-1}(q^h-q^k)$. We expand at infinity in $\Q((y^{-1}))=\{\sum_{j\le j_0}d_j y^j:j_0\in\Z,\ d_j\in\Q\}$. For bounded constructible coefficients on a finite type quotient, ordinary cohomology is bounded below with weights in degree~$i$ bounded below by~$i$ minus a constant. Use the weight bound for ordinary pushforward~\cite[\S\S5.1.1, 5.2.1]{Sym} after forgetting monodromy. The extra shift in~\eqref{eq:monwt} is bounded by one. Thus the calculation is valid weight by weight. In particular~$\nu$ is rational and additive for constructible partitions. For finite type algebraic spaces the weight is a Laurent polynomial, as one sees by stratifying into schemes.

\paragraph{Bounded opens.}
Use the projective bundle of one-dimensional quotients
\begin{equation*}
 \bar\pi:\bar X=\PP_S(\OO_S\oplus\OO_S(-K))\to S,\qquad
 D_\infty=\PP_S(\OO_S(-K)),\qquad \bar X\setminus D_\infty=X .
\end{equation*}
Off $D_\infty$ the first summand trivializes the quotient, leaving a map $\OO_S(-K)\to\OO_S$. Thus this chart is the total space of $K$. The line bundle~$\OO_{\bar X}(D_\infty)$ is relatively ample and restricts trivially to~$X$. For an integer~$m_0$ sufficiently large the divisor~$m_0\bar\pi^*A+D_\infty$ is ample. For a local sheaf of type~$u$ with support disjoint from infinity, the corresponding Hilbert polynomial is~$j\mapsto P_u(m_0 j)$, with the same substitution for all subsheaves. This disjointness is open in families by properness. Consequently for a fixed reduced polynomial~$p$ and size bound there are finitely many Hilbert polynomials, and the local semistables are bounded by~\cite[Definition 4.3 and Theorem 4.4]{Lan}. Indeed one may take a very ample multiple, and semistability bounds the maximal slope for each fixed polynomial. Pushforward gives a bounded family on~$S$ because the supports are finite over~$S$ in families. Numerical types are locally constant by the determinant test of Section~\ref{sec:frames}. This proves the finiteness required in~\eqref{eq:intrinsic}.

For bounded families of pure surface sheaves choose a very ample multiple~$B$ of~$A$ and a uniform integer~$m$ large enough for Castelnuovo--Mumford regularity. The open we use is given by
\begin{equation*}
 F\text{ is }m\text{-regular}\quad\Longleftrightarrow\quad
 H^i(S,F((m-i)B))=0\quad(i>0).
\end{equation*} Regularity is preserved by extensions, finite sums and summands. At fixed type the open has a framed Quot presentation as in Section~\ref{sec:frames}, using regularity in place of semistability. Over it the inverse image on~$X$ is obtained by adjoining a field. This is affine of finite type over the frame scheme. Indeed the relative derived Hom to the canonical twist is perfect and locally represented in degrees zero through two. Fields are the kernel of the first differential, including after base change. We can therefore use a finite type global quotient as ambient stack for any fixed bounded family of ends and their extensions.

\paragraph{Dimensional reduction over all fields.}
For a sheaf of type~$u$ the normalization in~\eqref{eq:cutstack} uses the surface Euler form. Write~$\RHom$ for the derived Hom complex, with $H^i\RHom=\Ext^i$, and use cohomological shifts $H^i(D[n])=H^{i+n}(D)$. In the derived moduli problem the tangent complex at a surface sheaf~$F$ is~$\RHom_S(F,F)[1]$, of Euler characteristic~$-C(u)$. This is the virtual dimension of the surface stack. The derived stack on~$X$ is its cotangent stack with the cotangent directions shifted by~$-1$, over pushforward by~$\pi$~\cite[Theorem 5.1]{Kin}. More explicitly, for the shifted cotangent projection~$\varpi:T^*[-1]\mathfrak Y\to\mathfrak Y$ of a quasi-smooth derived stack of virtual dimension~$m$, dimensional reduction with the standard orientation reads~\cite[(6.2.1.4)]{Sym}
\begin{equation}\label{eq:dimred}
 \mathbf R\varpi_*\varphi\simeq \mathbb L^{m/2}\otimes\mathbb D\Q_{\mathfrak Y}.
\end{equation}
Here~$\varphi$ is the DT vanishing-cycle complex, $\mathbb D$ denotes Verdier duality ($\mathbb D\Q_Z=p_Z^!\Q$ for the structure map~$p_Z:Z\to\operatorname{Spec}\C$), and~$\mathbb L^{1/2}$ is the half Lefschetz twist in the monodromic category~\cite[\S5.2.6]{Sym}. The surface stack satisfies the amplitude condition for quasi-smoothness, since only~$\Ext^0,\Ext^1,\Ext^2$ occur. Remove the twist before taking ordinary weights. More precisely, with~$\mathfrak Y_{\rm cl}$ the classical truncation, $\mathbf R\Gamma$ the derived global sections and~$\vee$ the dual of a vector space, set
\begin{equation*}
 D=\mathbb L^{-m/2}\otimes\mathbf R\Gamma(T^*[-1]\mathfrak Y,\varphi),
 \qquad H^{-i}(D)^\vee\simeq H^i_c(\mathfrak Y_{\rm cl},\Q).
\end{equation*}
The isomorphism follows by Verdier duality. We record the removed factor after dualizing as~$t^{-m}=t^{C(u)}$, assigning~$t=-y$ to a half twist. The dualizing complex pushed to a point is bounded below with weights at least~$i$ in degree~$i$~\cite[\S5.1.1]{Sym}, so each weight in the dual series receives only finitely many contributions. For quotient stacks the division by the frame group is understood at~$y=\infty$. Indeed, extending a partial frame of length~$i$ in a rank~$h$ bundle contributes~$y^{2h}-y^{2i}$, giving exactly the full frame polynomial after~$h$ steps.

Write~$\mathcal Y$ for the surface regularity open above and~$\varpi$ for the map from its full inverse image induced by~$\pi_*$. Use the derived structures for the shifted cotangent description and classical truncations for the constructible loci.

Kinjo~\cite[Corollaries 5.2--5.3]{Kin} treats the full stack and, for trivial canonical bundle, the semistable inverse image. Here we first work over an arbitrary bounded surface locus and postpone the local stability test to Section~\ref{sec:cut}.

\begin{lem}\label{lem:fullfiber}
For a constructible locus~$B\subset\mathcal Y$ of type~$u$ one has
\begin{equation}\label{eq:fullfiber}
 \nu(\varpi^{-1}B)=t^{C(u)}P(B;y).
\end{equation}
\end{lem}
\begin{proof}
Apply~\eqref{eq:dimred} with virtual dimension~$-C(u)$. On a locally closed piece~$i:B\hookrightarrow\mathcal Y$, base change of ordinary pushforward along exceptional pullback gives
\begin{equation*}
 i^!\mathbf R\varpi_*\varphi\simeq
 \mathbb L^{-C(u)/2}\otimes i^!\mathbb D\Q_{\mathcal Y}
 \simeq\mathbb L^{-C(u)/2}\otimes\mathbb D\Q_B .
\end{equation*}
Here the left hand side computes the pushforward of the exceptional restriction upstairs. This base change is the dual of base change for pushforward with compact supports, and holds with monodromy by the underlying six operations~\cite[\S5.2.1]{Sym}. Ordinary cohomology of~$\mathbb D\Q_B$ is dual to compactly supported cohomology of~$\Q_B$. Taking~$w_{y^{-1}}$ and summing the pieces proves the assertion.
\end{proof}

\paragraph{Integration over extensions.}
For local types~$a,v$ let~$\mathcal E(a,v)$, with both ends nonzero and pure of the same dimension, parametrize exact sequences
$0\to U\to E\to V\to0$ with~$[U]=a$, $[V]=v$, where brackets use pushforward. For such a sequence~$\sigma$ set
\begin{equation*}
 \mathrm{ev}(\sigma)=E,\qquad \mathrm{gr}(\sigma)=(U,V).
\end{equation*} We always take the whole stack of extensions of the indicated ends.

\begin{lem}[Local extension identity]\label{lem:extint}
Let~$B_a,B_v$ be bounded constructible families of ends, with the induced stack structures. The weight on~$\mathrm{gr}^{-1}(B_a\times B_v)$ pulled back along~$\mathrm{ev}$ is
\begin{equation}\label{eq:extint}
 \nu\bigl(\mathrm{ev}|_{\mathrm{gr}^{-1}(B_a\times B_v)}\bigr)=t^{\omega(a,v)}\nu(B_a)\nu(B_v),\qquad
 \omega(a,v)=\chi(a,v)-\chi(v,a).
\end{equation}
One may also pull the extension correspondence back along finite type maps to the ends from stacks stratified by general linear quotients, using pulled back coefficients on both sides.
\end{lem}
\begin{proof}
We give the details of the application of the integral isomorphism of Kinjo, Park and Safronov~\cite[Corollary 7.19 and Remark 7.20]{KPS}, in the mixed Hodge form~\cite[(6.2.3.1)]{Sym}. Work on the inverse image of the regularity open just constructed for the total type, with the two end opens chosen using the same bound. This oriented shifted cotangent stack is quasi-separated with affine stabilizers and quasi-compact components. Its graded points are quasi-compact on each prescribed grading by the quotient criterion~\cite[\S2.3.7]{Sym}. In the frame description the grading splits the frame space into fixed weight spaces, and one uses the fixed locus and the product of the corresponding general linear groups.

Give the two nonzero summands independent scalar weights, with the weight of the subobject higher than that of the quotient. On each component this defines a non-degenerate grading, since the two scalars act faithfully on the sum. The two-block filtration for this order is the exact sequence above. In the decreasing Rees filtration we have~$F^j E=E$ for~$j\le0$, $F^1 E=U$ and~$F^j E=0$ for~$j\ge2$. The associated graded is~$V$ in weight zero and~$U$ in weight one. Conversely the equivariant flat family gives these steps by taking its weight submodules inside the family over the punctured line~\cite[\S4.1, p.~26]{HFJ}. In a flat family the graded pieces are flat by taking weight summands on the zero fiber, and the steps are flat by successive extension. The regularity bound excludes no extensions of these ends. The nonzero weights of the tangent complex on the split object are differences of the two characters, so this order selects a chamber. Indeed the two characters have distinct values on the chosen cocharacter. If neither difference occurs on a component, the arrangement there is empty and the whole face is the unique chamber. The localized orientation on the graded stack is the product cotangent orientation by~\cite[(6.1.12.3)]{Sym} applied to the critical locus of zero on the derived surface open. Thus its vanishing-cycle complex is the exterior product by~\cite[(6.2.1.3)]{Sym}.

The virtual dimension of the filtered stack is the Euler characteristic of the filtration-preserving part of the shifted derived endomorphism complex at the split object~\cite[Proposition 5.11]{KPS}. Each diagonal block has Euler characteristic zero by threefold duality. The remaining block is~$\RHom_X(V,U)[1]$. Write $\chi_X(V,U)=\sum_{j=0}^3(-1)^j\dim\Ext_X^j(V,U)$ and $\chi_S(F,G)=\chi([F],[G])$. The two-term resolution of a module over the symmetric algebra gives
\begin{equation*}
 \chi_X(V,U)=\chi(v,a)-\chi_S(\pi_*V,\pi_*U(K))
            =\chi(v,a)-\chi(a,v).
\end{equation*}
Indeed for $F=\pi_*V$ and its field $\phi$ the resolution is
\begin{equation*}
 0\longrightarrow\pi^*(F(-K))
 \xrightarrow{\,\xi-\pi^*\phi\,}\pi^*F\longrightarrow V\longrightarrow0 ,
\end{equation*}
where $\xi$ denotes multiplication by the tautological section of $\pi^*K$ and $\phi$ is viewed as $F(-K)\to F$. The first map is injective by the leading coefficient of a polynomial. Adjunction and surface Serre duality give the displayed identity. The filtered virtual dimension is therefore~$\omega(a,v)$.

With this order the integral isomorphism reads
\begin{equation*}
 \mathbf R\mathrm{gr}_*\,\mathrm{ev}^!\varphi
 \simeq\mathbb L^{-\omega(a,v)/2}\otimes(\varphi_a\boxtimes\varphi_v),
\end{equation*}
where subscripts denote the two local opens. Exceptional base change as in Lemma~\ref{lem:fullfiber}, followed by ordinary cohomology and the product rule for~\eqref{eq:monwt} at~$y^{-1}$, proves all assertions. Indeed convolution uses ordinary pushforward along addition~\cite[\S5.2.4]{Sym}. Exceptional base change in the base variables and the ordinary K\"unneth formula therefore apply also to the monodromic exterior product.
\end{proof}

When a filtration is unique on geometric points we identify its integrated weight with that of its image. Indeed the forgetful map in our applications is representable of finite type by relative flag Quot spaces, with a single geometric point over each point of its image. After a frame base change it is a piecewise isomorphism on reductions in characteristic zero. To see this, use constructibility of the image, pass to an irreducible piece and take the dominant component. The generic extension of function fields is purely inseparable, hence trivial. Restrict to an open of isomorphism and proceed by noetherian induction. The coefficients in this comparison are always pulled back from the unfiltered object.

\paragraph{Objects of one reduced polynomial.}
We record a categorical fact used both for logarithms and for the section counts below. Over an algebraically closed field let $T=S$ or, in the local problem, $T=X$. Denote by $\operatorname{Coh}_{\rm prop}(T)$ the category of coherent sheaves with proper support. For a fixed reduced polynomial $p$ of degree one or two take the full subcategory
\[
 \mathcal B_p(T)=\{0\}\ \cup\
 \{E\in\operatorname{Coh}_{\rm prop}(T):E\text{ pure semistable},\ p_{[E]}=p\}.
\]
The local polynomial and stability test are those of Section~\ref{sub:local}. We abbreviate $\mathcal B_p(S)$ to $\mathcal B_p$.

\begin{lem}\label{lem:fixedcat}
The category $\mathcal B_p(T)$ is abelian and closed under extensions. Its simple objects are precisely the stable objects. Each object $E\ne0$ has a filtration with at most $s([E])$ simple factors.
\end{lem}
\begin{proof}
For a nonzero morphism $F\to G$ in the category, write $I$ for its image. Purity of $G$ gives $\dim I=\deg p$. If the kernel $L$ is nonzero, the identity
\[
 \operatorname{lc}(P_{[F]})p
 =\operatorname{lc}(P_{[L]})p_{[L]}+\operatorname{lc}(P_{[I]})p_{[I]}
\]
and $p_{[L]}\le p$ imply $p_{[I]}\ge p$. This also holds for $L=0$. The reverse inequality follows from $I\subset G$. Thus $I$ and any nonzero $L$ have polynomial $p$ after reduction and inherit semistability. A nonzero cokernel has Hilbert polynomial $(\operatorname{lc}(P_{[G]})-\operatorname{lc}(P_{[I]}))p$. The coefficient must be positive, since a nonzero sheaf has positive Hilbert polynomial for large twists. A nonzero subsheaf of smaller dimension in the cokernel would lift to a subsheaf of $G$ with the leading coefficient of $I$ and strictly larger Hilbert polynomial. A destabilizing subsheaf of full dimension would also lift to a destabilizing subsheaf. This proves the assertion about kernels and cokernels.

An extension is pure since a subsheaf of smaller dimension has zero image in both factors. Intersecting an arbitrary subsheaf with the first factor and taking its image in the second proves semistability by the same weighted average. A proper nonzero subsheaf with equality is semistable and belongs to the category. This proves the assertion about simplicity. Finally $s$ is additive and strictly positive on nonzero objects. Splitting successive nonsimple factors into subobject and quotient must therefore terminate.
\end{proof}

\subsection{A single cut in the local filtration}\label{sec:cut}\label{sub:finitecut}\label{sub:line}
To prove Proposition~\ref{prop:vcut} we use two filtrations in different categories. The slope filtration on the surface bounds the family to be counted. The Gieseker filtration on the threefold separates a local semistable coefficient from that count. Only the second filtration enters the alternating sum.

Use the slopes and the constant~$\ell$ in~\eqref{eq:cutdata}. For a pure local object~$E=(F,\phi)$, slope semistability means
\begin{equation*}
 \lambda(G)\le\lambda(F)\quad
 (0\ne G\subsetneq F,\ \phi(G)\subseteq G(K)).
\end{equation*} In dimension two it suffices to test smaller positive ranks. Local Gieseker semistability implies this condition.

\begin{lem}\label{lem:fieldgap}
If~$E$ is slope semistable on~$X$ and~$F=\pi_*E$, the consecutive slopes of the surface slope filtration of~$F$ differ by at most~$\ell$. Thus
\begin{equation}\label{eq:fieldgap}
 \lambda_{\min}(F)\ge\lambda(F)-(s([F])-1)\ell/2 .
\end{equation}
\end{lem}
\begin{proof}
For slope-semistable surface factors~$U,V$ and a nonzero map~$U\to V(K)$, let~$I$ be its image. Since~$I$ is a pure quotient of~$U$ and~$I(-K)$ is a subsheaf of~$V$,
\begin{equation*}
 \lambda(U)\le\lambda(I)\le\lambda(I(-K))+\ell\le\lambda(V)+\ell.
\end{equation*}
In dimension one the middle difference is~$K\cdot c_1(I)/(A\cdot c_1(I))$. In particular we need no preservation of curve semistability by the twist. If two successive slopes differ by more than~$\ell$, let $G$ be the filtration term ending at the higher slope. Applying the vanishing between every earlier and later factor gives~$\Hom(G,(F/G)(K))=0$. Then~$G$ is invariant and its slope is strictly greater than the average. This is impossible. Repeat each slope according to the positive integer size of its factor. In the resulting list of length~$s=s([F])$ the entry at position~$i$ exceeds the last by at most~$(s-i)\ell$. Their average proves~\eqref{eq:fieldgap}.
\end{proof}

The bound~$\lambda_{\min}\ge b$ passes to pure quotients of the same dimension by composition. To check extensions, use the additive functions
\begin{equation*}
 \sigma_{2,b}(W)=A\cdot c_1(W)-b\rk W,\qquad
 \sigma_{1,b}(W)=e(W)-b A\cdot c_1(W)
\end{equation*}
on sheaves of dimension at most~$d$ for the corresponding index~$d$. In dimension~$d$ they give~$s([W])(\lambda(W)-b)$. In smaller dimension they are nonnegative by effectivity of the support cycle or nonnegativity of length. Thus for pure~$F$ of dimension~$d$ we have
\begin{equation*}
 \lambda_{\min}(F)\ge b\quad\Longleftrightarrow\quad
 \sigma_{d,b}(W)\ge0\quad\text{for every quotient }F\twoheadrightarrow W .
\end{equation*}
Indeed one can first remove the largest subsheaf of~$W$ of dimension less than~$d$. Every quotient of an extension is an extension of quotients, as seen by taking the image of the subobject. Additivity now proves the bound for extensions, hence also for finite sums. Direct summands are quotients.

\paragraph{A finite set of surface inputs.}
Consider all ordered decompositions of~$u$ into types realized in~$\cU_b$, with no inequality on prefixes. Let $\mathcal T$ be the set of all their nonzero entries. Use~$\cU_b(0)=\{0\}$ for the stack of the zero sheaf. Then
\begin{equation*}
 \mathcal T=\{v\in\mathcal N_d:u-v\in\mathcal N_d\cup\{0\},\
 \cU_b(v)\ne\varnothing,\ \cU_b(u-v)\ne\varnothing\}.
\end{equation*} Indeed, one can take the direct sum of all other entries. Any further decomposition of an entry into realized types uses only members of~$\mathcal T$.

For positive rank put~$M=b+R(\lambda(u)-b)$ and~$U_0=\max\{b^2,M^2\}/(2A^2)$. Take the surface slope factors of every entry in one decomposition. For each such factor~$w=(r_w,c_w,e_w)$, additivity of~$r_w(\lambda(w)-b)$ and its nonnegativity give~$b\le\lambda(w)\le M$. By the ordinary Bogomolov inequality in characteristic zero~\cite[Theorem 3.13]{LanProj} and Hodge index,
\begin{equation}\label{eq:cutlattice}
 a(u)-(R-r_w)U_0\le a(w)\le\frac{c_w^2}{2r_w}
 \le r_w U_0 .
\end{equation}
The lower bound uses the upper bound on all the other factors. Thus~$A\cdot c_w$ is bounded and~$c_w^2$ bounded below. The lattice orthogonal to~$A$ is negative definite, so one can enumerate the finitely many possibilities for~$c_w$ and then for~$e_w$. Take sums of at most~$R$ entries from this list, allowing repetitions and imposing the total size bound.

For curves an integral component~$C$ satisfies
\begin{equation*}
 1\le A\cdot C\le R,\qquad (C+K/2)^2\ge K^2/4-2 .
\end{equation*}
The second inequality follows from adjunction and nonnegative arithmetic genus. The same lattice argument gives a finite list. Take sums with multiplicity of total degree at most~$R$. For each resulting class~$\gamma$ of degree~$s=A\cdot\gamma$ use the integers in
\begin{equation*}
 bs\le e_v\le e_u-b(R-s).
\end{equation*}
These constructions require no test for effectivity. They may include empty stacks, whose complex weights vanish. Lattice enumeration is over the complex surface. We will spread the entire finite list and will not impose these characteristic-zero inequalities anew on a reduction.

\paragraph{Separating the two parts of a filtration.}
Each~$\cU_b(v)$ is bounded. Indeed, its largest slope is at most~$b+s(v)(\lambda(v)-b)$ by the same additive estimate, so~\cite[Theorem 4.4]{Lan} applies at fixed polynomial. We give the frame and openness details in Section~\ref{sub:cutframes}. The local objects with pushforward in this stack also form a bounded family, by the description of fields in Section~\ref{sec:integration}.

Use~$\star$ of~\eqref{eq:star} on the basis with degrees in~$\{0\}\cup\mathcal T$, discarding sums outside this set. This algebra is associative. If a sum of realized degrees is retained, each partial sum is retained by taking direct sums and adjoining the complement. The ideal spanned by the positive degrees is nilpotent since size is at most~$R$. If~$\mathcal T$ is empty there is no semistable local object of type~$u$ by Lemma~\ref{lem:fieldgap}. Both logarithmic invariants also vanish, since a product of semistable terms of total degree~$u/h$ at fixed polynomial gives a semistable direct sum of degree~$u$ after~$h$ repetitions by Lemma~\ref{lem:fixedcat}. Otherwise~$u\in\mathcal T$. Let
\begin{equation*}
 D=1+\sum_{v\in\mathcal T}D_b(v)z^v .
\end{equation*}
By Lemma~\ref{lem:fullfiber}, this is the local series for all fields over the indicated surface stacks.

Split the ordinary local Gieseker filtration just after all factors with reduced polynomial strictly greater than~$p$. For~$v\in\mathcal T$ let~$E$ run over~$\varpi^{-1}\cU_b(v)$ and let~$p_i(E)$ denote the reduced polynomials of its local Gieseker factors in decreasing order. Define the two loci
\begin{equation*}
 \mathcal H_v=\{E:\min_i p_i(E)>p\},\qquad
 \mathcal L_v=\{E:\max_i p_i(E)\le p\}.
\end{equation*}
Their local series are
\begin{equation*}
 H_>=1+\sum_{v\in\mathcal T}\nu(\mathcal H_v)z^v,\qquad
 L_\le=1+\sum_{v\in\mathcal T}\nu(\mathcal L_v)z^v .
\end{equation*}

These conditions are constructible. For the relative Harder--Narasimhan filtration see~\cite[Theorem 2.3.2]{HL}. On the compactification of Section~\ref{sec:integration} use a fixed very ample multiple of the indicated polarization. Reduced-polynomial comparisons are unchanged. To recall the finiteness argument, in a bounded flat family the generic geometric filtration on each irreducible base descends to the function field by uniqueness in characteristic zero. It extends over a dense open by relative flag Quot. After shrinking, the quotients are flat, pure and semistable by openness, so this is the filtration on that open. Noetherian induction on a finite type frame scheme suffices. All factors have support disjoint from infinity.

We claim that
\begin{equation}\label{eq:onestep}
 D=H_>\star L_\le .
\end{equation}
Every factor taken in the first part has slope at least~$\lambda(u)$ by~\eqref{eq:hilb} and size at most~$R$. Its pushforward satisfies the lower bound by~\eqref{eq:bcut} and Lemma~\ref{lem:fieldgap}. Their successive extension still satisfies it. When nonzero, the second part is a pure quotient, so its pushforward satisfies the bound as a whole. We impose no bound on the individual factors of this quotient. Conversely, every local extension with the first part as subobject and the second as quotient belongs to the inverse image. Concatenating their filtrations gives strictly decreasing reduced polynomials across the cut. Uniqueness recovers the two parts. Lemma~\ref{lem:extint} for these unrestricted extensions and the comparison for unique filtrations following it prove~\eqref{eq:onestep}, including the two trivial cuts.

The reduced polynomial of a sum is the average weighted by leading coefficients. Thus the positive degrees in~$H_>$ lie strictly above~$p$ and those in~$L_\le$ at or below~$p$. At equality the latter series counts only semistables, and includes every such object by Lemma~\ref{lem:fieldgap}. Write~$G=H_>^{-1}$ for the inverse under~$\star$. Its nonconstant terms are also supported strictly above~$p$. If~$\operatorname{pr}_{>p}$ retains precisely the nonzero degrees with polynomial~$>p$, the identity~$G\star D=L_\le$ gives
\begin{equation*}
 G=1-\operatorname{pr}_{>p}\big(G\star(D-1)\big).
\end{equation*}
Iterating this finite recursion, each multiplication on the right appends one entry and tests the entire prefix formed so far. For~$[z^u](G\star D)$ the last entry is appended without a test. A word of length~$m$ therefore has~$m-1$ minus signs and exactly the proper prefix tests in~\eqref{eq:strictprefix}. Bilinearity supplies its exponent.

For the logarithm, take any nonzero product of coefficients at polynomial~$p$ and total degree~$u/h$ with~$h\mid u$. Every contributing local semistable has pushforward satisfying the same bound. Repeating the list~$h$ times gives a decomposition of~$u$ into realized types. This remains true when any coefficient is expanded by the recursion. Hence the one list suffices, including for the substitutions~$y\mapsto y^h$ after the logarithm.

\paragraph{Two checks on the order of the factors.}
In rank two the subtracted terms have~$p_a>p_v$ for~$a+v=u$ of ranks one and one. With the largest allowed~$b$ and~$A\cdot K\ge0$, the slope of the second term must satisfy
\begin{equation*}
 A\cdot c_v\ge (A\cdot c_u-A\cdot K)/2
 \quad\Longleftrightarrow\quad A\cdot(c_a-c_v)\le A\cdot K .
\end{equation*}
For a nonzero map from the first factor to the canonical twist of the second, the same inequality follows by taking double duals. We will use this observation in Section~\ref{sec:correction}.

In rank three restrict the sums to the ordered decompositions with nonempty~$\cU_b(v_i)$ and put
\begin{equation*}
 W(v_1,\ldots,v_m)=t^{\sum_{1\le i<j\le m}\omega(v_i,v_j)}
 \prod_{i=1}^{m}D_b(v_i).
\end{equation*} Formula~\eqref{eq:strictprefix} becomes
\begin{equation*}
 J_A(u;y)=D_b(u)
 -\sum_{\substack{a+v=u\\p_a>p}} W(a,v)
 +\sum_{\substack{a+v+w=u\\p_a>p,\ p_w<p}} W(a,v,w).
\end{equation*}
The first sum allows both orders of the ranks one and two. In the last sum all ranks are one. The comparison~$p_{a+v}>p$ is equivalent to~$p_w<p$ by averaging. There is no inequality on~$p_v$ alone. In particular sorting the individual polynomials would give a different formula.

\paragraph{A doubled line with empty surface moduli.}
Let~$S\subset\PP^3$ be a smooth quintic containing a line~$C$. For example the Fermat quintic contains the line~$x_0+x_1=x_2+x_3=0$. Set~$A=K=\OO_S(1)$ and~$u=(0,2[C],1)$, with~$[C]$ the numerical divisor class. Then
\begin{equation}\label{eq:doubleline}
 \M(u)=\varnothing,\qquad
 \Om_{X,A}(u;y)=\Omega_{X,A}(u;y)=t^5 .
\end{equation}
Indeed~$C^2=-3$ by adjunction. Every effective cycle of class~$2[C]$ contains~$C$ by negative intersection, and the same argument applied to the residual class forces the cycle~$2C$. Take~$\ell=1$ and~$b=0$ in~\eqref{eq:bcut}. A sheaf~$F$ in~$\cU_0(u)$ has all slope factors supported on~$C$ with slopes in~$[0,1]$, since their Euler characteristics are nonnegative and sum to one. For every nonzero pure sheaf~$V$ on this support, $c_1(V)=m[C]$ with~$m>0$. Thus
\begin{equation*}
 \tau(V(C))-\tau(V)=\frac{mC^2}{mA\cdot C}=-3 .
\end{equation*}
The same shift applies to every subsheaf, so the slope filtration twists to that of~$F(C)$. Its largest slope is at most~$-2$, below~$\lambda_{\min}(F)$, and hence~$\Hom(F,F(C))=0$. The section cutting out~$C$ acts by zero, so~$F$ is a rank-two vector bundle on the line. The same reasoning applies to any semistable surface sheaf of the target type.

Splitting on~$\PP^1$ and the condition~$e(F)=1$ give
\begin{equation*}
 F\simeq\OO_C(a)\oplus\OO_C(-1-a),\qquad a\ge0 .
\end{equation*}
The second summand has slope~$-a\ge0$, forcing~$a=0$. The first summand destabilizes~$F$. Its automorphisms have two nonzero diagonal entries and two free upper triangular coordinates. The only proper ordered decomposition passing the test in~\eqref{eq:strictprefix} has factors~$\OO_C,\OO_C(-1)$ in that order. Indeed their degrees against~$A$ are one, and the two Euler characteristics must be~$1,0$. Each such factor has generic length one along~$C$, so multiplication by its ideal has zero-dimensional image and vanishes by purity. Thus these factors are line bundles on~$C$. Using~$C(v)=-c_v^2$ for curve types, we get
\begin{equation*}
 J_A(u;y)=\frac{t^{12}}{q^2(q-1)^2}-\frac{t^6}{(q-1)^2}
         =\frac{t^6}{q-1}.
\end{equation*}
To compute these stack weights, take frames. Each single orbit on reductions is the homogeneous space of the frame group by the displayed automorphism group, a split extension of a torus by a vector group, whose torsors are Zariski locally trivial. The coprime degree and Euler characteristic exclude both equal-polynomial splittings and multiple covers. Multiplying by~$\epsilon(y)$ proves~\eqref{eq:doubleline}. Geometrically a nonzero component~$\OO_C\to\OO_C(-1)(K)$ breaks invariance of the unique destabilizing line.

\subsection{When pushforward preserves semistability}\label{sec:ordered}\label{sub:inverse}\label{sub:quarticwall}
A semistable surface sheaf $F$ remains semistable upstairs for every field, since only invariant subsheaves enter the local test. The doubled line shows that the converse can fail. We first single out a condition on curve classes that ensures the converse.

For an effective curve class~$\beta$ write~$0<\gamma\le\beta$ if~$\gamma$ is a nonzero effective numerical class and~$\beta-\gamma$ is effective or zero. Consider the test
\begin{equation}\label{eq:double}
 H\cdot\delta\ge0\qquad\text{for every nonzero effective class }\delta
 \text{ with }2\delta\le\beta\,.
\end{equation}
A nonzero image from one curve factor to the canonical twist of another has a cycle contained in the cycles of both factors. This explains the multiplicity two in the test.

Keep the notation of Proposition~\ref{prop:vcut} and fix a type~$u$ of positive size. The \emph{inverse image condition} holds at~$u$ when
\begin{equation*}
 E\text{ semistable on }X
 \quad\Longleftrightarrow\quad
 \pi_*E\text{ semistable on }S
 \quad\text{for every pure local }E\text{ of type }u .
\end{equation*}
This condition allows nonzero fields. To measure its effect, set~$p=p_u$ and replace the local coefficients in~\eqref{eq:intrinsic} by the weights of the full inverse images of the semistable surface stacks. We leave $A$ implicit in the surface series $I_p$ and write it explicitly in the invariants
\begin{equation}\label{eq:orderedDT}
 \begin{aligned}
 I_p&=1+\sum_{v\in\Gamma}t^{C(v)}P(\M(v);y)z^v\,,\\
 \Om_{S,A}(u;y)&=\epsilon(y)[z^u]\log_\star I_p\,,\\
 \Omega_{S,A}(u;y)&=\sum_{h\mid u}\mu_{\rm ar}(h)\ell_h(y)\Om_{S,A}(u/h;y^h)\,.
 \end{aligned}
\end{equation}
The two series $I_p$ and $J_{A,p}$ use the same ordered product. When $\omega|_{\Gamma\times\Gamma}=0$, this product is commutative and $\log_\star$ reduces to the ordinary logarithm $\log$. For a commutative series~$J=J(y,z)$ with constant term one write
\begin{equation*}
 \log J=\sum_{m\ge1}\frac{(-1)^{m-1}}m(J-1)^m,\qquad
 \Log J=\sum_{h\ge1}\frac{\mu_{\rm ar}(h)}{h}\log J(y^h,z^h).
\end{equation*}
The second expression defines the plethystic logarithm, with~$z^v\mapsto z^{hv}$ in its $h$th term. Then~\eqref{eq:orderedDT} becomes
\begin{equation}\label{eq:dt}
 \Om_{S,A}(u;y)=\epsilon(y)[z^u]\log I_p,\qquad
 \Omega_{S,A}(u;y)=\epsilon(y)[z^u]\Log I_p .
\end{equation}
Indeed $[z^u]\log I_p(y^h,z^h)$ vanishes unless~$h\mid u$. When~$h\mid u$ we have
\begin{equation*}
 \frac{\epsilon(y)}h [z^u]\log I_p(y^h,z^h)
 =\frac{\epsilon(y)}{h\epsilon(y^h)}\Om_{S,A}(u/h;y^h).
\end{equation*}
Multiplication by~$\mu_{\rm ar}(h)$ and summation give the multiple-cover formula
\begin{equation}\label{eq:cover}
 \Omega_{S,A}(u;y)=\sum_{h\mid u}\mu_{\rm ar}(h)\ell_h(y)\Om_{S,A}(u/h;y^h).
\end{equation}
The same identities hold for series supported on a submonoid on which~$\omega$ vanishes.

The surface and local invariants can differ. For the doubled line in Section~\ref{sub:line}, coprimality excludes equal-polynomial splittings and multiple covers. Since $\M(u)$ is empty, \eqref{eq:dt} and~\eqref{eq:doubleline} give
\begin{equation*}
 \Omega_{S,A}(u;y)=0,\qquad \Omega_{X,A}(u;y)=t^5.
\end{equation*}

For~$u=(r,c,e)$ of positive rank put~$g=\gcd(r,A\cdot c)$. For curves we use the test on repeated classes in~\eqref{eq:double}.

\begin{prop}[Local recovery by pushforward]\label{prop:vinverse}
The inverse image condition holds for every type of positive rank if and only if~$K\cdot A<0$ or~$K\equiv0$. Every semistable local sheaf of positive pushforward rank has zero field if and only if~$K\cdot A<0$.

Suppose~$K\cdot A=0$ and~$K\not\equiv0$. Set~$\kappa=-K^2>0$. For each torsion-free slope-semistable~$F$ of type~$u$,
\begin{equation}\label{eq:variance}
 \Hom(F,F(K))\ne0\quad\Longrightarrow\quad
 \Delta(u)\ge\frac{\kappa r^2}{2g}\,.
\end{equation}
If~$g=1$ or~$\Delta(u)<\kappa r^2/(2g)$ the inverse image condition holds at~$u$ with zero field. In rank two the inverse image condition can fail at equality.

For a curve type~$(0,\beta,e)$, condition~\eqref{eq:double} implies the inverse image condition. The inverse image condition holds for all pure curve types if and only if~$H$ is nef.

If the inverse image condition holds at~$u$, then
\begin{equation*}
 \begin{aligned}
 J_A(u;y)&=t^{C(u)}P(\M(u);y)\,,\\
 \Om_{X,A}(u;y)&=\Om_{S,A}(u;y)\,,\qquad
 \Omega_{X,A}(u;y)=\Omega_{S,A}(u;y)\,.
 \end{aligned}
\end{equation*}
In this case, given the reduction and presentation bounds of Proposition~\ref{prop:vframes}, one surface mass per type on a finite list over a common extension determines all three functions.
\end{prop}

We prove the criteria first. A direct-sum argument then passes the condition at~$u$ to the summands in both logarithms. Here we integrate over all fields, whereas the regularity argument at~$y=1$ in Proposition~\ref{prop:vlocalpoles} also uses the local extension identity.

\paragraph{Vanishing in families.}
Let~$\mathcal I$ be the ideal of the zero section in~$X$. The ideal~$\pi_*\mathcal I$ in~$\pi_*\OO_X$ is generated by the degree-one part~$\OO_S(-K)$. Write~$\phi(K)=\phi\otimes\mathrm{id}_{\OO_S(K)}$. The correspondence~\eqref{eq:field} gives
\begin{equation*}
 \mathcal I E=0\ \Longleftrightarrow\ \phi=0,\qquad
 \mathcal I^2 E=0\ \Longleftrightarrow\ \phi(K)\circ\phi=0 .
\end{equation*} For a flat family~$F$ over a base~$T$, let~$p_T:S\times T\to T$ be the projection. As in Section~\ref{sec:integration}, the complex
\begin{equation*}
 \mathbf R p_{T*}\mathbf R\mathcal H\!om(F,F(K))
\end{equation*}
is perfect and commutes with derived base change. For a geometric point~$x$ of~$T$ write~$F_x$ for the restriction to the fiber. If~$\Hom(F_x,F_x(K))=0$ for every~$x$, its fibers have cohomology only in degrees at least one. In a local finite free model we may therefore split off invertible minors to cancel all terms in degrees at most zero. Thus the relative Hom sheaf vanishes, even for a nonreduced base.

\paragraph{Repeated curve classes.}
Let~$(F,\phi)$ be a semistable pair of type~$(0,\beta,e)$ satisfying~\eqref{eq:double}. If~$F$ is unstable, let~$G$ be the first term of its Harder--Narasimhan filtration. A nonzero composite~$G\xrightarrow{\phi|_G} F(K)\to(F/G)(K)$ induces a nonzero map~$G\to T(K)$ for some later factor~$T$, by taking the first filtration step containing the image and projecting to its quotient. Write~$J$ for the image in~$T(K)$ and~$\delta=c_1(J)$. Purity makes~$\delta$ nonzero. It occurs in both~$G$ and~$T$, since~$J$ is a quotient of~$G$ and~$J(H)$ is a subsheaf of~$T$. Additivity of the generic lengths along each component gives~$2\delta\le\beta$. By~\eqref{eq:double} and the two semistability tests,
\begin{equation*}
 \tau(G)\le\tau(J)\le\tau(J)+\frac{H\cdot\delta}{A\cdot\delta}
 =\tau(J(H))\le\tau(T)<\tau(G)\,.
\end{equation*}
Thus~$G$ is invariant and destabilizes upstairs, a contradiction.

Nefness of~$H$ suffices in every curve type. Conversely, suppose~$K\cdot C>0$ for an integral curve~$C$. Take~$F=\OO_C\oplus\OO_C(K)$ with~$\phi$ mapping the second summand identically to the twist of the first and killing the first. The second summand destabilizes~$F$. At the generic point of~$C$ the only invariant line is the first summand. Every invariant subsheaf of generic rank one therefore lies in~$\OO_C$, since~$\OO_C(K)$ is torsion free on~$C$. Its slope is at most~$\tau(\OO_C)<\tau(F)$. A proper subsheaf of full generic rank loses positive length. This gives a stable sheaf upstairs with unstable pushforward.

\paragraph{A criterion in positive rank.}
In positive rank we first compare slopes~$\mu(F)=A\cdot c_1(F)/\rk F$. Suppose~$K\cdot A\le0$ and~$(F,\phi)$ is Gieseker semistable. If~$F$ is slope unstable, its first slope destabilizer has no maps to any later slope factor twisted by~$K$. Indeed~$\mu(V(K))=\mu(V)+A\cdot K$ for every torsion-free~$V$ of positive rank, so twisting preserves slope semistability. The first term is therefore invariant, and its larger slope makes its reduced Hilbert polynomial larger by~\eqref{eq:hilb}. This contradiction proves slope semistability of~$F$. If~$g=\gcd(r,A\cdot c)=1$, equality of slopes is impossible in any smaller positive rank. In that case~$F$ is slope stable and hence Gieseker stable.

\begin{prop}\label{prop:criterion}
The equivalence between Gieseker semistability on~$X$ and Gieseker semistability of the pushforward holds for all pure sheaves of proper support and positive pushforward rank if and only if
\begin{equation*}
 K_S\cdot A<0\quad\text{or}\quad K_S\equiv0\,.
\end{equation*}
All such semistable sheaves are scheme-theoretically supported on the zero section if and only if~$K_S\cdot A<0$.
\end{prop}
\begin{proof}
For~$K\cdot A<0$ the slope comparison just proved gives~$\Hom(F,F(K))=0$, as in Toda~\cite[(8) and Lemma 2.3]{Toda}. Hence every subsheaf is invariant, and the vanishing holds in families by the argument above. For~$K\equiv0$ twisting preserves every Hilbert polynomial by Riemann--Roch. If~$F$ were Gieseker unstable, its first Harder--Narasimhan term~$G$ would have no maps to~$(F/G)(K)$ by the strict ordering of the reduced polynomials. It would therefore be invariant and destabilizing.

For the converse take a line bundle~$L$ and put
\begin{equation}\label{eq:jordan}
 F=L\oplus L(K),\qquad
 \phi=\begin{pmatrix}0&1\\0&0\end{pmatrix}:F\longrightarrow L(K)\oplus L(2K)\,.
\end{equation}
The sheaf upstairs is pure since~$F$ is torsion free. The second iterate of the field is zero, so the sheaf is supported on the first infinitesimal neighborhood of the zero section. Its field is nonzero. At the generic point the only invariant line is the first summand, so every invariant rank-one subsheaf lies in~$L$ by torsion freeness of the quotient. Proper full-rank subsheaves have smaller reduced polynomial.

If~$K\cdot A>0$ take~$L=\OO_S$. Then~$L(K)$ has strictly larger slope than~$L$. If~$K\cdot A=0$ and~$K\not\equiv0$, the Hodge index theorem gives~$K^2<0$. Take~$L=\OO_S(-K)$. The slopes are equal but
\begin{equation*}
 e(L(K))-e(L)=c_1(L)\cdot K=-K^2>0\,.
\end{equation*}
In both cases the sheaf upstairs is stable and~$F$ is unstable. Finally when~$K\equiv0$ the two line bundles have equal polynomials, so~\eqref{eq:jordan} gives a semistable example with nonzero field.
\end{proof}

\paragraph{The discriminant at canonical degree zero.}
Assume~$K\cdot A=0$ and~$K\not\equiv0$, so~$\kappa=-K^2>0$. We prove~\eqref{eq:variance} for a torsion-free slope-semistable~$F$ of type~$u$. A nonzero field will force the normalized first Chern classes of two stable factors to differ by~$K$.

Filter~$F$ by torsion-free slope-stable factors~$R_i$ of slope~$\mu(F)$. To do this take a saturated subsheaf of the same slope and of minimal positive rank, allowing the whole sheaf. Saturation cannot decrease the slope, and semistability prevents an increase. Thus the chosen subsheaf is slope stable. The quotient is torsion free and, if nonzero, slope semistable since the inverse image of a subsheaf of larger slope would destabilize~$F$. Repeat on this quotient.

Write~$s_i=\rk R_i$, $c_i=c_1(R_i)$ and put
\begin{equation*}
 A^\perp=\{\xi\in\Lambda\otimes_\Z\mathbb R:A\cdot\xi=0\},\qquad
 b_i=\frac{c_i}{s_i}-\frac{c}{r}\in A^\perp,\qquad \sum_i s_i b_i=0 .
\end{equation*}
By Hodge index~$\|b\|^2=-b^2$ defines a squared norm on~$A^\perp$. Expanding the squares and using additivity of~$a$ gives
\begin{equation*}
 \frac{\Delta(u)}r
 =\sum_i\frac{\Delta([R_i])}{s_i}+\sum_i s_i\|b_i\|^2\,.
\end{equation*}
Every term is nonnegative by Bogomolov's inequality for slope-semistable sheaves in characteristic zero~\cite[Theorem 3.13]{LanProj} and Hodge index.

Given a nonzero map~$F\to F(K)$, restrict to the first source step on which the map is nonzero. It descends to a factor~$R_i$. Projecting from the smallest twisted target step containing its image to the corresponding factor gives a nonzero map~$R_i\to R_j(K)$. The image has slope at least~$\mu(F)$ as a quotient and at most~$\mu(F)$ as a subsheaf, since~$K\cdot A=0$. In full target rank the latter inequality follows from effectivity of the determinant difference. Stability makes one inequality strict if the image has smaller rank than either factor. Thus both ranks equal the rank~$s$ of the image. The map is injective by torsion freeness. Its determinant divisor has degree zero against~$A$ and hence vanishes. Consequently~$c_i=c_j+sK$, even if the cokernel has finite length. In particular~$i\ne j$ and~$b_i-b_j=K$.

Since~$A\cdot c_i=s(A\cdot c)/r$ is integral, $r/g$ divides~$s$. Keeping just the two corresponding squares gives
\begin{equation*}
 \frac{\Delta(u)}r\ge s\big(\|b_i\|^2+\|b_j\|^2\big)
 \ge\frac{s}{2}\|b_i-b_j\|^2
 =\frac{s\kappa}{2}\ge\frac{r\kappa}{2g}\,.
\end{equation*}
This proves~\eqref{eq:variance}. Below the bound every field on a slope-semistable pushforward vanishes. If~$g=1$, the same conclusion holds at every discriminant since two factors of rank at least~$r$ cannot occur. In either case semistability upstairs forces slope semistability downstairs by the positive-rank criterion just proved, and vanishing of the field then makes every subsheaf invariant. Again the vanishing holds in families. At equality the example~\eqref{eq:jordan} with~$L=\OO_S(-K)$ has~$r=g=2$ and~$\Delta(u)=(-K)^2-4(K^2/2)=\kappa$. Its unstable pushforward shows sharpness in rank two.

\paragraph{A quartic pencil.}
Blow up the sixteen transverse base points of a pencil of plane quartics. Write~$l$ for the pullback of a line and~$E_i$ for the exceptional divisors. The fiber class~$D=4l-\sum_{i=1}^{16} E_i$ is base-point free. Put~$A=4l+3D$. Then~$A^2=112$, and~$A$ is ample by Nakai--Moishezon since~$l$ is positive on every nonexceptional integral curve and~$D\cdot E_i=1$. Here~$K=-3l+\sum_i E_i$, so~$K\cdot A=0$ and~$\kappa=7$. In rank two with~$A\cdot c$ even the strict bound is~$\Delta(u)<7$. It includes the type of the strictly semistable sheaf~$\OO_S^{\oplus2}$.

\paragraph{Recovery from the inverse image.}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:vinverse}]
We may check equality of opens on geometric points. The inverse image condition and Lemma~\ref{lem:fullfiber} therefore give
\begin{equation*}
 \mathfrak X_A(u)=\varpi^{-1}(\M(u)),\qquad J_A(u;y)=t^{C(u)}P(\M(u);y).
\end{equation*}
Here~$C(u)=r^2\chi_0-\Delta(u)$ in positive rank and~$C(u)=-\beta^2$ for curves.

Fix~$h\mid u$ and an ordered decomposition~$u/h=v_1+\cdots+v_m$ with~$p_{v_i}=p_u$ for every~$i$. Suppose each~$v_i$ admits a semistable local sheaf~$E_i$. Then~$(\bigoplus_i E_i)^{\oplus h}$ is semistable by extension closure in Lemma~\ref{lem:fixedcat}. Its pushforward is semistable by hypothesis. Each~$\pi_*E_i$ is therefore semistable, since any destabilizing subsheaf would destabilize the full sum. We may vary each~$E_i$ arbitrarily among the semistable objects of its type, so the inverse image condition holds at each~$v_i$. Conversely, every semistable surface sheaf lifts with zero field. Hence a decomposition with an empty local factor also has an empty surface factor.

In either case the ordered products agree term by term. Before inserting the common signs and ordering factor, we have
\begin{equation*}
 \prod_{i=1}^m J_A(v_i;y)
 =t^{\sum_{i=1}^m C(v_i)}\prod_{i=1}^m P(\M(v_i);y).
\end{equation*} All needed surface types occur on the finite list of Section~\ref{sub:finitecut}, since their slopes equal~$\lambda(u)$ and repetition gives a decomposition of~$u$. For the arithmetic assertion, apply Proposition~\ref{prop:vframes} to this list, extract the ordered logarithmic coefficients and only then substitute~$y^h$ in~\eqref{eq:orderedDT}. For curves~$\omega=0$ and~\eqref{eq:dt} applies.
\end{proof}

\section{Rank reduction by sections}\label{sec:geocurve}
We prove Theorem~\ref{thm:geo}. The key to recovering a torsion-free sheaf from a curve sheaf is to choose enough sections to give a basis at one point. We first bound how many points are needed, then express the quotient slope bound in terms of relations on the determinant divisor.

\subsection{From positive rank to a locus of curve sheaves}\label{sub:geolocus}
Take one surface input $\cU_b(v)$ of~\eqref{eq:strictprefix}, where $v=(r,c,e)$ and $r>0$. We now work over $\C$. Put $\mu=\mu(v)=A\cdot c/r$. If $\mu<b$ then $F$ itself violates the quotient test. Assume $\mu\ge b$ and set
\begin{equation}\label{eq:defect}
 M=r\mu-(r-1)b,\qquad
 B=\left\lfloor\frac{M^2+(r-1)b^2}{2A^2}-a(v)\right\rfloor .
\end{equation}
The floor denotes the greatest integer no larger than its argument. The two numbers bound $\mu_{\max}(F)$ and the length of $F^{\vee\vee}/F$, respectively. If $B<0$ the stack is empty. For $B\ge0$ choose $n_*> B$ distinct points $x_1,\ldots,x_{n_*}$ of $S$. Choose an integer $m$ large enough that for every $F\in\cU_b(v)$ the sheaf $E=F(mA)$ is generated by its global sections and
\begin{equation}\label{eq:georeg}
 H^i(S,E)=H^i(S,E(K))=0\qquad (i>0).
\end{equation}
We also require the numerical inequalities in
\begin{equation}\label{eq:twists}
\begin{aligned}
 b'&=b+mA^2>0,&\beta&=c+rmA,\qquad A\cdot\beta>0,\\
 a_m&=a(v)+m A\cdot c+rm^2A^2/2,&
 N&=r\chi_0+H\cdot\beta/2+a_m\ge r .
\end{aligned}
\end{equation}
In particular $a_m=\deg\ch_2(E)$ and $N=h^0(E)$. The choice depends only on the bounded family.

Consider pure curve sheaves $U$ on $S$ of the single type
\begin{equation}\label{eq:curve}
 [U]=(0,\beta,H\cdot\beta/2-a_m).
\end{equation}
For each $U$ form the evaluation map and its cokernel.
\[
 V=H^0(S,U),\qquad \mathrm{ev}_U:V\otimes\OO_S\to U,\qquad Z=\coker(\mathrm{ev}_U).
\]
Impose the following conditions.
\begin{align}
 &\dim V=r,\qquad \dim\Supp Z\le0 \quad\text{(allowing $Z=0$)},\label{eq:sections}\\
 &x_j\notin\Supp U,\qquad x_i\in\Supp Z\quad(1\le i<j)
              \quad\text{for some }1\le j\le n_* .\label{eq:mark}
\end{align}
The index $j$ is unique because $\Supp Z\subseteq\Supp U$. It records the first point at which a torsion-free sheaf is locally free.

\paragraph{Relations on the divisor.}
Let $D$ be the effective divisor with ideal $\OO_S(-D)=\Fitt_0(U)$, the zeroth Fitting ideal of $U$, locally generated by the determinant of a square presentation of $U$. Its multiplicity along each curve is the generic length of $U$ there. In particular $U$ is an $\OO_D$-module. Define
\[
 R=\ker(V\otimes\OO_D\longrightarrow U),\qquad d(L)=A\cdot c_1(L)
\]
for a line bundle $L$ on $S$. For $1\le k<r$ form the following linear map, with exterior powers of $R$ taken over $\OO_D$,
\begin{equation}\label{eq:wedge}
\begin{aligned}
 \Theta_{k,L}:\ \bigwedge^k V\otimes H^0(S,L)
 &\longrightarrow
 \Hom_D\!\left(\bigwedge^{r-k}R,\det V\otimes L|_D\right),\\
 p&\longmapsto \left(w\longmapsto p|_D\wedge w\right).
\end{aligned}
\end{equation}
Here $\det V=\bigwedge^r V$ and $L|_D=L\otimes\OO_D$. The wedge is taken after mapping $R$ into $V\otimes\OO_D$. The final requirement is
\begin{equation}\label{eq:test}
 \ker\Theta_{k,L}=0
 \quad (1\le k<r,\quad L\in\Pic(S),\quad 0\le d(L)<kb').
\end{equation}
Only line bundles with nonzero sections can violate the test. Among those bundles the degree bound allows finitely many numerical classes, with a parameter space of finite type for each class. For $r=2$ the test is exactly injectivity of
\begin{equation}\label{eq:mult}
 H^0(S,U)\otimes H^0(S,L)\longrightarrow H^0(S,U\otimes L),
 \qquad 0\le d(L)<b'.
\end{equation}
We claim that the locus of~\eqref{eq:mainlocus} can be written entirely in terms of the relations on $D$. More explicitly, with sheaf isomorphisms as arrows,
\[
 \B_m(v,b)=\left\{U\text{ pure of dimension one on }S:
           \text{\eqref{eq:curve}--\eqref{eq:mark} and \eqref{eq:test} hold}\right\}.
\]
Indeed $r\chi_0-K\cdot\beta-N=H\cdot\beta/2-a_m$ by~\eqref{eq:twists}. Lemma~\ref{lem:slope} below identifies the last condition of~\eqref{eq:mainlocus} with~\eqref{eq:test}.

The evaluation sequence in the introduction is related to the construction of Lazarsfeld--Mukai bundles~\cite[\S2]{LC}. We need pure sheaves on possibly nonreduced divisors, and evaluation may fail to be surjective at finitely many points.

\paragraph{The possible singular points.}
A torsion-free sheaf $F$ on a smooth surface embeds in the vector bundle $F^{\vee\vee}$ with finite-length quotient. Write $l$ for this length. The nonfree locus of $F$ is exactly the support of the quotient. The minimum quotient slope is unchanged by double duality. Indeed a torsion-free quotient is specified by the generic subspace defining its kernel, saturated in the given sheaf, and the two saturations agree at every prime divisor. Here saturation means taking the largest subsheaf with that generic subspace, so that the quotient is torsion-free.

For $F\in\cU_b(v)$ write $x_i'$ for the slopes of the filtration factors of $F^{\vee\vee}$, repeated with rank multiplicity, for $1\le i\le r$. Each is at least $b$ and the sum is $r\mu$. For a semistable factor $G$ of rank $s$, the Bogomolov inequality \cite[Theorem 3.13]{LanProj} and Hodge index give
\[
 a([G])\le c_1(G)^2/(2s)\le s\mu(G)^2/(2A^2).
\]
Since $\sum_i(x_i'-b)=M-b$, we obtain
\[
 2A^2(a(v)+l)\le \sum_i(x_i')^2
 \le rb^2+2b(M-b)+(M-b)^2=M^2+(r-1)b^2.
\]
Thus $l\le B$. If $B\ge0$ at least one of the $n_*$ points is a free point of $F$. In fact the first such point is among the first $B+1$, so additional points do not affect the construction. We partition the stack by the least such index $j$. These are constructible conditions by local freeness in a flat family.

The largest slope of $F$ is at most $M$. Boundedness at fixed Hilbert polynomial \cite[Theorem 4.4]{Lan} gives a uniform twist for generation and \eqref{eq:georeg}, applying Serre vanishing also to the bounded family of $F(K)$. For explicit regularity bounds one can use Section~\ref{sub:cutframes} for both types, shifting $b$ by $A\cdot K$ for the second. That section also gives the openness of the minimum slope condition.

\subsection{A slope test on the curve}
Let $U$ satisfy \eqref{eq:curve} and \eqref{eq:sections}. A pure curve sheaf has local projective dimension one at its support by depth on the regular surface. Since its rank is zero it has square presentations by locally free sheaves. Their determinants generate $\Fitt_0(U)$, annihilate $U$ by the adjugate identity and have the stated orders along divisors by elementary divisors over a discrete valuation ring. This justifies the definition of $D$.

Put $\kk=\ker(\mathrm{ev}_U)$ on $S$. The image of $\mathrm{ev}_U$ is pure and agrees with $U$ away from finitely many points. Thus $\kk$ is locally free by the same projective dimension calculation. As subsheaves of $\det V\otimes\OO_S$ we have
\[
 \det\kk=\det V\otimes\OO_S(-D).
\]
Indeed the determinant vanishes to the generic length of the image of $\mathrm{ev}_U$ along each component. These orders determine the image of the determinant line on the smooth surface.

\begin{lem}\label{lem:slope}
For every $k,L$ in \eqref{eq:wedge},
\[
 \ker\Theta_{k,L}=H^0(S,\textstyle\bigwedge^k\kk\otimes L).
\]
Condition~\eqref{eq:test} is equivalent to $\mu_{\max}(\kk)\le-b'$.
\end{lem}
\begin{proof}
The image of $\kk$ modulo the equation of $D$ is $R$, since $\OO_S(-D)\otimes V\subseteq\kk$. Thus a section $p$ lies in the kernel precisely when wedging it with $\bigwedge^{r-k}\kk$ takes values in $\det\kk\otimes L$. The perfect exterior pairing on the bundle $\kk$ identifies this condition with membership in $\bigwedge^k\kk\otimes L$. The two sections agree generically in the ambient bundle and hence everywhere. For $k=1$, taking global sections of the evaluation sequence tensored with $L$ identifies this kernel with that of multiplication in \eqref{eq:mult}.

The total slope of $\kk$ is $-A\cdot\beta/r\le-b'$. If a saturated subsheaf $G\subset\kk$ of rank $k<r$ has larger slope than $-b'$, its determinant $(\bigwedge^kG)^{\vee\vee}$ maps nontrivially to $\bigwedge^k\kk$ by extension across finitely many points. For $L=(\det G)^\vee$ this gives a nonzero kernel vector. We have $d(L)<kb'$ and $d(L)\ge0$ because the determinant also maps to a trivial bundle.

Conversely $S$ is smooth projective over $\C$ and the ample class $A$ is movable. Maximal slopes add under tensor products of bundles by \cite[Theorem 4.2]{GKP}. The exterior power embeds in the tensor power in characteristic zero, so
\[
 \mu_{\max}\bigl(\textstyle\bigwedge^k\kk\otimes L\bigr)
 \le k\,\mu_{\max}(\kk)+d(L).
\]
If $\mu_{\max}(\kk)\le-b'$ and $d(L)<kb'$, this bound is negative, ruling out a nonzero section.
\end{proof}

The multiplicities of $D$ matter. Over a discrete valuation ring $T$ with uniformizer $\pi$, take $\kk=\pi T^2\subset T^2$. For the first standard vector $p$ the wedge with $\pi$ times the second vector is nonzero modulo $\pi^2$. Replacing the determinant divisor by its reduction would lose this condition.

\paragraph{The dual evaluation sequence.}
For a pure curve sheaf $T$ set $T^\dagger=\EE^1_S(T,\OO_S)$, the first sheaf Ext. Dualizing a length-one free resolution shows that $T^\dagger$ is pure, that $(T^\dagger)^\dagger\simeq T$, and that the two sheaves have the same support. Taking the class of the dual resolution gives
\[
 \ch(T)=(0,\gamma,a_T)\quad\Longrightarrow\quad
 \ch(T^\dagger)=(0,\gamma,-a_T),
\]
with the degree of the last component understood. As $\mathcal H\!om_S(T,\OO_S)=0$, global Ext satisfies $\Ext^1_S(T,\OO_S)=H^0(S,T^\dagger)$.

Fix a sheaf $F$ in the part indexed by $j$, and put $E=F(mA)$. Choose a subspace $W\subset H^0(S,E)$ of dimension $r$ mapping isomorphically to the fiber $E|_{x_j}$. Such subspaces are the images of splittings of the surjection onto that fiber. They form an affine space of dimension $r(N-r)$. The evaluation map is an isomorphism near $x_j$ and its source is torsion-free, so there is an exact sequence
\begin{equation}\label{eq:evaluation}
 0\longrightarrow W\otimes\OO_S\longrightarrow E\longrightarrow T\longrightarrow0.
\end{equation}
The quotient has rank zero and positive curve degree. At any closed point of its support the depth lemma gives depth at least one, since the left term is locally free and $E$ is torsion-free. Thus $T$ is pure. Set $U=T^\dagger$. The Chern character calculation gives \eqref{eq:curve}.

Global Serre duality and \eqref{eq:georeg} give
\[
 \Ext^i_S(E,\OO_S)=H^{2-i}(S,E(K))^\vee=0\qquad(i=0,1).
\]
The connecting map in global Ext therefore identifies $W^\vee$ with $H^0(S,U)=V$. In sheaf Ext the corresponding sequence is
\begin{equation}\label{eq:dual}
 0\longrightarrow E^\vee\longrightarrow V\otimes\OO_S
 \xrightarrow{\ \mathrm{ev}_U\ } U\longrightarrow \EE^1_S(E,\OO_S)\longrightarrow0.
\end{equation}
The middle arrow is evaluation by the global identification. The sheaf at the right is supported exactly where $E$ fails to be locally free. Indeed a torsion-free module at a closed point has projective dimension at most one. In a minimal free resolution of length one, the dual differential has entries in the maximal ideal, hence nonzero cokernel if the first syzygy is nonzero. This distinguishes the finite-length sheaf in \eqref{eq:dual} from the vanishing global Ext group.

We obtain \eqref{eq:sections} and \eqref{eq:mark}, since $T$ misses $x_j$. By duality at prime divisors, $\mu_{\max}(E^\vee)=-\mu_{\min}(E)$. Indeed a torsion-free quotient dualizes to a subsheaf of opposite degree, and a saturated subsheaf of the dual gives a quotient with that opposite degree after taking the image of the dual map from $E$. All these degree calculations are unchanged in codimension two. Lemma~\ref{lem:slope} now proves \eqref{eq:test}.

\paragraph{Recovering the subspace from the curve.}
Start with $U\in\B_m(v,b)$ and put $W=V^\vee$, $T=U^\dagger$. Under the canonical identification
\[
 \Ext^1_S(T,W\otimes\OO_S)
 =W\otimes H^0(S,U)=V^\vee\otimes V=\End(V),
\]
take the extension \eqref{eq:evaluation} corresponding to the identity. Its connecting map is the identity on sections, so \eqref{eq:dual} holds with the prescribed evaluation. At every prime divisor $\EE^1_S(E,\OO_S)$ vanishes by \eqref{eq:sections}. Over the discrete valuation ring this excludes torsion in $E$. The depth lemma in \eqref{eq:evaluation} excludes any remaining finite-length subsheaf, so $E$ is torsion-free.

The type of $F=E(-mA)$ is $v$ by \eqref{eq:twists} and \eqref{eq:curve}. Lemma~\ref{lem:slope} gives $\mu_{\min}(F)\ge b$. Condition~\eqref{eq:mark} identifies $j$ as its first free point among the chosen points. Since $x_j$ misses $T$, the induced subspace $W\subset H^0(S,E)$ maps isomorphically to $E|_{x_j}$. For isomorphisms we use the dual of the inverse map when passing to dual sheaves or spaces. Starting with $(F,W)$, the identification $W^\vee\simeq V$ is the connecting map itself, so the original extension class becomes $\mathrm{id}_V$. In the other direction biduality gives $(U^\dagger)^\dagger\simeq U$. Thus the constructions are inverse on geometric objects and isomorphisms. In particular the extension has no extra automorphisms fixing both ends, because $\Hom_S(T,W\otimes\OO_S)=0$.

\subsection{Constructibility and the weight}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:geo}]
In the bounded family of pairs $(F,W)$ the injection \eqref{eq:evaluation} is fiberwise injective, so its cokernel is flat over the base. The dual pure sheaves are obtained in families. Indeed a surjection from a locally free sheaf onto a flat family of pure curve sheaves has base-flat kernel with locally free fibers, hence locally free kernel. The resulting square matrix has fiberwise injective transpose. Its cokernel is flat and commutes with base change. By the inverse construction the image is exactly the curve locus. It is bounded, and Chevalley's theorem on a finite type frame gives constructibility.

We spell out why the incidence conditions can also be imposed on the curve side alone. If $\beta$ is ineffective there is no sheaf to test. Assume henceforth in this argument that $\beta$ is effective. Write $\tau(T)=e(T)/(A\cdot c_1(T))$ for the slope of a pure curve sheaf. The last semistable quotient of a sheaf satisfying \eqref{eq:sections} receives a nonzero section, since it is generated off finitely many points. The image is $\OO_C$ for an effective divisor $C$, as a pure quotient of $\OO_S$ of dimension one on a smooth surface has invertible ideal. Thus the last slope is at least
\[
 \min_{0<A\cdot C\le A\cdot\beta}
 \frac{-C\cdot(C+K)}{2A\cdot C},
\]
where $C$ ranges over effective divisor classes. The minimum uses a finite list. Indeed for each integral component $C_0$ we have $C_0^2+K\cdot C_0\ge-2$ by adjunction. The degree bound controls the component along $A$, and completing the square in $A^\perp$ bounds its negative definite component. Multiplicities are bounded by the degree. The fixed total Euler characteristic then bounds the maximal slope too, so boundedness follows also from \cite[Theorem 4.4]{Lan}.

The same finite-list argument applies to effective $c_1(L)$ in \eqref{eq:test}, including zero. Use the Picard schemes for these finitely many classes, rigidifying along a point of $S$. Each has finitely many connected components since the torsion of the N\'eron--Severi group is finite. Stratify for cohomology and base change to form the parameter spaces of nonzero sections $p$ in \eqref{eq:wedge}. The determinant presentation gives the relative divisor. Stratify for flat cokernel of evaluation to form $R$ fiberwise, and then for flat cokernel of the wedge map defined by $p$ to form its image fiberwise. Vanishing is detected by the support of this image, even on a nonreduced divisor. The bad locus is the constructible image of these finite type conditions. The point and generation tests are constructible in the same way.

Finally one can compare weights by adding an ordered basis of $W$, equivalently the dual basis of $V$. On both sides the framed objects have trivial stabilizers. For $E$ use the generic basis and torsion freeness. For $U$ any difference from the identity fixing all sections factors through $Z$ and is zero by purity. The map on these finite type algebraic spaces is bijective on geometric points. It is a piecewise isomorphism on reductions in characteristic zero, by stratifying into schemes, restricting to opens of birational isomorphism and applying noetherian induction. On frames of $F$ the splittings are a Zariski locally trivial affine bundle. The ordered bases multiply the weights on both sides by $P(\GL_r)$. Cancelling this common factor gives
\[
 q^{r(N-r)}P(\cU_b(v))=P(\B_m(v,b)).
\]
\end{proof}

\paragraph{Application to the local invariant.}
To deduce the local assertion of Theorem~\ref{thm:geo}, take the list of Proposition~\ref{prop:vcut} before imposing the prefix comparisons. For each nonempty input choose $m_v$ as in~\eqref{eq:georeg}--\eqref{eq:twists} and set $N_v=P_v(m_v)$. The substitution
\begin{equation}\label{eq:geoinput}
 D_b(v)=t^{C(v)}q^{-r_v(N_v-r_v)}P(\B_{m_v}(v,b);y)
\end{equation}
in~\eqref{eq:strictprefix} supplies every coefficient needed in~\eqref{eq:localDT}. The same cut $b$ works throughout, whereas the twists can vary. Section~\ref{sec:geoplane} gives a calculation in arbitrary rank.

\paragraph{A finite-field version.}
Let $S$ be a smooth geometrically connected projective surface over the finite field $\F_Q$ with $Q$ elements. Take a type $v=(r,c,e)$ defined on the model, $r>0$, and $b\le A\cdot c/r$. Impose the slope bound geometrically. Suppose $B_*$ is a nonnegative integer bounding $\operatorname{length}(F^{\vee\vee}/F)$ on this geometric family, and $S$ has $B_*+1$ distinct rational points. Use these points and a uniform twist satisfying \eqref{eq:georeg}--\eqref{eq:twists} for which every $F(mA)$ is globally generated. A defect bound exists for a bounded cut family by stratifying for double duals and flat quotients. Here boundedness follows from the bound $M$ on the maximal slope \cite[Theorem 4.4]{Lan}. We make no use of the characteristic-zero estimate \eqref{eq:defect} in this assertion.

Use $\B_m^{\rm dec}(v,b)$ for the same curve locus over this field, with the indicated points, replacing \eqref{eq:test} by the following requirement over the algebraic closure. The kernel contains no nonzero $p$ which, at the generic point and after trivializing $L$, is a single exterior product $v_1\wedge\cdots\wedge v_k$. For $k=1$ this is the original linear test. Write $\operatorname{mass}(\mathcal Y;\F_Q)=\sum_{[T]}1/|\Aut_{\F_Q}(T)|$ over ground-field isomorphism classes of a stack $\mathcal Y$. Then
\begin{equation}\label{eq:geomass}
 \operatorname{mass}(\cU_b(v);\F_Q)=Q^{-r(N-r)}\operatorname{mass}(\B_m^{\rm dec}(v,b);\F_Q).
\end{equation}

Indeed the determinant witness from a destabilizing subsheaf in Lemma~\ref{lem:slope} is generically decomposable. Conversely saturate the generic $k$-plane of such a witness in $\kk$, giving $G$. At prime divisors $G$ is a direct summand of $\kk$, so $p$ belongs to $\det G\otimes L$ there. It extends as a section of this line bundle across the remaining finite set. Thus $k\mu(G)\ge-d(L)>-kb'$. This proves the test without tensor semistability. For a rational sheaf violating the geometric slope bound the maximal destabilizing subsheaf is unique and descends to the ground field. Its determinant therefore gives a rational witness. Finally the two constructions by evaluation and the identity extension are inverse on the ground-field groupoids. Over each $F$ there are $Q^{r(N-r)}$ splittings. Summing over their orbits with reciprocal stabilizer orders gives \eqref{eq:geomass}. This identity computes a mass on the specified model. Recovering a complex weight from a mass requires a separate comparison of reductions.

\subsection{Two calculations on the plane}\label{sec:geoplane}
Let $S=\PP^2$, let $A$ be a line and set $b=0$. Then $H=3A$, $\chi_0=1$. The first calculation checks the weight of the space of sections. The second shows why failure of generation at a point must be allowed.

\paragraph{Arbitrary rank and zero discriminant.}
Take $v_r=(r,0,r)$ for $r\ge1$. The only sheaf in $\cU_0(v_r)$ up to isomorphism is $\OO_S^r$. Indeed every member $F$ is slope-semistable and $H^2(S,F)=0$ by Serre duality, so $h^0(F)\ge r$. For $r>1$ saturate the image of a nonzero section. Its double dual is a line bundle of nonpositive degree admitting a nonzero section, hence trivial, and the original section identifies the saturation with $\OO_S$. The quotient has type $v_{r-1}$ and minimum slope at least zero. The rank-one case follows from zero colength in the double dual. Induction and $H^1(S,\OO_S)=0$ give the splitting.

In this case $B=0$, and $m=1$ works because $\OO_S(-2)$ has no cohomology. We have $N=3r$, $b'=1$ and $[U]=(0,rA,r)$. Take $x_1=[1:0:0]$. Since $E=\OO_S(1)^r$, sequence \eqref{eq:dual} gives
\[
 0\longrightarrow\OO_S(-1)^r
 \xrightarrow{\,X_0M_0+X_1M_1+X_2M_2\,}
 \OO_S^r\longrightarrow U\longrightarrow0
\]
in homogeneous coordinates $[X_0:X_1:X_2]$. Here $M_i\in\operatorname{Mat}_{r\times r}(\C)$ for $0\le i\le2$ and $M_0$ is invertible. Conversely each such matrix gives the required sheaf by dualizing the map and using \eqref{eq:evaluation}. The two changes of bases account for every isomorphism, since the presentation is evaluation with its kernel. Normalizing $M_0$ to the identity leaves simultaneous conjugation on the remaining two matrices. More explicitly, writing $\operatorname{Mat}_r=\operatorname{Mat}_{r\times r}(\C)$, we get the presentation
\[
 \B_1(v_r,0)\simeq [(\operatorname{Mat}_r\times\operatorname{Mat}_r)/\GL_r],
 \quad g\cdot(B,C)=(gBg^{-1},gCg^{-1})
\]
on the strata used for the weight. The scalar stabilizer is retained. Thus
\[
 P(\B_1(v_r,0))=\frac{q^{2r^2}}{P(\GL_r)},\qquad
 P(\cU_0(v_r))=\frac{1}{P(\GL_r)}.
\]
In particular the matrix pair can give a nonreduced determinant curve, even when the kernel is split.

The only type of rank $j$ with this reduced polynomial is $v_j$. In \eqref{eq:strictprefix} any decomposition with nonempty terms has all slopes zero. The determinant degrees are therefore zero and each Euler characteristic is at most its rank by Bogomolov applied to the semistable terms. Equality of the totals forces equality throughout, excluding strict prefixes. Put $J_0=1$, $J_r=J_A(v_r;y)$ and $D(z)=\sum_{r\ge0}J_r z^r$. Choosing independent columns successively gives $P(\GL_r)=\prod_{i=0}^{r-1}(q^r-q^i)$, whence
\[
 J_r=\frac{t^{r^2}}{P(\GL_r)}
 =\frac{y^r}{\prod_{i=1}^r(1-q^i)},\qquad D(qz)=(1-yz)D(z).
\]
The skew form vanishes on this ray. Taking logarithms gives $[z^r]\log D=y^r/(r(1-q^r))$, and \eqref{eq:localDT} yields
\[
 \Om_{X,A}(v_r;y)=\frac{\epsilon(y)}{r\epsilon(y^r)},\qquad
 \Omega_{X,A}(v_r;y)=\mathbf 1_{r=1}.
\]

\paragraph{The ideal of one point.}
Take $v=(1,0,0)$. Each $F$ is the ideal $I_z$ of a point $z$. Here $B=1$ and $m=3$ works by the ideal sequence of $z$. Thus $N=9$ and $[U]=(0,3A,1)$. If $z\ne x_1$, a section up to scale cuts out a cubic through $z$ missing $x_1$. If $z=x_1$, use a cubic through $x_1$ missing $x_2$. In each case the sections form an affine space of dimension eight, since the value at the free point can be normalized to one. The two parts of the curve locus have weights
\[
 q^8\frac{P(S)-1}{q-1},\qquad q^8\frac{1}{q-1}.
\]
Indeed $Z$ in \eqref{eq:dual} has length one at $z$, by the local resolution of $I_z$. Requiring surjectivity of evaluation would discard both parts. Their sum gives $P(\cU_0(v))=(1+q+q^2)/(q-1)$ after multiplication by $q^{-8}$.

\subsection{What rank one detects}\label{sec:bi}
We have retained incidence conditions on the curve. Could the three functions $J_A$, $\Om_{X,A}$ and $\Omega_{X,A}$ in rank one alone supply enough data?

\begin{prop}[Rank-one data do not suffice]\label{prop:vbi}
There are two smooth projective complex surfaces $S_6,S_7$ with identified numerical lattices, intersection forms, ample cones, numerical canonical classes, holomorphic Euler characteristics and Betti numbers. Under these identifications all three rank-one functions agree for every type and polarization. Write $J_i,\Om_i,\Omega_i$ for the functions on $\Tot_{S_i}(K_{S_i})$ at corresponding ample classes. We suppress $y$ in their arguments. At $u=(2,0,0)$,
\begin{equation}\label{eq:diff}
 J_7(u)-J_6(u)=\frac{(1-y)^2}{q-1},\qquad
 \Om_7(u)-\Om_6(u)=\Omega_7(u)-\Omega_6(u)=-\frac{(1-y)^2}{y}.
\end{equation}
\end{prop}

We use two bielliptic surfaces. The difference of refined invariants vanishes at $y=1$. Their curve invariants already differ in a primitive class. Whether the ordinary rank-zero and rank-one DT functions together determine all positive ranks on arbitrary surfaces remains open here. In particular the right side of \eqref{eq:answer} retains information about sections and their relations.

We prove Proposition~\ref{prop:vbi} by separating the stable and strictly semistable contributions. The difference comes entirely from stable bundles on one of the two surfaces.

\paragraph{The two surfaces.}
Take bielliptic surfaces $S_6,S_7$ of types 6 and 7 in \cite[Tables 2--3]{Nuer}. We recall the data from \cite[Lemma 2.1 and Theorem 2.2]{Nuer} and \cite[Table 1]{FTV}. Both are quotients $(C\times B_0')/G$ of two elliptic curves by a finite group acting faithfully by translations on $C$. For type 6 take $G=C[3]$, the group of points killed by three. Its generators act on the second curve by a primitive cube root of unity and a commuting translation of order three. For type 7 take a cyclic group of order six whose generator acts on the second curve by a primitive sixth root of unity. One may use the elliptic curve of $j$-invariant zero as the second curve in both constructions. The base $C/G$ can be prescribed to be the same elliptic curve in the two cases, by multiplication by three and the dual of a cyclic isogeny of degree six, respectively.

Write $m_i$ for the order of the canonical line bundle on $S_i$, so $m_6=3$ and $m_7=6$. Both numerical lattices have primitive generators $A_0,B_0$ with
\[
 A_0^2=B_0^2=0,\qquad A_0\cdot B_0=1.
\]
The fiber of the projection to $B_0'/G=\PP^1$ has class $m_i A_0$, and that over $C/G$ has class $(|G|/m_i)B_0$. The ample cone is the open positive quadrant. Both surfaces have $K\equiv0$, $\chi_0=0$, torsion-free $H^2(S_i,\Z)$ and Betti numbers $(1,2,2,2,1)$. Their groups $\Pic^\tau$ of numerically trivial line bundles are connected and identify with the same elliptic curve $E_0=\Pic^0(C/G)$. Indeed pullback along the map with connected fibers is injective by the projection formula and both Picard varieties have dimension one. Set $p_0=P(E_0)=(1-y)^2$.

Since $K\equiv0$, Proposition~\ref{prop:vinverse} gives $J_A(v;y)=t^{C(v)}P(\M_A(v);y)$ in both dimensions. This identity integrates over all fields and will be used throughout this section.

A rank-one torsion-free sheaf is a line bundle times the ideal of a finite subscheme of length $n=c^2/2-e$. It is stable. For $n\ge0$ the Hilbert scheme $S_i^{[n]}$ parametrizes the subschemes. A Poincar\'e line bundle normalized at a point and the scalar automorphisms give
\[
 J_i(1,c,e)=t^{-2n}\frac{p_0\,P(S_i^{[n]})}{q-1}.
\]
For $n<0$ the weight is zero. G\"ottsche's formula \cite[(2.1)]{Gott} gives equality of the Hilbert scheme factors because the Betti numbers agree. Both logarithmic invariants in rank one equal $\epsilon(y)J_i$.

\paragraph{Strictly semistable extensions.}
For $u=(2,0,0)$ any saturated rank-one subsheaf gives two rank-one factors with first classes $c,-c$ and colengths $a,b\ge0$. Additivity of the second Chern character gives
\[
 0=(c^2/2-a)+(c^2/2-b),\qquad c^2=a+b\ge0.
\]
If $c\ne0$, Hodge index precludes $A\cdot c=0$ for any ample $A$. Thus the sign of $A\cdot c$ is constant on the ample cone. Equality of slopes forces $c=0$ and $a=b=0$. Thus every slope tie in a semistable sheaf gives an extension
\[
 0\longrightarrow L\longrightarrow F\longrightarrow M\longrightarrow0,
 \qquad L,M\in\Pic^\tau .
\]
Both lines have the same reduced polynomial as $F$. Consequently slope and Gieseker stability agree at $u$, as do the two notions of semistability. The same argument applies on a bielliptic surface of type 5, used below. The sign calculation also proves independence of the polarization, since it suffices to test saturated subsheaves.

The split strata have the same weights on both surfaces. Their presentations up to piecewise isomorphism are
\[
 E_0\times [\mathrm{pt}/\GL_2],\qquad
 [(E_0^2\setminus\Delta_{E_0})/(\mathbb G_m^2\rtimes\mathfrak S_2)].
\]
Here $\Delta_{E_0}=\{(x,x):x\in E_0\}$, $\mathbb G_m=\GL_1$ and $\mathfrak S_2$ is the group of permutations of two letters. The two scalars act trivially on the base and the transposition exchanges the two lines and the two scalars. The direct-sum maps formed with normalized Poincar\'e bundles preserve stabilizers and give geometric bijections of isomorphism classes. Passing to frames gives the piecewise comparison of Section~\ref{sec:geocurve}. In particular the permutation action is the same for the two surfaces.

Since $\Ext^2_S(M,L)^\vee=\Hom_S(L,M(K))$, Riemann--Roch gives
\[
 \dim\Ext^1_S(M,L)=\mathbf 1_{M=L}+\mathbf 1_{M=L(-K)}.
\]
A numerically trivial line with a nonzero section is trivial, which accounts for both indicators. A nonsplit extension has a unique subline of the indicated kind, since any other would project isomorphically to $M$. For $M=L$ and $M=L(-K)$ the nonsplit weights are respectively
\[
 \frac{p_0}{q(q-1)},\qquad \frac{p_0}{q-1}.
\]
Indeed the nonzero extension classes have weight $q-1$ in each fiber. Divide by the two scalar groups and the additive group $\Hom(M,L)$, of dimension one and zero respectively. The two graphs are disjoint since $K$ is nontrivial as a line bundle. This proves equality of all strictly semistable contributions.

\paragraph{The additional stable component.}
We spell out the normalization in Nuer's existence criterion~\cite[Theorem 10.4(1)]{Nuer}. Here $K\equiv0$ and $\chi_0=0$, so the numerical Todd class is one. The Mukai vector $\ch(F)\sqrt{\td(S)}$ is our type and its square is $c^2-2re$. Put $v_0=(1,0,0)$, a primitive vector of square zero. Choose a trivialization of $\OO_S(mK)$ for $m=\ord(K_S)$, the order of $\OO_S(K_S)$ in $\Pic(S)$. The canonical cover is $\pi_{\rm can}:\Spec_S(\bigoplus_{j=0}^{m-1}\OO_S(-jK))\to S$, with multiplication induced by this trivialization. The largest positive integer dividing $\pi_{\rm can}^*v_0$ is one, since its rank is one. Hence at a generic polarization the criterion reads
\[
 \text{a slope-stable sheaf of type }2v_0\text{ exists}
 \quad\Longleftrightarrow\quad 2\mid\ord(K_S).
\]
The preceding slope calculation removes the generic-polarization restriction. In particular there is no stable sheaf of type $u$ on a surface of type 6 or type 5, both of canonical order three.

Let $g$ generate the group for $S_7$. There is an \'etale double cover
\[
 p:T=(C\times B_0')/\langle g^2\rangle\longrightarrow S_7
\]
with involution $\sigma$. This is a surface of type 5. Its $H^2(T,\Z)$ has torsion $\Z/3$, and $\Pic^\tau(T)$ consists of three elliptic components \cite[Table 3]{Nuer}. The connected component is fixed pointwise by $\sigma$, since $p^*:\Pic^0(S_7)\to\Pic^0(T)$ is onto by the norm identity and dimension. Conversely an invariant line admits descent by rescaling the isomorphism to its transform so its square is the identity. A descended numerically trivial line belongs to $\Pic^0(S_7)$.

The other two components are exchanged. Indeed if $\sigma^*L=L\otimes N$ for $L$ in such a component and $N\in\Pic^0(T)$, then $N^2=\OO_T$ since $N$ is fixed. Also $N^3=\OO_T$ since $L^3\in\Pic^0(T)$. This would make $L$ invariant, contradicting descent. Choose one of the two components and call it $D_0$.

For $L\in D_0$ the bundle $p_*L$ pulls back to $L\oplus\sigma^*L$ and has type $u$. It is slope-semistable since its pullback is. An equal-slope saturated subline would be numerically trivial and by adjunction pull back to $L$, which is impossible. Conversely a stable sheaf $F$ of type $u$ on $S_7$ pulls back to a slope-semistable sheaf, since the maximal destabilizer would descend. By the type-5 vanishing it contains a numerically trivial line $L$. If $L$ descended, $p_*L$ would split into two numerically trivial lines, whereas \'etale adjunction gives a nonzero map $p_*L\to F$. This contradicts stability. Applying $\sigma$ if necessary puts $L$ in $D_0$. Now the same map is an isomorphism by stability and equality of the reduced polynomials. Pulling it back shows that $L$ in $D_0$ is unique.

Pushforward from the Picard stack of $D_0$ to the stable stack preserves scalar stabilizers and is bijective on geometric classes. As above, after a frame base change the representable comparison is a piecewise isomorphism on reductions. Every elliptic component has weight $p_0$, so the stable contribution is $p_0/(q-1)$. Since $C(u)=0$, this proves the difference of the $J_i$. The proper logarithmic products and the cover term in \eqref{eq:localDT} involve only rank one. They cancel between the two surfaces, proving \eqref{eq:diff}.

\paragraph{Where the difference appears on curves.}
In type $u$ the slope cut $b=0$ is the semistable stack by the tie calculation. Here $B=0$, $N=m^2A^2$ and \eqref{eq:curve} gives $(0,2mA,-m^2A^2)$. Write $\B_m^{(i)}$ for the corresponding locus on $S_i$, using the same sufficiently large $m$. Theorem~\ref{thm:geo} and Proposition~\ref{prop:vbi} give
\[
 P(\B_m^{(7)})-P(\B_m^{(6)})
 =q^{2(m^2A^2-2)}\frac{(1-y)^2}{q-1}.
\]
Thus the two loci of curve sheaves with two sections already detect the extra stable component.

\paragraph{A distinguishing curve class.}
The multiplicities of the special fibers over $\PP^1$ are $(3,3,3)$ on $S_6$ and $(2,3,6)$ on $S_7$ \cite[Table 3]{Nuer}. All reduced fibers are smooth elliptic curves. Every effective cycle of class $A_0$ is vertical by intersection with the fiber. The reduced fiber at a point of multiplicity $m$ has class $(m_i/m)A_0$, so the cycle is a single reduced fiber of maximal multiplicity. There are three choices on $S_6$ and one on $S_7$. Its reduced ideal kills a pure sheaf of this class since the image is generically zero. Such a sheaf is a line bundle on the curve and is stable. The class admits no proper effective splitting and no cover. Thus for every $e\in\Z$,
\[
 \Omega_6(0,A_0,e)=3p_0/t,\qquad \Omega_7(0,A_0,e)=p_0/t .
\]
This explains why the example leaves room for a reduction using ordinary curve invariants.

\section{Unstable pushforwards and discriminant bounds}\label{sec:correction}
\subsection{The rank-two test and the missing contribution}\label{sub:twoinverse}
The inverse image criterion addresses a whole surface and polarization. In rank two we can decide the question for each numerical type and calculate the error in using only semistable pushforwards. An unstable torsion-free sheaf $F$ of rank two has a unique maximal destabilizing subsheaf $G$. The decisive datum is the composite
\[
 G\hookrightarrow F\xrightarrow{\phi}F(K)\twoheadrightarrow (F/G)(K).
\]
The pair is stable precisely when this map is nonzero.

We work on the smooth projective complex surface $S$ with integral ample divisor~$A$. In the rank-two test and correction write $b=c_1(G)-c_1(F/G)\in\Lambda$. The scalar slope bound of~\eqref{eq:bcut} is no longer needed here.

\begin{prop}[The rank-two test]\label{prop:vtwoinverse}
Fix~$u=(2,c,e)$. For each effective divisor~$D$, allowing~$D=0$, put
\begin{equation*}
 b=K-D,\qquad N=\frac{\Delta(u)+b^2}{4},\qquad j=\frac{(c-K)\cdot b}{2}.
\end{equation*}
The inverse image condition fails at~$u$ if and only if some~$D$ satisfies
\begin{equation}\label{eq:twotest}
 c-b\in2\Lambda,\qquad N\in\Z_{\ge0},\qquad
 \begin{cases}
 A\cdot b>0,\quad\text{or}\\
 A\cdot b=0,\ D\ne0,\ j+N>0,\quad\text{or}\\
 A\cdot b=0,\ D=0,\ j>(N\bmod 2).
 \end{cases}
\end{equation}
Here~$N\bmod 2$ denotes the remainder, zero or one. Only finitely many numerical classes of~$D$ need testing. Whenever the condition fails, a stable local sheaf with split pushforward and a field satisfying~$\phi(K)\circ\phi=0$ realizes the failure.
\end{prop}

Even at positive canonical degree, the congruence can exclude failure for an entire series of Chern classes. At equal slopes the Euler characteristics decide the test. The parity term records the inclusion between two finite subschemes when the map between the double duals has no zeros.

For rank-one types~$a=(1,c_a,e_a)$ and~$v=(1,c_v,e_v)$ let~$\mathfrak N(a,v)$ be the stack of triples
\begin{equation}\label{eq:arrows}
 (G,T,\psi),\qquad G\in\M(a),\quad T\in\M(v),\quad
 0\ne\psi\in\Hom_S(G,T(K)).
\end{equation}
We require~$\psi$ to be nonzero on every geometric fiber. Isomorphisms are pairs of isomorphisms intertwining the maps. The possible ordered types, with the destabilizing subsheaf first, lie in the set
\begin{equation*}
 \mathcal B(u)=\left\{(a,v):
 \begin{array}{l}
 a+v=u,\quad r_a=r_v=1,\quad p_a>p_v\,,\\
 \M(a),\M(v)\ne\varnothing,\quad A\cdot(c_a-c_v)\le A\cdot K
 \end{array}\right\}.
\end{equation*}

\begin{prop}[Rank-two correction]\label{prop:vcorrection}
For every~$u=(2,c,e)$ the list~$\mathcal B(u)$ is finite and
\begin{equation}\label{eq:correction}
 \boxed{\displaystyle
 J_A(u;y)=t^{C(u)}\left(P(\M(u);y)+
 \sum_{(a,v)\in\mathcal B(u)}
 q^{-\chi(v,a)}P(\mathfrak N(a,v);y)\right).}
\end{equation}
The sum is nonzero exactly when the test~\eqref{eq:twotest} detects failure. Given a common good reduction and presentation bounds, the masses of the relevant semistable surface stacks and of the stacks of triples over one extension as in Proposition~\ref{prop:vframes} determine both local logarithmic invariants in rank two.
\end{prop}

We compute the correction in Section~\ref{sub:twocalc} by subtracting the locus on which the destabilizing subsheaf is invariant. In particular, the formula does not require a field on a prescribed nonsplit extension to lift every map in~\eqref{eq:arrows}. On a smooth quintic surface with~$A=K$, $c=K$ and second Chern number zero, Corollary~\ref{cor:canonical} shows that the surface term vanishes and the correction gives~$\Omega_{X,A}=y^{14}$.

\begin{lem}\label{lem:ranktwomap}
Let~$F$ be an unstable torsion-free sheaf of rank two. Write its Gieseker Harder--Narasimhan filtration as
\begin{equation}\label{eq:ranktwoHN}
 0\longrightarrow G\longrightarrow F\longrightarrow T\longrightarrow0\,,
 \qquad p_{[G]}>p_{[T]}\,.
\end{equation}
For a field~$\phi:F\to F(K)$ let~$\psi:G\to T(K)$ be its composite with the inclusion and the twisted projection. The pair is semistable if and only if~$\psi\ne0$, in which case it is stable.
\end{lem}
\begin{proof}
Both factors are torsion free of rank one. If~$\psi=0$, the invariant subsheaf~$G$ destabilizes the pair. Suppose~$\psi\ne0$. Then~$\psi$ has rank one at the generic point. Its kernel is torsion, hence zero. An invariant subsheaf of~$G$ must lie in this kernel. Every invariant rank-one subsheaf of~$F$ therefore maps nontrivially to~$T$, hence injects into~$T$ by torsion freeness. Its reduced polynomial is at most~$p_{[T]}<p_{[F]}$. Proper full-rank subsheaves have smaller reduced polynomial as well.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vtwoinverse}]
By Lemma~\ref{lem:ranktwomap}, failure at~$u$ requires rank-one torsion-free sheaves~$G,T$ with~$[G]+[T]=u$, $p_{[G]}>p_{[T]}$ and a nonzero map~$\psi:G\to T(K)$. Conversely, given these data, take~$F=G\oplus T$ and the field whose only nonzero entry is~$\psi$. The filtration~\eqref{eq:ranktwoHN} is the Harder--Narasimhan filtration since both rank-one factors are stable. The lemma gives stability of the pair and the field satisfies~$\phi(K)\circ\phi=0$.

Let~$\cL=T^{\vee\vee}$ be the double dual of~$T$. The double dual of a rank-one torsion-free sheaf on a smooth surface is a line bundle, and the quotient by the original sheaf has finite length. Indeed, a reflexive sheaf has depth two at closed points and is locally free there by the Auslander--Buchsbaum formula, while the original sheaf is already locally free in codimension one. For a finite subscheme $Z\subset S$ write $I_Z=\ker(\OO_S\to\OO_Z)$. The induced map~$G^{\vee\vee}\to\cL(K)$ has an effective zero divisor~$D$, possibly empty. We may therefore write
\begin{equation*}
 G=I_Z\otimes\cL(K-D)\,,\qquad T=I_W\otimes\cL\,,
 \qquad I_Z(-D)\subseteq I_W\,,
\end{equation*}
for finite subschemes~$Z,W$. The inclusion is exactly the condition for multiplication by the section cutting out~$D$ to induce~$\psi$. The same inclusion occurs in the description of nested Hilbert schemes for rank-one weight spaces in~\cite[\S3, p.~11]{Laa}. We give the length calculation here because the two lengths vary with their sum fixed.

Put~$z=\operatorname{length} Z$, $w=\operatorname{length} W$ and~$L=c_1(\cL)$. Then~$b=c_1(G)-c_1(T)=K-D$ and~$c=2L+b$. Additivity of the Chern character and Riemann--Roch give
\begin{align*}
 \Delta(u)&=c^2-2\big((L+b)^2+L^2\big)+4(z+w)=4(z+w)-b^2\,,\\
 e(G)-e(T)&=\frac{(2L+b-K)\cdot b}{2}+w-z=j+w-z\,.
\end{align*}
In particular~$N=z+w$. Conversely, if~$c-b\in2\Lambda$, take any line bundle of class~$(c-b)/2$ for~$\cL$. The displayed discriminant identity then fixes the required Euler characteristic as soon as~$z+w=N$, since~$r$ and~$c$ are fixed. Only the numerical class of the determinant is prescribed.

If~$D\ne0$, the maximum of~$w-z$ equals~$N$. Take~$Z$ empty and~$W$ a union of~$N$ distinct points on the support of~$D$. If~$D=0$, the inclusion says~$W\subseteq Z$. Thus~$w-z\le0$ and~$w-z$ has the parity of~$N$. Its maximum is~$-(N\bmod 2)$, attained by nested sets of~$\lfloor N/2\rfloor$ and~$\lceil N/2\rceil$ points. These constructions include~$N=0$.

By~\eqref{eq:hilb} the strict comparison~$p_{[G]}>p_{[T]}$ holds when~$A\cdot b>0$, fails when~$A\cdot b<0$, and for~$A\cdot b=0$ requires~$j+w-z>0$. Taking the maxima just computed proves the test. Finally~$0\le A\cdot D\le A\cdot K$. For each element~$L_i$ of a basis of~$\Lambda$ choose~$m_i$ with~$m_i A\pm L_i$ ample. Then~$|L_i\cdot D|\le m_i A\cdot K$, leaving finitely many numerical classes by nondegeneracy of the intersection pairing.
\end{proof}

\paragraph{Canonical degree zero.}
If~$A\cdot K=0$, the only possible divisor is~$D=0$. Thus failure requires~$c=2L+K$ for~$L\in\Lambda$ and~$N=(\Delta(u)+K^2)/4$ a nonnegative integer. Under these conditions failure is equivalent to
\begin{equation*}
 L\cdot K>N\bmod 2\,.
\end{equation*}
For instance, if~$L\cdot K=1$, failure occurs exactly for even~$N$. On the blow-up of the quartic pencil in Section~\ref{sub:quarticwall}, one may take~$L=-E_i$ for any exceptional divisor~$E_i$.

\paragraph{Positive canonical degree.}
Let~$S$ be the blow-up of a smooth quartic surface in~$\PP^3$ containing a line, at a point off that line. For example the Fermat quartic contains the line~$x_0=\zeta x_1$, $x_2=\zeta x_3$ for~$\zeta^4=-1$. Write~$B$ for the pullback of a hyperplane, $E$ for the exceptional curve and~$R$ for the strict transform of the line. Adjunction and the blow-up formula give~$K=E$. Take
\begin{equation*}
 A=3B-E\,,\qquad u=(2,B,e)\,.
\end{equation*}
The hyperplanes through the center generate~$\OO_S(B-E)$ on the blow-up, so~$A\cdot D\ge2B\cdot D$ for every effective divisor~$D$. Thus~$A$ is positive on each nonexceptional curve. Since~$A^2=35$ and~$A\cdot E=1$, it is ample. The bound~$A\cdot D\le A\cdot K=1$ forces~$B\cdot D=0$, hence~$D=0$ or~$E$. In either case~$(B-K+D)\cdot R=1$, excluding divisibility by two. The inverse image condition holds for every~$e$.

There are stable sheaves of these types for all~$e\le2$. Choose a smooth plane section~$C$ away from the center and a second plane meeting~$C$ in four distinct points~$Z$. Let~$s_1,s_2$ be the corresponding sections of~$\OO_S(B)$, and take~$s_3$ nonzero at all four points. The three sections have no common zero, so the cokernel~$V$ of
\begin{equation*}
 \OO_S(-B)\xrightarrow{(s_1,s_2,s_3)}\OO_S^{\oplus3}
\end{equation*}
is a rank-two bundle. Quotienting by the third summand gives~$0\to\OO_S\to V\to I_Z(B)\to0$ by the Koszul resolution of~$Z$. We have~$c_1(V)=B$ and~$e(V)=2$ by Riemann--Roch, since~$\chi_0=2$.

If~$V$ were slope unstable or strictly slope semistable, a rank-one subsheaf of slope at least~$A\cdot B/2=6$ would give a line bundle mapping into~$V$ by taking double duals. Its composite with~$I_Z(B)$ is nonzero since it cannot map nontrivially to~$\OO_S$. This gives an effective divisor~$D'$ through~$Z$ with~$A\cdot D'\le6$, hence~$C\cdot D'=B\cdot D'\le3$. If~$D'$ did not contain~$C$, the four distinct points would give~$C\cdot D'\ge4$. Thus~$D'\ge C$, contradicting~$A\cdot D'\le6<12=A\cdot C$. Thus~$V$ is slope stable. A quotient of~$V$ of any finite length exists by taking one-dimensional quotients at distinct points. Its kernel has the same slope as~$V$ and remains slope stable, with the Euler characteristic reduced by that length.

\subsection{The rank-two calculation}\label{sub:twocalc}
For extensions as in~\eqref{eq:ranktwoHN}, the surface weight depends on~$\Ext^2_S(T,G)$. The local extension identity computes the part on which the field preserves~$G$. Subtracting it leaves the weight of the nonzero elements of the dual space~$\Hom(G,T(K))$.

\begin{proof}[Proof of Proposition~\ref{prop:vcorrection}]
For an unstable pushforward use the unique filtration~\eqref{eq:ranktwoHN}, with~$a=[G]$ and~$v=[T]$. Lemma~\ref{lem:ranktwomap} shows that a local semistable object requires a nonzero composite~$G\to T(K)$. Taking double duals gives~$A\cdot(c_a-c_v)\le A\cdot K$. Thus the list in the statement includes every possible correction.

To prove finiteness, set~$b=c_a-c_v$, $z=\operatorname{length}(G^{\vee\vee}/G)$ and~$w=\operatorname{length}(T^{\vee\vee}/T)$. Even without a map, the numerical calculation of Section~\ref{sub:twoinverse} gives
\begin{equation*}
 0\le A\cdot b\le A\cdot K,\qquad
 -\Delta(u)\le b^2,\qquad z+w=(\Delta(u)+b^2)/4 .
\end{equation*}
The component orthogonal to~$A$ therefore satisfies
\begin{equation*}
 b_\perp=b-\frac{A\cdot b}{A^2}A,\qquad
 0\le-b_\perp^2=\frac{(A\cdot b)^2}{A^2}-b^2
 \le\frac{(A\cdot K)^2}{A^2}+\Delta(u).
\end{equation*}
Since the negative intersection form on~$A^\perp$ is positive definite, only finitely many lattice vectors~$b$ occur. Each determines the two first Chern classes and bounds both lengths. The same argument with~$A\cdot b=0$ bounds the equal-polynomial rank-one decompositions, regardless of the sign of~$A\cdot K$.

The finitely many rank-one families and all their extensions lie in a common regularity open by Section~\ref{sec:integration}. The inverse image over semistable pushforwards contributes~$t^{C(u)}P(\M(u);y)$ by Lemma~\ref{lem:fullfiber}. For a fixed pair in~$\mathcal B(u)$ let~$B=\M(a)\times\M(v)$ and let~$B_h$ be the locus where~$\dim\Hom(G,T(K))=h$. Write~$U$ for the surface stratum of extensions of~$T$ by~$G$ with these types, allowing all~$h$. Stratify the product further so that the relative extension groups are vector bundles compatible with base change. With the ends fixed, the isomorphism classes of extensions form~$\Ext^1(T,G)$ and the automorphisms inducing the identity on both ends form the additive group~$\Hom(T,G)$. On affine pieces of the framed strata the relative Hom complex splits by constant rank, so the stack of extensions there is a vector bundle modulo a trivially acting vector group. Since~$\Ext^2(T,G)^\vee\simeq\Hom(G,T(K))$, the relative weight on~$B_h$ is
\begin{equation*}
 \frac{q^{\dim\Ext^1(T,G)}}{q^{\dim\Hom(T,G)}}=q^{-\chi(v,a)+h}\,.
\end{equation*}
Dividing by the frame groups restores the automorphisms of the ends. The filtration is unique, so forgetting it preserves the weight by Section~\ref{sec:integration}. Lemma~\ref{lem:fullfiber} gives
\begin{equation}\label{eq:allfields}
 \nu(\varpi^{-1}U)=t^{C(u)}q^{-\chi(v,a)}\sum_{h\ge0}q^hP(B_h;y).
\end{equation}

Inside this inverse image the pairs for which~$G$ is invariant are exactly the local extensions with these end types and arbitrary fields on the ends. The rank-one pushforwards are stable. All such extensions have surface filtration~\eqref{eq:ranktwoHN}, so again forgetting it preserves the weight. By Lemmas~\ref{lem:extint} and~\ref{lem:fullfiber} the contribution is
\begin{equation*}
 t^{\omega(a,v)+C(a)+C(v)}P(B;y)
 =t^{C(u)}q^{-\chi(v,a)}P(B;y).
\end{equation*}
Here~$C(u)-C(a)-C(v)=\chi(a,v)+\chi(v,a)$, so subtracting~$\omega(a,v)$ from this difference gives~$2\chi(v,a)$. Subtract the invariant locus from~\eqref{eq:allfields}. By Lemma~\ref{lem:ranktwomap} the remainder counts exactly the stable local sheaves over~$U$. The remaining factor is
\begin{equation}\label{eq:nweight}
 \sum_{h\ge0}(q^h-1)P(B_h;y)=P(\mathfrak N(a,v);y)
\end{equation}
by taking the complement of the zero section of the relative Hom on each stratum. This proves~\eqref{eq:correction}. Each nonempty stack of triples has positive leading coefficient at infinity. In a frame presentation this follows from the top compactly supported cohomology of the top-dimensional components and the monic frame denominator. Indeed one can remove the lower-dimensional complement of their disjoint smooth dense opens and use the weight bound there. Multiplication by a power of~$q$ preserves this sign. Hence the sum cannot cancel and Proposition~\ref{prop:vtwoinverse} gives exactly its nonvanishing range.

For the arithmetic assertion frame both rank-one ends as in Section~\ref{sec:frames}. The relative Hom kernel with zero removed is a finite type scheme over the product of frame schemes. It carries the action of the two frame groups. After spreading this presentation and shrinking the good open as in Proposition~\ref{prop:vframes}, its point count is the mass of triples multiplied by the two group orders. Proposition~\ref{prop:vsingle} works simultaneously for this finite list and the surface frames. In particular one can compute an additional mass by enumerating the framed ends and the nonzero maps over the same field. No count of extensions upstairs is required.

In rank two the ordered logarithm has only two terms, since rank is additive. Thus
\begin{equation}\label{eq:logtwo}
 \frac{\Om_{X,A}(u;y)}{\epsilon(y)}
 =J_A(u;y)-\frac12
 \sum_{\substack{a+v=u,\ r_a=r_v=1\\p_a=p_v=p_u}}
 t^{\omega(a,v)}J_A(a;y)J_A(v;y).
\end{equation}
For a rank-one type~$a$ one has~$J_A(a;y)=t^{C(a)}P(\M(a);y)$ by Lemma~\ref{lem:fullfiber}. If~$2\mid u$, the multiple-cover transform adds~$-\ell_2(y)\Om_{X,A}(u/2;y^2)$, and otherwise it leaves the logarithmic invariant unchanged.
The bounds on equal-polynomial decompositions above and substitution in the recovered functions finish the proof.
\end{proof}

\paragraph{The discriminant boundary.}
Recall that~$\Pic^\tau(S)$ denotes the scheme of numerically trivial line bundles. It may have more than one connected component.

\begin{cor}\label{cor:canonical}
Suppose~$K$ is nef with~$K^2>0$. For every integral ample~$A$ and rank-two type~$u=(2,c,e)$ with~$\Delta(u)<-K^2$, the local semistable stack is empty and both logarithmic invariants vanish. At~$\Delta(u)=-K^2$ they are given by
\begin{equation}\label{eq:boundary}
 \Om_{X,A}(u;y)=\Omega_{X,A}(u;y)=
 \begin{cases}
 t^{2\chi_0+K^2-1}P(\Pic^\tau(S);y) & c-K\in2\Lambda,\\
 0 & \text{otherwise}.
 \end{cases}
\end{equation}
\end{cor}
\begin{proof}
In the whole range~$\Delta(u)\le-K^2$ the surface semistable stack is empty by Bogomolov's inequality. If a nontrivial equal-polynomial decomposition contributed to the logarithm, its local summands would have rank one and hence stable pushforwards. Their direct sum would contradict this emptiness. This also excludes repeated rank-one types. For a nonzero correction, Section~\ref{sub:twoinverse} gives~$b=K-D$ with~$D$ effective and
\begin{equation*}
 b^2\ge-\Delta(u)\ge K^2>0,\qquad A\cdot b\ge0.
\end{equation*}
Both~$K$ and~$b$ lie in the positive cone component~$\{x\in\Lambda\otimes_\Z\mathbb R:x^2>0,\ A\cdot x>0\}$. Indeed neither can be orthogonal to~$A$, and~$K$ is nef. Also~$K\cdot b=K^2-K\cdot D\le K^2$. Decomposing~$b$ along~$K$ and its negative definite orthogonal space gives
\begin{equation*}
 K^2\ge K\cdot b\ge\sqrt{K^2 b^2}\ge K^2 .
\end{equation*}
Thus~$b=K$ numerically. Ampleness gives $D=0$, and $\Delta(u)+b^2=0$ forces both lengths to vanish. We must have~$\Delta(u)=-K^2$ and~$c-K\in2\Lambda$.

Conversely, at these values every triple has~$T$ a line bundle of class~$(c-K)/2$, and the map identifies~$G$ with~$T(K)$. All these triples occur. Their stack is the stack of such~$T$, of weight~$P(\Pic^\tau(S);y)/(q-1)$ by translation and the Poincar\'e bundle normalized at a complex point. Here~$\chi(v,a)=e(\OO_S(K))=\chi_0$ and~$C(u)=4\chi_0+K^2$. Multiplication of~\eqref{eq:correction} by~$\epsilon(y)=(q-1)/t$ gives~\eqref{eq:boundary}.
\end{proof}

\paragraph{A quintic.}
Let~$S\subset\PP^3$ be a smooth quintic, $c=K$ and~$c_2=0$, where~$c_2$ denotes the second Chern number. Adjunction gives~$K=\OO_S(1)$ and~$K^2=5$. The hypersurface sequence gives~$\chi_0=5$ and~$H^1(S,\OO_S)=0$. The Lefschetz hyperplane theorem gives~$H_1(S,\Z)=0$, hence~$H^2(S,\Z)$ is torsion free. The exponential sequence and Hodge index then give~$\Pic^\tau(S)=\{\OO_S\}$. Since~$\Delta=4c_2-c^2=-5$, the answer is~$t^{14}=y^{14}$.

There is a direct check of the geometry. In the unique contributing filtration, $G=\OO_S(K)$ and~$T=\OO_S$. The composite~$F\to F(K)\to T(K)$ is an isomorphism on~$G$, so it splits the inclusion of~$G$ after identifying~$T(K)$ with~$G$. In fact a choice of isomorphism~$\OO_S(K)\to G$, together with its image under the field twisted by~$-K$, gives an isomorphism~$\OO_S(K)\oplus\OO_S\to F$. In this basis the first column of the field is~$(0,1)^{\rm t}$. Thus the field has the form
\begin{equation*}
 \phi=\begin{pmatrix}0&-d\\1&s\end{pmatrix},\qquad
 (d,s)=(\det\phi,\operatorname{tr}\phi)\in H^0(S,\OO_S(2K))\oplus H^0(S,\OO_S(K))\,.
\end{equation*}
Every such matrix gives a stable pair by Lemma~\ref{lem:ranktwomap}. The parameter space has dimension~$10+4=14$. Rescaling the chosen isomorphism rescales both basis maps together. Thus the local calculation detects an entire family that the empty surface semistable locus misses.

\subsection{Semistable factors in sizes two and three}\label{sub:three}\label{sub:coker}
To extend the subtraction to size three, stratify the surface stacks in the cut formula by their Gieseker filtrations. Size is rank for surface sheaves and $A$-degree for curve sheaves. When a map from a two-step extension restricts nontrivially to the first term, the second factor maps to the cokernel of this restriction.

Fix a target~$u$ with~$1\le s(u)\le3$ and~$p=p_u$. In this subsection~$b$ again denotes the scalar lower bound of~\eqref{eq:bcut}. Consider ordered decompositions~$\boldsymbol a=(a_1,\ldots,a_m)$ of~$u$ into types of the same dimension and positive size, with~$m=2$ or~$3$. Write
\begin{equation*}
 p_i=p_{a_i}\,,\qquad \mathcal B_{\boldsymbol a}=\prod_{i=1}^m\M(a_i)\,,
 \qquad w(\boldsymbol a)=q^{-\sum_{i<j}\chi(a_j,a_i)} .
\end{equation*}
All factors~$G_i$ at a point of~$\mathcal B_{\boldsymbol a}$ are Gieseker semistable on~$S$. Over this product we use stacks of maps. An isomorphism is a tuple of isomorphisms of factors intertwining the displayed maps. Nonzero maps are required to be nonzero on every geometric fiber. For~$i<j$ let~$\mathcal N_{ij}$ record the factors and one nonzero map~$f_{ij}:G_i\to G_j(K)$. Thus~$\mathcal N_{12}=\mathfrak N(a_1,a_2)$ for two rank-one factors. In a triple, even a factor absent from the map remains part of the data. For~$m=3$ also put
\begin{align*}
 \mathcal A_{123}&=\mathcal N_{12}\times_{\mathcal B_{\boldsymbol a}}\mathcal N_{23},\\
 \mathcal L_{13}&=\{(G_1,G_2,G_3,h,g):
 0\ne h:G_1\to G_3(K),\quad g:G_2\to\operatorname{coker} h\}.
\end{align*}
The map~$g$ may be zero. In a triple all sizes are one. For~$h\ne0$ the image is pure of positive size. Since~$s(a_1)=1$ and size is additive, a nonzero kernel would contradict purity of~$G_1$. Thus~$h$ is injective. Hence its cokernel is flat over the base in families by the fiber criterion. These stacks have finite type presentations by relative spaces of maps on frames, as in Section~\ref{sec:integration}. Below write~$P(\mathcal Z)=P(\mathcal Z;y)$.

\begin{prop}[Reconstruction through size three]\label{prop:three}
For~$1\le s(u)\le3$ the ordered decompositions above give
\begin{equation}\label{eq:three}
 t^{-C(u)}J_A(u;y)=P(\M(u))
 +\sum_{\substack{a_1+a_2=u\\p_1>p_2}}w(\boldsymbol a)P(\mathcal N_{12})
 +\sum_{a_1+a_2+a_3=u}w(\boldsymbol a)T(\boldsymbol a),
\end{equation}
where the triple contribution is
\begin{equation}\label{eq:tripletable}
 T(\boldsymbol a)=
 \begin{cases}
 P(\mathcal A_{123})+q^{\chi(a_2,a_1)}P(\mathcal L_{13})
       &p_1>p_2>p_3,\\
 -P(\mathcal N_{12}) &p_2\le p_3<p<p_1,\\
 -P(\mathcal N_{23}) &p_3<p<p_1\le p_2,\\
 0 &\text{otherwise}.
 \end{cases}
\end{equation}
Only finitely many nonempty terms occur. One may restrict the sums to the numerical list of Section~\ref{sub:finitecut} with~$b=\lambda(u)-(s(u)-1)\ell/2$. Both functions in~\eqref{eq:localDT} are consequently determined by masses of semistable surface stacks and the indicated stacks of maps at one common extension, given good reductions and presentation bounds for all these stacks.
\end{prop}

\begin{proof}
Set~$b=\lambda(u)-(s(u)-1)\ell/2$ in~\eqref{eq:strictprefix}. Stratify each~$\cU_b(v)$ by its ordinary surface Gieseker filtration. The factors have strictly decreasing polynomials, and each has slope at least~$b$. Indeed grouping consecutive factors of equal slope gives the slope filtration, since extensions of slope-semistables of the same slope are slope semistable. Conversely all successive extensions with these ordered factors belong to~$\cU_b(v)$ and have the specified filtration. Its uniqueness allows us to count flags. Direct sums of the factors still satisfy the bound, so Section~\ref{sub:finitecut} applies to all refinements.

A term of~\eqref{eq:strictprefix} now gives a list of semistable factors divided into consecutive blocks. Inside each block the polynomials strictly decrease. At each cut between blocks the polynomial of the whole prefix must exceed~$p$. Each cut supplies a minus sign. By~\eqref{eq:hilb} the leading coefficient is proportional to size in each dimension, so the reduced polynomial of a block is the size-weighted mean of its factors' reduced polynomials. For any split into two blocks of types~$a,v$ we have
\begin{equation*}
 t^{C(a)+C(v)+\omega(a,v)-C(a+v)}=q^{-\chi(v,a)}.
\end{equation*}
Thus the cuts supply the factors of~$w(\boldsymbol a)$ between blocks. Inside a two-term block~$ij$, the calculation preceding~\eqref{eq:allfields} gives the surface extension weight
\begin{equation*}
 q^{-\chi(a_j,a_i)}q^{h_{ij}},\qquad h_{ij}=\dim\Hom(G_i,G_j(K)).
\end{equation*}
We compute on strata of the framed ends where the relative groups have constant ranks and commute with base change, then divide by the frame groups. A single factor gives~$P(\M(u))$. For two factors the single block and its cut occur exactly when~$p_1>p_2$. Subtraction replaces~$q^{h_{12}}$ by~$q^{h_{12}}-1$, giving the first sum.

\emph{A block of three.}
Let~$p_1>p_2>p_3$. Fix an extension~$0\to G_1\to U\to G_2\to0$. Adjoining~$G_3$ gives the factor
\begin{equation*}
 q^{-\chi(a_3,a_1)-\chi(a_3,a_2)}q^{\dim\Hom(U,G_3(K))}.
\end{equation*}
The dimension in the last exponent can vary with~$U$. Stratify the stack of first extensions by this dimension and interpret the last power on each stratum as the weight of the space of maps~$f:U\to G_3(K)$. Put~$h=f|_{G_1}$. When~$h=0$ the map factors uniquely through~$G_2$. Its choices have weight~$q^{h_{23}}$ and the first extension has weight~$q^{-\chi(a_2,a_1)+h_{12}}$. Together with the factor for adjoining~$G_3$, this gives~$w(\boldsymbol a) q^{h_{12}+h_{23}}$ over the ends.

When~$h\ne0$, the extension with~$f$ is determined up to unique isomorphism over the ends by~$h$ and the induced map~$g:G_2\to\operatorname{coker} h$. Indeed there is a cartesian square
\begin{equation}\label{eq:fiberproduct}
 \begin{array}{ccc}
 U &\xrightarrow{\ f\ }& G_3(K)\\
 \downarrow &&\downarrow\\
 G_2 &\xrightarrow{\ g\ }& \operatorname{coker}h .
 \end{array}
\end{equation}
Both vertical maps are surjective and the map of kernels identifies~$G_1$ with~$\operatorname{im}h$. Conversely, if~$\rho:G_3(K)\twoheadrightarrow\operatorname{coker}h$ is the quotient, the extension is
\begin{equation*}
 U=\ker\big(G_2\oplus G_3(K)\xrightarrow{\,g-\rho\,}\operatorname{coker}h\big)\,,
 \qquad f=\operatorname{pr}_2|_U\,.
\end{equation*}
The map from~$G_1$ is~$(0,h)$. Since the cokernel is flat over the base and~$g-\rho$ is surjective, this kernel is flat and its formation commutes with base change. In particular there is no additive automorphism factor left for the first extension. Consequently the coefficient multiplying~$P(\mathcal L_{13})$ is
\begin{equation*}
 q^{-\chi(a_3,a_1)-\chi(a_3,a_2)}
 =w(\boldsymbol a)q^{\chi(a_2,a_1)} .
\end{equation*} It belongs only to the uncut block.

\emph{The cuts.}
Let~$\alpha,\beta,\eta,\theta$ be the indicators, in order, of
\begin{equation*}
 p_1>p_2,\qquad p_2>p_3,\qquad p_1>p,\qquad p_3<p .
\end{equation*}
After factoring out~$w(\boldsymbol a)$, the remaining four terms on each stratum of the ends, in the order~$123$, $12|3$, $1|23$, $1|2|3$, are
\begin{equation*}
 \alpha\beta q^{h_{12}+h_{23}}
 -\alpha\theta q^{h_{12}}-\eta\beta q^{h_{23}}+\eta\theta .
\end{equation*}
Here~$p_{a_1+a_2}>p$ is equivalent to~$p_3<p$ by averaging. For a decreasing triple all four indicators are one. The product~$(q^{h_{12}}-1)(q^{h_{23}}-1)$ counts the two nonzero adjacent maps. If only the first adjacent comparison is strict in the decreasing direction, a contribution requires~$p_3<p$. Then~$p_2\le p_3<p<p_1$ and the answer is~$-(q^{h_{12}}-1)$. If only the second decreases, a contribution requires~$p_1>p$, so~$p_3<p<p_1\le p_2$ and the answer is~$-(q^{h_{23}}-1)$. If neither decreases then~$\eta\theta=0$. Integrating these expressions gives~\eqref{eq:tripletable}, including ties.

\emph{Finiteness without imposing the bound.}
For a nonzero arrow~$G_i\to G_j(K)$ the image estimate in Lemma~\ref{lem:fieldgap} gives~$\lambda(a_i)-\lambda(a_j)\le\ell$. For two factors of total size two the minimum is therefore within~$\ell/2$ of the mean. For total size three the same estimate gives distance at most~$\ell$ for two factors. In a decreasing triple with two adjacent arrows the three slopes in order are bounded above by the minimum plus~$2\ell,\ell,0$, respectively. All have size one. Their mean exceeds the minimum by at most~$\ell$. The remaining possibilities involve a map between factors of largest and smallest slope. It is~$h$ for~$\mathcal L_{13}$, $f_{12}$ when~$p_2\le p_3<p<p_1$, and~$f_{23}$ when~$p_3<p<p_1\le p_2$. In each case the distance from the minimum to the mean is at most~$\ell$. Thus every surviving term was included in the bounded calculation.

For the logarithms, any additional local coefficients needed have smaller size, so the same calculation applies. The finite lists follow from Proposition~\ref{prop:vcut} and its proof for repeated summands. The frame schemes for the maps are obtained by adjoining the relative Hom spaces and removing the specified zero sections. For~$\mathcal L_{13}$ first form the universal quotient in~\eqref{eq:fiberproduct}, then adjoin the maps from~$G_2$. Spreading this finite list, the good-open argument of Section~\ref{sec:frames} and Proposition~\ref{prop:vsingle} give the last assertion.
\end{proof}

For sizes at most three the formula eliminates the unstable middle sheaves. The next example explains why the maps must still be counted together.

\paragraph{Why the cokernel occurs.}
Fixing all three semistable factors still allows the dimension of the space of maps into the cokernel to jump. Let~$C$ be a smooth hyperelliptic curve of genus four, with degree-two morphism~$\gamma:C\to\PP^1$, and put~$L=\gamma^*\OO_{\PP^1}(1)$ in additive notation. Let~$E$ be an elliptic curve and~$S=C\times E$. For points~$x_0\in C$, $e_0\in E$ take~$A=[\{x_0\}\times E]+[C\times\{e_0\}]$. Write~$L$ also for its pullback under~$S\to C$. We have~$h^0(C,L)=2$, since three independent sections of a base-point-free bundle of degree two would map~$C$ birationally to a conic. Also~$K_C\simeq3L$. Indeed pullback gives at least four independent sections of~$3L$, and Riemann--Roch implies that the degree-zero bundle~$K_C-3L$ has a section. Thus~$K=3L$ on~$S$.

Choose an unramified point~$x\in C$ and distinct~$e_1,e_2\in E$. Put~$Z=\{(x,e_1),(x,e_2)\}$ and fix
\begin{equation*}
 G_1=\OO_S(2L),\qquad G_2=I_Z(L),\qquad G_3=\OO_S .
\end{equation*}
These rank-one factors have slopes~$4,2,0$. For~$0\ne h\in\Hom(G_1,G_3(K))=H^0(C,L)$ its divisor~$D$ is the pullback of a divisor of degree two on~$C$. Its cokernel is~$\OO_D(3L)$. We claim that
\begin{equation*}
 \dim\Hom(G_2,\OO_D(3L))=
 \begin{cases}
 2 & h(x)\ne0,\\
 3 & h(x)=0 .
 \end{cases}
\end{equation*}
By adjunction for the inclusion of~$D$, we compute~$\Hom_D(I_Z\otimes\OO_D,\OO_D(2L))$. In the first case~$D$ misses~$Z$. The maps are sections of~$\OO_D(2L)$, of dimension two even for a doubled fiber, by projection to the length-two scheme on~$C$. In the second case~$D$ is a disjoint union of two reduced elliptic fibers. On the fiber over~$x$ the twist~$\OO_D(2L)$ is trivial. The image of the restricted ideal in the structure sheaf is~$\OO_E(-e_1-e_2)$ and the kernel has finite length. Every map to a line bundle kills that kernel. This fiber therefore contributes two dimensions by Riemann--Roch on~$E$, and the other contributes one.

The fiber of~$\mathcal L_{13}$ over these marked ends has weight
\begin{equation*}
 (q^2-q)q^2+(q-1)q^3 .
\end{equation*}
The evaluation~$H^0(C,L)\to L|_x$ is surjective by base-point freeness. Its kernel is a line, so the nonzero sections outside and inside that line have weights~$q^2-q$ and~$q-1$, respectively. This is a fiber calculation before division by automorphisms of the ends. It explains why the incidence with the cokernel in~\eqref{eq:fiberproduct} must be retained.

\paragraph{A limitation in rank four.}
Injectivity of~$h$ is essential to~\eqref{eq:fiberproduct}. In general the natural map
\begin{equation*}
 U\longrightarrow G_2\times_{\operatorname{coker} h}G_3(K)
\end{equation*}
is surjective with kernel~$\ker h$, by comparing the two exact sequences over~$G_2$. Already a three-step filtration of ranks~$(2,1,1)$ can lose information in this way.

For example, take a smooth quintic~$S\subset\PP^3$ with~$A=K=\OO_S(1)$. Let~$Z$ consist of five distinct points and take
\begin{equation*}
 G_1=\OO_S(K)^{\oplus2},\qquad G_2=I_Z(K),\qquad G_3=\OO_S .
\end{equation*}
The factors are semistable with~$p_1>p_2>p_3$. Indeed~$\mu(G_1)=\mu(G_2)=5>0=\mu(G_3)$ and~$e(G_1)/2=5>0=e(G_2)$. Take~$h:G_1\to G_3(K)$ to be projection to the first summand. Its cokernel vanishes, so~$g=0$. For any extension~$0\to\OO_S(K)\to V\to I_Z(K)\to0$, set~$U=\OO_S(K)\oplus V$ with~$f$ the first projection. These are extensions with the same~$h,g$, and~$\ker f$ recovers~$V$.
Conversely the first summand of~$G_1$ splits~$f$, so taking its kernel gives an equivalence with the stack of extensions defining~$V$, with both ends fixed. The hypersurface sequence gives~$\chi_0=5$. Therefore
\begin{equation*}
 \chi(I_Z(K),\OO_S(K))=\chi_0-5=0,\qquad
 \dim\Ext^1_S(I_Z(K),\OO_S(K))=1+h^0(S,I_Z(K)).
\end{equation*}
Indeed~$I_Z^\vee=\OO_S$ gives a one-dimensional Hom space and Serre duality identifies the dual of~$\Ext^2_S(I_Z(K),\OO_S(K))$ with~$H^0(S,I_Z(K))$. Thus both split and nonsplit choices occur. Dividing by the one-dimensional additive group of extension automorphisms gives their combined weight~$q^{h^0(S,I_Z(K))}$. The maps~$h,g$ alone do not classify the extensions, even though here the splitting of~$h$ makes their weight accessible.

\subsection{A sharp discriminant bound and the first interval}\label{sub:edge}\label{sec:edge}\label{sub:edgeshape}
Let~$F$ be a torsion-free sheaf of type~$u=(r,c,e)$ with~$r\ge1$, equipped with a field~$\phi:F\to F(K)$. For an ample rational divisor~$B$, slope stability of a pair~$(F,\phi)$ tests the inequalities
\begin{equation*}
 \frac{B\cdot c_1(U)}{\rk U}<\frac{B\cdot c_1(F)}{\rk F}
 \quad\big(0<\rk U<\rk F,\ U\subset F,\ \phi(U)\subset U(K)\big).
\end{equation*}
Use~$\le$ for slope semistability. Put~$x_+=\max\{x,0\}$ and define
\begin{equation}\label{eq:edge}
 h=\inf_{B\ {\rm ample,\ rational}}\frac{(B\cdot K)_+^2}{B^2},
 \qquad m_r=\frac{r^2(r^2-1)}{12},\qquad
 \delta(u)=\Delta(u)+m_r h .
\end{equation}
We call $\delta(u)$ the shifted discriminant, with $\Delta(u)=c^2-2r a(u)$ as in Section~\ref{sub:common}.

\begin{prop}[Discriminant and stability]\label{prop:vedge}
On every smooth connected projective complex surface, a slope-semistable pair of rank~$r\ge1$ satisfies~$\delta(u)\ge0$. If~$r\ge2$ and
\begin{equation}\label{eq:wallcost}
 \delta(u)<r^2(r-1)h/4 ,
\end{equation}
such a pair is slope stable for every ample rational divisor. For~$\delta(u)<0$ the local semistable stack is empty and both local logarithmic invariants vanish.
\end{prop}

For the explicit formula assume that there are integral divisors~$P_0,E_0$ with
\begin{equation}\label{eq:nefpart}
 K=P_0+E_0,\quad P_0\ \text{nef},\quad P_0^2>0,\quad
 E_0\ \text{effective or zero},\quad P_0\cdot E_0=0 .
\end{equation}
Then~$h=P_0^2$. A surface is of general type if~$\limsup_{m\to\infty}h^0(\OO_S(mK))/m^2>0$. Every such surface satisfies~\eqref{eq:nefpart}. Indeed its smooth minimal model has nef and big canonical divisor. Take the pullback of that divisor and the effective relative canonical divisor of the contraction~\cite[Corollary 1.13.5, \S1.13.3 and Proposition 1.13.23]{Kaw}. Orthogonality follows by projection. For every other surface~$h=0$, as shown below in the choice of polarization.

Fix~$r\ge2$. The letters $N,b_i$ below refer only to the incidence calculation. Let~$\boldsymbol n=(n_1,\ldots,n_r)$ consist of nonnegative integers and~$\boldsymbol\alpha=(\alpha_1,\ldots,\alpha_{r-1})$ of effective numerical divisor classes, allowing zero. Define
\begin{equation*}
 N=\sum_{i=1}^r n_i,\qquad b_i=K-\alpha_i,\qquad
 b_{ij}=\sum_{a=i}^{j-1}b_a\quad(1\le i<j\le r).
\end{equation*}
The incidence space~$Y_{\boldsymbol n,\boldsymbol\alpha}$ is the following locus in the product of Hilbert schemes of points and effective Cartier divisors.
\begin{equation}\label{eq:incidence}
 \left\{((Z_i)_{i=1}^r,(D_a)_{a=1}^{r-1}):
 \operatorname{length}Z_i=n_i,\ [D_a]=\alpha_a,\ 
 I_{Z_a}(-D_a)\subseteq I_{Z_{a+1}}\right\}.
\end{equation}
All divisors of the given class vary. The inclusion means that the composite to~$\OO_{Z_{a+1}}$ vanishes. This defines a constructible locus by stratification and base change.

\begin{prop}[The first interval]\label{prop:vinterval}
Assume~\eqref{eq:nefpart} and let~$u=(r,c,e)$, $r\ge2$. If~$0\le\delta(u)<(r-1)^2h$, then for every integral ample~$A$,
\begin{equation}\label{eq:edgeanswer}
 \begin{aligned}
 \Om_{X,A}(u;y)=\Omega_{X,A}(u;y)
 &=P(\Pic^\tau(S);y)
 \sum_{\boldsymbol n,\boldsymbol\alpha}
 t^{d_{\boldsymbol n,\boldsymbol\alpha}}
 P(Y_{\boldsymbol n,\boldsymbol\alpha};y),\\
 d_{\boldsymbol n,\boldsymbol\alpha}
 &=r\chi_0-1-2N+\sum_{1\le i<j\le r} K\cdot b_{ij}.
 \end{aligned}
\end{equation}
The sum is finite. Use precisely the data with
\begin{equation}\label{eq:edgelist}
 \begin{gathered}
 0<P_0\cdot b_i\le h\quad(1\le i<r),\qquad
 c-\sum_{i=1}^{r-1}i b_i\in r\Lambda ,\\
 \delta(u)=2rN+\sum_{1\le i<j\le r}\big((j-i)^2 h-b_{ij}^2\big).
 \end{gathered}
\end{equation}
In particular at~$\delta(u)=0$ the answer is
\begin{equation}\label{eq:edgezero}
 \begin{cases}
 t^{r\chi_0-1+\binom{r+1}{3}h}P(\Pic^\tau(S);y)
      & c-\binom r2 P_0\in r\Lambda,\\
 0 &\text{otherwise}.
 \end{cases}
\end{equation}
\end{prop}

The interval has a geometric meaning. Near the lower bound the slope filtration, taken at a suitable ample class, has only rank-one factors. A field can move forward by at most one step. Stability then requires a nonzero map across every step. We integrate over all fields on each surface stratum, including nonsplit extensions, then exclude fields that preserve a proper step.

For rank two, Tanaka and Thomas~\cite[\S8, Lemma 8.3 and the following discussion]{TT} describe the nonzero-field fixed locus under their hypotheses, including the nilpotent point of canonical determinant and second Chern number zero. For the nested Hilbert schemes and the Chern class calculation on the fixed locus with rank-one factors, see Laarakker~\cite[Proposition 2.4, Lemma 2.6 and \S3]{Laa}. In the interval of Proposition~\ref{prop:vinterval} the rank-one condition follows from the variance of the actual surface slopes. We integrate over all fields, with the standard cotangent orientation and without fixing the trace. The resulting weight need not be interpreted as a virtual localization invariant. Section~\ref{sub:quintic} evaluates the whole first interval for rank three and first Chern class~$3K$ on any smooth quintic.

For a rational ample class $B$ and a positive-rank sheaf $G$ put
\[
 \mu_B(G)=\frac{B\cdot c_1(G)}{\rk G}.
\]
At this polarization the estimate on the slopes of the pushforward gives a discriminant bound involving~$(B\cdot K)_+^2/B^2$. To take the infimum over~$B$, we must know that the same pair remains semistable as~$B$ varies. We prove this near the lower bound by estimating the discriminant of a pair on a wall in terms of its lower-rank factors.

\paragraph{The cost of a wall.}
\begin{proof}[Proof of Proposition~\ref{prop:vedge}]
Write~$\Delta(F)=\Delta([F])$. For any filtration of a rank-$r$ sheaf $F$ with torsion-free factors~$G_i$ of ranks~$r_i$, put~$d_i=c_1(G_i)/r_i$. Expanding the square of~$\sum_i r_i d_i$ and using additivity of~$a$ gives
\begin{equation}\label{eq:varlocal}
 \Delta(F)=r\sum_i\frac{\Delta(G_i)}{r_i}
       -\sum_{i<j}r_i r_j(d_i-d_j)^2 .
\end{equation}
We argue by induction on~$r$. In rank one~$m_1=0$ and~$\Delta=2n$ for a line bundle tensored with the ideal of a subscheme of length~$n$. Suppose~$r\ge2$ and the discriminant bound holds in smaller ranks.

\emph{Strict semistability.}
At a rational ample class where the pair is strictly slope semistable, take an invariant saturated subsheaf of equal slope and rank~$k$, $0<k<r$. Here saturation means that the quotient is torsion free. Saturating preserves invariance since the composite to the torsion-free quotient twisted by~$K$ vanishes generically, and the slope cannot decrease. The subobject and quotient are slope semistable pairs, as one sees by inclusion and by lifting any destabilizing subsheaf of the quotient. The two normalized first Chern classes have difference orthogonal to the ample class. By Hodge index, induction and~\eqref{eq:varlocal},
\begin{equation}\label{eq:indwall}
 \delta(u)\ge h\left(m_r-\frac{r m_k}{k}-\frac{r m_{r-k}}{r-k}\right)
 =\frac{r^2k(r-k)}4h\ge\frac{r^2(r-1)}4h .
\end{equation}

\emph{Variation of the polarization.}
For a fixed pair, only finitely many numerical slope inequalities can reach equality or fail along a segment joining two rational ample divisors. Indeed embed~$F$ into~$\OO_S(mA)^{\oplus a}$ for suitable integers~$m,a$ by dualizing generators of~$F^\vee(mA)$ and using torsion freeness. A nonzero minor on determinants for a rank~$k$ subsheaf gives its first Chern class as~$kmA-D$ with~$D$ effective or zero. At any~$B$ on the segment where the subsheaf has slope at least that of~$F$, we have
\begin{equation*}
 B\cdot D\le kB\cdot(mA-c/r)\,.
\end{equation*}
The right hand side is bounded on the segment. There exists~$\eta>0$ with~$B-\eta A$ ample on the whole segment by convexity and openness. Thus~$A\cdot D$ is bounded. Intersecting with~$A\pm\eta' D_j$ for a lattice basis~$D_j$ and a sufficiently small~$\eta'>0$ bounds every coordinate by nondegeneracy. There are therefore only finitely many relevant numerical inequalities.

Under~\eqref{eq:wallcost}, a slope-semistable pair is stable at the starting class by~\eqref{eq:indwall}. If stability were lost along the segment, the first equality would occur at a rational point, since the finitely many slope differences are affine with rational coefficients in the segment parameter. The pair would be strictly slope semistable there, again contradicting~\eqref{eq:indwall}. This proves the change of polarization in rank~$r$ using only the bound in smaller ranks.

\emph{The discriminant bound.}
For a slope-semistable pair at~$B$, apply~\eqref{eq:varlocal} to the ordinary slope filtration of $F$ at $B$. List its slopes, repeating $\mu_B(G_i)$ exactly $r_i$ times, as~$x_1\ge\cdots\ge x_r$. Set~$\kappa=(B\cdot K)_+$ and~$V=\sum_{i<j}(x_i-x_j)^2$. Lemma~\ref{lem:fieldgap} applies after clearing denominators, so~$0\le x_i-x_j\le(j-i)\kappa$ for~$i<j$. The Hodge index theorem gives~$B^2(d_i-d_j)^2\le (B\cdot(d_i-d_j))^2$ for each pair of factors. In the sum over the repeated slopes such a pair appears $r_i r_j$ times, while differences within one factor vanish. Using the surface Bogomolov inequality~\cite[Theorem 3.13]{LanProj} for each factor in~\eqref{eq:varlocal} gives
\begin{equation}\label{eq:maxvar}
 \Delta(F)\ge-\frac{V}{B^2}\ge-\frac{m_r\kappa^2}{B^2},
 \qquad \sum_{1\le i<j\le r}(j-i)^2
 =\sum_{a=1}^{r-1}(r-a)a^2=m_r .
\end{equation}
If~$\delta(u)<0$, the preceding wall argument makes this valid at every rational ample~$B$. Taking the infimum of~$\kappa^2/B^2$ gives~$\Delta(F)\ge-m_r h$, a contradiction. This completes the induction. Gieseker semistability implies slope semistability. A nonzero product contributing to either logarithmic invariant would give a semistable object of type~$u$ by direct sum, repeating the factors for a multiple cover. This proves vanishing.
\end{proof}

\paragraph{The choice of polarization.}
First suppose~$S$ is not of general type. By the surface classification~\cite[Corollary 1.13.5 and \S1.13.3]{Kaw}, a smooth minimal model is the plane, a ruled surface or a surface with nef canonical class of square zero. In the first two cases let~$D$ be the pullback of a line or of a ruling fiber, respectively. Then~$D$ is nef and~$D\cdot K<0$, so~$D+\varepsilon A$ has negative canonical degree for small positive rational~$\varepsilon$. In the last case use the pullback~$D$ of the minimal canonical divisor if it is numerically nonzero, and of an ample divisor otherwise. We have~$D\cdot K=0$, $D^2\ge0$ and~$D\cdot A>0$. The ratio in~\eqref{eq:edge} for~$D+\varepsilon A$ is bounded by~$\varepsilon(A\cdot K)_+^2/(2D\cdot A)$. This proves~$h=0$ in all three cases. In particular every slope-semistable pair on such a surface has nonnegative discriminant.

Assume~\eqref{eq:nefpart}. For every ample~$B$ we have~$B\cdot K\ge B\cdot P_0\ge\sqrt{B^2 P_0^2}$ by Hodge index. Taking~$B=P_0+\varepsilon A$ for positive rational~$\varepsilon$ tending to zero gives~$h=P_0^2$. In the proof of Proposition~\ref{prop:vinterval} we use slope filtrations only for ample~$B$.

\subsection{The shape of the surface filtration}\label{sub:onejump}
We now prove Proposition~\ref{prop:vinterval}. Assume~\eqref{eq:nefpart}, $r\ge2$ and~$0\le\delta(u)<(r-1)^2 h$. Since~$(r-1)^2\le r^2(r-1)/4$, any Gieseker semistable local sheaf of type~$u$ is slope stable for every rational ample class by Proposition~\ref{prop:vedge}. Conversely slope stability implies Gieseker stability, since proper subsheaves of full rank have smaller polynomial. Use~$B=P_0+\varepsilon A$ as above. In the notation of~\eqref{eq:maxvar}, write~$g_i=x_i-x_{i+1}$ for~$1\le i<r$. We have~$0\le g_i\le\kappa=B\cdot K$ and
\begin{equation}\label{eq:loss}
 0\le m_r\kappa^2-V\le m_r\kappa^2+\Delta(u)B^2
 \longrightarrow \delta(u)h<(r-1)^2 h^2 .
\end{equation}
We describe three consequences for all sufficiently small~$\varepsilon$, uniformly in the sheaf.

\emph{Consecutive slopes.}
If~$g_a=0$, the maximum of~$V$ occurs with every other difference equal to~$\kappa$, since~$x_i-x_j=\sum_{i\le k<j}g_k$ for~$i<j$. The loss from the absolute maximum is at least
\begin{equation*}
 \kappa^2\sum_{i\le a<j}\big(2(j-i)-1\big)
 =a(r-a)(r-1)\kappa^2\ge(r-1)^2\kappa^2.
\end{equation*}
This contradicts~\eqref{eq:loss}. In particular all factors have rank one. If~$g_a+g_{a+1}\le\kappa$, the same lower bound holds. With the other differences maximal, the sum of squares is increasing in each difference and convex along~$g_a+g_{a+1}=\kappa$. Its maximum occurs at an endpoint where one difference vanishes. Finally~$g_a\le\kappa-h$ would give loss at least
\begin{equation*}
 \sum_{i\le a<j}\big(2(j-i)\kappa h-h^2\big)
 =a(r-a)(r\kappa h-h^2)\longrightarrow a(r-a)(r-1)h^2 ,
\end{equation*}
also impossible. Thus
\begin{equation}\label{eq:gapsedge}
 g_i>\max\{0,\kappa-h\}\quad(1\le i<r),\qquad
 g_i+g_{i+1}>\kappa\quad(1\le i<r-1).
\end{equation}

\emph{The induced maps.}
Write the filtration as~$0=F_0\subset F_1\subset\cdots\subset F_r=F$, with~$G_i=F_i/F_{i-1}=L_i\otimes I_{Z_i}$, $L_i=G_i^{\vee\vee}$. For~$i\le r-2$ the second inequality in~\eqref{eq:gapsedge} gives~$x_i>x_{i+2}+\kappa$. Thus the smallest slope of~$F_i$ exceeds the largest slope of~$(F/F_{i+1})(K)$, so~$\Hom(F_i,(F/F_{i+1})(K))=0$. Hence every field sends~$F_i$ into~$F_{i+1}(K)$ and induces maps
\begin{equation}\label{eq:stepsedge}
 G_1\longrightarrow G_2(K),\quad
 G_2\longrightarrow G_3(K),\quad\ldots,\quad
 G_{r-1}\longrightarrow G_r(K).
\end{equation}
The map at~$i$ is nonzero precisely when~$F_i$ is not invariant. Stability requires every map to be nonzero. Each nonzero map extends on double duals, giving a divisor of zeros~$D_i$, an identification~$L_i\simeq L_{i+1}(K-D_i)$ and the ideal inclusion of~\eqref{eq:incidence}. Since~$g_i=\kappa-B\cdot D_i$, the first inequality in~\eqref{eq:gapsedge} gives~$P_0\cdot D_i\le B\cdot D_i<h$. Put $\alpha_i=[D_i]$ for $i<r$ and $n_i=\operatorname{length} Z_i$ for $i\le r$. Then $c_1(L_i)-c_1(L_j)=b_{ij}$ for $i<j$, so summing and applying~\eqref{eq:varlocal} gives
\[
 c=r c_1(L_r)+\sum_{i=1}^{r-1} i b_i,\qquad
 \Delta(u)=2rN-\sum_{i<j}b_{ij}^2.
\]
These are the remaining conditions of~\eqref{eq:edgelist}.

\emph{Finiteness and the converse.}
The numerical list~\eqref{eq:edgelist} is finite. Indeed~$0<P_0\cdot b_{ij}\le(j-i)h$ gives~$b_{ij}^2\le(j-i)^2 h$ by Hodge index. All terms in the last equality of~\eqref{eq:edgelist} are therefore nonnegative. In particular~$2rN\le\delta(u)$ and~$b_i^2\ge h-\delta(u)$. Since~$P_0\cdot b_i$ is bounded, the component of~$b_i$ in the negative definite orthogonal complement of~$P_0$ has bounded norm. For every retained list,
\begin{equation*}
 \sum_{i<j}(P_0\cdot b_{ij})^2
 \ge h\sum_{i<j} b_{ij}^2
 \ge m_r h^2-\delta(u)h .
\end{equation*}
The preceding calculation for two consecutive differences, with~$\kappa=h$ and differences~$P_0\cdot b_i$, now gives~$P_0\cdot(b_i+b_{i+1})>h$. By finiteness we can choose one sufficiently small rational~$\varepsilon>0$ so that~$B\cdot b_i>0$ and~$B\cdot (b_i+b_{i+1})>B\cdot K$ for all lists and all applicable indices. This step uses only numerical inequalities at~$P_0$.

Given a list, choose $L_r$ with the numerical class just computed, take divisors $D_i$ of classes $\alpha_i$ and set $L_i=L_{i+1}(K-D_i)$ in descending order. Take the factors $L_i\otimes I_{Z_i}$ with the prescribed lengths. The two displayed identities fix both $c$ and $e$ since the rank is positive.

For any extension with these successive factors, their slopes are strictly decreasing, so the given flag is its surface slope filtration at~$B$. The same vanishing forces the one-step condition on every field. If all adjacent maps are nonzero, any invariant subsheaf of rank~$k$, $0<k<r$, meets the flag in a filtration with graded pieces in~$G_i$. At the generic point every adjacent map is an isomorphism. By invariance a nonzero piece at~$i<r$ forces the piece at~$i+1$ to have rank one. Thus for an invariant subsheaf~$U$ the nonzero pieces occupy the last~$k$ positions. Since each piece embeds in the corresponding rank-one factor,
\begin{equation*}
 \frac{B\cdot c_1(U)}{k}\le\frac{1}{k}\sum_{i=r-k+1}^r x_i
 <\frac{1}{r}\sum_{i=1}^r x_i=\frac{B\cdot c}{r}\,.
\end{equation*}
Thus the pair is slope stable and Proposition~\ref{prop:vedge} transports stability back to~$A$. Every incidence datum occurs, by choosing~$L_r$ in the required class, forming the direct sum and using only the adjacent maps.

\subsection{Integrating the incidence conditions}\label{sub:quintic}
\begin{proof}[Completion of the proof of Proposition~\ref{prop:vinterval}]
Fix a numerical list~\eqref{eq:edgelist}. It specifies~$c_1(L_r)=(c-\sum_{i=1}^{r-1} i b_i)/r$ and all rank-one types~$a_i=[G_i]$. Distinct lists give disjoint strata, since the filtration recovers the first Chern classes and the lengths. Put
\begin{equation*}
 \mathcal B=\prod_{i=1}^r\M(a_i),\qquad
 h_i=\dim\Hom(G_i,G_{i+1}(K))\quad(1\le i<r).
\end{equation*}
For a constructible function~$f$ of these dimensions write~$\int_{\mathcal B} f\,dP$ for the finite sum of its values times the weights of the corresponding strata. Explicitly, if $\mathcal B_\eta$ denotes the locus where $(h_1,\ldots,h_{r-1})=\eta$, then
\[
 \int_{\mathcal B} f\,dP=\sum_\eta f(\eta)P(\mathcal B_\eta;y).
\]
Each rank-one family is bounded, so only finitely many vectors $\eta$ occur by stratifying for cohomology and base change. All successive extensions lie in a common regularity open by Section~\ref{sec:integration}. We use the entire product~$\mathcal B$, even where some~$h_i$ vanishes.

\emph{Surface extensions.}
For a consecutive block of indices, first count all surface extensions in the prescribed order. In adjoining~$G_j$ as quotient to the preceding extension~$U$ in this block, Serre duality gives
\begin{equation*}
 \dim\Ext^2(G_j,U)=\dim\Hom(U,G_j(K))=h_{j-1}.
\end{equation*}
Indeed~$x_i>x_j+\kappa$ for every index~$i\le j-2$ in the block. Thus every map kills the part of~$U$ preceding~$G_{j-1}$ and factors uniquely through~$G_{j-1}$. The extension weight over marked ends is~$q^{-\chi(a_j,[U])+h_{j-1}}$, by the vector space and additive automorphism calculation of Section~\ref{sec:correction}. Apply this successively over strata of constant ranks, refining on the intermediate extension stacks when needed. This factor depends only on the graded pieces in the block. For example, the exponent on a block $I$ is
\[
 -\sum_{\substack{i<j\\i,j\in I}}\chi(a_j,a_i)
 +\sum_{\substack{i,i+1\in I}}h_i
\]
in powers of $q$. The surface flag is unique because it is the slope filtration at $B$. Above this family all fields together contribute the additional multiplier~$t^{C(\sum a_i)}$ by Lemma~\ref{lem:fullfiber}, with the sum over that block.

\emph{Invariant steps.}
Fix~$T\subseteq\{1,\ldots,r-1\}$ and require invariance of each~$F_i$ for~$i\in T$. Cut the ordered list immediately after those indices. A pair with these invariances is an iterated local extension of the resulting blocks with arbitrary fields. Conversely every such extension has the prescribed surface filtration and the required invariances. Uniqueness allows us to forget the cuts. Lemma~\ref{lem:extint} contributes~$t^{\omega(a_i,a_j)}$ for every~$i<j$ in different blocks. For each block~$I$ use the identity
\begin{equation*}
 C\left(\sum_{i\in I}a_i\right)-2\sum_{\substack{i<j\\i,j\in I}}\chi(a_j,a_i)
 =\sum_{i\in I}C(a_i)+\sum_{\substack{i<j\\i,j\in I}}\omega(a_i,a_j).
\end{equation*}
Consequently the weight with these invariances is
\begin{equation*}
 t^{C(u)}q^{-\sum_{i<j}\chi(a_j,a_i)}
 \int_{\mathcal B}\prod_{\substack{1\le i<r\\i\notin T}} q^{h_i}\,dP .
\end{equation*}
In this expression the integral is a product of independent block integrals. In particular the local extension identity has been used before imposing any condition relating the ends across a cut.

By the stability test of Section~\ref{sub:onejump} we must exclude every invariant proper prefix. The inclusion--exclusion formula gives the integrand
\begin{equation*}
 \sum_{T\subseteq\{1,\ldots,r-1\}}(-1)^{|T|}
 \prod_{\substack{1\le i<r\\i\notin T}}q^{h_i}
 =\prod_{i=1}^{r-1}(q^{h_i}-1)\,.
\end{equation*}
On each stratum of constant Hom dimensions this is the weight of the nonzero adjacent arrows in~\eqref{eq:stepsedge}. The integral is therefore the weight of the stack of chains with these arrows. This calculation does not assert that a given set of arrows lifts to a field on each surface extension.

\emph{Chains and incidence data.}
The chain stack has weight
\begin{equation}\label{eq:chainstack}
 \frac{P(\Pic^\tau(S);y)}{q-1}P(Y_{\boldsymbol n,\boldsymbol\alpha};y).
\end{equation}
Indeed, on each locally closed stratum of the incidence space take the product with the Picard stack of line bundles~$L_r$ of the prescribed class. Set~$L_i=L_{i+1}(K-D_i)$ recursively. The ideal inclusions give canonical arrows~$L_i\otimes I_{Z_i}\to L_{i+1}(K)\otimes I_{Z_{i+1}}$ in families. Conversely, on a geometric fiber the chain determines the point schemes by taking double duals, and the divisors as the zero divisors of the resulting line bundle maps. Each such map identifies~$L_i$ with~$L_{i+1}(K-D_i)$. Hence the construction is bijective on geometric isomorphism classes. A rank-one torsion-free sheaf has only scalar automorphisms, by extension to its double dual, and nonzero arrows force the scalars to agree. Thus the map induces an isomorphism on stabilizers. It is representable and of finite type, so after passing to frames the piecewise comparison in Section~\ref{sec:integration} applies. Finally translation and a Poincar\'e bundle normalized at a complex point give the bottom Picard stack weight~$P(\Pic^\tau(S);y)/(q-1)$.

There are no contributions from equal-polynomial splittings or multiple covers. A direct sum would be strictly slope semistable, contrary to~\eqref{eq:wallcost}. Thus both invariants equal~$\epsilon(y)J_A(u;y)$. The factor~$(q-1)/t$ removes the scalar denominator. Since~$C(a_i)=\chi_0-2n_i$ and~$\omega(a_i,a_j)=K\cdot b_{ij}$ by~\eqref{eq:euler}, we have
\begin{equation*}
 C(u)-2\sum_{i<j}\chi(a_j,a_i)
 =\sum_i C(a_i)+\sum_{i<j}\omega(a_i,a_j)
 =r\chi_0-2N+\sum_{i<j}K\cdot b_{ij}.
\end{equation*}
This proves~\eqref{eq:edgeanswer}.

\emph{Equality.}
If~$\delta(u)=0$, every nonnegative summand in~\eqref{eq:edgelist} vanishes. Hence~$N=0$ and Hodge equality forces~$b_i=P_0$ numerically. Thus~$\alpha_i=[E_0]$ and the congruence becomes~$c-\binom r2P_0\in r\Lambda$. There is exactly one effective divisor of class~$[E_0]$. Indeed after removing the common components of any two such divisors, the remainders are numerically equal and orthogonal to~$P_0$. If nonzero they have negative self-intersection by Hodge index, contradicting their nonnegative mutual intersection. Thus, when the congruence holds, the reduced incidence space is a point. Since~$K\cdot P_0=h$, summing~$K\cdot b_{ij}=(j-i)h$ gives~$\binom{r+1}{3}h$ and proves~\eqref{eq:edgezero}. The direct sum construction at the end of Section~\ref{sub:onejump} attains the bound in every rank~$r\ge2$.

It also shows why the factor~$(R-1)/2$ in~\eqref{eq:bcut} occurs. When~$K$ itself is ample, the boundary chain with bottom line bundle~$\OO_S$ has pushforward~$\bigoplus_{j=0}^{r-1}\OO_S(jK)$ and identity arrows from~$\OO_S(jK)$ to~$\OO_S((j-1)K)(K)$ for~$j\ge1$. Its minimum slope is zero and its average is~$(r-1)A\cdot K/2$. Thus the estimate~\eqref{eq:fieldgap} is attained by a stable pair.
\end{proof}

\paragraph{Four rank-three counts on a quintic.}
Let~$S\subset\PP^3$ be any smooth quintic. We impose no restriction on its Picard number. By adjunction $\OO_S(K)\simeq\OO_S(1)$, so in~\eqref{eq:nefpart} we take $P_0=K$ and $E_0=0$. Take~$r=3$, $c=3K$ and let~$c_2=c^2/2-a(u)$ be the second Chern number. Then~$h=K^2=5$, $m_3=6$ and~$\delta(u)=6(c_2-10)$. The condition~$0\le\delta(u)<20$ is equivalent to~$10\le c_2\le13$. Put~$n=c_2-10$. With~$q=y^2$ we obtain
\begin{equation}\label{eq:quintic3}
 \Om_{X,A}(u;y)=\Omega_{X,A}(u;y)
 =t^{34-2n} R_n(q)
\end{equation}
for every integral ample~$A$, where
\begin{align*}
 R_0(q)&=1,\\
 R_1(q)&=1+53q+q^2,\\
 R_2(q)&=2+107q+1486q^2+54q^3+q^4,\\
 R_3(q)&=3+214q+4404q^2+29259q^3+1540q^4+54q^5+q^6 .
\end{align*}
At~$y=1$ the four invariants are~$1$, $55$, $1650$ and~$35475$, respectively. Since~$\Delta(u)=6n-30<0$, Bogomolov's inequality excludes semistable surface pushforwards in all four cases.

\emph{Exclusion of nonzero divisors.}
We first show that both divisors in~\eqref{eq:incidence} vanish. Write~$k_i=K\cdot D_i$ for~$i=1,2$. The inequalities and congruence in~\eqref{eq:edgelist} give~$0\le k_i\le4$ and~$[D_1]-[D_2]\in3\Lambda$, hence~$k_1\equiv k_2\bmod 3$. Expanding that equation gives
\begin{align*}
 \delta(u)&=6N+6(k_1+k_2)-D_1^2-D_2^2-(D_1+D_2)^2\\
 &\ge 6(k_1+k_2)-\big(k_1^2+k_2^2+(k_1+k_2)^2\big)/5
\end{align*}
by Hodge index. Up to interchange, four of the possible degree pairs already give lower bounds greater than~$18$, as the table shows.
\begin{equation*}
 \begin{array}{c|cccc}
 (k_1,k_2)&(1,4)&(2,2)&(3,3)&(4,4)\\ \hline
 \text{lower bound}&108/5&96/5&126/5&144/5
 \end{array}
\end{equation*}
For~$(0,3)$ we have~$D_1=0$ and~$[D_2]=3J$ with~$K\cdot J=1$. Hodge index gives~$J^2\le1/5$, and Riemann--Roch gives $J^2-K\cdot J\in2\Z$, so~$J^2\le-1$ and~$\delta(u)\ge36$. For~$(1,1)$ the divisors are lines, of square~$-3$ by adjunction. Two distinct lines meet at most once, with distinct tangent directions if they meet. Thus~$(D_1+D_2)^2\le-4$ even allowing coincidence, and~$\delta(u)\ge22$. Only~$(0,0)$ remains.

\emph{Weights of the point schemes.}
Consequently~$N=n$, and the inclusion of ideals orders the lengths by~$n_1\ge n_2\ge n_3$. Equal lengths force equality of the nested subschemes. As in Section~\ref{sec:correction}, $\chi_0=5$ and~$\Pic^\tau(S)$ is a point. The exponent in~\eqref{eq:edgeanswer} is~$34-2n$. Write~$S^{[j]}$ for the Hilbert scheme of length~$j$ subschemes and~$S^{[2,1]}$ for the nested Hilbert scheme
\[
 S^{[2,1]}=\{(Z,W)\in S^{[2]}\times S^{[1]}:W\subset Z\}.
\] The partitions of~$n\le3$ give, with~$U=P(S;y)$,
\begin{equation*}
 R_0=1,\qquad R_1=U,\qquad R_2=P(S^{[2]};y)+U,\qquad
 R_3=P(S^{[3]};y)+P(S^{[2,1]};y)+U .
\end{equation*}

The normal sequence gives~$c(TS)=(1+K)^4/(1+5K)$, so~$c_2(TS)=11K^2$ has degree~$55$. Lefschetz and duality give zero odd Betti numbers. Hence~$U=1+53q+q^2$. For $j\ge0$ set $U_j=P(\operatorname{Sym}^j S;y)$, where $\operatorname{Sym}^j S=S^j/\mathfrak S_j$ is the quotient by permutations. Use a formal variable $z$ and let $[z^j]$ extract its degree-$j$ coefficient. Rational cohomology of a finite quotient is the invariant part, by finite pushforward of the constant sheaf and averaging. As the cohomology is even, taking multisets of a homogeneous basis gives
\begin{equation*}
 U_j=[z^j]\frac{1}{(1-z)(1-qz)^{53}(1-q^2z)} .
\end{equation*}
Stratifying by the multiplicities of the support points yields
\begin{align*}
 P(S^{[2]};y)&=U_2+qU,\qquad P(S^{[2,1]};y)=U^2+qU,\\
 P(S^{[3]};y)&=U_3+qU^2+q^2U .
\end{align*}
Indeed, a double point gives a projective line of tangent directions. In the nested case the distinguished point orders the two distinct support points. For a triple point the punctual fiber has a unique quotient of embedding dimension two, the quotient by the square of the maximal ideal. All other quotients have embedding dimension one. In regular coordinates~$x,w$, where~$x$ generates their maximal ideal, they have equations~$x^3=0$, $w=ax+bx^2$. There is one free coefficient~$b$ over each tangent direction, using the chart with~$w$ as generator for the remaining direction. Thus the fiber has weight~$1+q+q^2$. These descriptions hold on strata of the base by choosing local \'etale coordinates, which identify the truncated neighborhoods along the diagonal with those of the plane. The support of multiplicities two and one has weight~$U^2-U$, so the correction to~$U_3$ is~$q(U^2-U)+(q+q^2)U$. Substitution gives the four displayed polynomials.

\section{Rank reduction on birationally ruled surfaces}\label{sec:reduction}
\subsection{The numerical data of a common resolution}\label{sub:reduction}
In positive rank, varying the polarization separates the contribution at the original rank from the corrections at smaller ranks. For types $v,w$ of positive rank with $c_v/r_v\ne c_w/r_w$, the slope wall is
\begin{equation*}
 \{B\in\Lambda_{\Q}:B\text{ ample},\ B\cdot(c_v/r_v-c_w/r_w)=0\}.
\end{equation*}
At such a wall the contribution of a nontrivial filtration is a product of weights of strictly smaller ranks multiplied by a power of~$t$. Thus we need the weight at the original rank in only one polarization. Proposition~\ref{prop:transport} proves this for every surface, even when $K$ has positive degree along part of the path.

Call $S$ birationally ruled if it is birational to $C_g\times\PP^1$ for a smooth connected projective curve $C_g$ of genus $g$. This includes rational surfaces when $g=0$. Take a common resolution
\begin{equation*}
 S\xleftarrow{\ p\ } Z\xrightarrow{\ q_R\ } R,\qquad
 R=C_g\times\PP^1\quad\text{or, for }g=0,\quad R=\PP^2,
\end{equation*}
by two sequences of point blowups. By the numerical data of this resolution we mean the intersection lattices, canonical classes, pullback maps and ordered exceptional classes, together with ample classes for the intermediate polarizations. Here $g=1-\chi_0$.

We prove Theorem~\ref{thm:reduce} with this resolution. For $g>0$ we use the following series at each required rank $r$. For formal variables $x,w$ put
\[
 Z_g(x)=\frac{(1-yx)^{2g}}{(1-x)(1-qx)},\qquad
 \mathcal F_{g,r}(w)=
 \frac{(1-y)^{2g}}{q-1}\prod_{i=1}^{r-1} Z_g(q^i)
 \prod_{k\ge1}\prod_{i=-r}^{r-1} Z_g(q^{rk+i}w^k).
\]
Only $k\le n$ enter the coefficient of $w^n$ for $n\ge0$. The curve data in this product are determined by $g$, or equivalently by the rank-one function
\begin{equation*}
 U(y)=\Omega_{X,A}((1,0,\chi_0);y)=t^{-g}(1-y)^{2g}.
\end{equation*}

The pencil of plane quartics in Section~\ref{sec:pencil} illustrates the last change of polarization. Counting only semistable pushforwards misses the term~$y^{-6}$ in a rank-two invariant.

For the starting values on birationally ruled surfaces we follow the calculation on the plane by Toda~\cite[\S3.3]{Toda} and the motivic formulas for ruled surfaces and blowups by Mozgovoy~\cite[Theorem 1.1 and \S7]{Moz}. We make the secondary slope calculation finite by summing over degree residues. To reach the target we use the discriminant bound of Proposition~\ref{prop:vedge} and the local extension identity. This last step allows the canonical degree to change sign along the path.

\subsection{Changing the polarization in positive rank}\label{sec:move}\label{sub:negativewall}\label{sub:seed}
At a wall, a semistable object can acquire a nontrivial filtration as soon as the polarization moves to one side. Its factors then have smaller ranks. Proposition~\ref{prop:transport} computes the resulting change in the local weight on every smooth connected projective complex surface. The local extension identity allows the path to pass through polarizations of positive canonical degree. We then construct the starting weights for Theorem~\ref{thm:reduce} and illustrate the calculation in Section~\ref{sec:pencil}.

Fix a type~$u=(r,c,e)$ with~$r>0$. For a rational ample divisor~$B$, clear denominators to define Gieseker semistability. For the slope and the comparison of reduced polynomials we use
\[
 \mu_B(u)=B\cdot c/r,\qquad
 p_{u,B}\le p_{v,B}
 \ \Longleftrightarrow\
 (\mu_B(u),e/r)\le_{\rm lex}(\mu_B(v),e_v/r_v).
\]
Here $v$ also has positive rank and the subscript $B$ on a reduced polynomial means that the same integral multiple of $B$ is used for both types. The equivalence follows from~\eqref{eq:hilb}. Positive rational rescaling of~$B$ preserves both orderings. Let~$\mathfrak X^\mu_B(u)$ be the locus of slope-semistable pairs~\eqref{eq:field} of type~$u$ with torsion-free pushforward, as in Section~\ref{sub:edge}. In the notation of Section~\ref{sec:integration} write
\begin{equation*}
 J^\mu_B(u)=\nu(\mathfrak X^\mu_B(u)),\qquad J_B(u)=J_B(u;y).
\end{equation*}
The two expressions use the same ambient vanishing-cycle complex. The first tests only slopes of invariant subsheaves. The second uses Gieseker semistability.

The slope locus is bounded for fixed~$B,u$. Indeed, the consecutive slopes of the ordinary surface filtration differ by at most~$(B\cdot K)_+$ by Lemma~\ref{lem:fieldgap}. Hence the maximal slope is bounded. The boundedness theorem for torsion-free sheaves applies~\cite[Theorem 4.4]{Lan}, and the fields form relative spaces of maps. One may test slope semistability on saturated invariant subsheaves by the argument in Section~\ref{sec:edge}.

\begin{prop}[Change of polarization]\label{prop:transport}
For any two rational ample divisors~$B_0,B_1$, each difference
\begin{equation*}
 J^\mu_{B_1}(u)-J^\mu_{B_0}(u),\qquad J^\mu_{B_0}(u)-J_{B_0}(u)
\end{equation*}
is a finite sum of products of local weights of strictly smaller positive ranks, with coefficients in~$\Z[t,t^{-1}]$. The first uses slope weights on the segment, the second Gieseker weights at~$B_0$.
\end{prop}

\begin{proof}
\emph{Finitely many walls.}
Parametrize the segment by $B(\lambda)=(1-\lambda)B_0+\lambda B_1$ for $0\le\lambda\le1$. First fix a pair. Embed its pushforward into a sum of ample twists as in Section~\ref{sec:edge}. Taking minors bounds the slopes of its subsheaves above at each endpoint. For a nonzero invariant subsheaf $G$ of smaller rank consider the vector
\[
 \big(\mu_{B_0}(G),\mu_{B_1}(G)\big)\in\mathbb Q^2.
\]
These vectors lie in a grid of bounded denominator. Only finitely many are maximal in the coordinatewise order. Indeed, subtracting the two slopes from fixed rational upper bounds and clearing denominators reduces this to finite generation of a monomial ideal in two variables. Semistability along the segment is therefore given by finitely many affine inequalities. A change requires a nonconstant slope difference to vanish, hence occurs at a rational point. There the pair is semistable and has a saturated invariant subsheaf of equal slope. Both this subsheaf and the quotient are semistable.

To bound the walls for \emph{all} pairs, consider decompositions~$u=\sum_{i=1}^k u_i$ into types~$u_i=(r_i,c_i,e_i)$ of positive rank realized by slope-semistable pairs of the same slope at some rational point~$B$ of the segment. Put~$d_i=c_i/r_i$. In~\eqref{eq:varlocal} every difference~$d_i-d_j$ is perpendicular to~$B$. By Proposition~\ref{prop:vedge} we have~$\Delta(u_i)\ge -m_{r_i}h$, where we may replace~$h$ by the ratio in~\eqref{eq:edge} at either endpoint. Thus each~$\Delta(u_i)$ is bounded above as well, and so is every~$-(d_i-d_j)^2$. By Hodge index and compactness, on all the orthogonal spaces along the segment we have~$-x^2\ge\gamma\|x\|^2$ for a common~$\gamma>0$ and a fixed Euclidean norm in lattice coordinates. To find such a rational $\gamma$, take the first $\gamma=2^{-j}$, for integers $j\ge0$ in increasing order, for which the system
\[
 0\le\lambda\le1,\quad \|x\|^2=1,\quad B(\lambda)\cdot x=0,\quad -x^2<\gamma
\]
has no real solution. Real quantifier elimination decides each test, and compactness ensures termination. Since~$\sum_i r_i d_i=c$ and the ranks bound the denominators, this gives a finite list of first classes and then of second Chern characters. For each decomposition test the equations $B(\lambda)\cdot(d_i-c/r)=0$ for all $i$. An identity on the entire segment imposes no restriction and gives no isolated wall. The remaining equations have at most one common solution. This gives a finite list containing every wall.

\emph{The filtration at a wall.} At a wall~$B$ take a rational class $B'$ sufficiently close on one side. Include endpoint walls with just the available side. Then
\begin{equation}\label{eq:wall}
 J^\mu_B(u)-J^\mu_{B'}(u)=
 \sum_{\substack{k\ge2,\ \sum u_i=u,\ r_i>0\\
 \mu_B(u_i)=\mu_B(u)\ \forall i\\
 \mu_{B'}(u_1)>\cdots>\mu_{B'}(u_k)}}
 t^{\sum_{i<j}\omega(u_i,u_j)}\prod_i J^\mu_{B'}(u_i).
\end{equation}
The sum runs over the finite list at~$B$. To construct the filtration, fix any rational point~$B_*$ on the chosen side. Among nonzero invariant subsheaves of a~$B$-semistable pair having the same~$B$-slope as the pair, allow the whole object and maximize first~$\mu_{B_*}$ and then rank. The secondary slopes are discrete and bounded above. Saturation preserves the two slopes, since any divisorial increase would violate~$B$-semistability. The saturated maximizer is unique. Indeed the sum of two maximizers and their intersection, if nonzero, have the common~$B$-slope by semistability and additivity. The same argument for the secondary slope makes their sum a maximizer, so maximal rank and saturation force equality.

Continue on the quotient. The secondary slopes strictly decrease, since a term of equal or larger slope would lift to a better choice at the preceding step. In each factor all invariant subsheaves of equal~$B$-slope have secondary slope at most that of the factor by maximality. The finite comparisons for a fixed pair then give semistability for sufficiently small perturbations towards~$B_*$. Apply the wall bound to~$u$ and to every possible factor type on the finite list. Taking~$B'$ before the next wall for any of them makes the perturbation uniform. Conversely, pairs of these types semistable at~$B'$ remain semistable at~$B$ by closedness of the slope inequalities and absence of intervening walls. Every iterated extension in the stated order is therefore~$B$-semistable and has the prescribed slope filtration at~$B'$.

\emph{Constructibility.} In a bounded family of pushforwards, dualizing and using relative generation after stratification gives a uniform embedding into sums of twists. At a fixed ample polarization the minor argument of Section~\ref{sec:edge} therefore bounds the first classes of possible destabilizers of slope at least the mean. For a saturated one, the embedding bounds its maximal slope above, while a common generating twist of the family bounds the minimal slope of its quotient below. As both ranks and first classes range over finite lists, the two ordinary slope filtrations have all slopes bounded. Applying Bogomolov's inequality to their factors bounds both second Chern characters above as in~\eqref{eq:cutlattice}, and additivity bounds them below. Relative Quot schemes and the equation of invariance now test instability on the bounded families at~$B$ and~$B'$. The resulting flag strata are constructible. The argument following Lemma~\ref{lem:extint} allows us to integrate the unique flags in place of their images.

\emph{Integration.} Since all extensions occur, Lemma~\ref{lem:extint} gives the factor in~\eqref{eq:wall}, subobject first, without a sign restriction on~$B\cdot K$. If $B_-$ and $B_+$ are the two neighboring polarizations and $W_-,W_+$ the corresponding sums in~\eqref{eq:wall}, subtraction gives
\[
 J^\mu_{B_+}(u)-J^\mu_{B_-}(u)=W_- - W_+ .
\]
At an endpoint we use the single available identity. At fixed~$B$, the Gieseker filtration of a slope-semistable pair has nonincreasing slopes, the first at most the mean. Hence all slopes equal the mean. The secondary values~$e_i/r_i$ then strictly decrease. Thus replacing the strict comparisons in~\eqref{eq:wall} by~$e_1/r_1>\cdots>e_k/r_k$ and all~$J^\mu_{B'}$ by~$J_B$ gives the formula for~$J^\mu_B-J_B$. Conversely every extension of these Gieseker semistables of common slope is slope semistable, and the strict secondary order makes its flag the Gieseker filtration. Every product uses smaller ranks.
\end{proof}

\paragraph{A wall with a negative discriminant.}
For a comparison with wall crossing in equivariant $K$-theory see Kuhn, Liu and Thimm~\cite[\S\S7.2.3--7.2.5]{KLT}. Their Definition~7.2.4 tests decompositions into two classes of nonnegative discriminant. For the local slope test in Proposition~\ref{prop:transport} we need the lower bound of Proposition~\ref{prop:vedge} even for the factors.

Let $S=C\times C$ for a smooth projective curve $C$ of genus two. Choose fibers $F_1,F_2$ of the two projections and put $D=F_1-F_2$. Use the same letters for the numerical classes. Then
\begin{equation*}
 F_1^2=F_2^2=0,\quad F_1\cdot F_2=1,\quad
 K\equiv 2(F_1+F_2),\quad K\cdot D=0,\quad D^2=-2 .
\end{equation*}
Take the following two pairs, writing $1$ for the identity $\OO_S(K)\to\OO_S(K)$.
\begin{equation*}
 U=\left(\OO_S(K)\oplus\OO_S,\begin{pmatrix}0&0\\1&0\end{pmatrix}\right),
 \qquad V=(\OO_S(2F_1),0).
\end{equation*}
The only invariant generic line of $U$ is the second summand. Every invariant rank-one subsheaf therefore has slope at most zero, while $K$ is ample and $\mu_B(U)=B\cdot K/2>0$ for every ample $B$. Both pairs are slope stable. For $B=K+\eta D$ with $|\eta|<2$ rational we have
\begin{equation*}
 \mu_B(V)-\mu_B(U)=B\cdot D=-2\eta,\qquad
 \Delta(U\oplus V)=\tfrac32(-8)-2D^2=-8 .
\end{equation*}
Thus $U\oplus V$ is slope semistable precisely at $\eta=0$ on this segment. By~\eqref{eq:varlocal} and Hodge index, no two classes of nonnegative discriminant summing to this type can have equal $K$-slope. The example concerns the list of possible slope walls. It makes no assertion about a jump of an integrated invariant.

\paragraph{A starting polarization.}
The coefficient of the rank-$r$ term is one on either side of a wall, so we still need its value at one polarization. Suppose~$B\cdot K<0$. If the pushforward~$F$ is slope unstable, its maximal destabilizing term~$G$ is invariant since~$\Hom(G,(F/G)(K))=0$ by the slope inequalities. If~$F$ is slope semistable then~$\Hom(F,F(K))=0$. Thus the local slope locus is the full inverse image of the stack~$\M^\mu_B(u)$ of slope-semistable torsion-free sheaves on~$S$ of type~$u$. Lemma~\ref{lem:fullfiber} gives
\begin{equation}\label{eq:surface}
 J^\mu_B(u)=t^{C(u)}P(\M^\mu_B(u);y)\,.
\end{equation}
We can therefore compute the starting weight on the surface.

To apply the blowup formula we also need surface slopes at pullbacks of ample classes. For a type $u=(r,c,e)$ with $r>0$ and a nonzero nef rational divisor~$D$ put~$\mu_D(u)=D\cdot c/r$ and let~$\M_D^\mu(u)$ denote the corresponding stack of slope-semistable torsion-free sheaves. Scaling~$D$ by a positive integer preserves semistability. For $D^2>0$ and $D\cdot K<0$ collect the coefficients at fixed $r,c$ in a Laurent series. With $x$ an independent formal variable put
\begin{equation*}
 Z_{S,D}(r,c;x)=\sum_{e\in\Z} y^{C(u)}P(\M_D^\mu(u);y)\,x^{-a(u)}.
\end{equation*}
Here $a(u)=e-r\chi_0+K\cdot c/2$ and $[x^j]$ extracts the coefficient of $x^j$ for $j\in\tfrac12\Z$. The lower bound on exponents follows from nonnegativity of the discriminant, proved below also at the big and nef endpoints. On~$C_g\times\PP^1$ and on the plane the N\'eron--Severi lattice has no torsion. This property persists on blowups and descends by pullback to the surfaces used below. We can therefore fix a numerical first class throughout.

We normalize the surface series by~$y^{C(u)}$ as in~\cite[(36)]{Moz}. The measure in~\cite[Remark 2.4]{Moz} agrees with~$P$ for~$q=y^2$, first on smooth projective varieties by purity and then by additivity and resolution of singularities. At an ample~$B$ of negative canonical degree, the conversion to~\eqref{eq:surface} is coefficientwise,
\begin{equation*}
 J^\mu_B(u)=(-1)^{C(u)}[x^{-a(u)}]\,Z_{S,B}(r,c;x)\,.
\end{equation*}
The sign uses~$C(u)$ on the surface in question and leaves the variable of~$P$ unchanged.

\subsection{The blowup formula}\label{sub:blow}\label{sub:fiberstart}\label{sub:planestart}
If $\rho:\widehat S\to S$ blows up a point with exceptional curve $E$ and $m\in\Z$, Mozgovoy~\cite[Corollary 7.7]{Moz} gives
\begin{align}
 Z_{\widehat S,\rho^*D}(r,\rho^*c+mE;x)&=B_{r,m}(x)\,Z_{S,D}(r,c;x),\notag\\
 B_{r,m}(x)&=
 \prod_{k\ge1}(1-x^k)^{-r}
 \sum_{\substack{b\in\Z^r\\\sum b_i=m}}
 y^{\sum_{i<j}(b_i-b_j)}x^{\sum b_i^2/2}.\label{eq:blow}
\end{align}
The exponent of $y$ in the sum is $\sum_i(r+1-2i)b_i$. Indeed the exponent of $q$ in the cited formula pairs $(b_i)$ with the half-sum of the positive roots, whose $i$th coordinate is $(r+1-2i)/2$. Thus $q=y^2$ gives the displayed power.

To find the lowest power of $x$, write $m=lr+j$ with $l\in\Z$ and $0\le j<r$. A minimizing tuple has $r-j$ entries $l$ and $j$ entries $l+1$, since replacing $b_i,b_h$ by $b_i-1,b_h+1$ lowers the sum of squares whenever $b_i-b_h\ge2$. Thus the lowest exponent is $((r-j)l^2+j(l+1)^2)/2$. Its coefficient is a nonzero sum of monomials in $y$, hence invertible in $\Q(y)$. An upper bound on the exponent bounds every~$b_i$ and truncates the infinite product. Since~$\Delta(u)\ge0$ gives~$-a(u)\ge-c^2/(2r)$, division requires only finitely many coefficients for any fixed output. In a term with exponent~$k+\sum b_i^2/2$ in the factor, $k\ge0$, the first Chern class has square~$c^2-m^2$ upstairs, so the discriminant increases by
\begin{equation*}
 2rk+r\sum_i b_i^2-m^2\ge0 .
\end{equation*}
These statements also hold for consecutive blowups using total transforms at each step.

\paragraph{The big and nef endpoints.}
Between ample classes of negative canonical degree we may use~\eqref{eq:wall} on the surface with~$y$ replacing~$t$ and coefficients from~$Z$. Indeed at equal slope, Serre duality and~$D\cdot K<0$ give vanishing of the second extension group. For a subobject of type~$u_i$ and quotient of type~$u_j$ the extension weight with ends fixed is~$q^{-\chi(u_j,u_i)}$. Normalization gives the factor~$y^{\omega(u_i,u_j)}$ since
\begin{equation*}
 C(u_i+u_j)-C(u_i)-C(u_j)-2\chi(u_j,u_i)=\omega(u_i,u_j)\,.
\end{equation*}

We also use the one-sided surface formula at a big nef pullback $D$ of negative canonical degree \cite[Proposition 7.1]{Moz}. Here are details on finiteness. Perturb towards an ample $B$. In a fixed~$D$-semistable sheaf, among subsheaves of the same~$D$-slope maximize first~$\mu_B$ and then rank. We may saturate. An increase in $D$-degree would contradict semistability, and a divisorial increase of zero $D$-degree would raise the secondary slope. Endpoint slopes are bounded above by the embedding argument of Proposition~\ref{prop:transport}, since effective classes pair nonnegatively with nef divisors. The resulting factors are semistable for sufficiently small positive perturbations, by the discrete comparisons used in Proposition~\ref{prop:transport}. They have nonnegative discriminant by the ordinary Bogomolov inequality. Thus~\eqref{eq:varlocal} gives nonnegative discriminant also at $D$ and bounds the list of factors there. The finite wall argument applies up to $D$ since $D^2>0$. Hence one ample perturbation works for the entire list. Conversely, semistability at this perturbation implies semistability at the endpoint for these types by closedness of the slope inequalities. The endpoint stratum is a finite union of bounded extension strata, and one-sided subtraction uses only smaller ranks. No local measure at a nonample polarization is needed.

\paragraph{Polarizations close to the fiber.}
Let $f$ be the class of a fiber of a ruling with generic fiber $\PP^1$, and let~$B$ be rational ample. For a sheaf $G$ of positive rank write $\mu_{B,T}(G)=\mu_B(G)+T\mu_f(G)$. For fixed~$u$ of nonnegative discriminant, semistability for $\mu_{B,T}$ agrees with semistability for the ordered pair~$(\mu_f,\mu_B)$, compared lexicographically, if
\begin{equation}\label{eq:cutoff}
 T> r^2\Delta(u)(B\cdot f)/8.
\end{equation}
For a fixed sheaf, eventual agreement follows from boundedness above of subsheaf $B$-slopes and discreteness of the fiber slopes. A transition at $T>0$ requires a saturated rank-$i$ subsheaf~$U$, $0<i<r$, with $\xi=r c_1(U)-ic$ orthogonal to $D=B+Tf$ and $\xi\cdot f\ne0$. Semistability of both factors at the transition and \eqref{eq:varlocal} give
\begin{equation*}
 i(r-i)\Delta(u)\ \ge\ -\xi^2
 \ \ge\ (B^2+2T B\cdot f)\frac{(\xi\cdot f)^2}{(B\cdot f)^2}.
\end{equation*}
The second inequality is Cauchy--Schwarz on $D^\perp$ applied to~$\xi$ and~$f-(B\cdot f)D/D^2$, whose square is~$-(B\cdot f)^2/D^2$. Since $|\xi\cdot f|\ge1$, no such transition occurs above \eqref{eq:cutoff}. For a fixed sheaf a change must have such a transition on some compact subsegment, as in Proposition~\ref{prop:transport}. This proves the uniform bound. For suitable polarizations on ruled surfaces see also~\cite[Proposition 5.6]{MM}. If $r\nmid c\cdot f$, the chamber is empty. The unequal splitting degrees on the generic projective line give a destabilizer by extending the maximal splitting block and saturating.

\paragraph{Starting on the plane.}
For~$S=\PP^2$ and rank~$r>1$, blow up one point. Write~$L$ for the pullback of a line and~$E$ for the exceptional curve. The pencil through the point has fiber class~$f=L-E$. For $c=lL$ choose $m=0$ if $r\nmid l$ and $m=1$ otherwise. Then~$(lL+mE)\cdot f=l+m$ and~$r\nmid l+m$. By \eqref{eq:blow}, to solve for the given coefficient we need upstairs only discriminants at most $\Delta(u)+m(r-1)$, since the lowest exponent of~$B_{r,m}$ is~$m/2$ and~$rm-m^2=m(r-1)$. Start at $B+Tf$ with $B=L+f$ and $T$ satisfying \eqref{eq:cutoff} for the whole bound. The starting stack is empty. Return to~$L$ by the surface formula, then divide by~$B_{r,m}$. Indeed~$K\cdot(L+sf)=-3-2s<0$ for~$s\ge0$. Every wall term uses smaller ranks. Compute their weights on the blowup by starting at~$L$ with~\eqref{eq:blow} in those ranks and moving outwards. Induction on rank closes the calculation.

For the numerical reduction using fiber degree one, see Toda~\cite[Lemma 3.5 and Proposition 3.6]{Toda}. For the use of the ruled surface and the blowup series in the motivic calculation see~\cite[Remark 7.8]{Moz}. The choice here needs only nondivisibility by~$r$. Rank one gives $P(\M^\mu_D(1,c,e);y)=P(S^{[c_2]};y)/(q-1)$ for $c_2\ge0$ on a rational surface, where $S^{[j]}$ is the Hilbert scheme of $j$ points. Indeed the double dual is a line bundle and the quotient has length $c_2$.

\subsection{The calculation on a product}\label{sub:product}\label{sub:balanced}
When the rank divides the fiber degree, the chamber near the fiber need not be empty. On a product, a formula of Mozgovoy gives the weight for the fiber slope alone. We obtain the chamber weight by subtracting the contributions of nontrivial filtrations for the second slope. We then pass to any birationally ruled surface by the blowup formula and changes of polarization.

On~$R=C_g\times\PP^1$ put~$s=C_g\times\{\mathrm{pt}\}$ and~$f=\{\mathrm{pt}\}\times\PP^1$. Then~$s^2=f^2=0$, $s\cdot f=1$ and
\begin{equation*}
 \chi_0=1-g,\qquad K_R\equiv-2s+(2g-2)f,\qquad B=s+(g+1)f,\qquad K_R\cdot B=-4\,.
\end{equation*}
The projective bundle formula gives $\Lambda(R)=\Z s\oplus\Z f$. Suppose~$r\mid c\cdot f$. Tensor by a line bundle of class~$-(c\cdot f/r)s$. This shifts each slope by a constant and preserves the discriminant. For the resulting type we have
\begin{equation*}
 c=df,\qquad d\in\Z,\qquad n=-a=c_2=\frac{\Delta}{2r}\,.
\end{equation*}
The type after tensoring is $u=(r,df,r(1-g)+d-n)$. Its secondary slope is $\mu_B(u)=d/r$. Define
\[
 \mathcal V(u)=\{G\in \M_f^\mu(u):
 (\mu_f(U),\mu_B(U))\le_{\rm lex}(0,d/r)
 \text{ for all }0\ne U\subseteq G\}
\]
and put $M(r,d,n)=P(\mathcal V(u);y)$. Each such sheaf is semistable for~$B+Tf$ for sufficiently large~$T$, so~$n$ is a nonnegative integer by Bogomolov's inequality. The uniform bound~\eqref{eq:cutoff} now gives boundedness of the stack. Tensoring by~$\OO_R(f)$ replaces~$d$ by~$d+r$ and preserves~$n$, so~$M$ is periodic in~$d$ modulo~$r$.

\paragraph{The product formula.}
Put $F(r,d,n)=P(\M_f^\mu(u);y)$ for the weight obtained by testing only $\mu_f$. This stack can be unbounded. We sum over finite type strata whose dimensions tend to~$-\infty$, expanding rational functions at~$y=\infty$. We verify this dimension condition below. For a formal variable~$x$ the zeta function of~$C_g$ for~$P$ is
\begin{equation*}
 Z_g(x)=\frac{(1-yx)^{2g}}{(1-x)(1-qx)}\,.
\end{equation*}
Write $[w^n]$ for coefficient extraction in a second formal variable $w$. Then Mozgovoy's product~\cite[Theorem 1.1, Remark 2.4 and (17)]{Moz} gives
\begin{equation}\label{eq:F}
 F(r,d,n)=[w^n]\mathcal F_{g,r}(w)=[w^n]\frac{(1-y)^{2g}}{q-1}
 \prod_{i=1}^{r-1} Z_g(q^i)
 \prod_{k\ge1}\prod_{i=-r}^{r-1}Z_g(q^{rk+i}w^k).
\end{equation}
The exponent of~$w$ in~\cite{Moz} is~$\Delta/(2r)$ in our convention. To extract~$[w^n]$ one needs only~$k\le n$ and degrees at most~$n$ in each factor. The values~$Z_g(q^i)$ for~$1\le i<r$ are evaluations of rational functions in~$\Q(y)$.

The curve data in this formula can also be recovered from~$U(y)=\Omega_{X,A}((1,0,\chi_0);y)$ on the original surface. For this type the pushforwards are numerically trivial line bundles, each stable with scalar automorphisms. The Picard variety is the Jacobian of~$C_g$ and is unchanged by point blowups. There are no other numerically trivial components. Since~$C(u)=1-g$ in this type, full-fiber integration and~\eqref{eq:localDT} give
\begin{equation*}
 U(y)=\epsilon(y)t^{1-g}\frac{(1-y)^{2g}}{q-1}=t^{-g}(1-y)^{2g}\,.
\end{equation*}
For a nonzero rational function $G$, write $\ord_{y=0} G=m$ if $y^{-m} G$ is regular and nonzero at zero. Thus~$g=-\ord_{y=0}U(y)$ and the numerator of~$Z_g(x)$ is~$(-yx)^g U(yx)$.

\paragraph{A finite subtraction for the second slope.}
Consider ordered decompositions into~$k\ge1$ terms with integer data~$r_i,d_i,n_i$. Let~$v_i$ have rank~$r_i$, first class~$d_i f$ and second Chern character of degree~$-n_i$. The filtration by decreasing secondary slope gives
\begin{align}
 F(r,d,n)&=
 \sum_{\substack{\sum_i(r_i,d_i,n_i)=(r,d,n)\\
 r_i>0,\ n_i\ge0,\ d_1/r_1>\cdots>d_k/r_k}}
 q^{-\sum_{i<j}\chi(v_j,v_i)}\prod_i M(r_i,d_i,n_i),\label{eq:HN}\\
 \chi(v_j,v_i)&=r_ir_j(1-g)-r_i n_j-r_j n_i+r_jd_i-r_i d_j.\notag
\end{align}
Indeed, filter an~$f$-semistable sheaf by maximizing~$\mu_B$ among subsheaves of the common fiber slope zero, as for a big and nef endpoint. The secondary slopes are bounded above for each sheaf and have bounded denominators. Each factor is lexicographically semistable and hence has~$n_i\ge0$. All partial extensions remain~$f$-semistable of slope zero. Since~$K_R\cdot f=-2$, Serre duality gives vanishing of the second extension group at every step. The ordinary extension weights give the powers of~$q$ in~\eqref{eq:HN}, with~$\chi(v_j,v_i)$ as in~\eqref{eq:euler}.

For each fixed list choose~$T$ satisfying~\eqref{eq:cutoff} for all its factors. The flag is the unique slope filtration at~$B+Tf$ since the slopes there are~$d_i/r_i$. Conversely every extension in this order gives such a flag. Thus each list gives a finite type stratum with the weight of its extension stack. In a bounded family the maximal~$B$-slope bounds~$d_1/r_1$ above. The strict inequalities and the fixed sums of the~$d_i$ and~$n_i$ then give only finitely many lists.

For fixed~$r_i,n_i$ in~\eqref{eq:HN}, write~$d_i=b_i+r_i l_i$ with~$0\le b_i<r_i$. For~$1\le j<k$ put
\begin{equation*}
 R_j=\sum_{i\le j}r_i,\qquad z_j=l_j-l_{j+1},\qquad
 \delta_j=\begin{cases}
  1&\text{if }b_j/r_j\le b_{j+1}/r_{j+1},\\
  0&\text{otherwise}.
 \end{cases}
\end{equation*}
The strict inequalities are equivalent to~$z_j\ge\delta_j$. The degree condition
\begin{equation*}
 d=\sum_i b_i+r l_k+\sum_{j<k}R_j z_j
\end{equation*}
determines~$l_k$ uniquely whenever the two sides agree modulo~$r$. For each residue list $(b_i)$ temporarily set $d_i=b_i$ in the expression on the right of~\eqref{eq:HN}, before imposing the degree or order conditions. To impose those conditions multiply this expression by
\begin{equation}\label{eq:gaps}
 \frac{\displaystyle\sum_{\substack{\delta_j\le z_j<\delta_j+r\\
 \sum_{j<k}R_j z_j\equiv d-\sum_i b_i\bmod r}}
 q^{-\sum_{j<k}R_j(r-R_j)z_j}}
 {\displaystyle\prod_{j<k}(1-q^{-rR_j(r-R_j)})}.
\end{equation}
Indeed increasing~$z_j$ by one at fixed~$l_k$ raises~$l_1,\ldots,l_j$ by one. Only pairs across this cut change, adding~$\sum_{i\le j<h}r_i r_h=R_j(r-R_j)$ to the sum of Euler pairings. Common translation by~$l_k$ changes neither the exponent nor the weights. Taking~$r$ consecutive representatives starting at~$\delta_j$ and then adding nonnegative multiples of~$r$ gives the displayed geometric series.

The dimensions of the factor stacks are bounded by periodicity. The relative dimension of the extension stack is~$-\sum_{i<j}\chi(v_j,v_i)$, which tends to~$-\infty$ as any~$z_j$ grows. The highest power of~$y$ in a quotient stack weight is at most twice its dimension, by the corresponding bound on a frame scheme and division by the frame group. This justifies summing at infinity and evaluating the result as a rational function. For an alternative formula see~\cite[\S5.1, Proposition 5.7]{MM}. The term with~$k=1$ in~\eqref{eq:HN} is~$M(r,d,n)$. Subtracting all terms with~$k\ge2$ from~\eqref{eq:F} determines it from lower ranks.

\paragraph{A rank-two calculation on the product.}
Take $R=\PP^1\times\PP^1$, $r=2$, $c=f$ and $n=1$. The fiber degree is divisible by the rank, so the empty chamber argument does not apply. In~\eqref{eq:F} the coefficient of $w$ in the product over $k$ is $(1+q)\sum_{j=0}^3 q^j$. Thus
\begin{equation*}
 F(2,1,1)=\frac{(1+q)(1+q^2)}{(q-1)^3}.
\end{equation*}
In a two-term filtration both ranks are one. The lengths are $(1,0)$ or $(0,1)$. In either case $d_1+d_2=1$ and $\chi(v_2,v_1)=d_1-d_2$ runs over the positive odd integers. For rank one $M=F$, with weights $1/(q-1)$ and $(1+q)^2/(q-1)$ for lengths zero and one. By~\eqref{eq:HN},
\begin{equation*}
 M(2,1,1)=F(2,1,1)-2\,\frac{(1+q)^2}{(q-1)^2}
 \sum_{j\ge0}q^{-2j-1}
 =\frac{1+q}{q-1}.
\end{equation*}
Take $A=B+Tf$ for an integer $T>2$, as allowed by~\eqref{eq:cutoff}. Since $A\cdot f=1$, there is no slope tie. For $u=(2,f,2)$ we have $C(u)=0$ and $K_R\cdot A<0$. By~\eqref{eq:surface} and primitivity, both local invariants equal $\epsilon(y)M(2,1,1)=t+t^{-1}$.

\subsection{Transfer through a common resolution}
\begin{proof}[Proof of Theorem~\ref{thm:reduce}]
The product formula, the empty chamber for nondivisible fiber degree, and \eqref{eq:cutoff} give the starting slope coefficients on $R$. Surface wall crossing takes these coefficients to any ample class of negative canonical degree on $R$. For $g=0$ one may start from the plane as in Section~\ref{sub:planestart}.

The rank-one weights needed on the plane can also be computed from the product. The blowup of the plane at two distinct points is the blowup of $\PP^1\times\PP^1$ at one point, by the two pencils of lines. Since rank-one slope semistability is independent of the polarization, applying~\eqref{eq:blow} in both directions at~$c=0$ gives
\begin{equation*}
 B_{1,0}^2 Z_{\PP^2,L}(1,0;x)=B_{1,0} Z_{\PP^1\times\PP^1,B}(1,0;x)\,,
\end{equation*}
where~$L$ denotes a line. We therefore divide the product series, computed by~\eqref{eq:F} with the normalization of~$Z_{S,D}$, by~$B_{1,0}$ to obtain the plane series. Tensoring gives every first class.

Use the common resolution $p:Z\to S$, $q_R:Z\to R$ by towers of point blowups \cite[Tag 0C5S]{Stacks}. There is an ample class of negative canonical degree on $S$. Indeed $D=p_*q_R^* f$ is nef by projection against pullbacks of effective curves. Since~$K_Z\cdot q_R^* f=K_R\cdot f=-2$ and~$K_Z-p^*K$ is effective,
\begin{equation*}
 K\cdot D=K_Z\cdot q_R^* f-(K_Z-p^*K)\cdot q_R^* f\le-2.
\end{equation*}
Choose $A_0=D+\eta A$ for small rational $\eta>0$. For a plane starting surface the same argument uses the class of a line in place of $f$, giving $-3$ in place of $-2$.

Pull an ample class of negative canonical degree on $R$ back to $Z$, using \eqref{eq:blow} to compute the slope weights there. For the class $p^*c$ the exceptional coefficients along $q_R$ are read off in the basis of total transforms. Move to $p^*A_0$ via an ample class of negative canonical degree, obtained by a small ample perturbation of the first pullback. Both segments have ample interiors and negative canonical degree throughout. Compute each lower-rank correction on $Z$ from the first pullback by induction. Divide by the blowup factors along $p$, using zero exceptional coefficients for the desired class, to get the slope weights on $S$ at $A_0$.

A rank-one weight on an auxiliary rational surface is obtained via \eqref{eq:blow} in either direction from the rank-one weights on $S$, since slope semistability at rank one is automatic. For rank one on $S$, either invariant in \eqref{eq:localDT} equals $\epsilon(y)J_A(u)$ and $J_A(u)=t^{C(u)}P(\M^\mu_A(u);y)$ by full-fiber integration. Thus rank-one inputs may be given directly as local invariants.

Finally apply \eqref{eq:surface} at~$A_0$, then Proposition~\ref{prop:transport} on~$S$ to pass from~$A_0$ to~$A$ and from slope to Gieseker weights. Each correction of smaller rank may be started at $A_0$. The transformations \eqref{eq:localDT} involve only finite lists by the equal-slope bound from~\eqref{eq:varlocal}. For~$h\mid u$, repeat a list for~$u/h$ exactly~$h$ times to obtain one for~$u$. Thus all changes at a fixed rank are finite. Within this rank the successive operations are computation on the model, transfer across the resolution, local change of polarization and extraction of the invariant. Recursive calls in the wall sums and \eqref{eq:HN} strictly decrease rank.
\end{proof}

\subsection{Rank reduction in examples}\label{sec:pencil}\label{sub:injection}
The examples below test the order of the two factors at a wall. In the pencil calculation an unstable pushforward contributes one term to the invariant. On the product the field of every semistable pair of the chosen type vanishes, even though the canonical degree is again positive.
\paragraph{A pencil of plane curves.}
We compute the local invariant first by crossing a single wall and then by separating the contributions of semistable and unstable pushforwards.
Blow up the $N=n^2$ transverse base points of a pencil of plane curves of degree $n\ge4$. Write $L$ for the pullback of a line, $E_i$ for the exceptional classes, $F=nL-\sum_i E_i$ for the fiber, and $K=-3L+\sum_i E_i$. Take
\begin{equation*}
 A=(N-1)L-3\sum_i E_i,\qquad d=-K^2=N-9.
\end{equation*}
Here $A=(N-1-3n)L+3F$ is ample by Nakai--Moishezon, since $F$ is nef, $N-1-3n\ge3$ and $F\cdot E_i=1$. Every nonexceptional integral curve has positive integral~$L$-degree. Thus every nonzero effective divisor has~$A$-degree at least three. Also~$A\cdot K=3$. In the quartic example of Section~\ref{sub:quarticwall}, the divisor $16L-3\sum_i E_i$ lies exactly on the wall below. Here $A=15L-3\sum_i E_i$ when $n=4$.

\begin{prop}\label{prop:pencil}
For each integer $j\ge1$ put $[j]_t=(t^j-t^{-j})/(t-t^{-1})$. For $(r,c_1,c_2)=(2,K,0)$, equivalently $u=(2,K,2)$, we have
\begin{equation}\label{eq:pencil}
 \Omega_{X,A}(u;y)=\Om_{X,A}(u;y)=[d]_t.
\end{equation}
The contribution from unstable pushforwards is exactly $t^{1-d}$. For a quartic pencil the seven terms are $y^{-6},y^{-4},y^{-2},1,y^2,y^4,y^6$.
\end{prop}
\begin{proof}
The discriminant is~$d$. At the pullback~$L$ the surface slope coefficient is zero. Indeed in~\eqref{eq:blow} each odd exceptional coefficient adds at least one to the discriminant in rank two, since~$2(b_1^2+b_2^2)-(b_1+b_2)^2=(b_1-b_2)^2$ is then odd. The plane discriminant is nonnegative and~$d<N$. No equal-slope splitting occurs at~$L$ since~$K\cdot L=-3$. Put
\begin{equation*}
 B_b=bL-\sum_i E_i=(b-n)L+F,\qquad B_b\cdot K=N-3b\,.
\end{equation*}
For~$b\gg1$ the surface computation near~$L$ and~\eqref{eq:surface} therefore give~$J^\mu_{B_b}(u)=0$.

Decrease~$b$ to~$(N-1)/3$, where~$3B_b=A$. These classes are ample since~$b>n$. For an equal-slope splitting, write~$U,V$ for the two rank-one terms and orient their difference
\begin{equation*}
 \xi=c_1(U)-c_1(V)=2c_1(U)-K=xL-\sum_i z_i E_i
\end{equation*}
so that~$x>0$. All coordinates are odd. If~$a_1,a_2$ are the lengths of~$U^{\vee\vee}/U$ and~$V^{\vee\vee}/V$, then~\eqref{eq:varlocal} gives~$4(a_1+a_2)=d+\xi^2$. Orthogonality to~$B_b$ and nonnegativity of the lengths give
\begin{equation*}
 bx=\sum_i z_i,\qquad N\le\sum_i z_i^2\le x^2+N-9.
\end{equation*}
Thus $x\ge3$. If $x\ge5$, the Cauchy--Schwarz inequality gives
\[
 b^2\le N\sum_i z_i^2/x^2\le N\bigl(1+(N-9)/25\bigr)
 =N(N+16)/25<(N-1)^2/9
\]
for $N\ge16$, contradicting the lower endpoint for $b$. Hence $x=3$, all $z_i=\pm1$, and their sum is at least $N-1$. They are all one. The unique possible wall is $b=N/3$ with $\xi=-K$, and both lengths are zero.

The ordered factors on the large-$b$ side are $\OO_S,\OO_S(K)$, with $\omega=K\cdot\xi=d$. Both weights equal $t/(q-1)$. The order reverses on the other side. Subtracting the two one-sided identities~\eqref{eq:wall} gives
\begin{equation*}
 J^\mu_A(u)=(t^d-t^{-d})\left(\frac{t}{q-1}\right)^2.
\end{equation*}
There is no slope tie at $A$ and $u$ is primitive. Multiplication by $\epsilon(y)$ gives \eqref{eq:pencil}.

For the correction use Proposition~\ref{prop:vcorrection}. The first term $G$ of a destabilizing filtration with torsion-free quotient $T$ must admit a nonzero map $G\to T(K)$. Its double dual gives $c_1(G)-c_1(T)=K-D$ with $D$ effective or zero. Since $A\cdot(c_1(G)-c_1(T))=2A\cdot c_1(G)-3$ is odd, destabilization gives~$0<A\cdot(K-D)=3-A\cdot D$, so the degree bound forces~$D=0$. The Chern classes then force $G=\OO_S(K)$ and $T=\OO_S$. The nonzero maps modulo the two scalars have weight $1/(q-1)$. Since $\chi(T,G)=1$ and $C(u)=4-d$, the correction is
\begin{equation*}
 \epsilon(y)t^{4-d}q^{-1}/(q-1)=t^{1-d}.
\end{equation*}
It is realized by a field sending the first summand of $G\oplus T$ identically to $T(K)$ and killing the second, by Lemma~\ref{lem:ranktwomap}.
\end{proof}

\paragraph{A second computation of the surface term.}
Let $G$ be an ordinary Gieseker semistable torsion-free sheaf of this type. It is slope stable by oddness. Its double dual $V$ is slope stable by intersecting any destabilizer with $G$. The determinant of $V$ is $\OO_S(K)$, since numerical and linear equivalence agree on this surface. Thus $V^\vee(K)\simeq V$ and $h^2(G)=h^0(V)$ by Serre duality and extension across finitely many points. Since~$2=e(G)\le h^0(G)+h^2(G)\le2h^0(V)$, the bundle~$V$ has a nonzero section. Saturating a section gives a line bundle $\OO_S(D)$, with $D$ effective or zero, because a saturated line subsheaf of a bundle on a smooth surface is reflexive. The slope bound~$A\cdot D<3/2$ forces~$D=0$. The quotient has the form $I_Z(K)$ for a finite subscheme $Z$. Comparing second Chern numbers gives
\begin{equation*}
 \operatorname{length}(Z)=c_2(V)=-\operatorname{length}(V/G).
\end{equation*}
Both lengths vanish. The sheaf is a nonsplit extension of $\OO_S(K)$ by $\OO_S$.

Conversely, a rank-one destabilizer of a nonsplit extension would have integral~$A$-degree at least two. It would map nontrivially to~$\OO_S(K)$ with divisor of~$A$-degree at most one. The divisor must vanish, so the image is~$I_W(K)$ for some finite~$W$. Pullback to this ideal is injective on extension classes by the vanishing of first Ext from a finite-length sheaf into $\OO_S$. The inclusion of the destabilizer would split this pullback, a contradiction. Thus every nonsplit extension is stable. The classes $K,2K,-K$ have no sections by intersecting with $L,L,A$, respectively. Riemann--Roch gives $e(\OO_S(-K))=1-d$, whence $h^1(\OO_S(-K))=d-1$ by Serre duality. The section of $G$ is unique up to scalar because $h^0(\OO_S(K))=0$. Also $\Hom(\OO_S(K),\OO_S)=0$, so a marked extension has no nontrivial automorphism. The nonzero extension classes modulo the two scalars give weight $P(\PP^{d-2};y)/(q-1)$. By full-fiber integration and the correction already computed, the answer is
\begin{equation*}
 t^{3-d}P(\PP^{d-2};y)+t^{1-d}=[d]_t .
\end{equation*}

\paragraph{The plane.}
Write $L$ for the pullback of a line to the one-point blowup of $\PP^2$, and $E$ for the exceptional curve. For $(r,c_1,c_2)=(2,L,1)$, equivalently $u=(2,L,3)$, use fiber $L-E$ and exceptional coefficient zero. The chamber at large $T$ is empty since $L\cdot (L-E)=1$. In returning from $L+T(L-E)$ to $L$, a wall difference $\xi=2c_1(U)-L=\alpha L+\beta E$ can be oriented with $\alpha>0$, $\alpha+\beta<0$. Here $U$ is the rank-one term. Then $\alpha$ is odd, $\beta$ even and $\beta^2-\alpha^2\le3$ by \eqref{eq:varlocal}. Thus $3\ge\beta^2-\alpha^2\ge 2\alpha+1$. Only $(1,-2)$ occurs and both lengths are zero. Here~$K\cdot\xi=-1$ and~$\xi\cdot(L+T(L-E))=1-T$. The order at large~$T$ therefore has exponent~$+1$, and the order near~$L$ has exponent~$-1$. The jump towards~$L$ in the signed convention is
\begin{equation*}
 (t-t^{-1})\left(\frac{t}{q-1}\right)^2=\frac{t}{q-1}.
\end{equation*}
The discriminants on the plane with this first class are $4c_2-1$, so $3$ is the smallest nonnegative one. The leading coefficient of~$B_{2,0}$ is one. There are no slope ties on the plane, so both local invariants equal~$\epsilon(y)t/(q-1)=1$.

\paragraph{A product in positive canonical degree.}
Take $S=C_g\times\PP^1$ with $g\ge2$, $s=C_g\times\{\mathrm{pt}\}$ and $f=\{\mathrm{pt}\}\times\PP^1$. Let $c=s-f$, $r=2$, $c_2=0$, and $A=2s+f$. Here $u=(2,c,1-3g)$ and $K\cdot A=4g-6>0$. Move along~$s+bf$ from~$b\gg1$ to~$b=1/2$, where the polarization is~$A/2$. The initial chamber has negative canonical degree and is empty by the odd fiber degree. At a wall the oriented difference $\xi=\alpha s+\beta f$ has odd coordinates, $\alpha>0$, $\beta<0$, and $-2\alpha\beta\le\Delta=2$. Hence the only wall is $b=1$, with factors of classes $c,0$ and lengths zero. Since~$(s+bf)\cdot c=b-1$, this is the order for~$b>1$, with~$\omega=K\cdot c=2g$. The two rank-one weights are both $t^{1-g}(1-y)^{2g}/(q-1)$. There is no tie at $A$ and the class is primitive. Thus
\begin{equation}\label{eq:example}
 \Om_{X,A}(u;y)=\Omega_{X,A}(u;y)
 =\epsilon(y)(t^{2g}-t^{-2g})
   \left(\frac{t^{1-g}(1-y)^{2g}}{q-1}\right)^2
 = t^{-2g}[2g]_t(1-y)^{4g}.
\end{equation}

One can verify this calculation without a wall formula. Take a semistable pair~$(F,\phi)$ of the given type. On the generic fiber the maximal splitting term is invariant since $K$ has degree $-2$ there. It extends by saturation to an invariant rank-one subsheaf. Its difference $\xi$ has $\alpha\ge1$ and $\beta<0$ by semistability at $A$. The discriminant bound forces~$(\alpha,\beta)=(1,-1)$ and both lengths zero. Thus we have an extension of line bundles
\begin{equation*}
 0\longrightarrow L\longrightarrow F\longrightarrow M\longrightarrow0,\qquad c_1(L)=c,\quad c_1(M)=0\,.
\end{equation*}
The generic splitting type is~$(1,0)$, so restriction to the generic fiber kills every field. Since~$F(K)$ is torsion free, the field vanishes on~$S$. Such an extension is stable precisely when nonsplit. Indeed a rank-one destabilizer has integral~$A$-degree at least zero, so cannot lie in~$L$ of degree~$-1$. Its image in~$M$ is therefore an ideal of points tensored by~$M$. Restriction to it is injective on extension classes since a finite-length sheaf has vanishing first Ext into $L$.

The extension space has dimension $2g$ by K\"unneth and Riemann--Roch on $C_g$, since~$L\otimes M^{-1}$ has degree~$-1$ along~$s$ and degree one along~$f$. The maximal generic splitting line recovers $L$ uniquely by saturation and $\operatorname{Hom}(M,L)=0$. The two Picard varieties and the projective space of nonsplit extensions give the same answer by the full-fiber identity, with the single scalar stabilizer. Indeed $C(u)=2-4g$ and $P(\PP^{2g-1};y)=(q^{2g}-1)/(q-1)$.

\paragraph{An obstruction to a rank-one injection.}
If $S$ is a smooth quintic in $\PP^3$, $\OO_S(K)\simeq\OO_S(1)$. Choose $\sigma\in H^0(S,\OO_S(2K))$ with a smooth nonempty zero divisor, by Bertini. On $\OO_S\oplus\OO_S(-K)$ take the field
\begin{equation*}
 \phi=\begin{pmatrix}0&\sigma\\1&0\end{pmatrix}.
\end{equation*}
For a nonzero rational section $v$ of $\OO_S(K)$ the endomorphism $\phi/v$ has characteristic polynomial $\det(\lambda I-\phi/v)=\lambda^2-\sigma/v^2$. It is irreducible over the function field, since~$\sigma/v^2$ has odd valuation along every component of the zero divisor of~$\sigma$. There is no invariant generic line, and proper subsheaves of full rank have smaller reduced polynomial. This gives a stable local sheaf for every polarization, without a rank-one local subsheaf. A section from a line bundle on $S$ need not generate an invariant line.

In the projective constructions of Feyzbakhsh and Thomas the positive threefold rank step takes a cokernel~\cite[(2)]{FT0}. Their rank-zero step uses a cone~\cite[(2)--(3)]{FT1}. Our local sheaves all have threefold rank zero, and the source $\OO_X(-n\pi^* A)$ of a section has nonproper support. Such sections can still be used for the pole calculation of Section~\ref{sub:localpoles}, which does not require a rank-one local subobject. Theorem~\ref{thm:geo} avoids the obstruction in a different way. One first integrates over all fields above a surface stack in~\eqref{eq:strictprefix}. The evaluation map~\eqref{eq:evaluation} is then a map of sheaves on $S$ and requires no compatibility with a field.

The curve sheaves produced by evaluation carry the conditions of~\eqref{eq:test}. To understand when one can instead use ordinary curve invariants, we first study the effect of changing stability on curve sheaves. Sections~\ref{sub:curvechange} and~\ref{sec:intrinsic} treat the surface and the canonical bundle separately. Section~\ref{sec:ell} uses the local comparison to remove the auxiliary twist introduced by an integral transform.

\section{Curve stability and rank reduction on elliptic surfaces}\label{sec:curves}
\subsection{Curve classes and numerical specialization}\label{sub:curvesmain}\label{sub:curveextension}
Recall the order on effective classes and the repeated-class condition~\eqref{eq:double}. We will compare local curve invariants while changing the polarization and twisting the stability test. For a curve type $u=(0,\beta,e)$ with $\beta$ nonzero effective define
\[
 \mathcal D_u=\{D\in\Lambda_\Q:D\cdot\beta=e\},\qquad
 \sigma_D(0,\gamma,e_v)=\frac{e_v-D\cdot\gamma}{A\cdot\gamma}
 \quad(A\cdot\gamma>0).
\]
Here $v=(0,\gamma,e_v)$ and $\sigma_D(v)$ is its twisted slope. For $D\in\mathcal D_u$ put
\[
 \mathfrak X_D^0(\gamma)=
 \left\{E\text{ pure on }X:
 \begin{array}{l}
 [E]=(0,\gamma,D\cdot\gamma),\\
 \sigma_D([G])\le0\quad(0\ne G\subset E)
 \end{array}\right\}.
\]
Use only $0<\gamma\le\beta$ with $D\cdot\gamma\in\Z$. Using the weight of~\eqref{eq:intrinsic} on these open stacks, set
\[
 J_D^0=1+\sum_{\substack{0<\gamma\le\beta\\D\cdot\gamma\in\Z}}
 w_{y^{-1}}\!\left(H^*(\mathfrak X_D^0(\gamma),\varphi)\right)
 z^{(0,\gamma,D\cdot\gamma)}.
\] On these series $\log=\log_\star$ because $\omega$ vanishes. In particular $D=eA/(A\cdot\beta)$ gives the ordinary test at the target slope.

\begin{prop}[Local curve wall crossing]\label{prop:vintrinsic}
For every nonzero effective curve class~$\beta$ on~$S$ and every integer~$e$, the two functions
\begin{equation*}
 \Om_{X,A}((0,\beta,e);y),\qquad
 \Omega_{X,A}((0,\beta,e);y)
\end{equation*}
are independent of the integral ample divisor~$A$. For every $D\in\mathcal D_u$ and every $h\mid u$,
\begin{equation}\label{eq:twistedlog}
 [z^{u/h}]\log J_D^0=[z^{u/h}]\log J_{A,p_u}.
\end{equation}
Under~\eqref{eq:double} one obtains the same functions by replacing~$J_A(v;y)$ with~$t^{C(v)}P(\M(v);y)$ in~\eqref{eq:intrinsic} for the calculation~\eqref{eq:localDT}.
\end{prop}

The proof in Section~\ref{sec:intrinsic} uses the vanishing of the threefold Euler pairing between curve sheaves. Without~\eqref{eq:double}, the invariance statement by itself gives no formula in terms of the masses of semistable surface sheaves.

\paragraph{Numerical specialization.}
For any type~$u=(r,c,e)$ of positive size define the positive integer
\begin{equation*}
 d(u)=\gcd\big(\{r,e\}\cup\{c\cdot D:D\in\Lambda\}\big).
\end{equation*}
It is enough to take a lattice basis for~$D$. The use of intersection numbers allows a non-unimodular divisor lattice.

\begin{prop}[Poles of the local logarithm]\label{prop:vlocalpoles}
Let~$S$ be any smooth connected projective complex surface and~$A$ any integral ample divisor. For every type~$u$ of support dimension one or two, all poles of~$[z^u]\log_\star J_{A,p_u}$ in~$\C^\times$ are simple and satisfy~$y^{2d(u)}=1$. Both~$\Om_{X,A}(u;y)$ and~$\Omega_{X,A}(u;y)$ have limits at~$y=1$. If~$d(u)=1$, the two functions agree and belong to~$\Q[y^{\pm1}]$.
\end{prop}

Section~\ref{sub:localpoles} uses sections of local sheaves, with coefficients pulled back from the sheaf stack. This argument controls the poles without computing any surface counts. It makes no general integrality assertion.

\paragraph{Surface formulas for curves.}
For a smooth projective complex surface~$S$ with integral ample divisor~$A$, the surface series~$I_p$ defines~$\Om_{S,A}$ and~$\Omega_{S,A}$ by~\eqref{eq:dt}. Under~\eqref{eq:double} these agree with the local functions by Proposition~\ref{prop:vinverse}. We first prove the comparison on~$S$, where one can also evaluate several families explicitly. The argument on~$X$ in Section~\ref{sec:intrinsic} will then remove the sign condition from the invariance statement.

We use the following conventions.
\[
 \begin{array}{ll}
 \text{weak del Pezzo} & S\text{ rational},\quad H\text{ nef},\quad H^2>0,\\
 \text{K3} & K_S\simeq\OO_S,\quad H^1(S,\OO_S)=0,\\
 \text{abelian} & S\text{ a projective abelian variety of dimension two}.
 \end{array}
\]
Write~$S^{[n]}=\operatorname{Hilb}^n(S)$ for the Hilbert scheme of length~$n$ subschemes, with~$S^{[0]}$ a point.

\begin{prop}[Curve logarithms]\label{prop:vcurveextension}
Let~$u=(0,\beta,e)$ with~$0<\beta$. Under~\eqref{eq:double}, both~$\Om_{S,A}(u;y)$ and~$\Omega_{S,A}(u;y)$ are independent of the ample polarization.
\begin{enumerate}
 \item On a rational surface, if~$H\cdot\beta>0$ and~$H\cdot\gamma\ge0$ for every~$0<\gamma\le\beta$, both functions have limits at~$y=1$. There exist a line bundle of class~$L$ and an integral ample divisor~$A'$ such that, for~$e'=e+L\cdot\beta$ and~$u'=(0,\beta,e')$,
 \[
 \Om_{S,A}(u;y)=\Om_{S,A'}(u';y),\qquad
 \Omega_{S,A}(u;y)=\Omega_{S,A'}(u';y),
 \]
 and
 \begin{equation}\label{eq:curveavoid}
 0<\gamma\le\beta,\quad H\cdot\gamma=0
 \quad\Longrightarrow\quad
 \frac{e'\,A'\cdot\gamma}{A'\cdot\beta}\notin\Z .
 \end{equation}
 Theorem~\ref{thm:rational} and Proposition~\ref{prop:vwall} will then recover both functions from finitely many surface masses over one finite field.
 \item On any surface, if every~$0<\gamma\le\beta$ satisfies~$K_S\cdot\gamma=0$ and~$\gamma^2<0$, then for all~$e$
 \begin{equation}\label{eq:root}
 \Omega_{S,A}(u;y)=
 \begin{cases}
 -y & \beta^2=-2\,,\\
 0 & \text{otherwise}\,.
 \end{cases}
 \end{equation}
 The first two cases together cover all pure curve types on weak del Pezzo surfaces.
 \item On a projective K3 surface, for primitive~$u$ with~$\beta^2\ge-2$,
 \begin{equation*}
 \Om_{S,A}(u;y)=\Omega_{S,A}(u;y)=t^{-\beta^2-1}P\big(S^{[1+\beta^2/2]};y\big)\,.
 \end{equation*}
 For~$\beta^2<0$, formula~\eqref{eq:root} holds on a K3 surface for every~$e$, without any restriction on the squares of subcycles.
 \item On a projective K3 or abelian surface, the multiple-cover transform~$\Omega_{S,A}((0,\beta,e);y)$ is independent of~$e$. In particular the formula
 \begin{equation}\label{eq:allk3}
 \Omega_{S,A}((0,\beta,e);y)=t^{-\beta^2-1}P\big(S^{[1+\beta^2/2]};y\big)
 \end{equation}
 holds on a K3 surface for every~$e$ when~$\beta^2\ge-2$. The rational invariant can still depend on~$e$.
\end{enumerate}
\end{prop}

The first step is to vary the slope test in a rational affine hyperplane. On a K3 surface this puts a primitive class in the range of Yoshioka's theorem~\cite[Corollary 3.5]{Yos}. The last assertion follows from the integrality and independence theorems of Davison, Hennecart, Kinjo, Schiffmann and Vasserot~\cite{DHKSV}, with the normalization in Section~\ref{sub:symplectic}.

\subsection{A change of slope}\label{sub:curvechange}\label{sub:symplectic}
Fix~$u=(0,\beta,e)$ as in Proposition~\ref{prop:vcurveextension}. In the algebra supported on effective cycles and the unit, discard terms with cycle outside~$0<\gamma\le\beta$, retaining the unit. Effectivity makes the discarded terms an ideal. Only finitely many numerical subcycles remain. Their degrees in a fixed embedding are bounded and the numerical class is constant on each component of the corresponding Chow varieties. At fixed slope each cycle determines the Euler characteristic. Condition~\eqref{eq:double} passes to every subcycle, so Proposition~\ref{prop:vinverse} identifies the resulting finite list of surface weights with the local inputs, even when the field~$\phi$ can be nonzero.

When~$H$ is nef, Joyce's extension product and change-of-stability formula~\cite[\S6.4, Propositions 6.19--6.20 and Theorem 6.24]{Joy} give polarization independence for these classes. Indeed every sheaf summand has rank zero, and the Euler form is symmetric on this sector. For K3 surfaces see also Toda~\cite[Theorems 6.2 and 6.6]{TodaK}. Section~\ref{sub:ordered} compares the two normalizations. At a single target we only need the extension formula between strictly ordered slopes. Extensions within a single slope can be obstructed even on a weak del Pezzo surface.

Keep~$A$ fixed and write $\sigma_D(G)=\sigma_D([G])$ for the twisted slope of a pure curve sheaf~$G$ as in Section~\ref{sub:curvesmain}. For~$D\in\mathcal D_u$ the slope-zero test reads
\[
 F\text{ is }D\text{-semistable at slope zero}
 \quad\Longleftrightarrow\quad
 \sigma_D(F)=0,\qquad
 \sigma_D(G)\le0\ \ (0\ne G\subset F),
\]
where~$F$ is a pure curve sheaf. Stability requires strict inequality for proper subsheaves. Let~$\M_D^0(\gamma)$ be the stack of these semistables with cycle class~$\gamma$. Since~$C((0,\gamma,D\cdot\gamma))=-\gamma^2$, the normalized series is
\begin{equation*}
 I_D^0=1+
 \sum_{\substack{0<\gamma\le\beta\\D\cdot\gamma\in\Z}}
 t^{-\gamma^2}P(\M_D^0(\gamma);y)z^{(0,\gamma,D\cdot\gamma)}\,.
\end{equation*}
At~$D=eA/(A\cdot\beta)$ this is the truncation of~$I_p$ for~$p(j)=j+e/(A\cdot\beta)$.

We can realize the test by ordinary semistability. Choose a sufficiently positive integral divisor~$L$ and an integer~$m\ge1$ such that~$A'=m(D+L)$ is integral and ample. Since~$e(G(L))=e(G)+L\cdot c_1(G)$,
\begin{equation*}
 \sigma_D(G)\le0\quad\Longleftrightarrow\quad
 \frac{e(G(L))}{A'\cdot c_1(G)}\le\frac1m\,.
\end{equation*}
Equality is preserved. In particular the~$D$-semistables of slope zero, together with zero, form an abelian category of finite length closed under extensions, by Lemma~\ref{lem:fixedcat}.

\begin{prop}\label{prop:wall}
Under~\eqref{eq:double}, the coefficient~$[z^{u/h}]\log I_D^0$ is independent of~$D\in\mathcal D_u$ for every~$h\mid u$. In particular~$\Om_{S,A}(u;y)$ and~$\Omega_{S,A}(u;y)$ are independent of the ample polarization.
\end{prop}
\begin{proof}
Join two parameters by a segment and use its rational points. For~$0<\gamma\le\beta$ a comparison with zero can change only when~$D\cdot\gamma$ reaches an integer. For each of the finitely many classes~$\gamma$, the function~$D\mapsto D\cdot\gamma$ is affine and bounded on the segment. Apart from identities along the whole segment, this gives finitely many walls. At a wall~$D_0$ choose~$D_1$ in an adjacent interval so close that every strict comparison with zero persists.

Write~$\mathcal C_0$ for the abelian category at~$D_0$. For~$0\ne R\in\mathcal C_0$ define secondary semistability by
\[
 \sigma_{D_1}(G)\le \sigma_{D_1}(R)
 \qquad(0\ne G\subset R\text{ in }\mathcal C_0).
\]
In our cycle range there are only finitely many possible slopes
\[
 \alpha_\gamma=\frac{(D_0-D_1)\cdot\gamma}{A\cdot\gamma},
 \qquad 0<\gamma\le\beta,\quad D_0\cdot\gamma\in\Z .
\]
Indeed~$e(G)=D_0\cdot c_1(G)$. The sum of two subobjects of maximal slope has the same slope. This follows by additivity, since their intersection is zero or has at most that slope. Finite length gives a largest maximizer. Any nonzero subobject of the quotient of at least that slope would contradict maximality on taking its inverse image. Iteration gives a filtration by secondary semistables of strictly decreasing slopes. Conversely, intersecting any subobject with such a filtration bounds its slope by the first slope, with equality only if it lies in the first term. This characterizes that term as the largest maximizer and proves uniqueness by induction.

At secondary slope zero, semistability in this category agrees with~$D_1$-semistability. Indeed every equality at~$D_1$ was an equality at~$D_0$, and any violation at~$D_0$ persists. Conversely, in a wall-semistable object only a subsheaf tied at~$D_0$ can violate the new test. Such a subsheaf is a subobject in~$\mathcal C_0$. Its quotient is pure if nonzero, since punctual torsion there would lift to a strict violation of the wall inequality.

Let~$R$ precede~$T$ among the factors. The image~$J$ of a nonzero map~$R\to T(K_S)$ would be a quotient of~$R$, with~$J(H)$ a subsheaf of~$T$. By purity its class~$\delta=c_1(J)$ would satisfy~$0<2\delta\le c_1(R)+c_1(T)\le\beta$. By~\eqref{eq:double},
\begin{equation*}
 0\le\sigma_{D_0}(J)\le\sigma_{D_0}(J(H))\le0\,.
\end{equation*}
Thus~$H\cdot\delta=0$, and both~$J$ and~$J(H)$ belong to the wall category. The secondary quotient and subobject inequalities give the contradiction
\begin{equation*}
 \sigma_{D_1}(R)\le\sigma_{D_1}(J)=\sigma_{D_1}(J(H))
 \le\sigma_{D_1}(T)<\sigma_{D_1}(R)\,.
\end{equation*}
Serre duality gives~$\Ext^2(T,R)=0$. By the long exact sequence the same holds with the entire earlier filtered term~$U$ in place of~$R$.

With~$U$ and~$T$ fixed, the stack of extensions~$0\to U\to F\to T\to0$ with the ends identified has weight
\[
 \frac{q^{\dim\Ext^1(T,U)}}{q^{\dim\Hom(T,U)}}=q^{-\chi(T,U)} .
\]
Indeed~$\Ext^1$ parametrizes extension classes and the additive group~$\Hom$ acts as the automorphisms of each extension. In families, pass to frames and stratify the relative Hom complex by the ranks of its differentials. Locally the extension stack is the quotient of the bundle of degree-one cocycles by the additive bundle of degree-zero cochains in a complex starting in degree zero. Cancellation gives the same ratio on each stratum. For curve sheaves~$\chi(T,U)=-c_1(T)\cdot c_1(U)$ is symmetric, so the cross term~$t^{2\chi(T,U)}$ in the normalization cancels this weight.

For each secondary slope~$\alpha$, let~$\mathfrak S_\gamma$ be the locus of secondary semistables in~$\M_{D_0}^0(\gamma)$, and put
\[
 I_\alpha^{\rm sec}
 =1+\sum_{\substack{0<\gamma\le\beta,\ D_0\cdot\gamma\in\Z\\
                     \alpha_\gamma=\alpha}}
     t^{-\gamma^2}P(\mathfrak S_\gamma;y)z^{(0,\gamma,D_0\cdot\gamma)} .
\]
Relative flag Quot schemes impose the finitely many subobject tests constructibly. After framing the middle sheaf, the map forgetting the filtration is bijective on geometric points by uniqueness, so it is a piecewise isomorphism after reduction as in Section~\ref{sec:integration}. Conversely, every extension of strictly ordered factors is wall semistable and carries precisely this filtration. Multiplying in decreasing order and discarding cycles outside the bound gives
\begin{equation*}
 I_{D_0}^0=\prod_\alpha I_\alpha^{\rm sec},\qquad I_0^{\rm sec}=I_{D_1}^0\,.
\end{equation*}
The product is finite and commutative. In its logarithm only~$\log I_0^{\rm sec}$ contributes at~$u/h$, since a sum of classes of slope~$\alpha$ has slope~$\alpha$ and~$\mathcal D_{u/h}=\mathcal D_u$. Noneffective cycles contribute zero. Thus~$[z^{u/h}]\log I_{D_0}^0=[z^{u/h}]\log I_{D_1}^0$, including at endpoint walls. Between walls the tests are unchanged.

The zero-slope test ignores the positive denominator. We can therefore compare the points~$eA/(A\cdot\beta)$ for different polarizations in this same hyperplane. Equations~\eqref{eq:dt} and~\eqref{eq:cover} give the two assertions.
\end{proof}

\paragraph{Positive anticanonical degree.}
Call~$D\in\mathcal D_u$ general if~$D\cdot\gamma\notin\Z$ for every~$0<\gamma\le\beta$ not proportional to~$\beta$. Such parameters are dense among the rational points of~$\mathcal D_u$. In a bounded ball the exclusions lie on finitely many proper affine hyperplanes, by nondegeneracy of the intersection form. At a general parameter all slope-zero types in the series are proportional to~$u$.

\begin{cor}\label{prop:positive}
Suppose~$S$ is rational, $H\cdot\beta>0$ and~$H\cdot\gamma\ge0$ for every~$0<\gamma\le\beta$. The conclusions of Proposition~\ref{prop:vcurveextension}(1) on limits and the choice of~$L,A'$ hold.
\end{cor}
\begin{proof}
Use Proposition~\ref{prop:wall} to choose a general~$D$ and take~$L,m,A'$ as above. Every nonzero subcycle~$\gamma$ orthogonal to~$H$ is nonproportional to~$\beta$. At the transformed slope~$1/m$ we therefore have
\begin{equation*}
 \frac{A'\cdot\gamma}{m}=D\cdot\gamma+L\cdot\gamma\notin\Z\,.
\end{equation*}
Since~$e'=A'\cdot\beta/m$, this is~\eqref{eq:curveavoid}. Twisting acts on curve types by the integral lattice automorphism~$(0,\gamma,e_v)\mapsto(0,\gamma,e_v+L\cdot\gamma)$, preserving self-pairings and divisibility. Thus it identifies the required coefficients of the series and of both logarithms. The limits follow from Propositions~\ref{prop:vinverse} and~\ref{prop:vlocalpoles}, since~\eqref{eq:double} holds. The proof of the latter in Section~\ref{sub:localpoles} uses only local sections and extensions.
\end{proof}

For the computational assertion, every nonzero subcycle now has either positive~$H$-degree or zero~$H$-degree and nonintegral prescribed Euler characteristic. This is precisely the hypothesis of the finite-field calculation in Theorem~\ref{thm:rational} and Proposition~\ref{prop:vwall}. There we will choose a marked model satisfying the same test and a field large enough for the finite list of required masses.

\paragraph{Curves orthogonal to the canonical class.}
When~$H\cdot\beta=0$, changing the polarization cannot remove the equality for the full cycle. If every nonzero subcycle is orthogonal to~$H$ and has negative square, rigidity determines the entire series needed at a general parameter.

\begin{prop}\label{prop:null}
Suppose~$K_S\cdot\gamma=0$ and~$\gamma^2<0$ for every~$0<\gamma\le\beta$. Then~\eqref{eq:root} holds for every integer~$e$.
\end{prop}
\begin{proof}
By Proposition~\ref{prop:wall} we may work at a general~$D$. Let~$R$ be a stable factor of cycle~$\gamma$ at slope zero. Twisting by~$K_S$ preserves all the slope tests on its subcycles. Stability and Serre duality give
\begin{equation*}
 0<-\gamma^2=\chi(R,R)=1-\dim\Ext^1(R,R)+\dim\Hom(R,R(K_S))\le2\,.
\end{equation*}
The square is even by Riemann--Roch. Hence~$\gamma^2=-2$, $\Ext^1(R,R)=0$ and~$R(K_S)\simeq R$. Two nonisomorphic stable objects of this type would have both~$\Hom$ and~$\Ext^2$ zero between them, contradicting their positive Euler pairing.

Call an effective class of square~$-2$ a root. It is primitive since its square is not divisible by any integer square greater than one. All stable factors are proportional to~$u$, so the existence of even one forces~$u=rv$ for an integer~$r\ge1$ and~$v=(0,\eta,a)$ with a root~$\eta$ and~$a\in\Z$. Otherwise all the logarithmic coefficients in~\eqref{eq:cover} vanish.

We construct a stable sheaf for each such~$v$. Let~$Z=\sum_i m_i C_i$ represent~$\eta$, with distinct integral components~$C_i$. Primitivity gives an integral linear functional on~$\Lambda$ taking~$\eta$ to~$a-1$. Represent it by a rational divisor class~$D'$ via the intersection form. Thus~$\ell_i=D'\cdot C_i$ is integral even when~$\Lambda$ is not unimodular.

At a smooth point of~$C_i$ away from the other components take local parameters~$x,s$ with~$C_i=(x=0)$. On~$Z$, locally given by~$x^{m_i}=0$, the parameter~$s$ is a nonzerodivisor. It cuts a Cartier divisor~$T_i$ supported at that point after shrinking the neighborhood and gluing to the empty divisor elsewhere. On a subdivisor~$W=\sum_i n_i C_i$ the cut has length~$n_i$. For~$M=\OO_Z(\sum_i\ell_i T_i)$, adding or subtracting one cut at a time and using adjunction and~$K_S\cdot W=0$ gives
\begin{equation*}
 e(M|_W)=e(\OO_W)+D'\cdot W,\qquad e(\OO_W)=-W^2/2\ge1
 \quad(0<W\le Z)\,.
\end{equation*}
In particular~$e(M)=a$. As a line bundle on a Cartier curve, $M$ is pure.

A proper subsheaf of full cycle loses positive length. If a nonzero subsheaf~$G$ has smaller cycle~$E$, put~$W=Z-E$. The map~$G\to M|_W$ is generically zero by the following local calculation. At the generic point of~$C_i$, if~$W$ has multiplicity~$n_i$, the submodule~$G$ has length~$m_i-n_i$ inside a free module of rank one over a discrete valuation ring modulo~$x^{m_i}$. Thus~$G$ is the submodule generated by~$x^{n_i}$, which maps to zero modulo~$x^{n_i}$. Purity of~$M|_W$ makes it zero everywhere. The kernel of~$M\to M|_W$ has cycle~$E$, so its quotient by~$G$ has finite length. Consequently
\begin{equation*}
 e(G)\le e(M)-e(M|_W)=1-e(\OO_W)+D'\cdot E\le D'\cdot E\,.
\end{equation*}
Thus~$M$ is stable at~$D=D'+A/(A\cdot\eta)$, which satisfies~$D\cdot\eta=a$. The strict inequalities persist at a nearby general parameter by the finite comparisons in Proposition~\ref{prop:wall}.

At that parameter the only possible stable factor has type~$v$, since any positive integral multiple~$j\eta$ has square~$-2j^2$. By rigidity every semistable object of type~$jv$, $1\le j\le r$, is the direct sum of~$j$ copies of the unique rigid stable object. Its automorphism group is~$\GL_j$. The reduced framed locus is a single orbit, so the stack weight is~$1/P(\GL_j;y)$. Put~$x=y^{-2}$ and~$w=z^v$. Since~$t^{2j^2}/P(\GL_j;y)=1/\prod_{i=1}^j(1-x^i)$, the normalized series through degree~$r$ agrees with
\begin{equation*}
 J(w)=\sum_{j\ge0}\frac{w^j}{\prod_{i=1}^j(1-x^i)},\qquad
 (1-w)J(w)=J(xw)\,.
\end{equation*}
This is the direct-sum calculation of Mellit and Okada for spherical classes on K3 surfaces~\cite[Corollaries 1.2--1.3 and their proofs]{MO}. They omit Joyce's factor $y^2-1$. Their factor $x^{r^2}$ cancels against $t^{2r^2}$ in our logarithmic coefficient. The construction on~$Z$ supplies the rigid object under the stated subcycle hypotheses on~$S$. Taking logarithms gives~$[w^r]\log J=1/(r(1-x^r))$. The divisors of~$u$ are exactly those of~$r$. Applying the same calculation at multiplicity~$r/h$ and substituting in~\eqref{eq:cover} yields
\begin{equation*}
 \Om_{S,A}(u;y)=\frac{\epsilon(y)}{r(1-y^{-2r})},\qquad
 \Omega_{S,A}(u;y)=\frac{\epsilon(y)}{r(1-y^{-2r})}\sum_{h\mid r}\mu_{\rm ar}(h)\,.
\end{equation*}
The sum vanishes for~$r>1$. At~$r=1$ the prefactor equals~$-y$, proving~\eqref{eq:root}.
\end{proof}

\paragraph{Weak del Pezzo surfaces.}
On a rational surface with~$H$ nef and~$H^2>0$, every subcycle has nonnegative~$H$-degree. In positive degree Corollary~\ref{prop:positive} applies. If~$H\cdot\beta=0$, every subcycle is orthogonal to~$H$ and hence has negative square when nonzero by the Hodge index theorem. Proposition~\ref{prop:null} then computes the invariants. This covers every pure curve type, including those with equal-slope factors of anticanonical degree zero.

\paragraph{Projective K3 surfaces.}
Now assume that~$S$ is a projective K3 surface. Proportionality at a general parameter forces the stable factors of a negative-square class to have negative square, even when other subcycles have nonnegative square.

\begin{cor}\label{cor:k3}
For every integral ample~$A$ and every primitive~$u=(0,\beta,e)$ with~$0<\beta$ and~$\beta^2\ge-2$,
\begin{equation*}
 \Om_{S,A}(u;y)=\Omega_{S,A}(u;y)=t^{-\beta^2-1}P\big(S^{[1+\beta^2/2]};y\big)\,.
\end{equation*}
For every effective~$\beta$ with~$\beta^2<0$, formula~\eqref{eq:root} holds for all~$e$ without a hypothesis on the squares of the subcycles.
\end{cor}
\begin{proof}
Choose a general~$D$ by Proposition~\ref{prop:wall} and twist as above, taking~$e'=e+L\cdot\beta>0$. The Mukai vector of a pure curve sheaf~$F$ on a K3 surface is~$(0,c_1(F),e(F))$, with Mukai square~$c_1(F)^2$. The transformed vector is therefore~$v=(0,\beta,e')$ of square~$\beta^2$. A nonzero subsheaf has equal slope precisely when its vector is proportional to~$v$, so~$A'$ is general in the sense of Yoshioka~\cite[Definition 3.1]{Yos}. First assume~$u$ primitive and~$\beta^2\ge-2$. The integral twist preserves primitivity, so~$v$ is primitive. Any integral vector proportional to~$v$ is then an integral multiple. A nonzero tied subsheaf must have the full cycle and Euler characteristic, hence zero quotient. Thus every semistable object is stable and there are no lower terms in the logarithm.

Since~$A'\cdot\beta>0$ and~$\beta^2\ge-2$, Yoshioka's theorem~\cite[Corollary 3.5]{Yos} gives a nonempty coarse moduli space~$M$ deformation equivalent to~$S^{[1+\beta^2/2]}$. Both are smooth projective, so their weight polynomials agree by purity and invariance of Betti numbers.

We compute the stack weight without assuming a universal sheaf on~$M$. Write~$\M_{A'}(v)=[Y/\GL_h]$, where~$Y$ records a sheaf~$F$ with an ordered basis of~$H^0(S,F(jA'))$. Here~$j$ is uniformly large enough for generation and vanishing of higher cohomology by boundedness, and~$h=e(F(jA'))$. The quotient of~$\OO_S(-jA')^h$ determined by the basis identifies~$Y$ with the corresponding locally closed locus in the Quot scheme. Each geometric fiber of~$Y\to M$ is a transitive~$\GL_h$-orbit with scalar stabilizers.

Spread the morphism and action over a finitely generated integral subring of~$\C$. Surjectivity, transitivity on geometric points and the scalar stabilizer condition persist after shrinking the base, by constructibility of the images of the projection, the orbit map~$\GL_h\times Y\to Y\times_M Y$ and the loci where the stabilizer differs from the scalars.

Over every finite extension~$k$ of a finite residue field of this base, the fiber over each~$k$-point of~$M$ has a~$k$-point by Lang's theorem for the connected group~$\GL_h$~\cite[Theorem A.1.1]{Lang}. With this base point the orbit bijection from projective classes of invertible matrices is Frobenius-equivariant. Its fixed points are the classes defined over~$k$. Hence
\begin{equation*}
 (|k|-1)\#Y(k)=|\GL_h(k)|\,\#M(k)\,.
\end{equation*}
Thus $\mathbb G_m\times Y$ and $\GL_h\times M$ have equal point counts over every extension, where $\mathbb G_m=\GL_1$. Choose a common closed fiber in the dense open of the comparison theorem of Nicaise~\cite[Definition 8.1 and Theorem 8.12]{Nic}. By~\eqref{eq:good}, subtracting the two point-count formulas and collecting the distinct nonzero Frobenius eigenvalues $\alpha_1,\ldots,\alpha_s$ with differences of signed multiplicities $a_1,\ldots,a_s$ gives
\[
 \sum_{i=1}^s a_i\alpha_i^n=0\qquad(n\ge1).
\]
The determinant of the first $s$ equations is $\prod_i\alpha_i\prod_{i<j}(\alpha_j-\alpha_i)\ne0$. Thus all differences $a_i$ of signed multiplicities vanish. The weight comparison in~\eqref{eq:good} gives equality of the two complex weight polynomials. Dividing by~$P(\GL_h;y)$ yields
\begin{equation*}
 P(\M_{A'}(v);y)=\frac{P(M;y)}{y^2-1},\qquad
 \epsilon(y)t^{-\beta^2}P(\M_{A'}(v);y)=t^{-\beta^2-1}P(M;y)\,.
\end{equation*}

Finally suppose~$\beta^2<0$. At a general~$D$ the possible stable factors have negative square by proportionality. The rigidity argument of Proposition~\ref{prop:null} applies since~$K_S$ is trivial. If~$u=rv_0$ for an effective root type~$v_0$, the same~$D$ is general for~$v_0$ since every subcycle of its cycle is a subcycle of~$\beta$. The primitive case just proved gives a stable object of that type after undoing the twist. The direct-sum series and divisor sum of Proposition~\ref{prop:null} give~\eqref{eq:root} for all multiples. This proves the assertions of Proposition~\ref{prop:vcurveextension} independent of cohomological integrality.
\end{proof}

\paragraph{Removing primitivity on a symplectic surface.}
Let~$S$ be a projective K3 or abelian surface. The cohomological integrality theorem of~\cite{DHKSV} expresses the surface series as the character of a symmetric algebra. We identify the contribution of its generators to~$\Omega_{S,A}$ before applying the independence theorem.

The numerical class of a curve determines its integral cohomology class, since the N\'eron--Severi group is torsion free here and its intersection pairing is nondegenerate. The Mukai vector of a pure curve sheaf of type~$v=(0,\gamma,e_v)$ is~$v$ itself. Fix a reduced polynomial~$p$. In this subsection all sums over~$v$ run through the nonzero curve types at~$p$ with effective~$\gamma$. After forming each series we retain the unit and the terms with~$0<\gamma\le\beta$, as in Proposition~\ref{prop:wall}.

Write~$M_v$ for the coarse space of~$\M(v)$. We recall the normalization of the surface Bogomolny--Prasad--Sommerfield (BPS) Hodge module~$\mathcal{BPS}_v$ used in~\cite[Proposition 2.20]{DHKSV}. Trivialize~$K_S$. The local stack~$\mathfrak X_A(v)$ then parametrizes sheaves with an endomorphism. Let~$\widetilde p_v:\mathfrak X_A(v)\to\widetilde M_v$ be its map to the space of polystable objects, which are direct sums of stable objects of the same reduced polynomial. Scalar endomorphisms give a map~$i_v:\mathbb A^1\times M_v\to\widetilde M_v$ on reductions. Write~$ {}^p\mathcal H^j$ for the $j$th perverse cohomology functor. For the projections $p_1,p_2$ from $\mathbb A^1\times M_v$ to its factors, the external tensor product is $U\boxtimes V=p_1^*U\otimes p_2^*V$. We take the intersection complex $\operatorname{IC}_{\mathbb A^1}$ in the normalization of~\cite[(2.46)]{DHKSV}, with underlying perverse sheaf $\Q_{\mathbb A^1}[1]$. With the oriented vanishing-cycle complex $\varphi$ the defining support identity is
\[
 \begin{aligned}
 i_v(\lambda,[F])&=[(F,\lambda\,\operatorname{id}_F)],\\
 {}^p\mathcal H^1\big(\mathbf R(\widetilde p_v)_*\varphi\big)
   &\simeq (i_v)_!\big(\operatorname{IC}_{\mathbb A^1}\boxtimes
                  \mathcal{BPS}_v\big).
 \end{aligned}
\]
The surface factor is a pure Hodge module.

Write $B\mathbb G_m$ for the classifying stack of the multiplicative group and~$\xi$ for the first Chern class of its universal line bundle. Set
\begin{equation*}
 V_v=H^\bullet(M_v,\mathcal{BPS}_v)\otimes H^\bullet(B\mathbb G_m,\Q),\qquad
 H^\bullet(B\mathbb G_m,\Q)=\Q[\xi],\quad
 \deg\xi=\operatorname{wt}(\xi)=2\,.
\end{equation*}
For a cohomologically graded mixed Hodge structure~$V$ with trivial monodromy, the character~\eqref{eq:monwt} at~$y^{-1}$ reduces to the signed dual weight series
\begin{equation*}
 W^\vee(V;y)=w_{y^{-1}}(V)=\sum_{i,j}(-1)^i y^{-j}\dim\Gr_j^W V^i\,.
\end{equation*}
We expand at~$y=\infty$. In each fixed type the factor~$\Q[\xi]$ gives finite contributions at each weight. As in Section~\ref{sec:integration}, $\mathbb D$ denotes Verdier duality and~$\mathbb L=\Q(-1)[-2]$ is the Lefschetz object of degree and weight two.

In our setting the relative integrality isomorphism~\cite[Corollary 2.22, (2.50)]{DHKSV} gives, after taking global sections,
\begin{equation}\label{eq:integral}
 \Q\oplus\bigoplus_v
 H^\bullet(\M(v),\mathbb D\Q)\otimes\mathbb L^{\gamma^2/2}
 \ \simeq\ \operatorname{Sym}\left(\bigoplus_v V_v\right)\,.
\end{equation}
Here~$\operatorname{Sym}$ is the graded symmetric algebra, with numerical types added and signs governed by cohomological degree. The full category at~$p$ is the semistable surface category of~\cite[\S\S3.2.6--3.2.7, Lemma 3.10(b) and \S4.2]{DHKSV}. Choose~$j$ with~$p(j)>0$. The determinant of cohomology of the universal sheaf twisted by~$jA$ pulls back to the shifted cotangent stack and gives the equivariant parameter of their~\S2.5.2, since its scalar weight is~$P_v(j)>0$ in every nonzero type.

The virtual dimension in their~(3.5) is~$-C(v)=\gamma^2$. Since~$K_S=0$, Riemann--Roch makes~$\gamma^2$ even. On the other side of~(2.50) the factor~$\mathbb L^{1/2}$ in the virtual cohomology of~$B\mathbb G_m$ cancels~$\mathbb L^{-1/2}$. Thus both sides have ordinary mixed Hodge structures. The K\"unneth isomorphism converts the direct-sum product to tensor product after global sections, and taking invariants under a finite symmetric group is exact over~$\Q$.

Verdier duality reverses degree and weight, so~\eqref{eq:coeffframe} gives
\begin{equation*}
 W^\vee\big(H^\bullet(\M(v),\mathbb D\Q)\otimes\mathbb L^{\gamma^2/2};y\big)
 =y^{-\gamma^2}P(\M(v);y)=t^{C(v)}P(\M(v);y)\,.
\end{equation*}
Thus the left side of~\eqref{eq:integral} has character~$I_p$. On the right, a generator in degree~$i$ and weight~$j$ contributes the factor~$(1-y^{-j}z^v)^{-(-1)^i}$. In its ordinary logarithm the coefficient at~$z^{hv}$ is~$(-1)^i y^{-hj}/h$, with the sign unchanged when~$h$ is even. The plethystic logarithm of Section~\ref{sub:inverse} therefore extracts the generators, giving
\begin{equation*}
 [z^v]\Log I_p=W^\vee(V_v;y),\qquad
 \Omega_{S,A}(v;y)=\epsilon(y)W^\vee(V_v;y)\,.
\end{equation*}

In particular~$H^\bullet(B\mathbb G_m,\Q)$ contributes~$(1-y^{-2})^{-1}$, so the scalar factor after multiplication by~$\epsilon(y)$ is~$t$. These identities at~$y=\infty$ are identities of rational functions.

Write~$\operatorname{Chow}_\gamma(S)$ for the variety of effective one-cycles of class~$\gamma$. The support map~$\rho_v$ records the generic lengths along the integral components~$C$ of the support, with generic points~$\eta_C$. Thus
\[
 \rho_v:M_v\longrightarrow\operatorname{Chow}_\gamma(S),\qquad
 [F]\longmapsto\sum_C \operatorname{length}_{\OO_{S,\eta_C}}(F_{\eta_C})\,C .
\]
Theorem~5.1 of~\cite{DHKSV} states that, for fixed~$\gamma$, the isomorphism class of
\[
 \bigoplus_{i\in\Z}{}^p\mathcal H^i\big(\mathbf R(\rho_v)_*\mathcal{BPS}_v\big)[-i],
 \qquad v=(0,\gamma,e_v),
\]
is independent of~$e_v$. By additivity along the perverse truncation triangles, the signed weight series after global sections agrees with that of the full pushforward. This proves independence of~$W^\vee(V_v;y)$ from~$e_v$, even though~$p$ changes. We may thus take~$e_v=1$. This type is primitive for every~$\gamma$. For K3 surfaces Corollary~\ref{cor:k3} gives~\eqref{eq:allk3} and the negative-square formula, completing the proof of Proposition~\ref{prop:vcurveextension}.

To recover the rational invariant as well, invert~\eqref{eq:cover}. The factors satisfy~$\ell_d(y)\ell_h(y^d)=\ell_{dh}(y)$, so the divisor identity for~$\mu_{\rm ar}$ gives
\begin{equation*}
 \Om_{S,A}(u;y)=\sum_{d\mid u}\ell_d(y)\Omega_{S,A}(u/d;y^d)\,.
\end{equation*}
Terms with noneffective cycle are zero. The divisibility constraint explains the dependence that can remain. For example, on a K3 surface with a smooth rational curve~$C$, take~$\beta=2[C]$. Then~$\Omega_{S,A}((0,\beta,e);y)=0$ for every~$e$. The rational invariant is zero for odd~$e$ and~$-y^2\ell_2(y)$ for even~$e$.

\subsection{Local curve walls and poles of the logarithm}\label{sec:intrinsic}
The surface argument of Proposition~\ref{prop:wall} requires~\eqref{eq:double} to control extensions between strictly ordered factors. On~$X$, Lemma~\ref{lem:extint} integrates over all extensions directly. We use it first to vary the polarization for curve sheaves, allowing unstable pushforwards, and then to bound the poles of the local logarithm in both support dimensions.

Toda~\cite[Theorem 7.3]{TodaGV} proves stability independence for a cyclewise invariant of Gopakumar--Vafa type on local surfaces. We work with the signed monodromic weight and its logarithm, without assuming an identification with that invariant. For numerical symmetry in motivic wall crossing in the self-dual setting, see Bu~\cite[Theorem 5.3.2 and Corollary 5.3.4]{Bu}.

\begin{proof}[Proof of Proposition~\ref{prop:vintrinsic}]
Fix $u=(0,\beta,e)$ and $D\in\mathcal D_u$. The series $J_D^0$ of Section~\ref{sub:curvesmain} uses the same truncation as $I_D^0$. Its coefficient at $(0,\gamma,D\cdot\gamma)$ is the local weight $\nu(\mathfrak X_D^0(\gamma))$ of~\eqref{eq:nu}. To verify boundedness choose $L,m,A'=m(D+L)$ as in Section~\ref{sub:curvechange}. Twist by~$\pi^*L$ and use~$m_0\bar\pi^*A'+D_\infty$ for~$m_0$ sufficiently large on the compactification of Section~\ref{sec:integration}. The new slope is~$1/(m_0m)$ for these types. The semistability inequalities agree, since the sign of the numerator of~$\sigma_D$ is unchanged by a positive denominator. This realizes the required stacks as opens in bounded semistable stacks.

Fix a wall~$D_0$ and a nearby parameter~$D_1$ as in Proposition~\ref{prop:wall}. The category of local wall semistables of slope zero with zero adjoined is abelian of finite length and closed under extensions by the reduced polynomial argument of Lemma~\ref{lem:fixedcat}. Here all subobjects, sums and intersections are taken on~$X$. We can therefore construct the secondary filtration as in Proposition~\ref{prop:wall}. A wall subobject~$G$ has~$e(\pi_*G)=D_0\cdot\gamma$ for one of finitely many cycles~$\gamma$, so its secondary slope~$\sigma_{D_1}$ runs through a finite set. The largest maximizer therefore exists, and iteration on the quotient gives the unique decreasing filtration. The test for its semistable factors is constructible by relative Quot spaces on~$\bar X$ for the finitely many tied types. A tied subsheaf of a wall semistable has pure quotient, since any zero-dimensional torsion would lift to a strict destabilizer. All these constructions preserve disjointness from infinity.

Use~$\alpha_\gamma$ from Proposition~\ref{prop:wall}. Let~$\mathfrak S^X_\gamma$ be the locus in~$\mathfrak X_{D_0}^0(\gamma)$ semistable for the secondary test, and put
\[
 J'_\alpha=1+\sum_{\substack{0<\gamma\le\beta,\ D_0\cdot\gamma\in\Z\\
                         \alpha_\gamma=\alpha}}
 \nu(\mathfrak S^X_\gamma)z^{(0,\gamma,D_0\cdot\gamma)} .
\]
Both ends of every step have rank zero, so~$\omega$ vanishes. By Lemma~\ref{lem:extint}, adjoining the next factor to any earlier filtered stratum gives the product of their weights. All extensions occur and forgetting the filtration preserves the weight by uniqueness. Thus
\begin{equation*}
 J_{D_0}^0=\prod_{\alpha\ {\rm decreasing}}J_\alpha',\qquad
 J'_0=J_{D_1}^0\,.
\end{equation*}
The second equality follows because strict comparisons at the wall persist and only tied subobjects need to be tested. If no factor has slope zero, we set~$J'_0=1$. This product is commutative. In its logarithm only the factor of slope zero can contribute at~$u/h$ for~$h\mid u$, since numerator and denominator of the secondary slope are additive and the denominator is positive. Thus each required logarithmic coefficient is constant along the segment, including its endpoints. Taking the endpoint $D=eA/(A\cdot\beta)$, where $J_D^0$ is the truncation of $J_{A,p_u}$, proves~\eqref{eq:twistedlog}. Since the test at slope zero depends only on the numerator, we can compare these parameters for the two polarizations while keeping the denominator fixed. Equation~\eqref{eq:localDT} gives independence for both local invariants. Under~\eqref{eq:double} every relevant class satisfies the inverse image condition, so Lemma~\ref{lem:fullfiber} identifies the terms with the surface ones.
\end{proof}

\subsection{Sections with vanishing-cycle coefficients}\label{sub:localpoles}
\begin{proof}[Proof of Proposition~\ref{prop:vlocalpoles}]
Fix~$p$ and bound the size~$s$ by a positive integer. Section~\ref{sec:integration} gives bounded families of pushforwards. Let~$V$ be any nonzero vector bundle on~$S$ and~$n$ a sufficiently large integer, depending on~$V$ and the bound. Use the source~$T=\pi^*(V^\vee(-nA))$. For a local semistable~$E$ in the chosen range write~$[E]=[\pi_*E]$ and put
\begin{equation*}
 N([E])=\dim\Hom_X(T,E)=e(\pi_*E\otimes V(nA))\,.
\end{equation*}
This equality and the vector bundle of maps over each stack follow from uniform Serre vanishing and base change. Riemann--Roch defines~$N$ additively on all numerical types by the right hand side, with~$N(0)=0$. It is positive on the nonzero types occurring. The source itself need not have proper support.

In the finite length category of local semistables at~$p$, call a section~$T\to E$ generating if it factors through no proper subobject in this category. Write~$f_{T,v}$ for the forgetful map from generating pairs of type~$v$ to the local sheaf stack~$\mathfrak X_A(v)$. Use the exceptional pullback in~\eqref{eq:nu} and set, within the chosen size bound,
\[
 R_T=1+\sum_{v\in\Gamma_{A,p}}\nu(f_{T,v})z^v .
\]
These coefficients are Laurent polynomials in~$y$. Indeed factoring through a proper subobject is constructible by the bounded list of types and relative Quot. To impose factorization one asks that the induced map to the quotient vanish, a constructible condition by base change on strata. An automorphism fixing the section has difference from the identity with kernel containing the section, so is the identity. The same kernel argument excludes infinitesimal stabilizers. After stratification the pairs are therefore finite type algebraic spaces, with bounded constructible coefficients.

Write~$\sigma_N(z^u)=q^{N(u)}z^u$ and extend linearly over~$\Q(y)$. In the algebra truncated by size we have
\begin{equation}\label{eq:localratio}
 \sigma_N(J_{A,p})=R_T\star J_{A,p}\,.
\end{equation}
The left side counts all sections by the vector bundle formula. Each section factors through a unique least subobject~$U$ by finite length and intersection, with~$U=0$ for the zero section. It generates~$U$. Conversely any extension with this generating section on the subobject gives precisely this least subobject by intersecting it with a competing one. With both ends nonzero apply Lemma~\ref{lem:extint}, pulling back along the generating pairs at the first end. If one end is zero the extension is the identity on the other end and the twist is one. Forgetting the filtration preserves the weight by the geometric uniqueness argument of Section~\ref{sec:integration}. This proves~\eqref{eq:localratio}. In particular the proof uses the pullback of the sheaf complex to pairs throughout.

Put~$L=\log_\star J_{A,p}$ and~$R=\log_\star R_T$. Additivity of~$N$ makes~$\sigma_N$ an algebra automorphism. For series of positive size set
\[
 \exp_\star U=\sum_{i\ge0}U^{\star i}/i!,\qquad
 [U,V]_\star=U\star V-V\star U .
\]
The first sum starts with the unit. In a formal variable~$x$ put
\[
 B_j(R,L)=[x^j]\log_\star\big(\exp_\star(xR)\star\exp_\star(xL)\big).
\]
By the Baker--Campbell--Hausdorff formula~\cite[\S\S2--3]{Hof}, each~$B_j$ for~$j\ge2$ is a rational linear combination of nested brackets of length~$j$ involving both letters. Thus~\eqref{eq:localratio} gives
\begin{equation}\label{eq:localbch}
 \sigma_N(L)-L=R+\tfrac12[R,L]_\star+\sum_{j\ge3}B_j(R,L).
\end{equation}
Only finitely many terms occur at the cutoff.

Fix~$y_0\in\C^\times$. We prove by induction on size that a pole in degree~$w$ is simple and requires~$y_0^2$ to have finite order~$h$ dividing~$d(w)$. In every bracket contributing to degree~$u$ each letter has smaller size. The coefficients of~$R$ are regular, and if~$y_0^2$ has infinite order all smaller coefficients of~$L$ are regular as well. For finite order use
\[
 [z^w,z^v]_\star=(t^{\omega(w,v)}-t^{-\omega(w,v)})z^{w+v},\qquad
 \omega(w,v)=(r_w c_v-r_v c_w)\cdot H.
\]
If either input has a pole allowed by the induction, then~$h\mid\omega(w,v)$, so the multiplier vanishes at~$y_0$. With one singular input the bracket is regular. With two it has at worst a simple pole and~$h\mid d(w+v)$ by additivity of rank, Euler characteristic and intersections. Induction on bracket length now shows that every subbracket satisfies the same pole condition and any subbracket containing~$R$ is regular. This proves regularity of the right side of~\eqref{eq:localbch} at degree~$u$, including the initial size where all brackets vanish.

It follows that~$(q^{N(u)}-1)[z^u]L$ is regular, for every~$V$ and all sufficiently large~$n$. This also starts the induction. At a degree with nonzero logarithmic coefficient there is a semistable object, by taking a direct sum of contributing factors. Thus~$N(u)>0$. A pole must be simple and the order~$h$ must divide every such~$N(u)$. For a pushforward~$F$ of type~$u=(r,c,e)$ the polynomial~$e(F\otimes V(nA))$ has degree at most two. Its third difference vanishes, so divisibility propagates back to~$n=0$. Taking~$V=\OO_S$ gives~$h\mid e$. Taking the alternating sum for a finite vector bundle resolution of a point gives~$h\mid r$, since the derived tensor with a point has Euler characteristic~$r$. Such a resolution exists by repeatedly taking surjections from sums of negative twists on the smooth surface. Finally
\begin{equation*}
 e(F(D))-e(F)=c\cdot D+r\,D\cdot(D-K)/2
\end{equation*}
and~$D\cdot(D-K)/2$ is integral by Riemann--Roch. This proves the required divisibility and completes the induction. Multiplying by~$\epsilon(y)$ removes the pole at one, and~$\ell_h(y)$ has limit~$1/h^2$ there. If~$d(u)=1$, only~$y=\pm1$ can be poles in~$\C^\times$, both canceled by~$\epsilon(y)$. Since~$h\mid u$ implies~$h\mid d(u)$, the cover sum then has only its~$h=1$ term.
\end{proof}

\subsection{Ordinary curve invariants on elliptic surfaces}\label{sec:ell}
We now use the curve invariance in Proposition~\ref{prop:vintrinsic} and the change of polarization in Proposition~\ref{prop:transport} to dispense with the conditions on sections. Let $\rho:S\to C$ be a relatively minimal elliptic fibration over a smooth projective curve, with a section, all geometric fibers integral and $\chi_0>0$. Thus the generic fiber is a smooth curve of genus one and there are no exceptional curves of the first kind in the fibers. Denote the fiber class by $f$. For $u=(r,c,e)$ with $r>0$, write
\[
 p_f=\frac{f\cdot c}{r}=\frac{d_0}{r_0},\qquad
 r_0>0,\qquad \gcd(r_0,d_0)=1.
\]
Let $Y=\mathcal J_S(r_0,d_0)$ be the relatively minimal surface obtained by closing the moduli of stable bundles of rank $r_0$ and degree $d_0$ on the smooth fibers in the relative moduli space of stable fiber sheaves~\cite[\S4]{Br}. Use Bridgeland's universal kernel $\cP$ on $S\times Y$ supported on the fiber product, with the normalization specified below. Denote the projections by $p_S,p_Y$. Write $D^b(S)$ for the bounded derived category of coherent sheaves, and similarly for $Y$. Use $\mathbf L$ for left derived pullback or tensor product and $\mathbf R$ for right derived pushforward or sheaf Hom, with the shifts of Section~\ref{sub:local}. Define the integral transform $\Psi:D^b(S)\to D^b(Y)$ by
\begin{equation}\label{eq:trans}
 \Psi(E)=\mathbf R p_{Y*}
 \big(\mathbf Lp_S^*E\otimes^{\mathbf L}
 \mathbf R\mathcal H\!om(\cP,\OO_{S\times Y})[2]\big).
\end{equation}
Use the same letter on numerical types, adding the types of cohomology sheaves with alternating signs. Put $X_Y=\Tot_Y(K_Y)$ and let $f'$ be the fiber class on $Y$.

To prove Theorem~\ref{thm:ell} we establish the following more precise form of the comparison.
Under the hypotheses above, $Y$ is isomorphic to $S$ over $C$, and
\[
 u'=\Psi u=(0,\gamma,e'),\qquad f'\cdot\gamma=\gcd(r,f\cdot c).
\]
There exists a rational ample class $B_1$ on $S$ with $B_1\cdot f=1$ such that for all sufficiently large rational $n$ and any ample polarization $A'$ on $Y$,
\begin{equation}\label{eq:ell}
 \begin{aligned}
 \Om_{X,B_1+nf}(u;y)&=\Om_{X_Y,A'}(u';y),\\
 \Omega_{X,B_1+nf}(u;y)&=\Omega_{X_Y,A'}(u';y).
 \end{aligned}
\end{equation}
Clear denominators in rational polarizations and take the right sides to be zero for a noneffective curve class. For every ample $A$ on $S$, the three positive-rank functions are determined by ordinary rank-zero local DT invariants and the numerical data of the transforms and changes of polarization.

For the surface problem, Yoshioka \cite[Theorem 5.13]{YosEll} relates semistable objects for general fiber stability data to twisted semistable one-dimensional sheaves when the transformed rank vanishes. We compare the ordinary surface stacks in a bounded interval of slopes on each side of \eqref{eq:trans}. This avoids a comparison of vanishing cycles under a threefold equivalence. Only after taking the logarithm do we remove the auxiliary twist on the curve side.

To prove Theorem~\ref{thm:ell} we must also account for unstable pushforwards when $K$ has positive degree. We compare intervals of slopes wide enough to contain all contributions to the local formula, then use~\eqref{eq:twistedlog} to remove the twist.

\paragraph{The transform and the two slopes.}
The section gives fiber index one, meaning that some divisor has fiber degree one. Thus the coprimality of $r_0,d_0$ suffices for \cite[Proposition 4.2, Lemma 5.1 and Theorem 5.3]{Br}. In that reference the last entry of the Chern classes of a fiber sheaf is $c_2=-d_0$. In our convention $[\cP_\eta]=(0,r_0 f,d_0)$, where $\cP_\eta$ is the restriction over a point $\eta\in Y$. Over the geometric generic fiber the determinant identifies the moduli curve with the degree-$d_0$ Picard curve by the coprime elliptic curve classification \cite[Theorem 7 and its corollary]{Ati}. Indeed the determinant is injective on geometric points, and varying a degree-zero tensor factor makes it surjective. This is an isomorphism of smooth curves in characteristic zero. The determinant morphism descends to the generic fiber, and the section identifies the Picard curve with that fiber. Uniqueness of the relatively minimal model over $C$ now gives $Y\simeq S$ over $C$, as in \cite[Remark 4.3]{Br}.

In particular all fibers on both surfaces are integral. Their dualizing sheaves are trivial, since they are invertible of degree zero with a nonzero section. Cohomology and base change for the relative dualizing line bundle makes its evaluation from the base an isomorphism on every fiber. Thus the canonical bundles come from the base. Write $K_S\equiv\kappa f$, $K_Y\equiv\kappa f'$ and $\kappa_+=\max(0,\kappa)$.

Define the transform in the other direction by
\[
 \Phi:D^b(Y)\longrightarrow D^b(S),\qquad
 \Phi(F)=\mathbf R p_{S*}(\mathbf Lp_Y^* F\otimes^{\mathbf L}\cP).
\]
It is an equivalence of bounded derived categories of coherent sheaves. The left adjoint in \cite[\S2.3]{Br} is the inverse equivalence. With the shift in~\eqref{eq:trans}, this gives
\[
 \Phi^{-1}(E)=\Psi(E\otimes\OO_S(K_S)),\qquad
 \Psi^{-1}(F)=\Phi(F)\otimes\OO_S(K_S).
\]
We use \cite[Remark 5.4]{Br} to choose the kernel so that
\[
 \Psi(\OO_x)=Q_x[1],\qquad
 Q_x=\mathbf R\mathcal H\!om_Y(\cP|_{\{x\}\times Y},\OO_Y)[1]
\]
is given by a stable vertical sheaf $Q_x$ of cycle $r_0 f'$ for each $x\in S$. Vertical means supported in fibers. Both $\cP$ and $\mathbf R\mathcal H\!om(\cP,\OO_{S\times Y})[1]$ are sheaves flat over both factors~\cite[Lemma 5.1]{Br}. The transform in~\cite[\S6]{Br} uses this shifted dual tensored with $p_S^*\OO_S(K_S)$. Our formula~\eqref{eq:trans} omits this tensor factor and shifts once more. The restrictions $\cP_\eta$ are pure curve sheaves, stable on the smooth generic fiber. Each $Q_x$ lies on a single fiber scheme-theoretically, so $Q_x(K_Y)\simeq Q_x$. All subsheaves of $Q_x$ have cycles proportional to $f'$. Thus its stability is unchanged by changing the polarization or subtracting the intersection with a divisor from the Euler characteristic in the slope numerator.

We use the Euler form~\eqref{eq:euler} on both surfaces. The numerical group is the integral group of types used here. Indeed line bundles, the structure sheaf and a point generate every type by subtraction, and pairing with these classes detects all three coordinates. The equivalence preserves Euler forms and divisibility. For a numerical divisor $D$ and a type $w$, let $\mu_D(w)=D\cdot c_w/r_w$ when $r_w>0$. By the fiber formula for \eqref{eq:trans} and pairing with $\OO_x$,
\begin{equation}\label{eq:fmrank}
 \rk\Psi w=\chi(\cP_\eta,w)=d_0r_w-r_0 f\cdot c_w,\qquad
 \Psi w=(0,\delta,e'_w)\ \Longrightarrow\ f'\cdot\delta=r_w/r_0.
\end{equation}
For the second equality, $\chi(w,\OO_x)=r_w$ and the class of $Q_x[1]$ is $-[Q_x]$. This proves the assertion on the degree of $\gamma$.

For $w$ of positive rank and $\Psi w=(0,\delta,e'_w)$, equation~\eqref{eq:fmrank} forces $f\cdot c_w/r_w=p_f$. We will use two test classes to recover the other coordinates needed for stability.

Let $\Sigma$ be the section divisor and take a rational ample $B_1$ with $B_1\cdot f=1$. We will choose it away from finitely many equalities. In the rational numerical group put
\[
 G_0=(1,p_f\Sigma,0),\qquad
 G_1=(0,-B_1,K_S\cdot B_1),\qquad
 B_2=c_1(\Psi G_0),\qquad D_0=c_1(\Psi G_1)/r_0 .
\]
Then $\rk\Psi G_0=0$, $\rk\Psi G_1=r_0$, $B_2\cdot f'=1/r_0$ and $\chi(G_1,w)=B_1\cdot c_w$. Positivity on the integral fibers gives relative ampleness of $B_2$. Thus $B_2+T_0 f'$ is ample for some $T_0>0$. For large positive integers $m$ and rational $T>T_0$ use
\[
 D_m=D_0+B_2/(mr_0),\quad A'_T=B_2+Tf',\qquad
 \sigma(0,\delta,e')=\frac{e'-D_m\cdot\delta}{A'_T\cdot\delta}.
\]
We write $\sigma(F)=\sigma([F])$ for a pure curve sheaf $F$. Here $m$ is independent of the twist in~\eqref{eq:georeg}. For $\Psi w=(0,\delta,e'_w)$, pairing with $\Psi(G_0+mG_1)$ gives
\begin{equation}\label{eq:sigma}
 mr_0(e'_w-D_m\cdot\delta)
 =m B_1\cdot c_w-B_2\cdot\delta .
\end{equation}
With $w=-[\OO_x]$ this yields $\sigma(Q_x)=-1/(mr_0)$. With $r_w>0$, writing $\mu_{B_1}(w)=B_1\cdot c_w/r_w$, we get
\begin{equation}\label{eq:combine}
 T\sigma(\Psi w)=
 \frac{\mu_{B_1}(w)-B_2\cdot\delta/(mr_w)}
 {1+r_0 B_2\cdot\delta/(T r_w)} .
\end{equation}
We will first choose $m$, then $T$.

\paragraph{A two-sided variant of the cut.}
For a slope function $\lambda$ on surface sheaves and an interval $I=[a-L,a+L]$ of radius $L>0$ around the target slope $a$, put
\[
 \cU^\lambda_I(v)=\{F\text{ pure}:[F]=v,\quad
 a-L\le\lambda_{\min}(F)\le\lambda_{\max}(F)\le a+L\}.
\]
We use the minimum over pure quotients and maximum over nonzero subsheaves, as in Section~\ref{sub:cut}. In positive rank we can use $t^{C(v)}P(\cU_I^\lambda(v))$ in place of $D_b(v)$ in~\eqref{eq:strictprefix}, with $\lambda$ the surface slope and the prefix comparisons still made with reduced polynomials. The same holds for a curve slope $\sigma$ as above, using nonzero effective curve terms in place of the positive-rank terms, and replacing polynomial comparisons by slope comparisons. In the curve case the weight of an interval stack of class $v$ is again $t^{C(v)}$ times its ordinary weight. Here is a sufficient bound. Let $s_0$ bound the length of a filtration by pure factors in the dimension under consideration, and let $\ell\ge0$ bound the slope increase under canonical twist for each nonzero image in that dimension. One can take $L>s_0\ell$.

Indeed for the pushforward of a local semistable object each consecutive ordinary slope gap is at most $\ell$. Otherwise every map from the prefix across that gap to the canonically twisted quotient vanishes. A nonzero map between the relevant semistable factors would have image a quotient of the higher factor and, after untwisting, a subsheaf of the lower one. This contradicts the gap, so the prefix would be invariant and destabilizing. Each extreme ordinary slope therefore differs from the mean by at most $(s_0-1)\ell$.

The interval is preserved by extensions, since the lower bound is a bound on quotients and the upper bound a bound on subobjects. Split the local Harder--Narasimhan filtration after the terms strictly above the target. Its prefix inherits the upper bound by inclusion and has the lower bound by applying the gap estimate to its local factors of mean slope at least $a$. Its remainder inherits the lower bound by projection and has the upper bound by the same estimate on its factors of mean at most $a$. Thus both parts lie in the interval. This applies also to every summand of the target in the interval, using the same split value. The factorization and its inversion in Section~\ref{sec:cut} therefore give \eqref{eq:strictprefix} with the interval in place of the lower bound. In detail, the series of all objects in the interval is the ordered product of the prefix and remainder series by Lemma~\ref{lem:extint}. Denote these three series, with constant term one, by $D,H_>,L_\le$, respectively, in the truncation to tuples contributing to the fixed type. Then $D=H_>\star L_\le$. Put $G=H_>^{-1}$ for the inverse with respect to $\star$. With $\operatorname{pr}_>$ retaining terms strictly above the target, $G\star D=L_\le$ gives $G=1-\operatorname{pr}_>(G\star(D-1))$. Thus each step appends a term and tests the entire prefix. Taking the target coefficient of $G\star D$ leaves the final term untested. At the target that remainder consists of semistables.

For curves the numerator $e'-D_m\cdot\delta$ is additive and all nonzero denominators are positive. Slopes of subsheaves are discrete and bounded above since there are finitely many possible subcycles and the ordinary slopes are bounded above. Choosing successively a maximal slope subsheaf of maximal degree gives the filtration, with pure quotients since removing punctual torsion increases the numerator of a subobject. In bounded families the same upper bound is uniform. With a fixed total type this also bounds the numerical lists of filtration factors from below, so relative Quot schemes give constructibility. Equivalently the test at any fixed slope $\lambda$ is the zero-slope test for $D_m+\lambda A'_T$ of Section~\ref{sec:intrinsic}. Only finitely many subcycles $0<\delta\le\gamma$ occur, by the degree bound of Section~\ref{sub:curvechange}. Interval bounds for $\sigma$ give ordinary slope bounds after allowing the finitely many values of $D_m\cdot\delta/(A'_T\cdot\delta)$. Thus the boundedness required in the cut is preserved.

Assume for now that $\gamma$ is effective. Fix an integral ample class $A'_0$ on $Y$ and choose a rational number
\begin{equation}\label{eq:L}
 L>\max\{r\kappa_+,\,2\kappa_+ A'_0\cdot\gamma\}.
\end{equation}
Interval widths always refer to the displayed rational classes. We clear denominators only for the polynomial comparison, leaving the numerical slopes and interval radii unscaled. On $S$ use $A_n=B_1+nf$ with center $\mu_{A_n}(u)$ and radius $L$. On $Y$ use center $\sigma(u')$ and radius $L/T$. The source has $\ell=\kappa_+$ since $B_1\cdot f=1$. The target has $\ell=\kappa_+/(T-T_0)$ since $A'_T-(T-T_0)f'$ is ample. The respective length bounds are $r$ and $A'_0\cdot\gamma$, so both radii suffice when $T>2T_0$.

\subsection{Uniform control near the fiber}
Consider ordered tuples of torsion-free sheaves in the source interval with types summing to $u$. We show that for $n$ sufficiently large every term is semistable on the geometric generic fiber with slope $p_f$. For a factor $w_i$ of an ordinary slope filtration put $r_i=r_{w_i}$, $x_i=c_{w_i}/r_i-c/r$, and $\Delta(w)=c_w^2-2r_w a(w)$. Expanding the squares gives
\[
 \frac{\Delta(u)}r=\sum_i\frac{\Delta(w_i)}{r_i}-\sum_i r_i x_i^2,
 \qquad |A_n\cdot x_i|\le L,\qquad x_i^2\le L^2/A_n^2 .
\]
Bogomolov gives $\Delta(w_i)\ge0$, so $-x_i^2$ and $\Delta(w_i)$ are bounded above uniformly. Projecting $f,x_i$ onto $A_n^\perp$ and applying Cauchy--Schwarz gives
\[
 |f\cdot x_i|\le L/A_n^2+(A_n^2)^{-1/2}\sqrt{L^2/A_n^2-x_i^2}.
\]
As $A_n^2=B_1^2+2n$, discreteness forces $f\cdot x_i=0$ for large $n$. We now have $|B_1\cdot x_i|\le L$, so Hodge index bounds all coordinates of $x_i$. The possible types and their sums form a finite list independent of $n$.

For each fixed type $w$ on the list, slope semistability at $A_n$ agrees with the lexicographic test for $(\mu_f,\mu_{B_1})$ for all sufficiently large $n$. For a fixed sheaf this follows from boundedness above of subsheaf $B_1$-slopes and discreteness of fiber slopes. A transition for rank $s$ at $n>0$ requires a saturated equal-slope subsheaf $G$ of rank $i$ with $\xi=s c_1(G)-i c_w$ orthogonal to $A_n$ and $f\cdot\xi\ne0$. On a compact segment the relevant comparisons are finite by the determinant bound of Section~\ref{sec:move}. At a transition both factors are semistable. The two-factor discriminant identity and projection of $f$ onto $A_n^\perp$ give
\[
 A_n^2\le A_n^2(f\cdot\xi)^2\le-\xi^2
 \le i(s-i)\Delta(w).
\]
This makes the cutoff uniform. The first slope test is semistability on the geometric generic fiber by descent of the unique maximal destabilizer and saturation on the surface. Extensions of semistable bundles of that slope on the generic fiber remain semistable.

Conversely consider a tuple summing to $u$, generically semistable of slope $p_f$ on the fibers. To recognize the source interval it suffices to bound the $B_1$-slopes of all equal-fiber-slope saturated subsheaves above by $\mu_{B_1}(u)+L$ and of all equal-fiber-slope torsion-free quotients below by $\mu_{B_1}(u)-L$, including the terms themselves. Indeed take the lexicographic filtration of each term, maximizing $B_1$-slope and then rank among saturated subsheaves of fiber slope $p_f$, allowing the whole term. The maximum exists by boundedness and discreteness. The quotient is generically semistable of the same fiber slope. Lifting the next maximizer shows that the secondary slopes strictly decrease. Each factor is lexicographically semistable and hence semistable for some large $n$, so its discriminant is nonnegative. The endpoint tests bound its secondary slope by bounding the first and last factors. The same finite-list argument and cutoff therefore apply, proving sufficiency. Necessity follows directly from the two slope bounds at $A_n$.

For precision in selecting parameters, first allow $B_1$ to vary in a small compact neighborhood inside the ample slice $B_1\cdot f=1$, and $L$ in a compact interval strictly satisfying \eqref{eq:L}. The coordinate bounds above are uniform by negative definiteness on $B_1^\perp$ and compactness. Choose rational $B_1$ avoiding equality of $B_1$-slopes between distinct normalized first classes of all the finitely many possible partial sums. Each forbidden equality is proper on the slice, since the slice spans the numerical space. Choose rational $L$ so neither endpoint $\mu_{B_1}(u)\pm L$ is a $B_1$-slope of an integral type of rank $1,\ldots,r$. These slopes lie in a discrete grid.

\paragraph{Sheaves under the transform.}
If $E$ is torsion-free and generically fiber-semistable of slope $p_f$, then $\Psi E$ is a pure curve sheaf. Indeed its derived fibers at $\eta\in Y$ are
$\RHom_S(\cP_\eta,E)[2]$. The degree $-2$ term vanishes by torsion freeness. Thus locally the transform is a complex of bundles in degrees $-1,0$. It is generically acyclic. On a general smooth fiber, restriction of $E$ is semistable and a stable bundle of slope $p_f$ mapping to it must occur among its finitely many stable factors. For general $\eta$ there are no maps in either direction on that fiber, by the same argument for a quotient. Adjunction to the fiber and Serre duality on the surface give vanishing in both extreme degrees, and the Euler characteristic is zero by \eqref{eq:fmrank}. Here one can work on the geometric generic fiber, using \cite[\S4.3]{Br} for the moduli interpretation. The differential is therefore generically invertible. Its kernel vanishes and its cokernel is pure by depth. Moreover
\begin{equation}\label{eq:orth}
 \Hom_Y(\Psi E,Q_x)=\Hom_S(E,\OO_x[-1])=0 .
\end{equation}

Conversely, suppose that a pure curve sheaf $F$ on $Y$ has no maps to any $Q_x$. The derived fibers of $\Psi^{-1}F$ are $\RHom_Y(Q_x,F)[1]$ up to the canonical line at $x$. The group $\Ext^2_Y(Q_x,F)$ vanishes by Serre duality since $Q_x(K_Y)\simeq Q_x$. This again gives a complex of bundles in degrees $-1,0$. Its kernel vanishes since $\Hom_Y(Q_x,F)=0$ for general $x$ by purity, the two supports then having no common component. Thus the inverse is a sheaf. On the geometric generic fiber a finite-length sheaf goes under $\Phi$ to successive extensions of the bundles parametrized by its support, by flatness and restriction to the fiber. Hence the inverse has semistable generic fiber of slope $p_f$ when its rank is positive. Any torsion in it is vertical.

\subsection{Matching the intervals}
For all subcycles $0<\delta\le\gamma$ with $\delta\cdot f'=0$, we have $B_2\cdot\delta>0$. Since $D_m\cdot\delta=D_0\cdot\delta+B_2\cdot\delta/(mr_0)$ decreases strictly to $D_0\cdot\delta$, these values are nonintegral for all sufficiently large $m$, uniformly on this finite list. At such a fixed $m$ all vertical slopes stay a positive distance away from zero since their denominators are $B_2\cdot\delta$. Thus no vertical term can lie in the target interval for $T$ large. Both endpoints exceed $\sigma(Q_x)=-1/(mr_0)$ since they tend to zero.

For horizontal subcycles, meaning $\delta\cdot f'>0$, the endpoint comparisons for $\sigma$ agree exactly with the corresponding comparisons for $\mu_{B_1}$ when $m$ and then $T$ are sufficiently large. Indeed solve \eqref{eq:combine} for $\mu_{B_1}(w)$ at each endpoint $T\sigma(u')\pm L$. The thresholds tend to $\mu_{B_1}(u)\pm L$ as first $T$ and then $m$ tend to infinity. This is uniform over the finite list of $\delta$, with $r_w=r_0\delta\cdot f'$. The possible $B_1$-slopes in these ranks lie in a discrete set. Each limiting endpoint has positive distance from that set by our choice of $L$. This requires no preliminary bound on the slope of a proposed destabilizer.

We also need a one-sided estimate. If $E_2$ is a nonzero vertical sheaf on $S$ whose transform is a curve sheaf of class $\delta\le\gamma$, then $f'\cdot\delta=0$. It cannot be a point-supported $E_2$ since such sheaves transform into sheaves shifted by one. Hence
\begin{equation}\label{eq:vert}
 \sigma(\Psi E_2)=\frac{m B_1\cdot c_1(E_2)-B_2\cdot\delta}{m r_0 B_2\cdot\delta}
\end{equation}
is strictly above the upper endpoint for $m$ and then $T$ large. Indeed $B_1\cdot c_1(E_2)$ is a positive multiple of a fixed rational unit and $\delta$ lies in a finite list.

Take a source tuple in its interval and write $F=\Psi E$ for one transformed term. If $F$ violates the upper endpoint, take its first slope filtration term $F_1$. If it violates the lower endpoint, take the entire prefix $F_1$ of slopes at least the lower endpoint, possibly zero. In both cases $F_1$ has no maps to $Q_x$ by the slope inequality and stability of $Q_x$. The quotient has none by \eqref{eq:orth}. Inverting gives an exact sequence of sheaves
\[
 0\longrightarrow E_1\longrightarrow E\longrightarrow E_2\longrightarrow0 .
\]
In the upper case $E_1$ has positive rank by torsion freeness, and has fiber slope $p_f$ by \eqref{eq:fmrank}. Its $B_1$-slope is at most the allowed upper bound, a contradiction. In the lower case the quotient cannot have rank zero by \eqref{eq:vert}. If it has torsion, that torsion is vertical. Removing it preserves fiber degree and can only decrease the $B_1$-slope. The source lower bound therefore contradicts the strictly smaller slope of $F/F_1$. This proves the target interval condition.

Conversely let $F$ occur in a tuple in the target interval summing to $u'$. Its slopes exceed $\sigma(Q_x)$, so its inverse $E$ is a sheaf. Its rank is positive by the exclusion of vertical terms. Let $Z$ be its maximal torsion subsheaf. The torsion-free quotient $E/Z$ is generically fiber-semistable, so its transform is a pure curve sheaf. In the transformed triangle, $\Psi Z$ has no negative cohomology because the other two terms are sheaves. It has no positive cohomology either, since the derived fibers $\RHom_S(\cP_\eta,Z)[2]$ have none. Thus any nonzero $Z$ gives a vertical subsheaf of $F$ contradicting \eqref{eq:vert}. This proves torsion freeness. A saturated subsheaf of fiber slope $p_f$ and its nonzero quotient are generically semistable of this same slope, so their sequence transforms to a short exact sequence of pure curve sheaves. The endpoint comparisons give the two bounds on $B_1$-slopes. The uniform criterion proves the source interval condition.

\paragraph{Taking the logarithm.}
The tuple comparison works for the ordinary stack weights in \eqref{eq:strictprefix}. The integral kernels are perfect on the smooth product and the relative transforms commute with derived base change. On the loci just proved to be sheaf-valued, the relative complexes are flat sheaves by the fiberwise flatness criterion, as in \cite[\S2.4]{Br}. The inverse functors give inverse comparisons on families. Equivalently one can stratify the finite type frames so the cohomology sheaves and their transforms are flat and commute with base change. This matches ordinary weights without a multiplicativity assertion for extensions on a surface.

In particular, for a matched type $w$ in a contributing tuple and the intervals $I_S,I_Y$ centered at $\mu_{A_n}(u),\sigma(u')$ with radii $L,L/T$, respectively, the comparison reads
\[
 P\big(\cU_{I_S}^{\mu_{A_n}}(w);y\big)
 =P\big(\cU_{I_Y}^{\sigma}(\Psi w);y\big).
\]
The comparison applies to every sheaf of this type in the interval, since the other terms of a tuple can be kept fixed.

For the finitely many source partial sums, compare first the $B_1$-slopes. Strict comparisons persist in \eqref{eq:combine} for $m$ and then $T$ large. A tie means equality of the normalized first classes by our choice of $B_1$. In that case
\[
 -B_2\cdot\delta/r_w=\chi(G_0,w)/r_w=e_w/r_w+\text{a common constant}
\]
by Riemann--Roch. The term with coefficient $1/m$ in the numerator of \eqref{eq:combine} therefore orders a tie by the second Gieseker coordinate $e_w/r_w$. At fixed $m$, increasing $T$ preserves each strict order. Identical normalized types remain tied exactly. This matches both strict prefixes and equal-polynomial splittings.

Self-pairings agree by the equivalence. The skew form vanishes on the source tuples since $K_S\equiv\kappa f$ and all fiber slopes coincide, and on the target since its terms have rank zero. Consequently the two interval calculations agree term by term. The same comparison applies upon expanding every factor in the logarithm since the concatenated tuple still has total type $u$ or $u'$. For a positive integer $h$ dividing the type, repeat the tuple $h$ times before using the bounds. The numerical isomorphism preserves divisibility by \eqref{eq:fmrank} and Euler duality. Thus the two logarithmic invariants agree for the indicated source test and the twisted target test. On the latter, recenter at zero by replacing $D_m$ with $D_m+\sigma(u')A'_T$. Indeed
\[
 (D_m+\sigma(u')A'_T)\cdot\gamma=e',
 \quad\text{so}\quad D_m+\sigma(u')A'_T\in\mathcal D_{u'}.
\]
The twisted assertion of Proposition~\ref{prop:vintrinsic} identifies these logarithmic coefficients with the ordinary ones at any polarization. This proves \eqref{eq:ell}. If $\gamma$ is noneffective, the source argument alone, with $L>r\kappa_+$, would transform every contributing tuple into curve sheaves summing to $\gamma$. There are no such terms on either side.

Finally assume the three functions known at every ample class in smaller positive ranks. At $B_1+nf$ recover $J$ from $\Om$ by \eqref{eq:localDT}, since every proper product uses smaller ranks. To move to any other ample class, Proposition~\ref{prop:transport} expresses the change of slope weights and the differences between slope and Gieseker weights by finite sums of smaller-rank products. The slope weight here uses only the first slope comparison for invariant subsheaves. Conversion in smaller ranks is triangular by the same proposition. The logarithm and cover formula give the other two functions at the desired class. In rank one no smaller-rank terms occur. This proves Theorem~\ref{thm:ell}.\hfill$\square$

\paragraph{A section class in the transformed problem.}
Let $g$ be the genus of the base and assume $\gcd(r,f\cdot c)=1$. Then $f'\cdot\gamma=1$. Every such class on $Y$ has the form $[\Sigma']+j f'$ for a section $\Sigma'$ and an integer $j$. Indeed the restriction of a representing line bundle to the generic fiber has degree one. Its unique effective divisor there is a rational point, which extends to a section by properness. Subtracting this section gives a line bundle trivial on the generic fiber. A rational trivialization there leaves a vertical divisor and each fiber is integral.

Every section has square $-\chi_0$. Indeed we have seen that the relative dualizing bundle is the pullback of a line bundle $\mathcal L$ on the base. For the fibration $\rho_Y:Y\to C$, relative duality gives $R^1\rho_{Y*}\OO_Y=\mathcal L^\vee$. Leray and Riemann--Roch give $\deg\mathcal L=\chi_0$, and adjunction gives the asserted square. Euler invariance now yields
\[
 C(u)=-\gamma^2=\chi_0-2j .
\]
An effective cycle of fiber degree one consists of one section and whole fibers, so $j<0$ forces vanishing. For $j=0$ the section is unique, since distinct integral curves have nonnegative intersection and $\chi_0>0$. It admits no effective decomposition. Any pure sheaf of this cycle is a line bundle on the section, by purity and generic length one. Every field on it gives a stable local object. Integration over the full inverse image by Lemma~\ref{lem:fullfiber} and the Picard stack of the section give, for $n$ as in Theorem~\ref{thm:ell},
\[
 \Omega_{X,B_1+nf}(u;y)=\Om_{X,B_1+nf}(u;y)=
 \begin{cases}
 0 & C(u)>\chi_0,\\
 t^{\chi_0-1}(1-y)^{2g} & C(u)=\chi_0 .
 \end{cases}
\]
For example, when $\chi_0$ is even, take $u=(2,[\Sigma],\chi_0/2+1-g)$ with $\Sigma$ a section of $S$. Then $K_S\cdot\Sigma=2g-2+\chi_0$ and $\Sigma^2=-\chi_0$, giving $C(u)=\chi_0$. This is an explicit positive-rank value obtained from an ordinary curve invariant.

The assumption of integral fibers ensures that positivity of fiber degree gives relative ampleness and that the stability test on $Q_x$ is unaffected by twists. The proof makes no assertion for fibrations without a section or with reducible fibers. For a general surface the remaining question is how to replace the incidences in Theorem~\ref{thm:geo} by ordinary curve and rank-one invariants.

\section{Finite-field reconstruction}\label{sec:field}
We now prove Theorem~\ref{thm:reconstruction}. The arithmetic starts with the surface stacks in~\eqref{eq:strictprefix}. No comparison of vanishing cycles across characteristics is needed. Fix a surface input $\cU_b(v)$ and a presentation $[Y/\GL_a]$ as in Section~\ref{sec:intro}. For a finite extension $\F_Q$ of the residue field, the frame count is
\[
 \#Y(\F_Q)=|\GL_a(\F_Q)|\,m_{b,v}(Q),
 \qquad |\GL_a(\F_Q)|=\prod_{i=0}^{a-1}(Q^a-Q^i).
\]
The question is how to choose $Q$ so that this one integer determines the weight polynomial of $Y$.

\subsection{Choosing the extension before counting}\label{sub:arith}\label{sec:proof}

Fix a prime power~$q_0$. For a separated scheme~$Y$ of finite type over~$\F_{q_0}$, define
\begin{equation}\label{eq:zeta}
 Z_Y(T)=\exp\left(\sum_{m\ge1}\#Y(\F_{q_0^m})\frac{T^m}{m}\right)
       =\prod_{\alpha}(1-\alpha T)^{-c_\alpha}\,.
\end{equation}
The product uses the distinct nonzero reciprocal roots and poles after cancellation. Thus~$c_\alpha\in\Z$ is positive for a pole. Rationality, the trace formula and Deligne's theorem on weights give a finite Galois-invariant signed list of algebraic integers. Each~$\alpha$ has a weight~$\wt(\alpha)=i\in\{0,\ldots,2\dim Y\}$, meaning that all Galois conjugates in~$\C$ have absolute value~$q_0^{i/2}$~\cite[\S8.2]{Nic}. Define the total degree and the weight polynomial by
\begin{equation*}
 b(Y)=\sum_\alpha |c_\alpha|,\qquad
 P(Y;y)=\sum_\alpha c_\alpha y^{\wt(\alpha)}\,.
\end{equation*}
Write~$Y_m=Y\times_{\F_{q_0}}\F_{q_0^m}$. Its list is obtained by raising each~$\alpha$ to the~$m$-th power and collecting multiplicities. Distinct weights cannot merge, so~$P(Y_m;y)=P(Y;y)$.

\begin{prop}[A single extension]\label{prop:vsingle}
Let~$B\ge1$ and~$w\ge0$ be integers. There are computable integers~$L\mid n$, both positive and depending only on~$q_0,B,w$, such that for all~$Y,Y'$ with total degree at most~$B$ and weights at most~$w$, the following are equivalent.
\begin{enumerate}
 \item $\#Y(\F_{q_0^n})=\#Y'(\F_{q_0^n})$.
 \item $Z_{Y_L}(T)=Z_{Y'_L}(T)$.
 \item $Z_{Y_m}(T)=Z_{Y'_m}(T)$ for some~$m\ge1$.
\end{enumerate}
One count over~$\F_{q_0^n}$ determines~$Z_{Y_L}$, $Z_{Y_n}$ and~$P(Y;y)$ by a finite procedure. For an absolute constant $c_*>0$ one can take $\log n\le c_* B^2(1+w\log q_0)$.
\end{prop}

The bound controls the number of bits of the extension degree. The field, the list of candidates and the count itself may be very large. Two rational points and a single point of degree two become isomorphic after a quadratic extension, so the original zeta function is outside this conclusion.

Chen~\cite[Theorem 1.5]{Chen} studies isogeny detection for abelian varieties from one count under a height hypothesis. Here the extension is chosen simultaneously for all zeta functions with the given bounds. We recover a zeta function after base change.

To choose the extension in Proposition~\ref{prop:vsingle}, we first enumerate the possible reciprocal roots and poles. After a common base change of degree $L$, distinct collected lists give different counts for all but a bounded number of extension degrees over $\F_{q_0^L}$. This estimate is a special case of the method of zeros of exponential sums~\cite[\S2, Lemma 2]{PS}. We give a proof using polynomials.

\paragraph{Candidate lists and a common power.}
Fix~$q_0,B,w$ as in Proposition~\ref{prop:vsingle}. Let~$\mathcal C$ consist of all Galois-invariant signed lists~$(\alpha,c_\alpha)$ as in~\eqref{eq:zeta} with~$\sum_\alpha|c_\alpha|\le B$ and~$0\le\wt(\alpha)\le w$, including lists unrealized by schemes. Here the bases are distinct nonzero algebraic integers, and the multiplicities satisfy
\[
 c_\alpha\in\Z\setminus\{0\},\qquad c_{\sigma\alpha}=c_\alpha
 \quad\big(\sigma\in\operatorname{Gal}(\overline{\Q}/\Q)\big).
\]
The empty list is allowed. The two monic polynomials
\begin{equation*}
 \prod_{c_\alpha>0}(X-\alpha)^{c_\alpha}\,,\qquad
 \prod_{c_\alpha<0}(X-\alpha)^{-c_\alpha}
\end{equation*}
have integral coefficients by Galois invariance and integrality of the roots. Their degrees sum to at most~$B$, so each~$\alpha$ has degree at most~$B$. In degree~$d$ the coefficient of~$X^{d-i}$ for~$1\le i\le d$ is bounded in absolute value by~$\binom di q_0^{wi/2}$. Enumerating these polynomials, removing common factors, excluding zero roots and testing the conjugate absolute values by real algebraic arithmetic gives a finite list. In particular
\begin{equation}\label{eq:size}
 \log|\mathcal C|=O\big(B^2(1+w\log q_0)\big)\,.
\end{equation}
Indeed there are at most~$(B+1)^2$ degree pairs and at most~$B$ free coefficients, each of bit length~$O(B(1+w\log q_0))$.

Use the prime~$\ell=2$ for odd~$q_0$ and~$\ell=3$ for even~$q_0$. Embed the candidate numbers in~$\overline{\Q}_\ell$, with valuation normalized by~$\nu(\ell)=1$, $\nu(0)=+\infty$ and absolute value~$|a|_\ell=\ell^{-\nu(a)}$. Writing $\LCM$ for least common multiple, put
\begin{equation}\label{eq:power}
 \eta=1+\left\lceil\frac{2B}{\ell-1}\right\rceil,\qquad
 L=\ell^{\lceil\log_\ell B\rceil+\eta-1}
       \LCM_{1\le f\le B}(\ell^f-1)\,.
\end{equation}
Every~$\alpha$ is an~$\ell$-adic unit since both~$\alpha$ and its complex conjugate are integral and their product is a power of~$q_0$. The residue degree and ramification index of~$\Q_\ell(\alpha)/\Q_\ell$ are at most~$B$. Raising~$\alpha$ to the least common multiple in~\eqref{eq:power} therefore gives a number differing from one by an element of valuation at least~$1/B$. The binomial theorem gives
\begin{equation*}
 \nu((1+x)^\ell-1)\ge\min\{\ell\nu(x),1+\nu(x)\}\qquad(\nu(x)>0)\,.
\end{equation*}
The first~$\lceil\log_\ell B\rceil$ iterations reach valuation at least one and each remaining iteration gains at least one. Thus~$\nu(\alpha^L-1)\ge\eta$.

\paragraph{A bound for exceptional degrees.}
\begin{lem}\label{lem:zero}
Suppose~$1\le s\le2B$ and~$\lambda_1,\ldots,\lambda_s\in\overline{\Q}_\ell$ are distinct with~$\nu(\lambda_i-1)\ge\eta$. For coefficients~$c_i\in\overline{\Q}_\ell$ not all zero, the sum~$\sum_{i=1}^s c_i\lambda_i^k$ has at most~$s-1$ distinct positive integer zeros~$k$.
\end{lem}
\begin{proof}
Set~$x_i=\lambda_i-1$, $d_j=\sum_i c_i x_i^j$ for~$j\ge0$ (with $x_i^0=1$) and~$M=\max_{0\le j<s}|d_j|_\ell>0$, the last inequality by the Vandermonde determinant. The recurrence with characteristic polynomial~$\prod_i(X-x_i)$ gives
\begin{equation*}
 |d_j|_\ell\le M\ell^{-\eta(j-s+1)}\qquad (j\ge s)\,.
\end{equation*}
Indeed the coefficient multiplying~$d_{j-i}$ has valuation at least~$\eta i$ for~$1\le i\le s$, so induction gives the bound. For~$j\ge s$ we have~$j/(j-s+1)\le s\le2B<\eta(\ell-1)$, so~$\nu(j!)\le j/(\ell-1)<\eta(j-s+1)$. Consequently every coefficient of
\[
 d_j\binom Xj=\frac{d_j}{j!}\prod_{a=0}^{j-1}(X-a)
 \qquad(j\ge s)
\]
has $\ell$-adic absolute value strictly less than~$M$.

Assume there are distinct positive zeros $k_1,\ldots,k_s$. Put $m=\max_i k_i\ge s$. By the binomial theorem,
\[
 \sum_{j=0}^m d_j\binom{k_i}j=\sum_{a=1}^s c_a\lambda_a^{k_i}=0.
\]
Thus $\sum_{j=0}^m d_j\binom Xj$ vanishes at every $k_i$. Reduce modulo~$\prod_i(X-k_i)$. The terms with~$j<s$ are unchanged and their sum has maximum coefficient norm~$\max_{j<s}|d_j/j!|_\ell\ge M$. This follows since the monic falling factorials and ordinary monomials are related by a unit triangular integral matrix with integral inverse. Division by a monic integral polynomial cannot increase the maximum coefficient norm of the remainder. The tail therefore cannot cancel the first~$s$ terms, a contradiction.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:vsingle}]
For each candidate, let~$\lambda$ run over the distinct values of~$\alpha^L$. Form the list of pairs~$(\lambda,d_\lambda)$ with nonzero coefficient and its power sums
\begin{equation*}
 d_\lambda=\sum_{\alpha^L=\lambda}c_\alpha\,,\qquad
 S(k)=\sum_\lambda d_\lambda\lambda^k=\sum_\alpha c_\alpha\alpha^{Lk}
 \qquad(k\ge1)\,.
\end{equation*}
To compare lists by integer arithmetic, form the two monic polynomials above with each root replaced by its $L$-th power. Their coefficients follow from the original power sums by Newton's identities. Dividing both by their monic greatest common divisor gives a unique polynomial pair for the collected list.

Let~$N$ count unordered pairs of distinct resulting lists. For each pair the difference of the power sums has at most~$2B$ bases and some nonzero coefficient. By Lemma~\ref{lem:zero} at most~$(2B-1)N$ indices give a coincidence for some pair. Search
\begin{equation*}
 1\le k\le (2B-1)N+1
\end{equation*}
for an index where all sums are distinct, and take~$n=Lk$. The tests use only integer power sums of the candidate polynomials, computable by Newton identities. The choice therefore precedes all point counts. For a scheme~$Y$, the sum~$S(k)$ is exactly~$\#Y(\F_{q_0^{Lk}})$ by~\eqref{eq:zeta}. Matching this count identifies the collected list, hence~$Z_{Y_L}$, every further base change and the unchanged weight polynomial. If two original zeta functions agree after some extension of degree~$m$, then their counts agree in every degree~$Lmj$ for~$j\ge1$. Distinct collected lists would contradict Lemma~\ref{lem:zero}. This proves all equivalences. Finally~$\log L=O(B^2)$ by bounding the least common multiple by the product, and~\eqref{eq:size} bounds~$\log k$.
\end{proof}

\paragraph{A necessary cost of uniformity.}
Even if one asks only for~$P(Y;y)$, a single degree~$n$ working for the entire class in Proposition~\ref{prop:vsingle} must satisfy
\begin{equation*}
 \LCM(1,2,\ldots,B)\mid n\,.
\end{equation*}
Indeed compare the empty scheme with~$\Spec\F_{q_0^d}$ for each~$1\le d\le B$. The latter has zeta function~$(1-T^d)^{-1}$ and weight polynomial~$d$, yet has zero points in degree~$n$ unless~$d\mid n$. For weight bound zero this least common multiple suffices. Indeed a weight-zero list has point count at most~$B$ in every degree. Any~$B+1$ distinct geometric points would all be defined over a common finite extension, a contradiction. The reduced scheme is therefore finite. All its Frobenius orbits have length at most~$B$ and the given degree splits them. This obstruction concerns a universal choice of degree. A specified finite list can admit much smaller choices.

\subsection{Reconstruction of surface stack weights}\label{sec:frames}
The equality of weights in~\eqref{eq:good} holds on a dense open for the usual semistable stacks, as follows. Write~$Y_u$ for the scheme of framed semistable sheaves of type~$u$ and~$h=P_u(j)$ for its frame size. We construct~$Y_u$ as an open and closed part of an open subscheme of a relative Quot scheme.

\begin{prop}[Surface stacks]\label{prop:vframes}
Fix a smooth connected projective complex surface~$S$, an integral ample divisor~$A$ and a finite list of nonzero types of support dimension one or two. Spread the surface, the polarization, representatives of the divisor classes and the framed presentations above over a finitely generated integral subring of~$\C$. After enlarging this ring if necessary, there is a nonempty open of the base such that, at any closed point of this open with residue field~$\F_{q_0}$, a common extension degree~$n$ can be chosen before counting. Given this reduction and bounds on the equations of affine pieces of the framed schemes, one mass~$m_u(q_0^n)$ per type determines all the corresponding~$P(\M(u);y)$.
\end{prop}

The good open depends on the family. Smooth reduction of~$S$ alone does not ensure membership. We use the constructibility theorem of Nicaise~\cite[Theorem 8.12]{Nic} to obtain the comparison on an open set. The result recovers the signed dimension at each weight. In general it does not separate cohomological degrees or the two Hodge indices.

\begin{proof}[Proof of Proposition~\ref{prop:vframes}]
\emph{The frame.}
Write~$R_0\subset\C$ for the integral ring of definition. After enlarging~$R_0$ and shrinking~$\Spec R_0$ we have a smooth projective family $\mathcal S\to\Spec R_0$ with geometrically integral fibers and a relatively very ample multiple $aA$ of the polarization. The numerical type fixes the Hilbert polynomial by surface Riemann--Roch. For a fixed polynomial, geometric semistability bounds the maximal slope. Mixed-characteristic boundedness~\cite[Definition 4.3 and Theorem 4.4]{Lan} therefore gives a uniform twist~$jA$ making every sheaf generated with higher cohomology zero. Take $a\mid j$ and $j$ large enough that $h=P_u(j)>0$. Use the relative Quot scheme parametrizing base-flat quotients on $\mathcal S$ with Hilbert polynomial $n\mapsto P_u(an)$ for $aA$. We take the locus of quotients
\begin{equation*}
 \OO(-jA)^{\oplus h}\twoheadrightarrow F
\end{equation*}
for which $F$ is pure and geometrically semistable and the induced map on each fiber over a field $k$ is a frame
\[
 \iota:k^h\xrightarrow{\sim}H^0(F(jA)).
\] Purity and geometric semistability are open in this flat family by~\cite[proof of Proposition 2.5, Theorem 6.11 and Example 6.19]{HFJ}, using the zero section and zero pair parameter for semistability. On this open the direct image of~$F(jA)$ is locally free of rank~$h$ and commutes with base change by higher cohomology vanishing. The basis condition is the open locus where the induced map from the trivial bundle of rank~$h$ is invertible.

\emph{The numerical class.}
Let~$L_c$ be the spread of a line bundle of class~$c$, and put~$D=\det(F)\otimes L_c^{-1}$. The kernel of the universal quotient is flat over the parameter scheme and locally free on fibers. Indeed a pure sheaf of positive dimension on a smooth surface has projective dimension at most one by depth at closed points. Thus the kernel $\mathcal K$ is locally free by the fiber criterion. We have a determinant compatible with base change,
\[
 \det(F)=\OO(-hjA)\otimes(\det\mathcal K)^{-1}.
\] In additive intersection notation, the Hodge index theorem gives
\begin{equation}\label{eq:dettest}
 D\equiv0\quad\Longleftrightarrow\quad
 D\cdot A=0\quad\text{and}\quad D^2=0\,.
\end{equation}
Each equality on the right defines an open and closed locus. By Riemann--Roch,
\begin{align*}
 D\cdot A&=e(D\otimes\OO(A))-e(D)-e(\OO(A))+e(\OO)\,,\\
 D^2&=e(D)+e(D^{-1})-2e(\OO)\,.
\end{align*}
The Euler characteristics on the right are locally constant in flat families. This argument still works at a jump of the Picard number. The resulting quasi-projective scheme~$Y=Y_u$ presents the stack as~$[Y/\GL_h]$ on every fiber, since the frames form a general linear torsor. Over any finite residue extension~$k$,
\begin{equation}\label{eq:mass}
 \#Y(k)=|\GL_h(k)|\,m_u(|k|),\qquad
 |\GL_h(k)|=\prod_{i=0}^{h-1}(|k|^h-|k|^i)\,.
\end{equation}
Indeed every vector space over~$k$ has a basis and the automorphism group acts freely on the frames by generation.

\emph{The good open.}
By Nicaise~\cite[\S\S8.1--8.2, Definition 8.1 and Theorem 8.12]{Nic} the fiber polynomial of a separated finite type morphism over a noetherian base is constructible and compatible with base change. Over~$\C$ this is the polynomial~$P(Y;y)$ of Section~\ref{sub:common}, obtained by giving the same variable to both Hodge indices. Over a finite field it is the signed polynomial of Section~\ref{sub:arith}. Indeed cancellation in the trace formula takes place within each weight. The level set of the generic polynomial contains a dense open. The embedding~$R_0\subset\C$ factors through the fraction field, so this polynomial is the complex one. Intersect these opens for the finite list of frames.

\emph{A bound before counting.}
Stratify each framed scheme over the chosen finite field into finitely many affine locally closed pieces, represented as closed affine schemes by adding variables for inverses on principal opens. For a piece in affine~$N$-space given by~$r$ equations of degrees at most~$d$, with~$N,r,d\ge1$, Wan and Zhang~\cite[Theorem 1.1.2]{WZ} bound the sum of compactly supported Betti numbers, taken in \'etale cohomology with~$\Q_\ell$-coefficients for~$\ell\nmid q_0$, by
\begin{equation*}
 3^r\binom{N+r-1}{r-1}(2d+1)^N\,.
\end{equation*}
One may pad the presentation with a dummy variable constrained to be zero. The trace formula bounds the reduced total zeta degree by the Betti sum. Write $I_u$ for the index set of pieces in $Y_u$ and $b_i$ for the displayed bound for a piece $i\in I_u$ of ambient dimension $N_i$. By additivity of counts and the weight bound for each piece we may take
\[
 B=\max\Big(\{1\}\cup\Big\{\sum_{i\in I_u} b_i:u\text{ in the list}\Big\}\Big),
 \qquad w=\max\big(\{0\}\cup\{2N_i:i\in I_u\text{ for some }u\}\big).
\] Proposition~\ref{prop:vsingle} now chooses one field~$k=\F_{q_0^n}$ for all frames. Multiply each mass by~$|\GL_h(k)|$ as in~\eqref{eq:mass}. The resulting count determines~$P(Y_u;y)$ on the good open. Division by~$P(\GL_h;y)=\prod_{i=0}^{h-1}(y^{2h}-y^{2i})$ gives~$P(\M(u);y)$.
\end{proof}

The good-open assertion by itself does not specify a good prime. Removing nilpotents changes neither point counts nor weights. To verify the comparison at a given prime one can supply finite cut-and-paste decompositions of the generic frames into signed sums of smooth projective varieties, with the isomorphisms of pieces and smooth projective models extending over the chosen base open. Such decompositions exist after shrinking by characteristic-zero resolution, compactification and induction on dimension, as in~\cite[Lemma 6.1.1]{Katz}. Smooth proper base change and purity then verify comparison there. For the split del Pezzo families in Section~\ref{sec:pairs}, we will instead compare all fibers at once by means of smooth proper moduli spaces of pairs.

\subsection{Successive extensions of one good reduction}\label{sub:moments}\label{sub:hodge}
Proposition~\ref{prop:vsingle} trades extension degree for the number of observations. If several counts are available, a different calculation avoids the search over all candidate zeta functions. Fix the same good reduction over $\F_{q_0}$ throughout. For a spread with the frame presentation and weight comparison of~\eqref{eq:good}, write $\mathcal B=[Y/\GL_h]$ for its chosen finite-field fiber and $\mathcal B_\C$ for its complex fiber. For $n\ge1$ put $Q_n=q_0^n$, let $m_n$ be its mass over $\F_{Q_n}$ and set
\[
 N_n^{\rm fr}=|\GL_h(\F_{Q_n})|m_n=\#Y(\F_{Q_n}).
\] We give an alternative which can be useful when the frame has many more cohomology classes than the stack requires.

\begin{prop}\label{prop:traces}
Assume $Y\ne\varnothing$ over $\F_{q_0}$. Fix an integer $k\ge1$ and put $D_k(x)=\prod_{j=1}^k(1-x^j)$. Here $b$ is a normalizing exponent, independent of the slope cutoff. Use either of the following hypotheses on geometric sheaves of this fiber.
\begin{enumerate}
 \item Every decomposition $E=\bigoplus_{i=1}^j E_i$ with $E_i\ne0$ satisfies $j\le k\le h$. Take $b=h^2$.
 \item The sheaves are semistable of a fixed reduced polynomial. Their geometric Jordan--H\"older length is at most $k$, meaning that any filtration $0=E_0\subsetneq\cdots\subsetneq E_j=E$ with stable factors of that polynomial has $j\le k$. Take $b=k^2$.
\end{enumerate}
In either case the normalized observation
\[
 N_n=Q_n^b D_k(Q_n^{-1})m_n=\sum_\lambda c_\lambda\lambda^n
\]
is an integer for every $n\ge1$. The right side is a finite sum over distinct nonzero algebraic integers with signed integral multiplicities. The weights in the sense of~\eqref{eq:zeta} lie between zero and $2(b+\dim Y-h^2)$, and
\[
 \sum_\lambda c_\lambda y^{\wt(\lambda)}
 =y^{2b}D_k(y^{-2})P(\mathcal B_\C;y)
\]
for the corresponding complex stack.
\end{prop}
\begin{proof}
Write $Q=Q_n$. For $E\in\mathcal B(\F_Q)$ put $A_E=\End(E)$, $a=\dim_{\F_Q}A_E$ and let $R_E$ denote its Jacobson radical. By the structure theorem for semisimple algebras and the finite division ring theorem,
\[
 A_E/R_E\simeq\prod_i M_{r_i}(\F_{Q^{f_i}}),\qquad
 \dim_{\F_Q}R_E=a-\sum_i f_i r_i^2,
\]
where $M_r$ denotes a full $r$ by $r$ matrix algebra. Over an algebraic closure the quotient has $f_i$ matrix factors of size $r_i$ for each $i$. Lifting their diagonal idempotents through the nilpotent radical decomposes the geometric sheaf into $\sum_i r_if_i$ nonzero summands. This number is at most $k$ in either case, by additivity of length in the second. Lifting units gives
\[
 |\Aut(E)|=Q^a B_E(Q^{-1}),\qquad
 B_E(x)=\prod_i\prod_{j=1}^{r_i}(1-x^{jf_i}).
\]
The multiplicity of a primitive $l$th root in $B_E$ is $\sum_i\lfloor r_i\gcd(l,f_i)/l\rfloor\le\lfloor k/l\rfloor$, so $B_E$ divides $D_k$ in $\Z[x]$. Hence $N_n\in\Z[1/Q]$. For $b=h^2$ and $k\le h$ the expression
\[
 N_n=\#Y(\F_Q)\prod_{j=k+1}^h(1-Q^{-j})^{-1}
\]
is integral also at the residue characteristic, since $Q^j-1$ is a unit there.

In the second case take the inverse image $U$ of the product of upper unitriangular groups in the geometric semisimple quotient. Its kernel over this product consists of $1$ plus the geometric radical. Thus $U$ is connected unipotent with
\[
 \dim U=a-\sum_i f_i r_i^2+\sum_i f_i\binom{r_i}{2}=a-\deg B_E.
\] The group preserves a Jordan--H\"older filtration and acts trivially on its factors. Indeed, for a simple subobject $L$ in the fixed reduced polynomial category, the action on $\Hom(L,E)$ has a nonzero fixed vector by triangularization. Repeat in the quotient. Subtracting the identity embeds the group in the space of endomorphisms strictly lowering the filtration. For length $j$ this space has dimension at most $\binom j2$, by restriction to the penultimate step, since the kernel is $\Hom(E/E_{j-1},E_{j-1})$, of dimension at most $j-1$ by simplicity of the factors. Thus $a-\deg B_E\le\binom k2$. The exponent $k^2-a-\deg D_k+\deg B_E$ is nonnegative, which proves termwise integrality after clearing the powers of $Q$.

\emph{Finiteness of the exponential sum.}
Write $D_k(x)/D_h(x)=\sum_{i\ge0}u_i x^i$. The $u_i$ are integers of growth $O_{h,k}((1+i)^h)$ by geometric expansion of each inverse factor. Expand
\[
 N_n=Q_n^{b-h^2}\#Y(\F_{Q_n})\,D_k(Q_n^{-1})/D_h(Q_n^{-1})
\]
in powers of $Q_n^{-1}$ using~\eqref{eq:zeta}. Let $d_\alpha$ denote the signed multiplicities of $Y$ in~\eqref{eq:zeta}. Collect equal bases by setting
\[
 c_\lambda=\sum_{\substack{i\ge0,\ \alpha\\
                 \alpha q_0^{b-h^2-i}=\lambda}} u_i d_\alpha,
 \qquad N_n=\sum_{\lambda:\,c_\lambda\ne0}c_\lambda\lambda^n.
\]
Each coefficient is a finite sum. Polynomial growth of $u_i$ gives $\sum_\lambda|c_\lambda\lambda|<\infty$, and only finitely many bases lie outside any neighborhood of zero.

Suppose there are infinitely many bases with nonzero coefficients. Choose $m$ so that the product $\delta$ of the $m$ largest absolute values is below one. Apply the Cauchy--Binet identity to finite partial sums and pass to the limit to obtain the Hankel determinants
\[
 H_m(n)=\det(N_{n+i+j})_{0\le i,j<m}
       =\sum_{|I|=m}\prod_{\lambda\in I}(c_\lambda\lambda^n)
                  \prod_{\{\lambda,\mu\}\subset I}(\lambda-\mu)^2,
\]
where $I$ ranges over subsets of the bases. The squared Vandermonde factors are at most $C_m=(1+2\sup_\lambda|\lambda|)^{m(m-1)}$ in absolute value. This justifies absolute convergence and gives
\[
 |H_m(n)|\le C_m\delta^{n-1}\left(\sum_\lambda|c_\lambda\lambda|\right)^m
\]
for every $n\ge1$. Thus $H_m(n)$ vanishes eventually by integrality. Take the least such $m$. If $m=1$ the sequence is eventually zero. Otherwise, with $r=m-1$, the adjacent minor identity with $H_0=1$ gives, for all sufficiently large $n$,
\[
 H_r(n)H_r(n+2)-H_r(n+1)^2=H_{r+1}(n)H_{r-1}(n+2)=0.
\]
A zero of $H_r$ there would force every subsequent value to vanish, contradicting minimality. Thus the first $r$ columns of the order-$m$ matrix are independent and span the last. In other words,
\[
 N_{n+r+i}=\sum_{j=0}^{r-1}a_j(n)N_{n+j+i}\qquad(0\le i\le r).
\]
The systems at $n$ and $n+1$ overlap in $r$ rows with determinant $H_r(n+1)\ne0$. Hence each $a_j(n)$ is constant on the tail.

Thus $\sum_{n\ge1}N_nT^{n-1}$ is rational. Near zero it equals $\sum_\lambda c_\lambda\lambda/(1-\lambda T)$, which converges normally away from the indicated poles. Every base gives a genuine pole, contradicting infinitude. The series is therefore rational in all cases. At each finite place it converges in the open unit disk by integrality. No pole lies there, so the bases are algebraic integers. For each contributing pair $(\alpha,i)$ one has $\wt(\lambda)=\wt(\alpha)+2(b-h^2-i)\le 2(b+\dim Y-h^2)$. A negative weight would give a nonzero algebraic integer with absolute norm less than one. Equal bases have equal weight. Summing by weight in the expansion, a formal series in $y^{-1}$ bounded above in degree, now gives the asserted identity.
\end{proof}

\paragraph{Recovering the weights.}
Write $N_n$ for either sequence ($N_n^{\rm fr}$ or the normalized observations) and suppose that $B$ bounds $\sum_\lambda|c_\lambda|$ and $w$ bounds the weights. For the frame sequence the preceding presentation bounds suffice. They also give a bound after normalization. Indeed let $B_{\rm fr}$ bound $\sum_\alpha|d_\alpha|$ for the frame, and take an integer $d_Y\ge\dim Y$, for example the largest ambient dimension in the affine presentation. Put $M=b+d_Y-h^2$. For every pair $(\alpha,i)$ contributing to a base $\lambda$ of nonzero collected multiplicity, Proposition~\ref{prop:traces} gives
\[
 0\le\wt(\lambda)=\wt(\alpha)+2(b-h^2-i)\le 2(M-i).
\]
Thus no $i>M$ contributes, even when several pairs give the same base. By the triangle inequality one may take
\begin{equation}\label{eq:normalizedbound}
 B=B_{\rm fr}\sum_{i=0}^{M}|u_i|,
 \qquad w=2\max\{M,0\}
\end{equation}
for the normalized observations, with an empty sum interpreted as zero. Truncating $D_k/D_h$ computes this bound. A sharper bound, when available, reduces the number of counts.

Write
\[
 Z(T)=\exp\left(\sum_{n\ge1}N_nT^n/n\right)=U(T)/V(T)
\]
in lowest terms with constant coefficients one. Given degree bounds $a,p$ for $U,V$, the first $a+p$ observations suffice~\cite[p.~2]{LW}. Write $[T^j]$ for the coefficient of $T^j$. Compute $Z$ to that order and solve $[T^j](VZ)=0$ for $a<j\le a+p$, then truncate $VZ$ at $a$. Cross multiplication shows uniqueness since the difference numerator has degree at most $a+p$ and vanishes to higher order. Taking $a=p=B$ uses $2B$ observations. If $\delta=\deg V-\deg U$ is known, take $a=\lfloor(B-\delta)/2\rfloor$, $p=\lfloor(B+\delta)/2\rfloor$ and use at most $B$. With a bound $s\ge1$ on the number of distinct bases, apply the same argument to $Z'/Z=\sum_{n\ge1}N_nT^{n-1}$ with degrees $s-1,s$, using $2s$ observations.

For each of $U,V$, starting with $J$ equal to that polynomial, remove in descending order $i=w,\ldots,0$ the factor with constant coefficient one
\[
 G_i(T)=\gcd\big(J(T),(q_0^i T)^{\deg J}J(1/(q_0^i T))\big).
\]
Replace $J$ by $J/G_i$ after each step. The polynomials $U,V$ have rational coefficients by the reconstruction, so complex conjugation preserves their roots with multiplicity. A match pairs bases with product $q_0^i$. Both have weight $i$ since no greater weight remains. Every such base matches its complex conjugate with equal multiplicity. The degree removed from $V$ minus that from $U$ is the signed multiplicity. For the logarithmic derivative, write $Z'/Z=L/J_0$ in lowest terms. The roots of $J_0$ are simple. Start with $J=J_0$ and perform the same extraction. The sum of $-L(\xi)/J_0'(\xi)$ over roots $\xi$ of $G_i$ gives this same multiplicity by residues. It is the trace of multiplication by $-L/J_0'$ modulo $G_i$, computable by rational arithmetic. Finally undo the chosen normalization.

A closed point of degree $B$ and the empty scheme agree for the first $B-1$ observations. Thus even these procedures need an independent bound. None chooses a good reduction.

\paragraph{When the two Hodge indices can be separated.}
For a complex variety~$Y$ and indeterminates~$U,V$ write
\begin{equation*}
 E(Y;U,V)=\sum_{i,a,b\ge0}(-1)^i h^{a,b}(\Gr^W_{a+b}H^i_c(Y,\Q))U^aV^b
\end{equation*}
for its Hodge--Deligne polynomial. Here~$h^{a,b}$ is the dimension of the indicated Hodge summand. Extend~$E$ to a framed quotient by dividing by~$E(\GL_h;U,V)=\prod_{j=0}^{h-1}((UV)^h-(UV)^j)$. We give a sufficient extra hypothesis for recovering this refinement.

Let~$p_0$ be the residue characteristic and choose a valuation~$\nu_{p_0}$ of~$\overline{\Q}$ with~$\nu_{p_0}(p_0)=1$. For each reciprocal root or pole~$\alpha$ of the zeta function over~$\F_Q$ define the normalized slope $s_\alpha$. For the scheme $Y$ with this zeta function put
\begin{equation}\label{eq:slopeweight}
 s_\alpha=\frac{\nu_{p_0}(\alpha)}{\nu_{p_0}(Q)},\qquad
 E_{\rm sl}(Y;U,V)=\sum_\alpha c_\alpha U^{s_\alpha}V^{\wt(\alpha)-s_\alpha}.
\end{equation}
The exponents are rational and nonnegative, since $\alpha\bar\alpha=Q^{\wt(\alpha)}$ and both factors are integral. Proposition~\ref{prop:vsingle} supplies the zeta function after taking $Q=q_0^L$. Group the factors by weight and sign, repeating each with multiplicity~$|c_\alpha|$. If $\prod(1-\alpha T)=\sum_j b_jT^j$ in a group, take the lower convex hull of $(j,\nu_{p_0}(b_j))$ for $b_j\ne0$. The slopes of this Newton polygon, repeated according to horizontal length, give the valuations of the $\alpha$ in the group. The choice of valuation above~$p_0$ permutes conjugates. Raising roots and field size to the same power preserves both indices, so collection and cancellation commute with this sum.

\begin{cor}\label{cor:hodge}
Suppose the frames of Proposition~\ref{prop:vframes} admit the cut-and-paste decompositions of Section~\ref{sec:frames} at the chosen reduction. For each smooth projective variety~$Z$ in these decompositions and each degree~$i$, assume that the normalized Frobenius slopes on degree~$i$ cohomology of the reduction consist of~$a=0,\ldots,i$ with multiplicities~$h^{a,i-a}(H^i(Z_\C,\Q))$. Then the masses of Proposition~\ref{prop:vframes} also recover the corresponding two-variable stack functions~$E$.
\end{cor}
\begin{proof}
On each smooth projective piece, purity fixes the cohomological degree to be the weight. Every factor in that degree has sign~$(-1)^i$. The hypothesis therefore identifies~\eqref{eq:slopeweight} with~$E$. In crystalline terms this hypothesis holds if the Hodge numbers are preserved and the Newton and Hodge polygons coincide degree by degree, by the Katz--Messing comparison recalled in~\cite[\S6, p.~26]{MR}. The two expressions are additive under these decompositions, hence agree on the frames. Division gives the assertion.
\end{proof}

\paragraph{A limitation even with every extension.}
Over~$\F_9$ consider the Fermat quartic~$\sum_{i=0}^3 X_i^4=0$ in~$\PP^3$ and the blow-up of~$\PP^2$ at~$21$ distinct rational points. Both lift smoothly and projectively over~$\Z[\sqrt{-1}]_{(3)}$, using the same equation and lifting the points to disjoint sections. On~$\F_9$ the fourth power is the norm to~$\F_3$ with fiber sizes~$1,4,4$. For either nontrivial additive character $\psi:\F_3\to\C^\times$,
\[
 \sum_{x\in\F_9}\psi(x^4)=1+4\psi(1)+4\psi(-1)=-3.
\]
Applying character orthogonality, discarding the origin and dividing by the eight representatives of each projective point gives the quartic
\begin{equation*}
 \frac{(9^4+2(-3)^4)/3-1}{8}=280
\end{equation*}
rational points. Its odd Betti numbers vanish by weak Lefschetz and duality, and the second Betti number is~$22$ since its total Chern class~$(1+\xi)^4/(1+4\xi)$ for the hyperplane class~$\xi$ gives $c_2=6\xi^2$ and Euler number~$24$. Smooth proper base change and purity now force all~$22$ degree-two eigenvalues to be~$9$, since their sum is~$280-1-81=22\cdot9$. Thus the counts of both surfaces are~$1+22\cdot9^m+9^{2m}$ in every degree~$m$. For the blow-up this follows by replacing each point with a line. But the complex quartic has one holomorphic two-form by adjunction, whereas the plane blow-up has none. The degree-two terms are therefore~$U^2+20UV+V^2$ and~$22UV$, respectively. The Hodge--Deligne polynomials differ by~$(U-V)^2$. Thus even the entire zeta function at one smooth reduction need not determine the two indices separately.

\subsection{Computing the masses}\label{sec:finite}
Fix a numerical type~$u=(r,c,e)$ of support dimension one or two. Choose an embedding $S\subset\PP^N$ over $\F_Q$ with very ample hyperplane class $L=aA$ for an integer $a\ge1$. Write
\[
 P(j)=P_u(aj),\qquad \OO_S(L)=\OO_{\PP^N}(1)|_S.
\] A twist by~$j$ in this embedding means tensoring with~$\OO_S(jaA)$. Replacing the variable by~$aj$ preserves every comparison of reduced polynomials.

\begin{prop}[Finite mass calculation]\label{prop:vfinite}
Let~$S$ be any smooth geometrically connected projective surface over~$\F_Q$ in this embedding. Given its equations and a homogeneous presentation of a line bundle~$L_c$ representing~$c$, there are explicit nonnegative integers~$m,m_{\rm test}$ depending only on~$P$ with the following property. Put~$h=P(m)$ and~$w=(N+1)h-P(m+1)$. If~$h\le0$ or~$w\notin[0,(N+1)h]$, the mass is zero. Otherwise~$m_u(Q)$ can be computed by enumerating~$w$-dimensional subspaces of~$\F_Q^{(N+1)h}$, testing the sheaves presented by their linear forms, and dividing the number retained by~$|\GL_h(\F_Q)|$. The geometric semistability test requires only subspaces of the section space in twist~$m_{\rm test}$ over~$\F_Q$.
\end{prop}

We give both twists and all tests below. The enumeration works over every finite field. The determinant test~\eqref{eq:dettest} needs only~$L_c$, even when the geometric Picard number jumps. It applies in particular to the good reductions in Proposition~\ref{prop:vframes}. For the marked split del Pezzo models of Theorem~\ref{thm:main} over sufficiently large fields, the resulting mass determines the complex stack weight. This enumeration can require a very large number of candidates. Theorem~\ref{thm:plane} obtains a polynomial bound for plane curve sheaves by a different calculation.

Langer~\cite{LanReg} obtained effective regularity bounds on surfaces. For semistability tests using sections see \'Alvarez-C\'onsul and King~\cite[Theorems 5.1 and 5.10]{ACK}. To prove Proposition~\ref{prop:vfinite}, we bound two twists directly from~$P$. The first suffices to present every semistable sheaf. The second detects the first destabilizing subsheaf of any unstable candidate that survives the first test. The bounds apply to sheaves of dimension one or two on any closed subscheme of projective space. The line bundle~$L_c$ enters only in the numerical type test.

\paragraph{Projection and slopes.}
Write~$\mathcal F(j)=\mathcal F\otimes\OO_{\PP^N}(j)$ for a coherent sheaf on~$\PP^N$. We call~$\mathcal F$ \emph{$m$-regular} if
\begin{equation*}
 H^i(\PP^N,\mathcal F(m-i))=0\qquad(i>0).
\end{equation*}
Then~$\mathcal F$ is also~$(m+1)$-regular, $\mathcal F(m)$ is generated by global sections, and multiplication by linear forms maps sections in degree~$j$ onto those in degree~$j+1$ for~$j\ge m$~\cite[Tag 08A2]{Stacks}. We regard sheaves on a closed subscheme as sheaves on~$\PP^N$ by direct image. For sheaves of polynomial~$P$ their support dimension is~$d=\deg P\in\{1,2\}$. Define integers~$r_0>0,D$ by
\begin{equation}\label{eq:projP}
 P(j)=
 \begin{cases}
 r_0(j+1)+D & d=1,\\
 r_0j^2/2+(3r_0/2+D)j+P(0) & d=2 .
 \end{cases}
\end{equation}
The multiplicity~$r_0$ in the embedding is~$aA\cdot c$ for~$d=1$ and~$a^2A^2r$ for~$d=2$ by~\eqref{eq:hilb}.

We use the projection method in Langer's boundedness proof~\cite[proof of Theorem 3.11]{LanProj}. Over an algebraic closure, let $E$ be pure of polynomial $P$. Define its scheme-theoretic support by $\OO_Z=\OO_{\PP^N}/\operatorname{Ann}(E)$. Project $Z$ linearly to $\PP^d$ from a disjoint $(N-d-1)$-plane. Such a center exists by the dimension inequality. For $N=d$ take the identity on the ambient space. The projection~$f$ is finite, since it is proper and the pullback of~$\OO(1)$ is ample, ruling out positive-dimensional fibers. Put~$V=f_*E$. Its torsion subsheaf is preserved by~$f_*\OO_Z$ and hence would give lower-dimensional torsion upstairs. Thus~$V$ is torsion free. Write $e$ also for the Euler characteristic on projective space. Finiteness and the projection formula give
\[
 H^i(\PP^d,V(j))\simeq H^i(\PP^N,E(j))\qquad (i\ge0,\ j\in\Z),
\]
so projection preserves regularity. Since~$e(V(j))=P(j)$, Riemann--Roch on~$\PP^d$ and~\eqref{eq:projP} give~$\rk V=r_0$ and~$\deg V=D$, with degree the first Chern class against the hyperplane class to the power~$d-1$.

For a torsion-free sheaf $V$ on $\PP^d$ let $0=V_0\subsetneq\cdots\subsetneq V_{h'}=V$ be the slope Harder--Narasimhan filtration. Here the slopes use the hyperplane polarization,
\[
 \mu(V)=\deg V/\rk V,\qquad \mu_i=\mu(V_i/V_{i-1}),\qquad
 \mu_{\max}(V)=\mu_1,\quad \mu_{\min}(V)=\mu_{h'}.
\]
For dimension one the following argument on successive slopes is due to Choi and Chung~\cite[Proposition 2.4 and proof of Theorem 1.3]{CC}. In dimension two we use the slope filtration in place of a splitting on the line.
\begin{lem}\label{lem:gap}
Suppose $E$ is slope semistable, so for each nonzero subsheaf the ratio of the next coefficient to the leading coefficient of its Hilbert polynomial is at most the corresponding ratio for $E$. Then consecutive distinct slopes of~$V$ differ by at most one. In particular
\begin{equation}\label{eq:gap}
 \frac{D}{r_0}-\frac{r_0-1}2\ \le\ \mu_{\min}(V)\ \le\ \mu_{\max}(V)\
 \le\ \frac{D}{r_0}+\frac{r_0-1}2 .
\end{equation}
\end{lem}
\begin{proof}
If two successive slopes differ by more than one, take the filtration term~$U$ ending at the larger slope. Then~$\mu_{\min}(U)>\mu_{\max}(V/U)+1$, so~$\Hom(U,(V/U)(1))=0$ by the slope inequalities. Multiplication by every ambient coordinate sends~$U$ into~$U(1)$. On a standard affine chart divide by the nonvanishing projection coordinate. The resulting functions generate the algebra~$f_*\OO_Z$ there, since the inverse image is closed in the corresponding affine chart of~$\PP^N$. Thus~$U$ comes from a subsheaf of~$E$. The slope of~$U$ exceeds~$D/r_0$, contradicting semistability by~\eqref{eq:projP}. Repeat slopes according to rank. The distance of the first from the~$i$-th is at most~$i-1$. Averaging gives the upper bound, and the reverse order gives the lower one.
\end{proof}

\paragraph{Two explicit twists.}
For~$d=1$ use
\begin{equation}\label{eq:onebound}
 m=m_{\rm test}=\max\left(0,\left\lfloor (r_0-1)/2-D/r_0\right\rfloor\right).
\end{equation}
Indeed~$V$ splits as a direct sum of line bundles on~$\PP^1$, so its smallest slope is an integer. By~\eqref{eq:gap} every summand has degree at least~$-m$. The same holds for the projection of any semistable destabilizing subsheaf of a pure sheaf of polynomial~$P$, since its multiplicity is at most~$r_0$ and its slope in~\eqref{eq:projP} is larger than~$D/r_0$. Thus~$m$ bounds regularity both for semistable objects and for the first destabilizing term when there is one.

For~$d=2$ we give a numerical rule. Let~$s$ be a positive integer, $M,\beta$ nonnegative integers and~$P_0$ an integer-valued polynomial with leading term~$sj^2/2$. For~$j\ge0$ put
\begin{equation}\label{eq:reg}
 \begin{aligned}
 B_M(j)&=\binom{j+M+2}{2},\qquad
 n=\min\{j\in\Z:j\ge \beta,\ P_0(j)>(s-1)B_M(j)\},\\
 \mathcal R(s,M,\beta,P_0)&=n+1+\max\{0,sB_M(n)-P_0(n)\}.
 \end{aligned}
\end{equation}
The leading coefficients ensure that the minimum exists.

\begin{lem}\label{lem:elementary}
Let~$V$ be a torsion-free sheaf of rank~$s$ on~$\PP^2$ with
\begin{equation*}
 \mu_{\max}(V)\le M,\quad \mu_{\min}(V)\ge-\beta,\quad
 e(V(j))\ge P_0(j)\quad(j\ge0),
\end{equation*}
where~$e$ denotes the Euler characteristic. Then~$V$ is~$\mathcal R(s,M,\beta,P_0)$-regular.
\end{lem}
\begin{proof}
We may extend scalars to an algebraic closure since cohomology commutes with field extension and the slope bounds are geometric. For $i\in\Z$ put
\[
 G_i=\operatorname{im}\big(H^0(V(i))\otimes\OO\to V(i)\big),\qquad s_i=\rk G_i.
\] The ranks are nondecreasing by multiplication by a nonzero linear form, and are zero for~$i<-M$ by the slope bound. For each~$i$ choose a general line~$\ell$ avoiding the singular points of~$V$ and~$G_i$, with equation a nonzerodivisor on~$V(i)/G_i$. Thus~$G_i|_\ell$ injects into~$V(i)|_\ell$. The restriction map on sections of~$V(i)$ factors through~$H^0(G_i|_\ell)$ and has kernel isomorphic to~$H^0(V(i-1))$. The bundle~$G_i|_\ell$ is generated and has degree at most~$s_i(M+i)$. Splitting on the line gives
\begin{equation*}
 h^0(V(i))-h^0(V(i-1))\le h^0(G_i|_\ell)\le s_i(1+M+i).
\end{equation*}
Summation from~$-M$ to~$j$ yields~$h^0(V(j))\le s_j B_M(j)$ for~$j\ge0$.

By duality~$H^2(V(j))=0$ for~$j\ge n-1$, since~$-3-j<-\beta$. Now
\begin{equation*}
 s_n B_M(n)\ge h^0(V(n))\ge P_0(n)>(s-1)B_M(n).
\end{equation*}
Thus sections generate~$V(n)$ at the generic point. On a fixed general line $\ell$ the restriction of $V(n)$ is generically generated, so every line bundle summand has nonnegative degree. For $j\ge n$ this gives $H^1(\ell,V(j+1)|_\ell)=0$. The restriction sequence
\[
 0\to V(j)\to V(j+1)\to V(j+1)|_\ell\to0
\]
shows that~$h^1(V(j))$ is nonincreasing for~$j\ge n$. If equality holds at~$j$ and~$j+1$, restriction on sections at~$j+1$ is surjective. The line bundle splittings show that sections on $\ell$ in the next twist are generated by products with linear forms. These forms lift to the plane, so surjectivity persists in every higher degree. The same sequence forces~$h^1$ to remain constant, hence zero by Serre vanishing. Thus~$h^1$ drops strictly until zero, starting at most at~$sB_M(n)-P_0(n)$. Together with the vanishing of~$H^2$ this proves the bound.
\end{proof}

For~$d=2$ define
\begin{equation}\label{eq:firsttwist}
 M=\max(0,\lceil D/r_0+(r_0-1)/2\rceil),\quad
 \beta=\max(0,\lceil(r_0-1)/2-D/r_0\rceil),\quad
 m=\mathcal R(r_0,M,\beta,P).
\end{equation}
Lemmas~\ref{lem:gap} and~\ref{lem:elementary} give~$m$-regularity for every semistable~$E$. We next bound the first destabilizing subsheaf of an arbitrary pure~$m$-regular candidate. Write $\Delta_m=D+r_0m$ for the projected degree after twisting. This is nonnegative since $m\ge\beta\ge-D/r_0$. For~$1\le s<r_0$ define
\begin{align}
 P_s(j)&=s(j^2+3j)/2+P(m)-(r_0-s)B_{\Delta_m}(0),\notag\\
 m_{\rm test}&=m+\max_{1\le s<r_0}\mathcal R\big(s,\Delta_m,(s-1)\Delta_m,P_s\big),\label{eq:secondtwist}
\end{align}
where the maximum over the empty set is zero.

\begin{lem}\label{lem:testtwist}
If~$E$ is pure, $m$-regular and unstable of polynomial~$P$, the first term of its Gieseker Harder--Narasimhan filtration is~$m_{\rm test}$-regular.
\end{lem}
\begin{proof}
Dimension one was treated in~\eqref{eq:onebound}. In dimension two project the exact sequence of the first term and its quotient after twisting by~$m$. Write the result as
\begin{equation*}
 0\longrightarrow U\longrightarrow V(m)\longrightarrow V'\longrightarrow0 .
\end{equation*}
The factors are torsion free by purity. Put~$s=\rk U$. We have~$s<r_0$ since the quotient is nonzero and pure of the same dimension. Destabilization implies~$\deg U\ge s\Delta_m/r_0\ge0$, allowing equality for a comparison of constant terms. The sheaf~$V(m)$ is generated because regularity is preserved by projection. Its quotient~$V'$ is generated as well. A generated torsion-free sheaf has nonnegative minimal slope, since every torsion-free quotient has effective determinant. Hence
\begin{equation*}
 \mu_{\max}(V(m))\le\Delta_m,\quad \mu_{\max}(V')\le\deg V'\le\Delta_m,
 \qquad \mu_{\max}(U)\le\Delta_m,\quad \mu_{\min}(U)\ge-(s-1)\Delta_m .
\end{equation*}
The last inequality follows by summing slopes with multiplicity. We have~$H^2(V')=0$ by duality and~$h^0(V')\le(r_0-s)B_{\Delta_m}(0)$ by the section bound in Lemma~\ref{lem:elementary}. Thus~$e(U)\ge P(m)-(r_0-s)B_{\Delta_m}(0)$ and~$e(U(j))\ge P_s(j)$ for~$j\ge0$ by~\eqref{eq:projP}. Applying Lemma~\ref{lem:elementary} and undoing the twist proves the claim.
\end{proof}

\subsection{Enumeration and the geometric test}
Let~$L=aA$ define the given embedding~$S\subset\PP^N_{\F_Q}$. The homogeneous presentations of~$S$ and~$L_c$ suffice to compute~$P(j)=P_u(aj)$. Indeed Riemann--Roch gives
\begin{align*}
 P(j)&=e+r\big(e(\OO_S(jL))-e(\OO_S)\big)+j(L\cdot c),\\
 L\cdot c&=e(L_c(L))-e(L_c)-e(\OO_S(L))+e(\OO_S).
\end{align*}
Write~$h=P(m)$ and~$w=(N+1)h-P(m+1)$. If~$h\le0$ or~$w\notin[0,(N+1)h]$ the list is empty. Otherwise enumerate the~$\F_Q$-linear subspaces
\begin{equation}\label{eq:finiteW}
 W\subset H^0(\PP^N,\OO(1))^{\oplus h},\qquad \dim W=w.
\end{equation}
On projective space form the cokernel of the associated matrix of linear forms,
\begin{equation*}
 E_W=\operatorname{coker}\big(W\otimes\OO(-m-1)\longrightarrow\OO(-m)^{\oplus h}\big).
\end{equation*}
Use the following two tests.
\begin{enumerate}
\item Require that the ideal of~$S$ annihilates~$E_W$, that it is pure of polynomial~$P$ and type~$u$, and that it is~$m$-regular with the induced map~$\F_Q^h\to H^0(E_W(m))$ an isomorphism.
\item For every~$\F_Q$-subspace~$U\subset H^0(E_W(m_{\rm test}))$ form
\begin{equation*}
 G_U=\operatorname{im}\big(U\otimes\OO(-m_{\rm test})\longrightarrow E_W\big).
\end{equation*}
Reject if any nonzero proper image has reduced polynomial greater than that of~$E_W$.
\end{enumerate}

To verify the first test, start with any pure~$m$-regular sheaf~$E$ of type~$u$ and a basis of~$H^0(E(m))$. Use the evaluation sequence on $\PP^N$,
\[
 0\longrightarrow\mathcal K\longrightarrow\OO(-m)^{\oplus h}
   \longrightarrow E\longrightarrow0.
\]
It gives $(m+1)$-regularity of $\mathcal K$. In degree one of cohomology this uses the frame isomorphism. The higher vanishings follow from regularity of~$E$ and the free source. Thus~$\mathcal K(m+1)$ is generated by its sections and~$H^1(\mathcal K(m+1))=0$. The space~$H^0(\mathcal K(m+1))$ has dimension~$w$ and realizes the given quotient by~\eqref{eq:finiteW}. Conversely, for a retained presentation~$W$ is contained in this section space and has the same dimension. This proves uniqueness and justifies the empty cases since~$E(m)$ is nonzero and generated.

In the second test every rejection witnesses geometric instability. Conversely the geometric first destabilizing subsheaf descends to~$\F_Q$ by uniqueness. Indeed it is defined over some finite extension and is invariant under the Galois group, so descends as a subsheaf. By Lemma~\ref{lem:testtwist} its twist by~$m_{\rm test}$ is generated by sections. These sections over~$\F_Q$ form one of the tested subspaces by flat base change. The projection used to find the bounds need never be chosen over~$\F_Q$.

All tests involve finite operations on homogeneous presentations. For clarity, kernels, images, saturation and Hilbert polynomials can be computed by graded module operations. Purity means that the projective associated primes all have dimension~$d$. It can be checked over the finite field by primary decomposition, since the largest lower-dimensional subsheaf also descends by uniqueness. For the type test, $P$ determines the rank and Euler characteristic. Form the kernel~$\mathcal K_W$ of the quotient~$\OO_S(-mL)^{\oplus h}\to E_W$. It is locally free for a pure candidate of positive dimension, by Section~\ref{sec:frames}. Compute
\begin{equation*}
 D_W=\OO_S(-mhL)\otimes(\det\mathcal K_W)^{-1}\otimes L_c^{-1}
   =\det(E_W)\otimes L_c^{-1}\,.
\end{equation*}
The exterior power~$\det\mathcal K_W=\bigwedge^{h-r}\mathcal K_W$ is computable on a finite affine cover. Apply~\eqref{eq:dettest} to~$D_W$ with~$L$ in place of~$A$, using the Euler characteristics displayed there. All computations are over the ground field and the conclusion is numerical equivalence on the geometric surface.

Here is one way to compute any required cohomology. A finite graded free resolution gives a twist above which the section spaces are computed by graded pieces and higher cohomology vanishes, by the cohomology of line bundles on projective space. For a lower twist~$i$, choose~$a'>0$ large enough that~$i+a'$ is in this range. The Koszul complex of the powers of the homogeneous coordinates of degree~$a'$ is exact on projective space because they have no common zero. It gives a locally split resolution
\begin{equation*}
 0\longrightarrow E_W(i)\longrightarrow E_W(i+a')^{\oplus(N+1)}
 \longrightarrow E_W(i+2a')^{\oplus\binom{N+1}{2}}\longrightarrow\cdots
 \longrightarrow E_W(i+(N+1)a')\longrightarrow0 .
\end{equation*}
Taking sections of the terms after~$E_W(i)$ computes its cohomology by finite linear algebra. The same procedure applies to the line bundles in the type test. Sections so obtained give the evaluation maps on the standard affine charts by division by the corresponding coordinate power.

For each semistable sheaf the number of framed quotients above its isomorphism class is~$|\GL_h(\F_Q)|/|\Aut_{\F_Q}(E)|$, since the sections generate and hence the action on frames is free. Thus if~$N_u(Q)$ subspaces survive, the required input is
\begin{equation}\label{eq:finitecount}
 m_u(Q)=\frac{N_u(Q)}{\prod_{i=0}^{h-1}(Q^h-Q^i)} .
\end{equation}
This proves Proposition~\ref{prop:vfinite}. The bounds ensure termination. They can make even the first Grassmannian too large for practical enumeration.\hfill$\square$

If only the Hilbert polynomial is prescribed, omitting the determinant test computes the mass summed over all numerical first Chern classes. For the fixed type of Proposition~\ref{prop:vframes}, take~$L_c$ to be the specialization of the chosen line bundle. This computes the mass once the field has been selected. It does not decide whether a reduction belongs to the good open.

\paragraph{An equal-slope test.}
On~$\PP^2$ with its line embedding consider~$E=\OO\oplus I_x$, where~$I_x$ is the ideal of a rational point~$x$. The summands have equal slopes but different reduced polynomials, and~$\OO$ destabilizes. Here~$P(j)=j^2+3j+1$ and~$(r_0,D)=(2,0)$. Formula~\eqref{eq:firsttwist} gives~$M=\beta=1$, $n=2$ and~$m=12$. Thus~$\Delta_m=24$, $P(m)=181$ and~$P_1(j)=j(j+3)/2-144$. The next minimum occurs at~$n=16$, giving~$m_{\rm test}=12+16+1+861-8=882$. The sections of the first summand in that twist recover~$\OO\subset E$. The large bound illustrates the cost of allowing every pure candidate with the prescribed polynomial.

\subsection{Counting sheaves above a lower slope bound}\label{sub:cutframes}
To complete the proof of Theorem~\ref{thm:reconstruction}, we modify the two twists for the slope condition~$\lambda_{\min}\ge b$. The same estimates prove that this condition is open on the frame schemes. If~$\lambda(v)<b$, the answer for this input is zero. Otherwise use a very ample~$L=aA$ with~$a$ a positive integer and the polynomial~$P(j)=P_v(aj)$ in~\eqref{eq:projP}. Use the same symbols~$r_0,D$ for its multiplicity and projected degree. In the following calculation all regularities and integer twists refer to this embedding.

For any pure sheaf~$F$ of dimension~$d$, the slope after projection is an increasing affine function~$f$ of the surface slope~$x=\lambda(F)$. By~\eqref{eq:hilb} and~\eqref{eq:projP},
\begin{equation}\label{eq:cutaffine}
 f(x)=
 \begin{cases}
 (x+A\cdot H/2)/(a A^2)-3/2 & d=2,\\
 x/a-1 & d=1 .
 \end{cases}
\end{equation}
In particular~$D/r_0=f(\lambda(v))$. Project the entire slope filtration from the same center. Lemma~\ref{lem:gap} applies to each factor, since its proof only uses slope semistability. Finite projection is exact and the filtration factors project to torsion-free sheaves. For~$F\in\cU_b(v)$ each projected factor has minimum slope at least~$f(b)-(r_0-1)/2$, since its rank is at most~$r_0$. This lower bound passes to extensions by the slope inequalities for quotients. Put
\begin{equation*}
 \beta=\max\{0,\lceil(r_0-1)/2-f(b)\rceil\},\qquad
 M=\max\{0,D+(r_0-1)\beta\}.
\end{equation*}
The largest projected slope is at most~$M$ by summation with multiplicity. Use~$m=\beta$ in dimension one and~$m=\mathcal R(r_0,M,\beta,P)$ from~\eqref{eq:reg} in dimension two. Splitting on the line and Lemma~\ref{lem:elementary} on the plane give~$m$-regularity in every characteristic.

If~$P(m)\le0$, the stack is empty since any member would be nonzero and generated in twist~$m$, with higher cohomology zero. Otherwise, in the relative Quot scheme take the pure~$m$-regular quotients~$F$ of polynomial~$P$ with a basis in twist~$m$ as in Section~\ref{sec:frames}. Regularity is open by semicontinuity. Failure of the slope condition amounts to the existence of a pure quotient of dimension~$d$ and slope less than~$b$. The test also works for impure quotients. For any $d$-dimensional quotient $T$ use its Hilbert polynomial in the embedding and write $r_T,D_T$ for the coefficients $r_0,D$ in~\eqref{eq:projP}. If $T_{<d}$ denotes its largest subsheaf of smaller dimension, then
\[
 \lambda(T):=f^{-1}(D_T/r_T),\qquad
 \lambda(T/T_{<d})\le\lambda(T).
\]
Indeed, removing $T_{<d}$ leaves the leading coefficient unchanged and subtracts a nonnegative amount from the next coefficient. When the test fails geometrically, use the canonical exact sequence
\begin{equation}\label{eq:cutwitness}
 0\longrightarrow U\longrightarrow F\longrightarrow T\longrightarrow0.
\end{equation}
For the slope filtration $0=F_0\subsetneq\cdots\subsetneq F_n=F$ this means
\[
 U=F_j,\qquad j=\max\{i:\lambda(F_i/F_{i-1})\ge b\},\qquad T=F/U.
\] Both ends are nonzero and pure, since~$\lambda(F)\ge b$ and the last slope is below~$b$. In particular~$\lambda(U)>\lambda(F)$.

Here are uniform bounds on the Hilbert polynomial and regularity of the witness. After projection and twisting by~$m$, the middle term is generated and the last is a torsion-free quotient. The twisted projection of~$U$ has minimum slope at least~$m-\beta\ge0$ by the same estimate on its factors. The twisted projection of~$T$ is generated, so its minimum slope is also nonnegative. All projected slopes of both ends now lie in~$[0,\Delta_m]$, where~$\Delta_m=D+r_0m$, by additivity of degree. Each twisted end has projected rank~$1\le s<r_0$ and integral degree between zero and~$\Delta_m$. In dimension one this bounds the polynomials and~$U$ is~$m$-regular. In dimension two each twisted end of projected rank~$s$ has Euler characteristic at most~$sB_{\Delta_m}(0)$ by duality and the section estimate in Lemma~\ref{lem:elementary}. The two Euler characteristics add to~$P(m)$, so the corresponding lower bound is~$P(m)-(r_0-s)B_{\Delta_m}(0)$. In particular the polynomial of the twisted first term is at least~$P_s(j)$ of~\eqref{eq:secondtwist} for~$j\ge0$. The same formula~\eqref{eq:secondtwist} with the present~$m$ bounds the regularity of~$U$ by~$m_{\rm test}$, as in Lemma~\ref{lem:testtwist}.

Substituting~$j-m$ for~$j$ in the finitely many polynomials of the twisted quotient gives a finite list for~$T$. Retain only polynomials with slope below~$b$. The corresponding relative Quot schemes are proper over the frame scheme. The union of their images is precisely the failure locus, hence closed. The argument works after spreading the embedding, since every bound uses only the indicated numerical data.

For explicit enumeration keep the first frame test of Section~\ref{sec:finite}. In the second test take all subspaces of sections in degree~$m_{\rm test}$, with~$m_{\rm test}=m$ on curves. Reject precisely when the quotient by the generated image has dimension~$d$ and slope below~$b$. Sequence~\eqref{eq:cutwitness} descends over a finite field by uniqueness. Generation in the test twist ensures that a violation will be found over the ground field.

Using the numerical class test~\eqref{eq:dettest}, we have obtained a relative frame for each~$\cU_b(v)$. Apply the comparison and equation bounds of Section~\ref{sec:frames} to these finitely many frames. This gives a common good reduction. If $N_{b,v}(Q)$ subspaces survive and $h=P(m)>0$, equation~\eqref{eq:finitecount} now reads
\[
 m_{b,v}(Q)=N_{b,v}(Q)/|\GL_h(\F_Q)|.
\]
The twist used for enumeration may differ from the one used to certify a good reduction. For a frame $Y$ of size $a$ satisfying~\eqref{eq:good} we have
\[
 \#Y(\F_Q)=|\GL_a(\F_Q)|\,m_{b,v}(Q),\qquad
 P(\cU_b(v);y)=P(Y_\C;y)/P(\GL_a;y).
\]
Apply Proposition~\ref{prop:vsingle} with the common bounds for these frames. Their counts at the chosen extension determine $P(Y_\C;y)$ by~\eqref{eq:good}, hence the surface inputs. Proposition~\ref{prop:vcut} and~\eqref{eq:localDT} then give the claimed invariants. Only the surface frames are spread out. The filtration identity and the vanishing-cycle calculation are over~$\C$.\hfill$\square$

\section{Reconstruction by stable pairs on split del Pezzo surfaces}\label{sec:pairs}
\subsection{Split del Pezzo surfaces}\label{sub:data}\label{sub:bound}
Proposition~\ref{prop:vframes} uses a good reduction and a prescribed extension degree. On a del Pezzo surface the marking alone controls the comparison. Any split model with that marking gives the same rational function, and a numerical bound on the field size makes one evaluation sufficient to recover it.

A del Pezzo surface is a smooth geometrically connected projective surface with~$H=-K_S$ ample. We use the following markings.
\begin{itemize}
\item On~$\PP^1\times\PP^1$ use the two ruling classes~$f,g$, with~$f^2=g^2=0$, $f\cdot g=1$ and~$H=2f+2g$.
\item On the blow-up of~$\PP^2$ at~$0\le m\le8$ distinct ordered points use the pullback~$l$ of a line and the exceptional classes~$E_i$, $1\le i\le m$. The intersection matrix is~$\operatorname{diag}(1,-1,\ldots,-1)$ and~$H=3l-\sum_i E_i$. We require ampleness of~$H$.
\end{itemize}
These are all the complex del Pezzo surfaces up to choice of marking~\cite[\S3.5]{KN}. Numerical and linear equivalence agree on the geometric surface, so~$\Lambda=\Pic(S_{\bar k})$ has rank~$\rho=m+1$ for a plane blow-up and~$\rho=2$ for the quadric. Here~$\bar k$ denotes an algebraic closure of the ground field. A \emph{split model} over a field~$k$ uses the same construction, with both rulings defined over~$k$ or all centers~$k$-rational. Only the type and marking must match. The positions of the centers may differ.

Throughout this calculation $\chi_0=1$. We take $A=H$ in positive rank and allow any ample $A$ for curves. The marked class of $A$ remains ample on every split model by Section~\ref{sub:model}.

Fix a reduced Hilbert polynomial~$p$ and use~$\Gamma$ and~$s$ as in Section~\ref{sub:common}. In dimension two this fixes~$H\cdot c/r$ and~$e/r$, and in dimension one it fixes~$e/(A\cdot c)$. In particular~$\chi$ is symmetric on~$\Gamma$ by~\eqref{eq:euler}. For~$u=(r,c,e)\in\Gamma$ set
\begin{equation}\label{eq:lambda}
 \lambda_p=
 \begin{cases}
 1+2a(u)/r-(H\cdot c/r)^2/H^2 & d=2,\\
 -1/A^2 & d=1.
 \end{cases}
 \qquad
 \begin{aligned}
 c_\perp&=c-\frac{A\cdot c}{A^2}A\,,\\
 C(u)&=\lambda_p s(u)^2-c_\perp^2\,.
 \end{aligned}
\end{equation}
The formula for~$C(u)$ follows by substituting the orthogonal decomposition of~$c$ in~\eqref{eq:euler}. The constant~$\lambda_p$ is independent of~$u\in\Gamma$. The form~$-c_\perp^2$ is positive definite on~$A^\perp$ by the displayed intersection matrices.

Assume~$\Gamma\ne\varnothing$. To measure size in the smallest units allowed by~$p$, put
\begin{equation*}
 g_p=\gcd\{s(v):v\in\Gamma\}\,,\qquad k(u)=s(u)/g_p\quad(u\in\Gamma)\,.
\end{equation*}
Indeed, after clearing denominators the prescribed ratios impose homogeneous linear equations on~$(r,c,e)$, including~$r=0$ in dimension one. The image of the integral solution lattice under~$s$ is~$g_p\Z$. Its positive part is exactly the set of sizes in~$\Gamma$, whether or not the corresponding sheaves exist. Hereafter in the split calculation $b$ denotes a positive integer cutoff for $k(u)$, independent of the earlier slope bound. Put
\begin{equation}\label{eq:list}
 \Gamma_b=\{u\in\Gamma:k(u)\le b,\ C(u)\le k(u)^2\}.
\end{equation}
This list is finite. At each size the projection onto~$A$ is fixed, and~\eqref{eq:lambda} bounds the other component in a discrete lattice. Lemma~\ref{lem:category} will show that the list contains every occurring type with~$k(u)\le b$.

\paragraph{Related calculations.}
Manschot~\cite[\S3]{Man} discusses stabilizers in finite-field calculations on rational surfaces. Mozgovoy~\cite[Theorem 1.1 and \S7]{Moz} compares counting and Poincar\'e measures on ruled surfaces and gives wall-crossing and blow-up formulas for slope stability. We apply the framed extension identity of Manschot and Mozgovoy~\cite[\S3.2]{MM} at fixed reduced Hilbert polynomial. For ample base-point-free curve classes on del Pezzo surfaces, Groechenig, Wyss and Ziegler~\cite[\S6.2]{GWZ} study arithmetic BPS functions pushed forward to the linear system. Here we use the total stack mass for a specified type.

The coefficient bounds come from the diagonal method for stable sheaves~\cite[Theorem 8]{Mar}, in the form developed for small-parameter pairs by Kononov, Lim, Moreira and Pi~\cite[Proposition 4.7 and Remark 4.8]{KLMP}. Counting monomials in the resulting generators gives bounds as in Si and Zhang~\cite[\S5.1]{SZ}. On the complex side, plethystic formulas already constrain denominators under the hypotheses of~\cite[Theorem 1.1]{MM}. Zhao~\cite[Lemma 2.4]{Zhao} gives a divisibility test for logarithmic poles on generic geometric stability rays.

Coskun and Woolf~\cite[Theorem 1.7 and Definition 3.5]{CW} compute stable virtual Betti numbers on rational surfaces of negative canonical degree as the second Chern number grows at fixed positive rank and first Chern class. Their limiting partition numbers will bound our coefficients at every second Chern number.

\paragraph{Recovery from one field.}
The denominator and the degree bound reduce reconstruction to a finite list of coefficients. A partition bound lets us distinguish them from one evaluation. For an integer~$R\ge1$ let~$p_R(j)$ count partitions of~$j\ge0$ in which each part has one of~$R$ colors. With~$x$ a formal variable,
\begin{equation*}
 \sum_{j\ge0}p_R(j)x^j=\prod_{i\ge1}(1-x^i)^{-R},
 \qquad p_R(j)=0\quad(j<0).
\end{equation*}
Write~$[x^j]$ for coefficient extraction. The difference
\begin{equation*}
 b_R(j)=p_R(j)-p_R(j-1)
\end{equation*}
counts partitions with one specified color forbidden for parts of size one. Indeed multiplication of the generating series by~$1-x$ cancels that factor. For the bounds fix~$u\in\Gamma$, write~$k=k(u)$ for the size in units of~$g_p$ (so $k$ here is an integer), and put
\begin{align}
 D_k(x)&=\prod_{i=1}^k(1-x^i),\qquad D_k^+(x)=\prod_{i=2}^k(1-x^i),\qquad D_1^+(x)=1,\notag\\
 L(u)&=\left\lfloor\frac{k(k+1)-C(u)-\min(\lambda_p,0)s(u)^2}{2}\right\rfloor,\qquad
 W_u=b_{\rho+2}(L(u)).\label{eq:limits}
\end{align}
The bound~$W_u$ uses only the numerical type, the polarization and the marked lattice.

\begin{thm}[One finite field]\label{thm:main}
Fix the marked type of a del Pezzo surface, the polarization and the reduced polynomial as above. For every~$u\in\Gamma$ there is a rational function~$F_u(x)$, regular at zero, such that for every complex realization and every split model over~$\F_Q$,
\begin{equation}\label{eq:both}
 F_u(y^{-2})=y^{2C(u)}P(\M(u);y),\qquad F_u(Q^{-1})=Q^{C(u)}m_u(Q).
\end{equation}
It has the bounds
\begin{equation}\label{eq:bounds}
 \begin{aligned}
 0&\le [x^j]\big((1-x)F_u(x)\big)\le b_{\rho+2}(j)\quad(j\ge0)\,,\\
 G_u(x)&:=D_k(x)F_u(x)\in\Z[x]\,,\qquad \deg G_u\le L(u)\,,
 \end{aligned}
\end{equation}
where~$\deg 0=-\infty$. In particular~$0\le[x^j]F_u(x)\le p_{\rho+2}(j)$ by summation. If~$C(u)>k^2$, then~$F_u=0$. Otherwise the single number~$m_u(Q)$ for any such model with~$Q>W_u$ determines~$G_u$ by the integer divisions in Section~\ref{sec:recover}.
\end{thm}

The field size condition enters only in recovering a polynomial from a number. In particular~\eqref{eq:both} holds in characteristics two and three. For any prime~$\ell$ and any finite list one may use~$Q=\ell^a$ with an integer~$a\ge8$ and~$Q$ greater than all the thresholds. Section~\ref{sub:model} gives explicit split models and checks ampleness of the marking.

To prove Theorem~\ref{thm:main}, we add a section to form smooth proper spaces of pairs. Their cohomology controls both the complex weight and the point count. A recursion then removes the section. Varying its source bounds the denominator independently of the twist, and Section~\ref{sec:recover} turns the bounds into integer divisions.

\paragraph{The local specialization.}
Symmetry of $\chi$ on $\Gamma$ makes the product~\eqref{eq:star} commutative at fixed $p$. Applying~\eqref{eq:dt} to the surface series $I_p$ of~\eqref{eq:orderedDT} will therefore suffice once we identify the local stacks.

\begin{prop}[Local recovery]\label{prop:vlocal}
For~$d=1,2$ the local semistable sheaves of support dimension~$d$ are scheme-theoretically supported on the zero section, and
\begin{equation}\label{eq:local}
 J_{A,p}=I_p(y,z)=1+\sum_{u\in\Gamma} t^{-C(u)} F_u(y^{-2})z^u .
\end{equation}
Hence $\Om_{X,A}(u;y)=\Om_{S,A}(u;y)$ and $\Omega_{X,A}(u;y)=\Omega_{S,A}(u;y)$ for $u\in\Gamma$.
Fix~$p$ and an integer~$b\ge1$. Choose one split model over~$\F_Q$ with~$Q>W_v$ for every~$v\in\Gamma_b$. The masses~$m_v(Q)$ for~$v\in\Gamma_b$ determine both refined invariants in~\eqref{eq:dt} for every~$u\in\Gamma$ with~$k(u)\le b$. Both functions have limits at~$y=1$, determined by the same masses. For pure curves the two functions at a fixed numerical type are independent of the ample polarization.
\end{prop}

Section~\ref{sec:local} proves the proposition and treats finite-length sheaves separately. The order of operations matters. We recover the rational functions before taking logarithms and making the substitutions $y\mapsto y^h$, so no counts over extension fields are required. An empty list requires no counts.

\subsection{Vanishing at a fixed reduced polynomial}
Over an algebraically closed field consider the finite length category $\mathcal B_p=\mathcal B_p(S)$ of Lemma~\ref{lem:fixedcat}. A section will be required to generate the sheaf among subobjects in $\mathcal B_p$. The same vanishing controls deformations of these pairs and the extensions used to remove the section. For curves $p_{[E]}(j)=j+\tau(E)$ by~\eqref{eq:hilb}.

\begin{lem}\label{lem:category}
For~$E,F\in\mathcal B_p$ one has
\begin{equation}\label{eq:vanish}
 \Hom(E,F(K_S))=0,\qquad \Ext^2(F,E)=0 .
\end{equation}
For nonzero~$E$ of type~$u$, one has~$C(u)\le k(u)^2$.
\end{lem}
\begin{proof}
By Lemma~\ref{lem:fixedcat} the simple factors are stable. Denote the number of such factors of $E$ by $\ell_p(E)$. Since each nonzero factor has size at least~$g_p$ and sizes add,
\[
 \ell_p(E)\le s([E])/g_p=k([E])\qquad(E\ne0).
\]
For positive rank, twisting by~$K_S$ lowers the slope by~$A\cdot H>0$ and preserves slope semistability. For curves a nonzero image~$J$ of~$E\to F(K_S)$ would satisfy
\begin{equation*}
 \tau(E)\le\tau(J)<\tau(J)+\frac{H\cdot c_1(J)}{A\cdot c_1(J)}
 =\tau(J(H))\le\tau(F).
\end{equation*}
The strict inequality uses ampleness on the nonzero effective cycle of~$J$. This proves the first vanishing, and Serre duality gives the second. Maps between two simple objects have dimension at most one by Schur's lemma. Left exactness of $\Hom$ in each variable bounds $\dim\Hom(E,F)$ by the sum of the dimensions for all pairs of simple factors. Hence
\[
 C(u)=\dim\End E-\dim\Ext^1(E,E)\le\ell_p(E)^2\le k(u)^2 .
\]
\end{proof}

\paragraph{The parameter space.}
Let~$B$ be~$\Spec\Z$ for the plane or the split quadric, and otherwise the open in~$(\PP^2_{\Z})^m$ of distinct ordered centers with ample~$H$ on the blow-up. Restrict to the open where~$A$ is ample. The universal marked surface~$\mathcal S\to B$ is smooth and projective. The base is integral. A type is locally constant in a flat family, since the Hilbert polynomial and the Euler characteristics of the twists by the marked divisors are locally constant. Indeed, subtracting the Euler characteristic before twisting by~$D$ recovers~$c\cdot D$ up to the known term~$rD\cdot(D+H)/2$.

Fix~$b\ge1$ and consider only~$k(u)\le b$. For each of the finitely many Hilbert polynomials, the sheaves are bounded over~$B$ by Langer's mixed characteristic theorem~\cite[Definition 4.3 and Theorem 4.4]{Lan}. Use a relatively very ample multiple of~$A$. This replaces~$P_u(j)$ by~$P_u(aj)$ for a fixed positive integer~$a$, preserving its comparisons. Semistability bounds the maximal slope in Langer's theorem by the slope of the fixed polynomial.

In the Euler pairing we identify a sheaf argument with its numerical type. Write $\OO_{\mathcal S}(D)$ for the relative line bundle obtained from the specified basis by tensor products and duals. For a marked divisor~$D$ and an integer~$n$ set
\begin{equation}\label{eq:source}
 T=\OO_{\mathcal S}(-nA-D)\,,\qquad
 N(u)=\chi([T],u)=e(E(nA+D))\quad([E]=u)\,.
\end{equation}
Here~$[T]$ is the numerical type on a fiber and the last equality applies whenever~$E$ exists. For a fixed finite set of divisors~$D$, take~$n$ uniformly large enough that on all the indicated fibers
\begin{equation}\label{eq:uniform}
 \Ext^{i}(T,E)=0\quad(i>0),\qquad
 \dim\Hom(T,E)=N(u)>0\quad([E]=u\ne0).
\end{equation}
This follows by relative Serre vanishing applied to bounded families. We also take~$N(u)>0$ on the finite list~$\Gamma_b$. For fixed~$D$ these numbers tend to infinity with~$n$.

Apply the construction of Section~\ref{sec:frames} over~$B$ with one uniform twist~$jA$ giving generation and vanishing of higher cohomology. For~$h=P_u(j)$ take the framed quotient~$\OO_{\mathcal S}(-jA)^{\oplus h}\twoheadrightarrow E$. The marking supplies the numerical class test on all fibers. The stack is smooth over~$B$ since the obstruction to lifting a sheaf over an infinitesimal extension lies in~$\Ext^2(E,E)$, which vanishes by Lemma~\ref{lem:category}. Equivalently, for the kernel~$K'$ of the framed quotient its relative Quot obstruction group~$\Ext^1(K',E)$ vanishes by the same lemma and~$H^1(E(jA))=0$.

\begin{defn}\label{def:pair}
A stable pair of type~$u$ with source~$T$ is a semistable~$E$ of that type and a map~$\sigma:T\to E$ satisfying, on geometric fibers,
\begin{equation*}
 \operatorname{im}\sigma\subset G\subset E,\quad G\in\mathcal B_p
 \quad\Longrightarrow\quad G=E .
\end{equation*}
Here inclusions allow equality, and the subobject is taken in the sheaf category. In particular~$\sigma\ne0$. An isomorphism from~$(E,\sigma)$ to~$(F,\tau)$ is an isomorphism~$a:E\to F$ with~$a\sigma=\tau$. Denote the relative space of these pairs by~$\cP_T(u)$.
\end{defn}

Over~$\C$ this condition agrees with stability for a sufficiently small positive constant parameter in Lin's construction~\cite[Definitions 2.6--2.7 and Theorem 1.1]{Lin}. For the chosen very ample multiple~$aA$ write~$P_E(j)=P_{[E]}(aj)$ and~$m_E=d!\operatorname{lc}(P_E)$, and use the same convention for subsheaves. In the test for a nonzero proper subsheaf~$G$ compare
\begin{equation*}
 \frac{P_G+\delta\,\epsilon_G}{m_G}\quad\text{with}\quad
 \frac{P_E+\delta}{m_E},
 \qquad \epsilon_G=\mathbf1_{\operatorname{im}\sigma\subset G}.
\end{equation*}
Take~$\delta\in\Q$ with~$0<\delta<1/m_E$. Here $\mathbf1$ is the indicator of the stated inclusion. After multiplying the difference by $m_Gm_E$ its constant term changes by~$\delta(m_E\epsilon_G-m_G)$, of absolute value less than one. Thus a strict inequality persists. At equality of the uncorrected polynomials one has~$m_G<m_E$, so exactly the subobjects containing the section violate stability. There are no strictly semistable pairs. Lin's theorem gives a projective fine moduli scheme in characteristic zero. Our type cuts out an open and closed subscheme by local constancy.

\begin{prop}\label{prop:proper}
For~$u\in\Gamma_b$ and~$T$ satisfying~\eqref{eq:uniform}, the morphism~$\cP_T(u)\to B$ is smooth and proper. Its source is an algebraic space carrying a universal pair. Each nonempty fiber has dimension~$N(u)-C(u)$.
\end{prop}
\begin{proof}
\emph{The open locus.}
All maps form a vector bundle of rank~$N(u)$ over~$\M(u)$ by base change. The complement of the pair condition is the union of images of relative Quot schemes of the cokernel of the map. For the quotients $E\twoheadrightarrow E'$ in this union we require the following polynomials with respect to $aA$.
\[
 P_{E'}(j)=\frac{m_{E'}}{m_E}P_E(j),\qquad 1\le m_{E'}\le m_E,\quad m_{E'}\in\Z .
\] These schemes are projective over the parameter space of maps, and the list is finite. Such a quotient has no lower-dimensional torsion by semistability of~$E$, and belongs to~$\mathcal B_p$ by the quotient test. The kernel belongs to~$\mathcal B_p$ as well.

A morphism from~$E$ to another object of~$\mathcal B_p$ killing~$\sigma$ is zero by the kernel test. In particular the stabilizer has only the identity and its tangent space is zero. Thus the inertia is unramified and its identity section is a surjective open immersion. The open stack is an algebraic space~\cite[Tag 04SZ]{Stacks}, carrying the universal family. It is of finite type and quasi-separated by the framed presentation. It is smooth, with dimension on the fiber
\begin{equation*}
 N(u)+\dim\Ext^1(E,E)-\dim\End(E)=N(u)-C(u).
\end{equation*}

\emph{Uniqueness over a valuation ring.}
We use the noetherian valuative criteria in~\cite[Tag 0ARL]{Stacks}. Let~$R$ be a complete discrete valuation ring over~$B$, with uniformizer~$\pi$. For two families over~$R$ a generic isomorphism of pairs extends as a sheaf map after multiplication by the least nonnegative power~$\pi^j$, $j\ge0$. Indeed Hom commutes with localization, and maps to a flat family have no~$\pi$-torsion. If~$j>0$ the resulting map on the special fiber is nonzero by minimality, yet kills the section. This is impossible even after extension to a geometric fiber. The inverse also extends, and compositions agree with the identities by flatness. This gives separatedness.

\emph{Changes of lattice.}
For existence the criterion allows an extension of complete discrete valuation rings. We may take the residue field to be algebraically closed. Indeed, lift a monic irreducible polynomial of the residue field to a monic polynomial over the ring and adjoin a root. The resulting finite free algebra is local with maximal ideal generated by~$\pi$, hence is a discrete valuation ring with the prescribed simple residue extension. Iterate inside a chosen algebraic closure of the residue field. Directed unions along the resulting chain preserve the value group~$\Z$ and uniformizer, and completion at the end preserves the residue field. 

A lattice is a coherent~$R$-flat model of the generic sheaf on~$\mathcal S_R$. Start with a lattice~$L_0$ with pure special fiber by~\cite[Proposition 6.16]{HFJ}. We give the remaining semistable reduction argument to include changes of characteristic. At step~$i$ write~$E_i=L_i/\pi L_i$. For a proper subsheaf~$U_i\subset E_i$ with quotient~$V_i$, put
\begin{equation}\label{eq:modify}
 L_{i+1}=\ker(L_i\to V_i),\qquad
 0\longrightarrow V_i\longrightarrow E_{i+1}\longrightarrow U_i\longrightarrow0 .
\end{equation}
The new lattice is flat because it has no~$\pi$-torsion. The injection in~\eqref{eq:modify} comes from multiplication by~$\pi$.

We record what happens if multiplication by~$\pi$ eventually induces isomorphisms~$V_i\to V_{i+1}$. Restart the indices at that stage. The quotient~$L_0/L_j$ has filtration by~$L_i/L_j$ for~$0\le i\le j$, with graded pieces~$V_i$ for~$i<j$. Indeed $L_{i+1}=\pi L_i+L_{i+2}$ by surjectivity on successive quotients. Iterating this equality gives $L_{i+1}=\pi L_i+L_j$ for $i+1<j$. Hence
\[
 \pi^i(L_0/L_j)=L_i/L_j\qquad(0\le i\le j).
\] The successive isomorphisms give flatness over~$R/(\pi^j)$ by the local flatness criterion, or by lifting a residue-field basis on affine opens and using the graded pieces to test independence. These compatible quotients define an~$R$-point of the relative Quot scheme of~$L_0$ by completeness. Indeed, in an affine neighborhood of the special point the compatible ring maps have values in~$\varprojlim_j R/(\pi^j)=R$. The generic kernel therefore has polynomial~$P_{U_0}$. If a fixed map~$T_R\to L_0$ factors through each~$L_i$, the same argument on the Quot scheme of its cokernel gives a generic kernel containing the image of this map.

\emph{Semistable reduction.}
For each instability test below choose~$U_i$ to be the first Harder--Narasimhan term, that is, the maximal subsheaf of largest slope or reduced polynomial. For slope take it saturated, so the quotient is torsion free. Existence follows from the usual Harder--Narasimhan filtration for pure sheaves on a polarized projective variety. The maximal value for~$V_i$ is strictly smaller. Both~$U_i$ and~$V_i$ are pure of dimension~$d$, so the new special fiber is pure. Intersecting a subsheaf of~$E_{i+1}$ with~$V_i$ and projecting it to~$U_i$ in~\eqref{eq:modify} shows that the successive maximal values cannot increase.

In dimension two first test slopes. They stabilize in any infinite sequence since they are bounded below by the slope of the whole sheaf and have bounded denominators. Once they agree, $U_{i+1}\to U_i$ is injective, since a nonzero kernel in~$V_i$ would force the image to have slope larger than that of~$U_i$. The ranks stabilize. The cokernels are now zero-dimensional, by equality of degrees and ampleness. Consequently~$V_i\to V_{i+1}$ is injective with finite-length cokernel. These sheaves identify inside a fixed double dual, since an inclusion with finite-length cokernel induces an isomorphism of double duals on a smooth surface. The quotient of this double dual by the initial sheaf has finite length. The chain thus stabilizes. The preceding lattice argument would give a generic destabilizing subsheaf, a contradiction.

Now test reduced polynomials. In dimension two we have slope semistability, which is preserved at each step since both ends in~\eqref{eq:modify} have the common slope. Thus in either dimension only the constant term of the reduced polynomial can change. Again the maximal values stabilize by discreteness. The same kernel argument gives injections~$U_{i+1}\to U_i$. Multiplicities stabilize, and equal reduced polynomials then imply isomorphisms. Thus~$V_i\to V_{i+1}$ becomes an isomorphism, again contradicting generic semistability.

\emph{Extending the section.}
Write~$L_0$ now for the semistable lattice. By scaling the generic sheaf by a power of~$\pi$ we may arrange that the section extends and has nonzero reduction. Indeed~$\Hom(T_R,L_0)$ is finite and torsion free over~$R$, spans the generic Hom space, and has kernel~$\pi\Hom(T_R,L_0)$ under reduction to the special fiber. In~$\mathcal B_p$ take the smallest subobject~$U_i$ containing the reduced section. It exists by intersections and finite length. If it is proper, perform~\eqref{eq:modify}. The section lies in~$L_{i+1}$ and still has nonzero reduction since its image in~$U_i$ is the previous section. The new fiber belongs to~$\mathcal B_p$. The image of~$U_{i+1}\to U_i$ contains the reduced section, so the map is surjective by minimality. Thus the multiplicities are nondecreasing. An infinite sequence would again give eventual isomorphisms on the~$U_i$ and hence on the~$V_i$. The generic kernel constructed above would contain the generic section and be proper with the same reduced polynomial. This contradicts pair stability and proves existence.
\end{proof}

\subsection{Polynomial counts of pairs}\label{sec:diagonal}
Fix~$u\in\Gamma_b$ and a source~$T$ satisfying~\eqref{eq:uniform}. The key to comparing the two weights is that Chern classes of the universal pair generate the cohomology on every fiber of $\cP_T(u)\to B$. We use $q=y^2$ as a polynomial variable. Let~$Y$ be a complex fiber of~$\cP_T(u)$ and~$Y_Q$ the fiber at any point of~$B(\F_Q)$. Write~$b_i(Y)=\dim_\Q H^i(Y,\Q)$ for~$i\ge0$.

\begin{prop}\label{prop:poly}
The polynomial
\begin{equation*}
 B_{T,u}(q)=\sum_{j\ge0}b_{2j}(Y)q^j
\end{equation*}
is independent of the marked configuration in~$B$. It satisfies
\begin{equation}\label{eq:poly}
 P(Y;y)=B_{T,u}(y^2),\qquad
 \#Y_Q(\F_Q)=B_{T,u}(Q),\qquad
 b_{2j}(Y)\le p_{\rho+2}(j)\quad(j\ge0)\,.
\end{equation}
For a nonempty fiber the polynomial has degree~$N(u)-C(u)$ and satisfies~$q^{N(u)-C(u)} B_{T,u}(q^{-1})=B_{T,u}(q)$.
\end{prop}

The diagonal construction used below is that of Kononov, Lim, Moreira and Pi~\cite[Proposition 4.7 and Remark 4.8]{KLMP}. They explain its application to both sheaf dimensions on del Pezzo surfaces. We include it to specify the generators over the marked base and to keep their number independent of the twist.

\begin{proof}
\emph{The diagonal over~$\C$.}
Suppose first~$Y\ne\varnothing$ and put~$a=N(u)-C(u)$. On~$S\times Y$ write the universal pair as a complex~$I=[T\to\cE]$ in degrees zero and one, with~$T$ pulled back from~$S$. Write~$I_1,\cE_2$ for pullbacks from the two copies of~$S\times Y$ to~$S\times Y\times Y$, and~$p_{YY}$ for projection onto~$Y\times Y$. Consider the complex of relative derived maps
\begin{equation*}
 V=\mathbf R p_{YY*}\mathbf R\mathcal Hom(I_1,\cE_2).
\end{equation*}
It is perfect and commutes with derived base change, since the sheaves on the smooth product are perfect and the projection is smooth proper. At a pair of points~$(E,\sigma),(F,\tau)$ the fiber is the cone of
\begin{equation*}
 \RHom_S(E,F)\longrightarrow \RHom_S(T,F),\qquad f\longmapsto f\sigma .
\end{equation*}
The map on~$\Hom$ is injective by Definition~\ref{def:pair}. By~\eqref{eq:vanish} and~\eqref{eq:uniform} the cone has cohomology only in degree zero, of dimension~$a$. Hence~$V$ is a vector bundle of rank~$a$.

The second section~$\tau$ gives a section of~$V$. It vanishes precisely when~$\tau=f\sigma$ for some~$f:E\to F$. Such an~$f$ is surjective by the pair condition on~$F$, and is an isomorphism by equality of Hilbert polynomials. This test works on every base. Indeed the relative cone sequence after base change gives local lifts on the zero scheme. The lifts are unique since the cone has no negative cohomology. A lift is an isomorphism on fibers and hence on families by flatness and Nakayama's lemma. Thus the zero scheme is exactly the diagonal. Write $\Delta_Y\subset Y\times Y$ for this diagonal. Its codimension is the rank~$a$ of~$V$, so the section is regular and its class in rational cohomology is
\begin{equation}\label{eq:diagonal}
 [\Delta_Y]=c_a(V).
\end{equation}

\emph{Generators over the base.}
Complete~$D_1=H$ to a basis~$D_1,\ldots,D_\rho$ of~$\Lambda\otimes\Q$ using marked divisors. Put
\begin{equation*}
 \mathcal D=\{0,D_1,\ldots,D_\rho,2H\}.
\end{equation*}
Write~$p_Y:S\times Y\to Y$ for projection. Choose~$m\gg0$ uniformly on the relative pair space so that higher direct images vanish and the following bundles commute with base change.
\begin{equation*}
 U_D=p_{Y*}\big(\cE(mA+D)\big)\qquad (D\in\mathcal D).
\end{equation*}
Such a choice follows from the uniform boundedness in Section~\ref{sec:pairs}. The ranks are constant by Riemann--Roch. The Chern character~$\ch$ of a line bundle with divisor~$D$ is~$1+D+D^2/2$ on~$S$. The class~$\ch(\OO(2H))-2\ch(\OO(H))+1=H^2$ spans top cohomology. Thus these line bundle characters form a basis of~$H^*(S,\Q)$, since a plane blow-up adds the exceptional divisor in degree two and the quadric has the two ruling classes.

Grothendieck--Riemann--Roch gives, with~$\td(S)$ the Todd class of the tangent bundle,
\begin{equation*}
 \ch(U_D)=\int_S\ch(\cE)\exp(mA+D)\td(S).
\end{equation*}
Here~$\int_S$ denotes integration along the surface factor. The class~$\exp(mA)\td(S)$ is a unit. Nondegeneracy of the surface pairing therefore expresses every K\"unneth component on~$Y$ of~$\ch(\cE)$ in terms of the~$\ch(U_D)$. Applying the same formula to~$V$ expresses~$\ch(V)$ as sums of products of classes from the two factors, each polynomial in these generators. Indeed in the integrand one uses~$\ch(I_1^\vee)\ch(\cE_2)$, with~$[I_1]=[T]-[\cE_1]$ in the group of perfect complexes and duality multiplying the degree~$2j$ part by~$(-1)^j$.

Let~$R_Y$ be the subalgebra generated by the Chern classes~$c_j(U_D)$ for~$j\ge1$. By~\eqref{eq:diagonal} the diagonal class lies in~$R_Y\otimes R_Y$ since rational Chern classes and Chern characters determine one another. For projections~$p_i:Y\times Y\to Y$, every class~$\alpha$ is
\begin{equation*}
 \alpha=p_{2*}\big(p_1^*\alpha\smile[\Delta_Y]\big)\in R_Y .
\end{equation*}
Thus odd cohomology vanishes. There are at most~$\rho+2$ generators in each degree~$2j$, so counting monomials gives the bound in~\eqref{eq:poly}. The complex fiber is smooth by Proposition~\ref{prop:proper} and projective by Lin's theorem as applied after Definition~\ref{def:pair}. Purity gives the formula for~$P(Y;y)$, and Poincar\'e duality gives the symmetry.

\emph{Specialization.}
Choose a prime~$\ell$ invertible at the fibers being compared. Over~$B[1/\ell]$ use the \'etale Chern classes of the same relative bundles~$U_D$. Smooth proper base change identifies the cohomology of any geometric fiber with that of a common geometric generic fiber, compatibly with these classes. We recall the argument for algebraic spaces. Over the strict henselization~$U$ at the point, let~$j:\bar\eta\to U$ be a geometric generic point and~$j'$ its base change to the pair space. For constant coefficients~$\Z/\ell^h$, $h\ge1$, the closed stalk of~$\mathbf Rj_*$ is the coefficient group in degree zero by the strict local description of stalks. Smooth base change on \'etale charts gives the same assertion for the restriction of~$\mathbf Rj'_*$ to the special fiber. Thus the adjunction map from the constant sheaf to~$\mathbf Rj'_*$ of its generic restriction is an isomorphism on the special fiber. Proper base change applied to both complexes identifies the cohomology of the total space over~$U$ with that of each fiber in the comparison. The same applies with Tate twists, which are constant over~$U$. See~\cite[Tags 0EYU and 0DFW]{Stacks}. Passing to~$\Q_\ell$ gives the asserted comparison. Here the base is smooth over~$\Z$ and integral, so the strict local bases have a geometric generic point over the generic point of~$B$.

By the comparison of \'etale with singular cohomology on the complex projective fiber, all geometric fibers have zero odd cohomology. In degree~$2j$ the monomials above span after the Tate twist~$(j)$. This includes the empty case by comparison in degree zero. On the split fiber these monomials are defined over~$\F_Q$. Geometric Frobenius acts trivially after twisting, hence by~$Q^j$ before twisting, since on~$\Q_\ell(1)$ it acts by~$Q^{-1}$. The trace formula for the proper space~\cite[Theorem 4.2(ii)]{Sun} gives the point count in~\eqref{eq:poly}.
\end{proof}

\subsection{Removing the section}\label{sec:mass}
To pass from pairs to sheaves we stratify the space of sections by the subobject they generate. Given a semistable sheaf $E$ of reduced polynomial $p$ and a map $\sigma:T\to E$, write $\langle\sigma\rangle_p$ for the intersection of all subobjects of $E$ in $\mathcal B_p$ containing $\operatorname{im}\sigma$. By Lemma~\ref{lem:fixedcat} a finite subfamily attains the intersection. Its type indexes the terms in the recursion.

Put~$q=y^2$ and write~$M_u=P(\M(u);y)$, initially a rational function of~$y$. Set~$M_0=m_0(Q)=1$, $C(0)=N(0)=0$. We work up to size~$k(u)\le b$. At this cutoff we omit positive types with~$C(u)>k(u)^2$, whose stacks are empty by Lemma~\ref{lem:category}. The source~$T$ is as in~\eqref{eq:source}--\eqref{eq:uniform}.

We adapt the argument of Manschot and Mozgovoy~\cite[proof of Theorem 3.10]{MM} to both measures and both support dimensions.
\begin{lem}\label{lem:section}
For~$u\in\Gamma_b$,
\begin{equation}\label{eq:section}
 (q^{N(u)}-1)M_u
 =\sum_{\substack{a+v=u\\ a\in\Gamma_b,\ v\in\Gamma_b\cup\{0\}}}
 q^{-\chi(v,a)} B_{T,a}(q)M_v .
\end{equation}
The same identity holds with~$q=Q$ and each~$M_v$ replaced by~$m_v(Q)$, including the term on the left.
\end{lem}
\begin{proof}
The left side counts nonzero maps~$T\to E$ with~$E$ semistable. Indeed the fiber of such maps is $\mathbb A^{N(u)}\setminus\{0\}$ by~\eqref{eq:uniform}. For each such map $\sigma$ take the subobject~$U=\langle\sigma\rangle_p$, as in Proposition~\ref{prop:proper}. This gives a stable pair with target~$U$ and an exact sequence
\begin{equation*}
 0\longrightarrow U\longrightarrow E\longrightarrow V\longrightarrow0 ,
 \qquad [U]=a,\quad [V]=v .
\end{equation*}
Conversely any extension with these ends and such a pair has least subobject~$U$, by intersecting any competing subobject with~$U$. Over a finite field the geometric least subobject descends by uniqueness. With the ends identified, extension classes are parametrized by~$\Ext^1(V,U)$ and each has automorphism group~$\Hom(V,U)$ under addition. Their mass is~$Q^{-\chi(v,a)}$ by~\eqref{eq:vanish}. Forgetting the identification of~$V$ divides by~$|\Aut(V)|$ by orbit counting, while the pair has trivial stabilizer. Proposition~\ref{prop:poly} now gives the formula over~$\F_Q$.

Over~$\C$ one may keep the subobject as part of the data. After framing the middle sheaf as in Section~\ref{sec:pairs}, this amounts to using a relative Quot scheme, imposing the vanishing of the composite to the quotient and the open conditions on the ends and the pair. The resulting finite disjoint union maps bijectively on geometric points to the space of framed sheaves with a nonzero section. It has the same virtual polynomial. Indeed a bijective morphism of complex varieties is piecewise an isomorphism after reduction, by generic separability and induction on the closed complement. Divide both sides by the weight of the frame group.

To compute the weight with the subobject retained, frame~$V$ instead. Over the product of the complex pair scheme and the framed quotient locus for~$V$, stratify by the ranks of the differentials in the perfect complex of relative maps from~$V$ to~$U$. By~\eqref{eq:vanish} the two remaining cohomology bundles have fibers~$\Hom(V,U)$ and~$\Ext^1(V,U)$. On affine pieces the tautological extension class on the total space of the latter bundle lifts to an extension by the local-to-global Ext sequence. All other lifts of the same class are locally isomorphic to it, with the first bundle acting by automorphisms. Thus the relative weight is the quotient of the two affine-space weights, again~$q^{-\chi(v,a)}$. Explicitly, one may frame the middle sheaf on the chosen extension. Its frame bundle maps to the space with both frames by a torsor under the additive Hom bundle. Both frame and additive torsors are Zariski locally trivial, giving the stated quotient. Removing the frame of~$V$ proves~\eqref{eq:section}.
\end{proof}

Induction on~$k(u)$ in~\eqref{eq:section} shows that~$M_u$ belongs to~$\Q(q)$, is independent of the complex configuration, and specializes to~$m_u(Q)$ for every split model. Indeed the only divisions introduced are by powers of~$q$ and by~$q^{N(u)}-1$. These are nonzero at every~$Q>1$. Write~$M_u(q)$ for this rational function. Define~$F_u$ by
\begin{equation}\label{eq:normalize}
 F_u(q^{-1})=q^{C(u)}M_u(q).
\end{equation}
This proves~\eqref{eq:both}, without any lower bound on the field size.

\paragraph{Stabilization at infinity.}
Put~$x=q^{-1}$. By duality~$q^{C(a)-N(a)} B_{T,a}(q)=B_{T,a}(x)$, also for an empty space. Using~$C(a+v)=C(a)+2\chi(v,a)+C(v)$, we obtain
\begin{equation}\label{eq:stabilize}
 (1-x^{N(u)}) F_u(x)=B_{T,u}(x)+
 \sum_{\substack{a+v=u\\a,v\in\Gamma_b}}
 x^{N(v)-\chi(v,a)} B_{T,a}(x) F_v(x).
\end{equation}
Hold~$D$ fixed and let~$n$ tend to infinity. Each~$F_v$ is a fixed rational function, with a Laurent expansion bounded below in degree. Each exponent~$N(v)-\chi(v,a)$ tends to infinity and there are only finitely many terms. Hence for each~$j\in\Z$, the coefficient~$[x^j]F_u(x)$ equals~$[x^j]B_{T,u}(x)$ for all sufficiently large~$n$ depending on~$j$. In particular~$F_u$ is regular at zero and its coefficients are integers between zero and~$p_{\rho+2}(j)$ by Proposition~\ref{prop:poly}.

We need a bound on successive differences. Fix~$j\ge1$ and choose~$n$ in the stable range for both~$j$ and~$j-1$, also with~$N(u)-C(u)\ge2j$. If the complex fiber~$Y$ is empty the two coefficients are zero. Otherwise multiplication by an ample class~$\eta\in H^2(Y,\Q)$ is injective from degree~$2j-2$ to degree~$2j$ by hard Lefschetz. Thus the difference of coefficients is
\begin{equation}\label{eq:difference}
 [x^j]\big((1-x)F_u(x)\big)=\dim_\Q\big(H^*(Y,\Q)/(\eta)\big)^{2j}.
\end{equation}
By Section~\ref{sec:diagonal}, $\eta$ is a nonzero linear combination of the degree-two Chern classes used there. In the quotient we can eliminate one such generator. The remaining generators number at most~$\rho+1$ in degree two and~$\rho+2$ in every higher even degree. Counting monomials gives the upper bound~$b_{\rho+2}(j)$. In degree zero use~$p_{\rho+2}(0)=1$. This proves the difference bound in~\eqref{eq:bounds}.

\paragraph{Changing the source and bounding the poles.}
We need an integral test for divisibility. Recall that~$h\mid u$ means divisibility of~$r,c,e$ in their respective lattices.
\begin{lem}\label{lem:div}
Fix~$u\in\Gamma$, an integer~$h\ge1$ and a twist~$n$. Suppose~$h\mid N(u)$ for~$D=0$, for all marked basis elements~$D$ and for~$D=L+L'$ where~$L,L'$ are two possibly equal marked basis elements with~$L\cdot L'=1$. Then~$h\mid u$. In particular~$h\mid k(u)$.
\end{lem}
\begin{proof}
Take~$L=L'=l$ in a plane marking and~$L=f,L'=g$ on the quadric. Write~$N_D$ for~$N(u)$ with the indicated divisor. Then
\begin{equation*}
 N_D=e+(nA+D)\cdot c+\tfrac r2(nA+D)\cdot(nA+D+H).
\end{equation*}
The second difference~$N_{L+L'}-N_L-N_{L'}+N_0$ is~$r$. Since~$D\cdot(D+H)$ is even for every divisor, the first differences now give~$h\mid D\cdot c$ on the basis. The intersection matrix is unimodular, so~$h\mid c$. Finally~$N_0$ gives~$h\mid e$. The type~$u/h$ belongs to~$\Gamma$, and~$k(u)=h k(u/h)$.
\end{proof}

For any integer~$h\ge1$, at a primitive~$h$-th root of unity the pole order of~$M_u(q)$ is at most~$\lfloor k(u)/h\rfloor$. To prove this by induction use all the sources of Lemma~\ref{lem:div} with one sufficiently large~$n$. If~$h\mid k(u)$, each proper remainder~$v$ on the right of~\eqref{eq:section} has pole order at most~$k(u)/h-1$. Division on the left adds at most one. If~$h\nmid k(u)$, choose a source for which~$h\nmid N(u)$. There is then no additional pole. The argument includes~$v=0$ with pole order zero.

The product~$D_{k(u)}(x)$ vanishes at each such root with precisely this upper bound as its multiplicity. There are no other possible nonzero finite poles, and regularity at~$x=0$ is already proved. Consequently~$G_u=D_{k(u)}F_u$ is a polynomial, integral by the stabilization argument.

\paragraph{Bounding the degree.}
Write~$\ord_0$ for the least exponent of~$q$ at zero, with value~$+\infty$ for the zero function. In~\eqref{eq:section} the divisor~$q^{N(u)}-1$ is a unit at zero. Expanding recursively, a term from an ordered decomposition~$u=u_1+\cdots+u_m$ with~$1\le m\le k(u)$ and~$u_i\in\Gamma_b$ has order at least~$-\sum_{1\le i<j\le m}\chi(u_i,u_j)$, since every pair polynomial has nonnegative exponents. Hence
\begin{align*}
 \ord_0\big(q^{C(u)}M_u(q)\big)
 &\ge \min_{(u_i)}\tfrac12\Big(C(u)+\sum_i C(u_i)\Big)\\
 &\ge \tfrac12\big(C(u)+\min(\lambda_p,0)s(u)^2\big).
\end{align*}
Here~\eqref{eq:lambda} gives~$C(u_i)\ge\lambda_p s(u_i)^2$ and~$\sum_i s(u_i)^2\le s(u)^2$. With~$k=k(u)$, multiplication by~$D_k(q^{-1})$ subtracts~$k(k+1)/2$ from the order. The negative of the resulting order is the degree of~$G_u(x)$ when~$G_u\ne0$, giving~\eqref{eq:limits}.

\subsection{Recovering the coefficients}\label{sec:recover}\label{sub:model}
We finish the proof of Theorem~\ref{thm:main}. Fix~$u\in\Gamma$ and set~$k=k(u)$. If~$C(u)>k^2$, the stack is empty by Lemma~\ref{lem:category}. For $C(u)\le k^2$ put $L=L(u)$ and $R=\rho+2\ge3$. If $L<0$ the degree bound forces vanishing. For $L\ge0$ write
\begin{equation*}
 U(x)=(1-x)F_u(x)=\sum_{j\ge0}a_jx^j,\qquad
 D_k^+(x)=\sum_{i\ge0}e_ix^i,\qquad G_u(x)=D_k^+(x)U(x).
\end{equation*}
In particular~$e_0=1$, $e_1=0$ and~$e_i=0$ for~$i>k(k+1)/2-1$. We know~$0\le a_j\le b_R(j)$ and~$\deg G_u\le L$. The numbers~$b_R(j)$ strictly increase for~$j\ge0$. Appending a part of size one in an allowed color gives an injection, and the partition into ones of a different allowed color is missed.

For a split model with~$Q>b_R(L)$ compute
\begin{equation}\label{eq:integer}
 Z=Q^{L+C(u)}m_u(Q)D_k(Q^{-1})=Q^L G_u(Q^{-1}).
\end{equation}
This is an integer since~$G_u\in\Z[x]$ has degree at most~$L$. Ordinary positional reconstruction uses a height bound on polynomial coefficients, as in~\cite[Theorem 2.1]{HG}. Here the sharper bounds apply to the nonnegative coefficients of~$U$, which may be an infinite series. To recover them we use the integer weights~$A_n$ given by
\begin{equation}\label{eq:weights}
 A_n=\sum_{i=0}^n e_i Q^{n-i}\quad(0\le n\le L)\,,\qquad
 Z=\sum_{j=0}^L a_j A_{L-j}\,.
\end{equation}
The second equality follows by truncating~$D_k^+ U$ through degree~$L$ before evaluation. No omitted tail is being estimated.

For~$L=0$ the answer is~$a_0=Z$. Suppose~$L\ge1$. Then~$Q\ge3$, $A_0=1$ and~$A_1=Q$. For~$1\le n\le L$ one has~$|e_n|\le 2^{n-1}$, since subsets of~$\{2,\ldots,k\}$ of sum~$n$ give distinct ordered compositions of~$n$ by listing their parts in increasing order. There are~$2^{n-1}$ compositions by choosing breaks between successive ones. Hence induction gives
\begin{equation*}
 A_n=Q A_{n-1}+e_n\ge(Q-1)A_{n-1}\ge 2^n.
\end{equation*}
We claim that
\begin{equation}\label{eq:dominance}
 \sum_{i=0}^{n-1}b_R(L-i)A_i<A_n\qquad(1\le n\le L).
\end{equation}
For~$n=1$ this is the field size hypothesis. For~$n\ge2$ the induction bound on the sum through~$n-2$ shows that the left side of~\eqref{eq:dominance} is strictly less than
\begin{equation*}
 \big(1+b_R(L-n+1)\big)A_{n-1}
 \le b_R(L) A_{n-1}\le (Q-1) A_{n-1}\le A_n ,
\end{equation*}
by strict increase of~$b_R$.

Start with~$Z_0=Z$. For~$j=0,\ldots,L$ perform the divisions
\begin{equation}\label{eq:digits}
 a_j=\left\lfloor Z_j/A_{L-j}\right\rfloor,\qquad
 Z_{j+1}=Z_j-a_j A_{L-j}.
\end{equation}
Indeed~$Z_j=\sum_{i=j}^L a_i A_{L-i}$ by induction. The tail after the first term is nonnegative and strictly less than~$A_{L-j}$ by~\eqref{eq:dominance} with~$n=L-j$, and is zero for~$j=L$. These are therefore the required coefficients. Multiplying~$\sum_{j=0}^L a_j x^j$ by~$D_k^+(x)$ and discarding degrees above~$L$ recovers~$G_u$. This proves Theorem~\ref{thm:main}.\hfill$\square$

\paragraph{How much the numerical bounds alone imply.}
For~$k=1,2$ and~$L\ge1$ the sufficient threshold is sharp within the class of functions satisfying these coefficient, denominator and degree bounds. Indeed, if~$2\le Q\le b_R(L)$ consider
\begin{equation*}
 U_1(x)=\frac{x^{L-1}}{D_k^+(x)},\qquad U_2(x)=\frac{Qx^L}{D_k^+(x)}.
\end{equation*}
The corresponding functions~$F_i=U_i/(1-x)$ agree at~$x=1/Q$. Since~$D_k^+$ is either~$1$ or~$1-x^2$, each series satisfies the bounds on~$a_j$, and each product with~$D_k^+$ has degree at most~$L$. For~$L\ge2$ we can even add one to both series to fix the constant coefficient at one. This argument concerns the numerical constraints alone. It does not supply two geometric stacks with the same mass.

For a finite list of classes it suffices to choose a single split model over a field larger than the maximum threshold. The divisions use only the individual masses and numerical data. We construct such a model below and compute the masses directly in rank two in Section~\ref{sec:rank}.

\paragraph{Choosing the split model.}
For a prime~$\ell$ take~$Q=\ell^a$ with~$a\ge8$ and~$Q$ greater than the required thresholds. The plane and the quadric have their standard split models. For a plane blow-up at~$m\le8$ points take
\begin{equation}\label{eq:centers}
 [1:t_i:t_i^3],\qquad 1\le i\le m,\qquad
 t_1,\ldots,t_m\in\F_Q\ \text{linearly independent over }\F_\ell .
\end{equation}
Such elements exist because~$[\F_Q:\F_\ell]=a\ge m$. We check ampleness over the algebraic closure, including in characteristics two and three.

The strict transform of the integral cubic~$X^2 Z=Y^3$ in plane coordinates~$[X:Y:Z]$ has class~$H$. Its self-intersection is positive and it has nonnegative intersection with any other integral curve. Suppose a geometric integral curve has intersection zero with~$H$. Its square is negative by the intersection form and is~$-2$ by adjunction. It cannot be exceptional over the plane, since $H\cdot E_i=1$. Write~$b$ for its plane degree and~$m_i$ for its multiplicity at the~$i$-th center. In applying Cauchy's inequality we pad the list of multiplicities with zeros to length eight. Then
\begin{equation*}
 \sum_{i=1}^m m_i=3b\,,\qquad \sum_{i=1}^m m_i^2=b^2+2\,.
\end{equation*}
Cauchy's inequality gives~$b\le4$, with equality impossible since all multiplicities would be~$3/2$. For~$b=1,2$ the positive entries are respectively three or six ones. For~$b=3$ there is one two and seven ones, by subtracting the equations.

Substitution of~$[1:t:t^3]$ in the curve equation gives a nonzero polynomial of degree at most~$3b$ with no term of degree~$3b-1$. Indeed each monomial has degree $j+3h$ after substitution, with $j,h\ge0$ and $j+h\le b$, so $3b-(j+3h)=3(b-j-h)+2j$ cannot be one. It is nonzero since the curve is not the given cubic. Each~$t_i$ is a root of multiplicity at least~$m_i$ when~$m_i>0$. Thus the degree is~$3b$ and~$\sum_{i=1}^m m_i t_i=0$, contradicting independence since some entry is one. The Nakai--Moishezon criterion now gives ampleness of~$H$.

Any marked divisor~$A$ ample on the complex realization remains ample on every split model with this marking. Indeed~$A^2>0$ and~$A\cdot H>0$. The intersection form gives~$A\cdot C>0$ for every integral curve~$C$ of nonnegative square, since~$H\cdot C>0$. A negative curve has~$C^2=-1$ and~$H\cdot C=1$ by adjunction. On the complex realization the corresponding class~$D$ has~$e(\OO(D))=1$ by Riemann--Roch and~$H\cdot(K-D)<0$. Duality gives~$h^2(\OO(D))=0$, so~$D$ is effective. Hence it also pairs positively with~$A$. This proves the assertion by the same ampleness criterion.

The finite calculation allows any chosen very ample multiple of~$A$. If one is not supplied, try successive multiples and their complete linear systems until the sections have no common zero and separate all geometric subschemes of length two. These are finite algebraic tests. For the second one, push the restricted line bundle on the universal length-two family to the Hilbert scheme of two points. The resulting bundle has rank two by finite flatness. Failure of surjectivity of evaluation is a determinantal locus on this projective Hilbert scheme. Geometric emptiness is tested by homogeneous ideals. Global sections commute with field extension. Separation of length-two subschemes over an algebraic closure gives a closed immersion, which descends to the ground field~\cite[Tags 0E8T and 02L6]{Stacks}. Ampleness ensures termination.

\subsection{Local invariants on del Pezzo surfaces}\label{sec:local}\label{sub:points}

To deduce Proposition~\ref{prop:vlocal} from the recovered surface weights, consider the pair $(F,\phi)$ of~\eqref{eq:field} associated to a semistable local sheaf $E$.

For positive rank $K\cdot H=-H^2<0$. For curves $H\cdot\gamma>0$ for every nonzero effective class $\gamma$, so~\eqref{eq:double} holds. Proposition~\ref{prop:vinverse} therefore gives
\[
 E\text{ semistable on }X\quad\Longleftrightarrow\quad
 F=\pi_*E\text{ semistable on }S
\]
in the two support dimensions. Once $F$ is semistable, Lemma~\ref{lem:category} gives $\Hom(F,F(K))=0$. Thus $\phi=0$, which means precisely that the ideal of the zero section annihilates~$E$.

The relative argument of Section~\ref{sec:ordered} gives vanishing also over nonreduced bases. Thus the local semistable stack identifies with the surface stack, and Lemma~\ref{lem:fullfiber} gives~$J_{A,p}=I_p$.

For positive dimension the logarithm also has a direct interpretation in terms of chains of subsheaves. For~$m\ge1$ and~$u_1,\ldots,u_m\in\Gamma$ consider flags~$0=F_0\subsetneq F_1\subsetneq\cdots\subsetneq F_m$ with~$F_i/F_{i-1}\in\mathcal B_p$ of type~$u_i$. Their stack has weight
\begin{equation*}
 q^{-\sum_{1\le i<j\le m}\chi(u_j,u_i)}\prod_{i=1}^m M_{u_i}(q)
\end{equation*}
by the extension calculation of Lemma~\ref{lem:section}. Its product with~$t^{C(\sum_i u_i)}$ is~$\prod_i t^{C(u_i)}M_{u_i}(q)$ by symmetry. Thus the alternating sums of flags with coefficients~$(-1)^{m-1}/m$ give the ordinary logarithm in~\eqref{eq:dt}. This comparison uses only the weights of ordinary surface extensions.

\paragraph{The logarithm at the numerical specialization.}
Equation~\eqref{eq:local} is~\eqref{eq:normalize} since~$t^2=q$. Work modulo terms with~$k(u)>b$. Define
\begin{equation*}
 J_T=1+\sum_{u\in\Gamma_b}t^{C(u)} B_{T,u}(q)z^u,\qquad
 \sigma_N(z^u)=q^{N(u)}z^u ,
\end{equation*}
where~$T$ is as in~\eqref{eq:source}--\eqref{eq:uniform} and~$\sigma_N$ fixes coefficients. Additivity of~$N$ makes this a ring homomorphism. Multiplying~\eqref{eq:section} by~$t^{C(u)}$ gives
\begin{equation}\label{eq:ratio}
 \sigma_N(I_p)=J_T I_p,\qquad
 (q^{N(u)}-1)[z^u]\log I_p=[z^u]\log J_T .
\end{equation}
For~$u\in\Gamma_b$ the right side of the second identity is a Laurent polynomial in~$y$ over~$\Q$. As~$N(u)>0$, the polynomial~$y^{2N(u)}-1$ has only simple roots. Hence a pole of~$[z^u]\log I_p$ at~$y_0\in\C^\times$ is simple, and the order of~$y_0^2$ must divide~$N(u)$ for every admissible source. Applying Lemma~\ref{lem:div} at one sufficiently large twist shows that this order divides~$u$. In particular~$\epsilon(y)$ cancels the possible pole at one. The factors~$\ell_h(y)$ in~\eqref{eq:cover} tend to~$h^{-2}$, proving existence of both limits. Reconstructing the coefficients of~$I_p$ to the prescribed order suffices for both logarithms by additivity of~$k$. A product contributing at~$u/h$ gives a semistable direct sum of type~$u$ by repeating each summand~$h$ times. Hence a type outside the numerical list in this range contributes nothing, even after removing covers.

For the last assertion of Proposition~\ref{prop:vlocal}, every nonzero effective subcycle on a del Pezzo surface has positive anticanonical degree. Proposition~\ref{prop:vintrinsic} now gives polarization independence. Proposition~\ref{prop:wall} also gives a proof on the surface using strictly ordered extensions.

\paragraph{Sheaves of finite length.}
For a sheaf of finite length $n\ge1$ extend the notation of~\eqref{eq:types} by setting
\[
 u_n=(0,0,n),\qquad s(u_n)=n,\qquad P_{u_n}(j)=n,\qquad p_{u_n}=1,\qquad z^{u_n}=z^n.
\]
We abbreviate $u_n$ to $n$ in the arguments of the invariants. Every nonzero subsheaf has the same reduced polynomial, so every such sheaf is semistable for every~$A$. The surface self-pairing is zero. Although the field~$\phi$ on the pushforward may be nonzero, the full inverse image formula~\eqref{eq:dimred} gives
\[
 I_{\rm pt}:=1+\sum_{n\ge1}P(\M_A(u_n);y)z^n
 =1+\sum_{n\ge1}J_A(u_n;y)z^n .
\] We use~\eqref{eq:localDT} and~\eqref{eq:dt} for these equal series. For a series~$V=V(y,z)$ of positive size write
\begin{equation*}
 \Exp V=\exp\left(\sum_{h\ge1}V(y^h,z^h)/h\right).
\end{equation*}
This is inverse to the plethystic logarithm of Section~\ref{sub:inverse} by~$\sum_{h\mid n}\mu_{\rm ar}(h)=\mathbf1_{n=1}$, obtained by expanding the product of~$1-1$ over the distinct primes dividing~$n$. The surface series is
\begin{equation*}
 I_{\rm pt}=\Exp\left(\frac{1+\rho q+q^2}{q-1}\frac{z}{1-z}\right).
\end{equation*}
Indeed the motivic Feit--Fine product on the affine plane has factors~$(1-q^{2-m}z^j)^{-1}$ for~$m,j\ge1$ after taking weights. Decomposition by support replaces the plane by~$S$ by raising the motivic product to the power~$[S]/[\mathbb A^2]$ in the geometric power structure~\cite[Remark 1.12 and Theorems 5.2, 5.5]{FR}. Here brackets denote classes of varieties with the cut-and-paste relation. The class of~$S$ is~$1+\rho[\mathbb A^1]+[\mathbb A^1]^2$ by the blow-up formula. Each affine-line power in the exponent shifts the corresponding power inside a factor~\cite[(6)]{BM}. Thus for each~$j$ the sum of the shifted weights is~$(1+\rho q+q^2)\sum_{m\ge1}q^{-m}$, giving the formula in the expansion at infinity. Consequently for~$n\ge1$,
\begin{equation*}
 \begin{aligned}
 \Omega_{X,A}(n;y)&=\Omega_{S,A}(n;y)=-\frac{1+\rho y^2+y^4}{y},\\
 \Om_{X,A}(n;y)&=\Om_{S,A}(n;y)=\sum_{h\mid n}\ell_h(y)\Omega_{S,A}(n/h;y^h).
 \end{aligned}
\end{equation*}
No finite-field input is needed in this dimension.

\subsection{Counting rank-two bundles by sections}\label{sec:rank}
In rank two a direct count can supply the input for reconstruction. Take $A=H$. We count the zero schemes of sections and correct for bundles admitting more than one section up to scale. For a type~$u=(2,D,1)$ of anticanonical degree~$H\cdot D=1$ set
\begin{equation*}
 n=(D^2+3)/2.
\end{equation*}
By Riemann--Roch the integer~$n$ is the second Chern number. The Hodge index inequality gives~$D^2\le1/H^2$, so~$n\le2$. For the following polynomial in an indeterminate~$q$ we use the rank~$\rho$ of the divisor lattice.
\begin{equation}\label{eq:rankpoly}
 B_n(q)=
 \begin{cases}
 0 & n<0,\\
 1 & n=0,\\
 1+(\rho-1)q+q^2 & n=1,\\
 1+9q+45q^2+9q^3+q^4 & n=2 .
 \end{cases}
\end{equation}
\begin{prop}[Rank two in anticanonical degree one]\label{prop:vrank}
For these types every semistable sheaf is a stable vector bundle. For every split model over~$\F_Q$,
\begin{equation*}
 (Q-1)m_u(Q)=B_n(Q).
\end{equation*}
On the complex local surface,
\begin{equation}\label{eq:rankdt}
 \Omega_{X,A}(u;y)=\Om_{X,A}(u;y)=y^{-2n}B_n(y^2).
\end{equation}
The last row of~\eqref{eq:rankpoly} occurs only when~$H^2=1$ and~$D=H$.
\end{prop}
The last row agrees with the Betti numbers of the complex moduli fourfold computed by Casagrande, Codogni and Fanelli~\cite[Proposition 6.1]{CCF}.

\paragraph{A forced extension.}
For Proposition~\ref{prop:vrank} we work over an algebraically closed field or on a split model over a finite field, testing stability geometrically. Write~$I_Z$ for the ideal of a finite subscheme~$Z\subset S$, allowing the empty scheme.
For a divisor class $D$ with sections let $|D|$ denote the complete linear system, the projective space of nonzero sections of $\OO_S(D)$ up to scalars. Let~$V$ be semistable of type~$(2,D,1)$ with~$H\cdot D=1$. Every rank-one subsheaf has integral slope, so slope semistability at slope~$1/2$ implies slope stability. Since~$\mu(\OO_S(K))=-H^2<1/2$, we have~$\Hom(V,\OO_S(K))=0$. Duality gives~$H^2(V)=0$ and hence~$h^0(V)\ge1$. The image of a nonzero section is saturated. Indeed, enlarge it to make the quotient torsion free. The double dual of the enlarged rank-one sheaf is a line bundle~$\OO(B)$ with~$B$ effective. Stability gives~$H\cdot B<1/2$, so~$B=0$. The composite~$\OO_S\to\OO_S$ is a nonzero scalar, proving the assertion. The quotient has double dual~$\OO_S(D)$, and a splitting would give a subsheaf of slope one. Thus we have a nonsplit sequence
\begin{equation}\label{eq:rankext}
 0\longrightarrow\OO_S\longrightarrow V\longrightarrow I_Z(D)
 \longrightarrow0,\qquad \operatorname{length}Z=n.
\end{equation}
Indeed~$e(I_Z(D))=e(V)-e(\OO_S)=0$, so the length is~$e(\OO_S(D))=1+(D^2+1)/2$. This excludes~$n<0$.

We record the possibilities for the determinant.
\begin{itemize}
\item If~$n=0$, then~$D^2=-3$ and~$D$ is not effective. Indeed every effective divisor of anticanonical degree one is geometrically integral by ampleness. Its arithmetic genus~$1+(D^2-H\cdot D)/2$ would be negative.
\item If~$n=1$, then~$D^2=-1$. Riemann--Roch and duality give~$h^0(\OO(D))\ge1$. Its divisor is unique by negative self-intersection and is a smooth rational curve by the genus formula. The line bundle of degree one obtained by restricting~$H$ identifies this curve with~$\PP^1$ over the ground field.
\item If~$n=2$, then~$D^2=1$. Equality in the Hodge index inequality forces~$H^2=1$ and~$D=H$.
\end{itemize}

Conversely for every~$Z$ of the indicated length one has
\begin{equation}\label{eq:oneext}
 \Ext^1(I_Z(D),\OO_S)\simeq H^1(I_Z(D-H))^\vee,\qquad
 h^1(I_Z(D-H))=1.
\end{equation}
For~$n\le1$ the line bundle~$\OO(D-H)$ has no sections, since~$H\cdot(D-H)\le0$ and~$D\ne H$. The second cohomology vanishes by duality. Its Euler characteristic is~$n-1$, which drops to~$-1$ after imposing~$Z$. For~$n=2$ use~$H^1(I_Z)=H^0(\OO_Z)/H^0(\OO_S)$. Here and below~$H^1(\OO_S)=H^2(\OO_S)=0$ by the marked construction.

A nonsplit extension is slope stable. A rank-one destabilizer has degree at least one. Its map to~$I_Z(D)$ must be nonzero, since it cannot map nontrivially to~$\OO_S$. On double duals the map is an isomorphism by degree and ampleness. Its image is therefore~$I_W(D)$ for~$W\supset Z$ finite. A lift of this inclusion would split the pullback of~\eqref{eq:rankext}. But pullback on~$\Ext^1$ is injective, dual to the surjection
\begin{equation*}
 H^1(I_W(D-H))\longrightarrow H^1(I_Z(D-H))
\end{equation*}
given by the inclusion with zero-dimensional cokernel. This also proves stability after scalar extension.

Every such~$V$ is locally free. Indeed its double dual is slope stable by intersecting any possible destabilizer with~$V$. If the quotient by~$V$ has positive length~$a$, the same saturation argument applied to the induced section of~$V^{\vee\vee}$ gives a nonsplit sequence as in~\eqref{eq:rankext}, with~$Z$ replaced by a scheme~$Z'$ of length~$n-a$ since~$e(V^{\vee\vee})=1+a$. A negative length is impossible. For~$n=1$ and length zero, the extension group vanishes since~$h^1(\OO(D-H))=0$. For~$n=2$ and length at most one it vanishes since~$h^1(I_{Z'})=0$ for every~$Z'$ of such length. This contradicts stability. A reflexive sheaf on a smooth surface is locally free. In a local basis, if the section has entries $a,b$, wedging against the section maps the bundle to its determinant by $(x,y)\mapsto ay-bx$. Its image ideal is $(a,b)$ and equals the ideal of $Z$, because the induced map on the double dual of the quotient is an isomorphism away from finitely many points and hence everywhere. Thus $Z$ is indeed the zero scheme of the section.

\paragraph{The extra sections.}
Over~$\F_Q$ isomorphism classes of pairs~$(V,s)$ with~$s\ne0$ correspond to rational length-$n$ subschemes. Indeed~$s$ determines the quotient in~\eqref{eq:rankext}, and its inclusion into its double dual recovers~$Z$. For fixed~$Z$ all nonzero classes in~\eqref{eq:oneext} differ by a scalar on the quotient. Each bundle has only scalar automorphisms by geometric stability, so it contributes~$(Q^{h^0(V)}-1)/(Q-1)$ such classes.

We have~$h^0(V)=1+h^0(I_Z(D))$. For~$n=0$ this equals one. For~$n=1$ it equals two precisely for points of the unique exceptional curve in~$|D|$. Otherwise it is one. The~$Q+1$ points of this curve account for~$Q+1$ section classes, hence exactly one bundle with~$h^0(V)=2$.

For~$n=2$ the anticanonical system is a pencil. Indeed~$h^0(\OO(H))\ge2$ by Riemann--Roch. Every member~$C$ is geometrically integral of arithmetic genus one and is Gorenstein with dualizing sheaf~$\omega_C\simeq\OO_C$ by adjunction. The degree-one bundle~$\OO_C(H)$ has one section by duality and Riemann--Roch. Restricting~$\OO(H)$ to~$C$ gives~$h^0(\OO(H))=2$. Two distinct members intersect in a single reduced rational point~$o$, smooth on each since the local intersection number is one. Thus~$\OO_C(H)=\OO_C(o)$. A scheme~$Z$ of length two cannot lie on two distinct members, since their intersection has length one. Thus~$h^0(V)=2$ precisely when~$Z$ lies on a member of the pencil, which is then unique and defined over the ground field if~$Z$ is. The remaining bundles have one section up to scalars.

\begin{lem}\label{lem:pencil}
For every member~$C$ of this pencil defined over~$\F_Q$, including a singular member, the number of rational length-two subschemes of~$C$ equals~$(Q+1)\#C(\F_Q)$.
\end{lem}
\begin{proof}
For a torsion-free rank-one sheaf~$J$ on~$C$, define its degree by~$e(J)-e(\OO_C)=e(J)$. A nonzero map between such sheaves is injective and the length of its cokernel is the difference of degrees. In particular a sheaf of degree one has a unique nonzero section up to scalar by duality, since it cannot map nontrivially to~$\OO_C$.

Put~$L=\OO_C(3o)$. For~$Z\subset C$ of length two put $I_{Z/C}=\ker(\OO_C\to\OO_Z)$. The sheaf~$I_{Z/C}\otimes L$ has degree one. Thus~$Z$ lies in a unique divisor~$B$ of~$|L|$. This degree-three Cartier divisor is a finite Gorenstein scheme. In its coordinate algebra the annihilator of the ideal of~$Z$ is the ideal of a subscheme of length one, and taking annihilators again returns the original ideal. Indeed an Artinian Gorenstein algebra over a finite field has a perfect multiplication pairing after applying a suitable linear functional. On each local factor take a functional nonzero on the socle, the subspace killed by the maximal ideal. In each local factor every nonzero ideal contains the socle, so the pairing is nondegenerate. Orthogonal complements of ideals are their annihilators. This proves the length assertion and the involution.

Consequently~$Z$ corresponds bijectively to a pair~$(p,B)$ with~$p\in C(\F_Q)$ and~$B\in|L|(\F_Q)$ containing~$p$. For each~$p$ the space~$H^0(I_{p/C}\otimes L)$ has dimension two, again by degree and duality, even when~$p$ is singular. There are~$Q+1$ choices of~$B$.
\end{proof}

\paragraph{The mass and the local invariant.}
Write~$s_Q=1+\rho Q+Q^2=\#S(\F_Q)$ and for~$0\le n\le2$ let~$\nu_n$ count ground-field isomorphism classes of the bundles under consideration with~$h^0(V)=2$. Then~$\nu_0=0$, $\nu_1=1$ and
\begin{equation*}
 \nu_2=\sum_{C\in|H|(\F_Q)}\#C(\F_Q)=s_Q+Q
\end{equation*}
in degree one, by Lemma~\ref{lem:pencil} and division by~$Q+1$. Each point off the base point occurs in one rational member and~$o$ occurs in all~$Q+1$ members.

Denote the space of length-$n$ subschemes by~$S^{[n]}$. Removing the~$Q$ excess choices for every bundle with two independent sections gives
\begin{equation}\label{eq:rankcount}
 (Q-1)m_u(Q)=\#S^{[n]}(\F_Q)-Q \nu_n .
\end{equation}
The first two Hilbert scheme counts are~$1,s_Q$. For the third,
\begin{equation*}
 \#S^{[2]}(\F_Q)=\binom{s_Q}{2}
 +\frac{1+\rho Q^2+Q^4-s_Q}{2}+(Q+1)s_Q .
\end{equation*}
The three terms count pairs of rational points, conjugate pairs and double points with a tangent direction. Indeed~$\#S(\F_{Q^2})=1+\rho Q^2+Q^4$ on a split model. The nonrational points over~$\F_{Q^2}$ form orbits of size two, and the tangent lines at a rational point form~$\PP^1(\F_Q)$. For~$n=2$ we have~$\rho=9$. Substitution in~\eqref{eq:rankcount} gives~\eqref{eq:rankpoly} in all cases.

Every type with the same reduced polynomial has even rank since its Euler characteristic is half its rank. Thus~$k(u)=1$ and there are neither smaller summands nor multiple covers at~$u$. By Theorem~\ref{thm:main} the stack weight is~$B_n(q)/(q-1)$, since this equality holds at infinitely many field sizes. With~$q=y^2$, $C(u)=1-2n$ and~$\epsilon(y)t=q-1$, the normalization in~\eqref{eq:dt} gives
\begin{equation*}
 \epsilon(y)t^{1-2n}\frac{B_n(q)}{q-1}=y^{-2n}B_n(y^2)\,.
\end{equation*}
The local formula~\eqref{eq:rankdt} follows by Proposition~\ref{prop:vlocal}.\hfill$\square$

\subsection{Reconstruction examples and sharp bounds}\label{sec:examples}
\paragraph{Two points on a degree-five surface.}
Blow up the plane at the three coordinate points and~$[1:1:1]$, in general linear position in every characteristic. Take~$A=H$ and~$u=(1,0,-1)$. Here~$\rho=5$. Every torsion-free sheaf of type~$u$ is an ideal of colength two since its double dual is a line bundle of class zero, hence trivial. These ideals are stable with scalar automorphisms, so the mass is the length-two count divided by~$Q-1$.

With~$s_Q=1+5Q+Q^2$, the length-two count of Section~\ref{sec:rank} gives
\begin{equation*}
 (Q-1)m_u(Q)=\binom{s_Q}{2}+\frac{1+5Q^2+Q^4-s_Q}{2}+(Q+1)s_Q.
\end{equation*}
We abbreviate $k=k(u)$ and $L=L(u)$ in the examples. Here~$k=1$, $C(u)=\lambda_p=-3$, $L=4$ and~$W_u=p_7(4)-p_7(3)=350$. At~$Q=353$, equation~\eqref{eq:integer} gives~$Z=(Q-1)m_u(Q)=15793943651$. Since~$D_1^+=1$, the weights in~\eqref{eq:weights} are powers of~$Q$. The coefficients in ascending degree are~$1,6,21,6,1$. Hence
\begin{equation*}
 G_u(x)=1+6x+21x^2+6x^3+x^4,\qquad
 \Omega_{S,A}(u;y)=\Om_{S,A}(u;y)=y^{-4}G_u(y^2).
\end{equation*}
Rank one excludes proper splittings. In all the examples Proposition~\ref{prop:vlocal} gives the same values on $X$.

\paragraph{Two rank-two calculations.}
On the same degree-five surface take~$u=(2,E_1,1)$. We have~$k=1$, $C(u)=-1$, $\lambda_p=-11/20$, $L=2$, $W_u=35-7=28$. At~$Q=32$, equation~\eqref{eq:rankcount} gives~$Z=(Q-1)m_u(Q)=1153$. Its expansion~$32^2+4\cdot32+1$ recovers
\begin{equation*}
 G_u(x)=1+4x+x^2,\qquad \Omega_{S,A}(u;y)=y^{-2}+4+y^2 .
\end{equation*}

For~$H^2=1$ take~$u=(2,H,1)$. Now~$\rho=9$, $k=1$, $C(u)=-3$, $\lambda_p=-3/4$, $L=4$ and~$W_u=1925-418=1507$. Use the eight centers of~\eqref{eq:centers} over~$\F_{2048}$. At this field size~\eqref{eq:rankcount} gives
\begin{equation*}
 Z=(Q-1)m_u(Q)=17669684217857
 =Q^4+9Q^3+45Q^2+9Q+1 .
\end{equation*}
Thus the coefficient in the middle of~$\Omega_{S,A}(u;y)$ is~$45$. Omitting the correction in~\eqref{eq:rankcount} would give~$55$.

\paragraph{Sharp pole orders in every rank.}
On any split del Pezzo surface with~$A=H$, take~$u=r[\OO_S]$ for~$r\ge1$. Then~$k=r$, $C(u)=r^2$. Every semistable~$E$ of this type has~$H^2(E)=0$ by duality and the slope inequality, so~$h^0(E)\ge r$. A nonzero section embeds~$\OO_S$ as a subobject of the same reduced polynomial. The quotient is semistable if nonzero. Induction and~$H^1(\OO_S)=0$ give~$E\simeq\OO_S^{\oplus r}$, also over a split finite field. Counting ordered bases gives
\begin{equation*}
 m_u(Q)=\frac1{\prod_{i=0}^{r-1}(Q^r-Q^i)},\qquad
 F_u(x)=\frac1{D_r(x)} .
\end{equation*}
Thus the bound~$\lfloor k/h\rfloor$ for the pole order at a primitive~$h$-th root cannot in general be decreased.

\paragraph{A strictly semistable calculation on the plane.}
Take~$A=l$ on~$\PP^2$, $v=(0,l,1)$ and~$u=2v$. The reduced polynomial is~$j+1$. The direct sum of two line structure sheaves is strictly semistable of type~$u$. We use the familiar matrix presentation of conic sheaves, recalled over~$\C$ in~\cite[p.~1]{DM}. We justify it over the counting field to keep track of the full automorphism groups.

\paragraph{The presentation.}
For the standard embedding the Hilbert polynomial~$P_u(j)=2j+2$ gives~$r_0=2$ and~$D=0$ in~\eqref{eq:onebound}. Thus~$m=m_{\rm test}=0$, and~$h=P_u(0)=2$ and~$w=3h-P_u(1)=2$ in~\eqref{eq:finiteW}. The algorithm enumerates two-dimensional subspaces of a six-dimensional space. We spell out the geometry of the test in this case.

\noindent
Write~$E(i)=E(il)$. If~$E$ is semistable of type~$u$, then~$H^0(E(-1))=0$. Over an algebraic closure the image of a nonzero section would be a pure cyclic quotient~$\OO_C$ of~$\OO_{\PP^2}$. Such a quotient is the structure sheaf of a plane divisor. Indeed its ideal agrees in codimension one with the ideal of that divisor, and the discrepancy would give a finite-length subsheaf. The degree is one or two, and~$e(\OO_C)=1$ in both cases by the divisor sequence. This contradicts semistability of~$E(-1)$ with reduced polynomial~$j$.

Since~$e(E(-1))=0$, also~$H^1(E(-1))=0$. A sheaf~$B$ on the plane is~$0$-regular if~$H^1(B(-1))=H^2(B(-2))=0$. Such a sheaf is generated by sections and has no higher cohomology~\cite[Tag 08A2]{Stacks}. Thus~$E$ is generated by its two sections. The kernel~$\mathcal K$ of evaluation satisfies~$H^1(\mathcal K)=H^2(\mathcal K(-1))=0$ by the evaluation sequence. Hence~$\mathcal K(1)$ is~$0$-regular and is generated by~$e(\mathcal K(1))=6-4=2$ sections. The resulting surjection from~$\OO^2$ has zero kernel by rank and torsion freeness. We have proved
\begin{equation}\label{eq:conic}
 0\longrightarrow\OO(-1)^2\xrightarrow{\,B\,}\OO^2
 \longrightarrow E\longrightarrow0,\qquad \det B\not\equiv0 .
\end{equation}
Conversely a matrix of linear forms with nonzero determinant polynomial gives an injection. Its cokernel is pure by the depth lemma at closed points, and has~$H^0(E(-1))=0$ by~\eqref{eq:conic}. Any destabilizing subsheaf would have positive Euler characteristic after twisting by~$-1$, hence a section, a contradiction. The two choices of basis in the presentation correspond to bases of~$H^0(E)$ and~$H^0(\mathcal K(1))$. Every isomorphism lifts uniquely to the corresponding changes of bases. In particular we divide by both general linear groups, including the diagonal scalars.

\paragraph{The mass.}
Write~$B=X_0B_0+X_1B_1+X_2B_2$ in homogeneous coordinates, with~$B_i\in\operatorname{Mat}_2(\F_Q)$ for~$0\le i\le2$. Its determinant vanishes identically exactly when all three matrices kill a common line or have images in a common line, allowing the zero triple. In fact all nonzero matrices in their span must have rank one. Two with different kernels and different images would have invertible sum. If two kernels differ, the two images therefore agree and any matrix of rank one with another image would have to share both kernels. The converse is immediate in bases adapted to the common line. This works even in characteristic two.

Outside the zero triple each common line, if present, is unique. Fixing one line leaves six free entries, and fixing both leaves three. Inclusion-exclusion gives
\begin{equation}\label{eq:conicmass}
 m_u(Q)=\frac{Q^{12}-1-2(Q+1)(Q^6-1)+(Q+1)^2(Q^3-1)}
                 {Q^2(Q-1)^2(Q^2-1)^2}.
\end{equation}

As a small check, at~$Q=2$ there are~$(2^6-1)(2^6-2)/|\GL_2(\F_2)|=651$ subspaces in~\eqref{eq:finiteW}. With independent columns there is no common kernel. A fixed common image line leaves a two-dimensional subspace of the three-dimensional space of linear forms, giving seven choices. Removing~$3\cdot7$ leaves~$630$, so the mass is~$630/6=105$.

\paragraph{Recovering a negative coefficient.}
Here~$k=s(u)=2$, $C(u)=-4$, $\lambda_p=-1$ and~$L=7$. For~$R=\rho+2=3$ the first eight values of~$p_3$ are
\begin{equation*}
 1,\ 3,\ 9,\ 22,\ 51,\ 108,\ 221,\ 429 .
\end{equation*}
Thus~$W_u=429-221=208$. We use just the value of~\eqref{eq:conicmass} at~$Q=211$. The initial integer in~\eqref{eq:integer} is~$Z_0=(Q-1)(Q^2-1)m_u(Q)$. Since~$D_2^+(x)=1-x^2$, the weights are~$A_0=1$, $A_1=Q$ and~$A_i=Q^i-Q^{i-2}$ for~$2\le i\le7$.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$j$ & $Z_j$ & $A_{7-j}$ & $a_j$\\
\midrule
0 & 18708979649014629 & 18619475035310520 & 1\\
1 & 89504613704109 & 88243957513320 & 1\\
2 & 1260656190789 & 418217808120 & 3\\
3 & 6002766429 & 1982074920 & 3\\
4 & 56541669 & 9393720 & 6\\
5 & 179349 & 44520 & 4\\
6 & 1269 & 211 & 6\\
7 & 3 & 1 & 3\\
\bottomrule
\end{tabular}
\end{center}
Multiplying the recovered truncation by~$1-x^2$ through degree seven gives
\begin{equation}\label{eq:recovered}
 G_u(x)=1+x+2x^2+2x^3+3x^4+x^5-x^7 .
\end{equation}
In particular the degree bound is attained. At~$Q=2$ the mass is~$105$. The alternative~$F_u(x)+x^2(1-2x)$ agrees at~$x=1/2$ and has the same cleared degree. After multiplication by~$1-x$ the coefficients in degrees two through four change from~$3,3,6$ to~$4,0,8$, within the bounds~$6,13,29$. Thus the numerical bounds alone can allow ambiguity at a small field. We make no claim of a second geometric realization.

\paragraph{The two logarithms.}
Every semistable sheaf of type~$v$ is the structure sheaf of a line. Indeed $e(E)=1$ and $H^2(E)=0$ give a section. Its cyclic image is the structure sheaf of a line by the divisor argument above and already has the full Hilbert polynomial. Put~$n(q)=1+q+q^2$ and~$B(q)=q^7G_u(q^{-1})$. Then
\begin{equation*}
 M_v(q)=\frac{n(q)}{q-1},\qquad
 M_u(q)=\frac{B(q)}{(q-1)(q^2-1)} .
\end{equation*}
The coefficients of~$z^v$ and~$z^u$ in~$I_p$ are~$a(y)=-M_v(q)/y$ and~$b(y)=M_u(q)/q^2$. In particular~$a(y^2)=-n(q^2)/(q(q^2-1))$. Equations~\eqref{eq:dt} and~\eqref{eq:cover} give
\begin{align*}
 \Omega_{S,A}(v;y)&=q^{-1}n(q),\\
 \Omega_{S,A}(u;y)&=\epsilon(y)\left(b(y)-\tfrac12 a(y)^2-\tfrac12 a(y^2)\right)
 =-y^{-5}\sum_{i=0}^5 q^i,\\
 \Om_{S,A}(u;y)&=\Omega_{S,A}(u;y)+\frac{n(q^2)}{2y^3(1+q)} .
\end{align*}
For the middle equality substitute~\eqref{eq:recovered} and expand
\begin{equation*}
 2B(q)-q(q+1)n(q)^2+q(q-1)n(q^2)=2(q^2-1)\sum_{i=0}^5q^i .
\end{equation*}
At~$y=1$ this gives~$\Omega_{S,A}(u;1)=-6$ and~$\Om_{S,A}(u;1)=-21/4$.

\section{Rational surfaces and reconstruction over smaller fields}\label{sec:rational}
\subsection{Markings and arbitrary polarizations}\label{sub:general}
The pair construction has two geometric requirements. Vanishing of~$\Ext^2$ makes the pair spaces smooth, and a common marking supplies the cohomology classes that compare their fibers. On a rational surface these requirements can be met without assuming that the anticanonical class is ample.

Start with the plane or a Hirzebruch surface
\begin{equation*}
 \Sigma_n=\PP_{\PP^1}(\OO\oplus\OO(n)),\qquad n\ge0\,.
\end{equation*}
On~$\PP^2$ let~$l$ be the class of a line. On~$\Sigma_n$ use a section~$B$ of square~$-n$ and a fiber~$f$, with~$B\cdot f=1$, $f^2=0$. Perform~$m\ge0$ successive point blow-ups, allowing points on earlier exceptional curves. Mark the pullbacks of the starting basis and the \emph{total} pullbacks~$E_i$ of the exceptional divisors. Each blow-up adds an orthogonal summand of square~$-1$. Thus the marked lattice~$\Lambda$ has rank~$\rho=m+1$ for the plane and~$\rho=m+2$ for~$\Sigma_n$. The anticanonical class is
\begin{equation*}
 H=H_0-\sum_{i=1}^m E_i,\qquad
 H_0=3l\ \text{on the plane},\qquad H_0=2B+(n+2)f\ \text{on }\Sigma_n\,.
\end{equation*}
Here $H_0$ denotes the pullback of the initial anticanonical class. Every smooth complex projective rational surface admits such a presentation by the classification of rational surfaces~\cite[Theorem 1.3]{CSSV}. Fix the starting surface, the number of steps and the integral class~$A$. Require~$A$ to be ample on each realization compared. A split model uses the indicated split starting surface and rational centers at each step.

Since~$e(\OO_S)=1$, the type and formulas~\eqref{eq:hilb}--\eqref{eq:euler} still apply. Fix a reduced polynomial~$p$ with~$\Gamma=\Gamma_{A,p}\ne\varnothing$. As in Section~\ref{sub:data}, use the size~$s$ of~\eqref{eq:types}, its unit~$g_p=\gcd_{v\in\Gamma}s(v)$, the integer~$k(u)=s(u)/g_p$ and the list~$\Gamma_b$ of~\eqref{eq:list}. In positive rank the fixed ratios are now~$A\cdot c/r$ and~$e/r$. We replace~\eqref{eq:lambda} and the degree estimate as follows. For~$u=(r,c,e)$ set
\begin{equation}\label{eq:translate}
 d_u=c+rH/2,\qquad
 C(u)=2re-r^2+r^2H^2/4-d_u^2\,.
\end{equation}
At fixed size and~$p$, both~$A\cdot d_u$ and the first three terms of~$C(u)$ in~\eqref{eq:translate} are fixed. The intersection form is negative definite on~$A^\perp$, so~$C(u)\le k(u)^2$ again cuts out a finite list at each size. For~$u\in\Gamma$ with~$C(u)\le k(u)^2$, abbreviate~$k=k(u)$ and set
\begin{equation}\label{eq:orderedbound}
 L_{\rm ord}(u)=
 \begin{cases}
 0 & C(u)=k^2,\\
 k^2-k+1-C(u) & C(u)<k^2\,.
 \end{cases}
\end{equation}
This bound uses the lengths of filtrations and needs no symmetry of the Euler form. For curves one can also use~$L(u)$ from~\eqref{eq:limits} with~$\lambda_p=-1/A^2$.

For a curve type~$u=(0,\beta,e)$ put~$\tau=e/(A\cdot\beta)$. Use the order on effective classes of~\eqref{eq:double}, tested over an algebraic closure. The condition below is imposed on each realization separately.
\begin{equation}\label{eq:curvecondition}
 0<\gamma\le\beta\quad\Longrightarrow\quad
 \big[H\cdot\gamma>0\ \ \text{or}\ \ 
 (H\cdot\gamma=0\ \text{and}\ \tau A\cdot\gamma\notin\Z)\big]\,.
\end{equation}
For a subcycle of anticanonical degree zero the test excludes a sheaf of slope~$\tau$ by requiring its prescribed Euler characteristic to be nonintegral. If~$H$ is nef, then~$H\cdot\beta>0$ and~$\gcd(e,A\cdot\beta)=1$ suffice. Indeed the degree of a proper nonzero subcycle is strictly between zero and~$A\cdot\beta$.

\begin{thm}[One field on a rational surface]\label{thm:rational}
Fix the marking and ample class above. Take either a positive-rank type~$u\in\Gamma$ with~$K_S\cdot A<0$, or a pure curve type~$u=(0,\beta,e)\in\Gamma$ satisfying~\eqref{eq:curvecondition}. Then~\eqref{eq:both} holds with a common rational function for all such complex realizations and split models. If~$C(u)>k(u)^2$, the function is zero. Otherwise~\eqref{eq:bounds} holds with~$L_{\rm ord}(u)$ in place of~$L(u)$. In the latter case one mass~$m_u(Q)$ over any such split model with
\begin{equation*}
 Q>b_{\rho+2}\big(L_{\rm ord}(u)\big)
\end{equation*}
determines the complex stack weight by~\eqref{eq:integer}--\eqref{eq:digits} with that replacement. Given a complex realization satisfying the hypotheses, suitable split models over arbitrarily large finite fields exist and can be found by finite search.
\end{thm}

For positive rank on a plane blow-up, Proposition~\ref{prop:nodal} gives explicit models in every characteristic, with no bound on the number of centers. The explicit choice in Section~\ref{sub:model} remains available in the del Pezzo setting.

We prove Theorem~\ref{thm:rational}. Two changes to the del Pezzo proof are essential. For a prescribed curve we compare each realization to the generic surface before comparing two special fibers. In positive rank we keep track of which sheaf is the subobject and which is the quotient.

\subsection{A common family and the classes needed for a curve}\label{sub:findsplit}
Put~$B_0=\Spec\Z$ and let~$\mathcal S_0$ be the split starting surface. For~$0\le i<m$ put
\begin{equation*}
 B_{i+1}=\mathcal S_i,\qquad
 \mathcal S_{i+1}=\operatorname{Bl}_{\Delta}(\mathcal S_i\times_{B_i}\mathcal S_i)
 \longrightarrow B_{i+1}\,,
\end{equation*}
where the map uses the second projection and~$\Delta$ is the diagonal. This is the successive blow-up construction of Marinescu~\cite[\S\S1--2]{Marine}. The diagonal is a section of a smooth family of surfaces. In relative \'etale coordinates its ideal has the two coordinate differences as generators, so the two usual blow-up charts are smooth over the base and the construction commutes with base change. Inductively each family is smooth projective with geometrically integral fibers. The bases are smooth over~$\Z$ and integral, since smoothness makes every component dominate the preceding integral base and the generic fiber is integral. Total pullbacks give relative line bundles for every marked class. Restrict~$B_m$ to the nonempty open~$\mathcal B$ where~$A$ is ample.

For positive rank we work over all of~$\mathcal B$. For curves we use a neighborhood of a chosen point~$s$ of~$\mathcal B$, testing effectivity on geometric fibers. A complex realization or a split model gives such a point by taking its image on the base. In this subsection $s$ indexes a fiber and $s(u)$ denotes the numerical size.

\begin{lem}\label{lem:neighbour}
For any positive integer~$D$ only finitely many classes of effective divisors of~$A$-degree at most~$D$ occur anywhere on~$\mathcal B$. They belong to a list computable from the marking. There is an open neighborhood of~$s$ such that every class in this degree range effective on a fiber of the neighborhood is effective at~$s$.
\end{lem}
\begin{proof}
For an integral component of class~$c$ we have~$1\le A\cdot c\le D$ and, by adjunction,
\begin{equation*}
 (c-H/2)^2=c^2-H\cdot c+H^2/4\ge -2+H^2/4\,.
\end{equation*}
At each degree the projection of~$c-H/2$ onto~$\Q A$ is fixed. Thus the complementary projection is confined to a bounded ellipsoid in the negative definite space~$A^\perp$. Enumerate the lattice points and take sums of at most~$D$ of these classes, retaining total degree at most~$D$. For each candidate~$c$ the condition~$h^0(\OO(c))>0$ is closed by upper semicontinuity and is equivalent to effectivity. Remove the finitely many such closed sets missing~$s$.
\end{proof}

Take~$D=A\cdot\beta$ and suppose~\eqref{eq:curvecondition} holds at~$s$. Throughout the resulting open use the fixed list of types
\begin{equation*}
 \{(0,\gamma,\tau A\cdot\gamma):0<\gamma\le\beta\text{ at }s,\quad \tau A\cdot\gamma\in\Z\}\,.
\end{equation*}
Here the Euler characteristic of each listed type is forced by its cycle and the prescribed slope. An effective splitting of a listed class on any fiber gives a splitting at~$s$, since each summand has degree at most~$D$ and is effective at~$s$ by Lemma~\ref{lem:neighbour}. Thus the set contains all nonzero factors of equal reduced polynomial needed for a listed class, even if the residual class ceases to be effective on some fibers. If~$\beta$ itself is ineffective at~$s$, all its counts vanish on this open by the same lemma.

\paragraph{Extension groups and comparison.}
For positive rank the slope proof of~\eqref{eq:vanish} needs only~$A\cdot H>0$, as in~\cite[Lemma 3.1]{MM}. For curves let~$E,F$ be semistable of listed types at the common slope~$\tau$. A nonzero image~$J$ of~$E\to F(K_S)$ has class~$\gamma$ with~$0<\gamma\le\beta$ at~$s$. Indeed it is a quotient of~$E$ and its cycle is a subcycle of that of~$E$. Since~$J$ is pure and~$J(H)\subset F$, semistability and~\eqref{eq:curvecondition} give
\begin{equation*}
 \tau\le\tau(J)\le\tau(J)+\frac{H\cdot\gamma}{A\cdot\gamma}
 =\tau(J(H))\le\tau\,.
\end{equation*}
Equality would give~$H\cdot\gamma=0$ and~$e(J)=\tau A\cdot\gamma\in\Z$, excluded by~\eqref{eq:curvecondition}. This proves both vanishings in~\eqref{eq:vanish} by duality. The length argument of Lemma~\ref{lem:category} applies in the full category at~$p$, so for the types under consideration~$C(u)\le k(u)^2$ whenever the stack is nonempty.

We detail why the pair argument applies to these restricted lists. Boundedness, framing and uniform vanishing use only the finite set of Hilbert polynomials and the relatively ample class. The condition on a section in Definition~\ref{def:pair} tests subobjects in the full category at~$p$. When the target is semistable, every such subobject and quotient that occurs has a listed type. In the valuative argument of Proposition~\ref{prop:proper} the sheaf may be unstable during modification. That part uses only smoothness of the surface, purity and the ordering of polynomials. Smoothness of the pair space uses the self-extension vanishing for the final semistable targets. The diagonal computation needs the two-object vanishing for targets of the same type, proved above.

In the proof of Proposition~\ref{prop:poly} choose~$D_1=A$ and use~$2A$ in place of~$2H$. The second difference~$\ch(\OO(2A))-2\ch(\OO(A))+1=A^2$ spans top cohomology, even when~$H^2=0$. The projective bundle formula for~$\Sigma_n$ gives the basis~$1,B,f,Bf$ in cohomology. Each blow-up adds one degree-two class. Thus the same~$\rho+2$ bundles give generators defined over the base, and the comparison with split fibers applies on each of the integral opens above.

Fix a complex realization of the geometric generic surface by embedding an algebraic closure of the function field of~$\mathcal B$ into~$\C$. It belongs to every open used here. Compare each point~$s$ with this same generic realization. For every type on the list at~$s$, Proposition~\ref{prop:poly} gives the same pair polynomial on both fibers. Recursing in~\eqref{eq:section} therefore identifies the mass at a split model with the specialization of the generic complex weight, and gives equality of weights for a complex realization. Use the list at~$s$ on both sides. No decomposition at the generic point is missed by the lemma. A term impossible there has zero generic weight and hence zero specialization by induction on size. This proves~\eqref{eq:both} for~$u$.

For the logarithms, consider an ordered decomposition of~$\beta$ at the fixed slope. If a summand is ineffective at one point, it is also ineffective on the generic surface. Its weight, hence the entire product, vanishes at every other point where the decomposition is listed, by the same recursion. For summands of~$u/h$ with~$h\mid u$, repeat the decomposition~$h$ times to make the same argument at~$u$. Thus the list on the counting model suffices even when the effective cones differ.

\paragraph{The degree bound without symmetry.}
In~\eqref{eq:section} the extension group is~$\Ext^1(V,U)$ with quotient first. Since
\begin{equation*}
 C(a+v)=C(a)+C(v)+\chi(a,v)+\chi(v,a)\,,
\end{equation*}
the factor~$x^{N(v)-\chi(v,a)}$ in~\eqref{eq:stabilize} becomes~$x^{N(v)-\chi(a,v)}$. The exponent still tends to infinity. Consequently regularity at zero, integrality and the successive difference estimate follow from Section~\ref{sec:mass} without any change to the bounds. In Lemma~\ref{lem:div} use the two pullbacks~$B,f$ on a ruled starting surface, since~$B\cdot f=1$. The marked lattice remains unimodular. This gives the denominator~$D_k$. The proof of the remaining degree estimate keeps the two arguments of $\chi$ in the order dictated by the extension group.

\begin{prop}\label{prop:ordered}
For a nonempty type in Theorem~\ref{thm:rational} the polynomial~$D_k F_u$ has degree at most~$L_{\rm ord}(u)$. If~$C(u)<k^2$ and~$k\ge2$, then~$C(u)\le(k-1)^2+1$.
\end{prop}
\begin{proof}
Work on a complex fiber. In the recursive expansion of~\eqref{eq:section}, retain only terms with nonempty pair spaces, and list the targets in the order they are removed. For types~$u_1,\ldots,u_h$ of such targets the contribution to~$M_u(q)$ has order at zero at least
\begin{equation*}
 -\sum_{i<j}\chi(u_j,u_i)\,.
\end{equation*}
Choose stable factors of each target. In total there are at most~$k$ such factors. For two of them~$R,T$ one has~$\chi(R,T)\le\dim\Hom(R,T)$ by~\eqref{eq:vanish}. Stability gives~$\dim\Hom(R,T)=1$ for~$R\simeq T$ and zero otherwise. Hence the sum is at most~$\binom{k}{2}$.

Suppose~$C(u)<k^2$. If there are fewer than~$k$ factors the bound improves to~$\binom{k-1}{2}$. With exactly~$k$ factors of at least two different isomorphism classes, the number of equal pairs is at most~$\binom{k-1}{2}$, by concentrating all but one factor in a single class. If all are isomorphic to~$R$, then~$C(u)=k^2\chi(R,R)$ forces~$\chi(R,R)\le0$. These estimates also show~$C(u)\le(k-1)^2+1$ for~$k\ge2$, by counting all ordered pairs including the diagonal. For~$k=1$ the sum over~$i<j$ is empty and~$\binom{0}{2}=0$.

Finally~$D_k(q^{-1})q^{C(u)}$ has order~$C(u)-k(k+1)/2$ at zero. By~\eqref{eq:normalize}, the degree of~$G_u$ is therefore bounded by~$k(k+1)/2-C(u)$ plus~$\binom{k}{2}$ if~$C(u)=k^2$ and plus~$\binom{k-1}{2}$ otherwise. These are the two cases of~\eqref{eq:orderedbound}. For curves the symmetric estimate in Section~\ref{sec:mass} also applies.
\end{proof}

The divisions in Section~\ref{sec:recover} use only the degree, the denominator and the successive differences. This proves the recovery assertion.

\paragraph{Finding a split model.}
The open~$\mathcal B$, shrunk as in Lemma~\ref{lem:neighbour} for a curve at a complex realization, has closed points with finite residue fields. Indeed it is nonempty and of finite type over~$\Z$. Extension of a residue field preserves the geometric conditions and provides arbitrarily large fields. To find a model, enumerate finite fields and rational centers on the successive blow-ups, testing ampleness by the search for a very ample multiple in Section~\ref{sub:model}. Interleave the trials by bounding the field size and the multiple simultaneously and increasing this bound. Once ampleness is verified, use the finite list of Lemma~\ref{lem:neighbour} and section tests for the classes and their complements to check~\eqref{eq:curvecondition}. All tests are over the ground field since global sections commute with field extension. Proposition~\ref{prop:vfinite} uses only a projective presentation and the marked twists to compute the masses, so its proof applies unchanged. This completes the proof of Theorem~\ref{thm:rational}.\hfill$\square$

\paragraph{Explicit plane models in every characteristic.}
In positive rank on a plane blow-up one can avoid the search over configurations. A nodal cubic lets us encode the restrictions on the centers as a single calculation in~$\F_Q^\times$. The number of centers is unrestricted.

\begin{prop}\label{prop:nodal}
Suppose~$m\ge1$ and~$A=a l-\sum_{i=1}^m w_i E_i$ is ample on a complex marked plane blow-up with~$A\cdot H>0$. Take an integer~$M\ge2$ with~$M^2>2a^2/A^2$. For any prime power~$Q$ with~$Q-1>M^m$, let~$g$ generate~$\F_Q^\times$. The class~$A$ is ample on the blow-up at the distinct points
\begin{equation}\label{eq:nodal}
 [t_i:t_i^2:1+t_i^3],\qquad -t_i=g^{M^{i-1}}\quad(1\le i\le m)\,.
\end{equation}
\end{prop}
\begin{proof}
We have~$a=A\cdot l>0$ and $w_i=A\cdot E_i>0$ since the total pullbacks of a line and the exceptional divisors are effective, and~$\sum_i w_i^2=a^2-A^2<a^2$. In homogeneous coordinates~$[X:Y:Z]$ the parameter is~$t_i=Y/X$. The exponents in~\eqref{eq:nodal} are distinct between~$1$ and~$Q-2$, so the points are distinct. They lie on the smooth torus chart of the integral cubic~$XYZ=X^3+Y^3$. Indeed the parametrization with~$t\ne0$ identifies this chart with the multiplicative group $\mathbb G_m=\mathbb A^1\setminus\{0\}$, and neither coordinate line is a component. The strict transform has class~$H$. This curve and the exceptional curves have positive intersection with~$A$.

Every other geometric integral curve has class~$C=b l-\sum_i n_iE_i$, with~$b\ge1$, $n_i\ge0$ and~$H\cdot C\ge0$. If~$C^2\ge0$, Cauchy's inequality gives~$\sum_i w_i n_i\le\sqrt{a^2-A^2}\,b<ab$, so~$A\cdot C>0$. Otherwise adjunction gives~$(C^2,H\cdot C)=(-1,1)$ or~$(-2,0)$. In the first case the same class is effective on the original complex surface. Indeed~$e(\OO(C))=1$ and~$l\cdot(K_S-C)=-3-b<0$ with~$l$ nef. Duality gives the claim, so~$A\cdot C>0$.

In the second case suppose~$A\cdot C\le0$. Then~$a^2 b^2\le(a^2-A^2)(b^2+2)$ and hence
\begin{equation*}
 \sum_i n_i^2=b^2+2\le 2a^2/A^2<M^2,\qquad \sum_i n_i=3b\,.
\end{equation*}
Restrict a degree~$b$ equation for the plane image to~$[t:t^2:1+t^3]$. The resulting polynomial is nonzero since the image is distinct from the cubic. Its constant and degree~$3b$ coefficients agree since both come only from~$Z^b$. At each~$t_i$ its order of vanishing is at least~$n_i$. The sum of these lower bounds forces degree~$3b$, so comparing the two coefficients gives~$\prod_i(-t_i)^{n_i}=1$. But each~$n_i<M$ and~$0<\sum_i n_iM^{i-1}<M^m<Q-1$. This contradicts~\eqref{eq:nodal}. The Nakai--Moishezon criterion now gives ampleness.
\end{proof}

\subsection{Ordered flags and the local logarithm}\label{sub:ordered}\label{sub:twist}\label{sub:reduciblecurve}
We now apply the surface series of Section~\ref{sub:inverse} to the rational surfaces of Theorem~\ref{thm:rational}. The Euler pairing can be asymmetric even for two sheaves with the same reduced polynomial. We keep the order of the factors in~\eqref{eq:orderedDT} and use the inverse image condition of Proposition~\ref{prop:vinverse} to identify the result with~\eqref{eq:localDT}.

For comparison with Joyce~\cite[Definition 6.22, (119)]{Joy} write his expression using the weight measure $P$ as
\[
 \bar J^u=(q-1)\!\!
 \sum_{\substack{j\ge1,\ u_1+\cdots+u_j=u\\u_i\in\Gamma}}
 \frac{(-1)^{j-1}}j\,
 q^{-\sum_{i<l}\chi(u_l,u_i)}
 \prod_{i=1}^j P(\M_A(u_i);y).
\]
The sum is over ordered decompositions. Only terms with nonempty factors are included. Joyce's virtual Poincar\'e variable is specialized to~$t=-y$ and his Lefschetz class to~$y^2$. This comparison is algebraic and makes no change-of-stability assertion outside his hypotheses. For an ordered decomposition~$u=u_1+\cdots+u_j$,
\begin{equation*}
 \sum_i C(u_i)+\sum_{i<l}\omega(u_i,u_l)
 = C(u)-2\sum_{i<l}\chi(u_l,u_i)\,.
\end{equation*}
Since~$\epsilon(y)=(y^2-1)/t$, comparison term by term gives~$\Om_{S,A}(u;y)=t^{C(u)-1}\bar J^u$ for the surface expression in~\eqref{eq:orderedDT}.

In the setting of Theorem~\ref{thm:rational}, for~$j\ge1$ let~$\mathcal F_j(u)$ be the stack of strict flags~$0=F_0\subsetneq\cdots\subsetneq F_j$ of surface sheaves with~$[F_j]=u$ and semistable quotients~$F_i/F_{i-1}$ of reduced polynomial~$p$. The normalized flag logarithm is
\begin{equation*}
 \epsilon(y)t^{C(u)}\sum_{j=1}^{k(u)}\frac{(-1)^{j-1}}{j}\,P(\mathcal F_j(u);y)\,.
\end{equation*}

\begin{prop}[Local recovery with ordered factors]\label{prop:vwall}
Under the hypotheses of Theorem~\ref{thm:rational}, the local semistable sheaves of type~$u$ are scheme-theoretically supported on the zero section. The normalized flag logarithm equals~$\Om_{S,A}(u;y)$, and
\begin{equation*}
 \Om_{S,A}(u;y)=\Om_{X,A}(u;y),\qquad
 \Omega_{S,A}(u;y)=\Omega_{X,A}(u;y)\,.
\end{equation*}
Both functions have limits at~$y=1$. In~$\C^\times$ the poles of~$[z^u]\log_\star I_p$ are at most simple, and a pole at~$y_0$ requires that~$y_0^2$ have finite multiplicative order $h$ with $u/h\in\mathcal N$. To recover both functions from one split model as in Theorem~\ref{thm:rational}, use the masses for~$\Gamma_{k(u)}$, retaining for curves only classes~$0<\gamma\le\beta$ on that model. Require~$Q>b_{\rho+2}(L_{\rm ord}(v))$ for every retained type~$v$.
\end{prop}

\paragraph{Vanishing and its limits.}
For positive rank, Proposition~\ref{prop:criterion} gives the inverse image condition and vanishing of the field since~$K\cdot A<0$. For curves, condition~\eqref{eq:curvecondition} implies~\eqref{eq:double} and hence gives the inverse image condition by Proposition~\ref{prop:vinverse}. It also forces every field on a semistable surface sheaf to vanish. Indeed, once~$F$ is semistable, the image~$J$ of a nonzero field would be a quotient of~$F$ with~$J(H)\subset F$. For~$\delta=c_1(J)$ we would have
\begin{equation*}
 \tau(F)\le\tau(J)\le\tau(J)+\frac{H\cdot\delta}{A\cdot\delta}=\tau(J(H))\le\tau(F)\,.
\end{equation*}
It follows that~$H\cdot\delta=0$ and~$e(J)=\tau(F)A\cdot\delta$, excluded by~\eqref{eq:curvecondition} even when~$\delta=\beta$. The relative vanishing argument of Section~\ref{sec:ordered} applies also over nonreduced bases.

The inverse image condition alone does not justify the extension factors in the flag calculation. On~$\Sigma_2$ the section~$B\simeq\PP^1$ has~$H\cdot B=0$ and~$\OO_B(K)\simeq\OO_B$. The stable sheaf~$\OO_B$ admits a nonzero field, and~\eqref{eq:curvecondition} fails for the full cycle~$B$. For two copies of~$\OO_B$, condition~\eqref{eq:double} still holds since~$H$ is nef. Serre duality gives~$\dim\Ext^2_S(\OO_B,\OO_B)=1$, and~$\chi(\OO_B,\OO_B)=-B^2=2$ gives~$\Ext^1_S(\OO_B,\OO_B)=0$. Writing~$q=y^2$, the surface extension factor for these two fixed ends is~$q^{-1}$ from the additive automorphisms, whereas~$q^{-\chi(\OO_B,\OO_B)}=q^{-2}$.

\paragraph{The pole of an ordered logarithm.}
We now prove Proposition~\ref{prop:vwall}. For curves every factor of slope~$\tau$ in a decomposition inherits~\eqref{eq:curvecondition}. Use the algebra of series supported on effective cycles, including the unit. Terms with cycle outside $0\le\gamma\le\beta$ form an ideal, since adding an effective class cannot make a class outside this range a subcycle of $\beta$. We take the quotient by this ideal. For positive rank fix a size cutoff~$b$ as before.

By the vanishing just proved, the classical flags on~$X$ identify with the surface flags, also in families. Proposition~\ref{prop:vinverse} identifies the two functions in~\eqref{eq:orderedDT} with their local counterparts. By the degree-two vanishing of Section~\ref{sub:findsplit} and the calculation of Lemma~\ref{lem:section}, a two-step flag with subobject of type~$a$ and quotient of type~$v$ contributes the extension factor~$q^{-\chi(v,a)}$. Under the cotangent normalization the additional power relating the weight of the flag to the product of the normalized end weights is
\begin{equation*}
 t^{C(a+v)-C(a)-C(v)}q^{-\chi(v,a)}
 =t^{\chi(a,v)-\chi(v,a)}\,.
\end{equation*}
This proves the order in~\eqref{eq:star}. Iteration gives~$[z^u](I_p-1)^{\star j}=t^{C(u)}P(\mathcal F_j(u);y)$. The expansion of~$\log_\star I_p$ in Section~\ref{sub:local} now gives the stated flag formula.

For later use we record the ordered version of the pair identity. Use the pair series~$J_T$ and scaling~$\sigma_N$ of Section~\ref{sec:local}, with a source~$T$ satisfying~\eqref{eq:uniform} on the retained types. The scaling preserves~$\star$ by additivity of~$N$. Multiplying~\eqref{eq:section} by~$t^{C(u)}$ and using the preceding calculation gives
\begin{equation}\label{eq:bch}
 \sigma_N(I_p)=J_T\star I_p.
\end{equation}
In particular this identity uses the quotient as the first argument of $\chi$ and the subobject as the first factor of $\star$.

For the assertion on poles we can now apply Proposition~\ref{prop:vlocalpoles} directly. Indeed equality of rational invariants identifies the two logarithmic coefficients after division by $\epsilon(y)$ in $\Q(y)$. The intersection matrix of each marked surface is unimodular, so for any positive integer~$h$,
\[
 h\mid d(u)
 \ \Longleftrightarrow\
 h\mid r,\quad h\mid e,\quad c\cdot\Lambda\subset h\Z
 \ \Longleftrightarrow\
 h\mid u .
\]
Thus the pole condition there is exactly the stated condition, and both limits follow. Alternatively the same argument applies to~\eqref{eq:bch} using the polynomial pair coefficients and Lemma~\ref{lem:div} in place of the local source test.

Finally the comparison of decompositions in Section~\ref{sub:findsplit} supplies all contributing factors, including those for the cover terms. Apply Theorem~\ref{thm:rational} separately to their masses and then use~\eqref{eq:orderedDT}. This proves Proposition~\ref{prop:vwall}.\hfill$\square$

\paragraph{Two orders on a Hirzebruch surface.}
On~$\Sigma_2$ let~$A=B+3f$. This is ample since~$A^2=4$, $A\cdot B=A\cdot f=1$ and every other integral curve meets~$B$ and~$f$ nonnegatively. We have~$H=2B+4f$ and~$A\cdot H=6$. Take
\begin{equation*}
 U=\OO(-f),\qquad V=\OO(-B),\qquad
 a=[U],\qquad v=[V],\qquad u=a+v=(2,-B-f,0)\,.
\end{equation*}
Both line bundles have~$A$-slope~$-1$ and Euler characteristic zero, hence the same reduced polynomial $p=p_a=p_v=p_u$. They are stable with~$\chi(a,v)=0$, $\chi(v,a)=-2$ by~\eqref{eq:euler}. In particular~$C(u)=0$.

Every semistable sheaf~$E$ of type~$u$ contains~$U$ as a subobject at the same reduced polynomial. Indeed~$\chi(U,E)=1$ and~$\Ext^2(U,E)=0$, so a nonzero map exists and is injective by stability in~$\mathcal B_p$. The quotient has type~$v$ and is~$V$, since its double dual is~$V$ and has the same Euler characteristic. Conversely every extension of~$V$ by~$U$ is semistable. The inclusion is unique up to scalar since~$\Hom(U,V)=0$. There are no maps in the other direction either, and~$\dim\Ext^1(V,U)=2$. Over~$\F_Q$, with the ends identified, this gives~$Q^2$ classes and no nontrivial automorphisms. Removing the identifications divides the mass by~$(Q-1)^2$, so
\begin{equation*}
 m_u(Q)=\frac{Q^2}{(Q-1)^2},\qquad
 F_u(x)=\frac1{(1-x)^2},\qquad G_u(x)=1+x\,.
\end{equation*}
Here~$k=2$ and~$L_{\rm ord}=3$. The threshold is~$b_4(3)=40-14=26$. At~$Q=29$ the integer in~\eqref{eq:integer} is~$25230$. The successive divisors in~\eqref{eq:digits} are~$24360,840,29,1$, giving four digits equal to one. Multiplication by~$1-x^2$ and truncation through degree three recovers~$1+x$.

Only the orders~$(a,v)$ and~$(v,a)$ contribute to the quadratic term at~$u$, by uniqueness of the stable factors in the finite length category $\mathcal B_p$. Indeed any two nonzero summands here must both have rank one and their direct sum has type $u$. As~$\omega(a,v)=2$ and~$u$ is indivisible, the result is
\begin{equation*}
 \Omega_{S,A}(u;y)=\Om_{S,A}(u;y)
 =\epsilon(y)\left(\frac{q^2}{(q-1)^2}
 -\frac{q(q+q^{-1})}{2(q-1)^2}\right)
 =-\frac{y+y^{-1}}2\,.
\end{equation*}
The two terms~$q$ and~$q^{-1}$ in the numerator come from~$t^{\omega(a,v)}$ and~$t^{\omega(v,a)}$. Setting both factors equal to one would give~$-y$. This example also shows why the multiple-cover transform on a wall need not have integral coefficients.

\paragraph{A reducible curve with a component of canonical degree zero.}
Keep~$\Sigma_2$ and~$A=B+3f$, but take~$u=(0,\beta,1)$ with~$\beta=B+f$. The divisor~$H=2B+4f$ is nef by intersection with~$B,f$ and all other integral curves. We have~$H\cdot B=0$, $H\cdot\beta=2$ and~$A\cdot\beta=2$. Thus~\eqref{eq:curvecondition} holds by coprimality. Every cycle in this class contains~$B$ since~$\beta\cdot B=-1$. The residual cycle is a fiber~$f_p$ over a point~$p\in\PP^1$, so the support is a union~$D=B\cup f_p$ of two projective lines meeting transversely in one point.

Every semistable~$E$ of this type has a section since~$e(E)=1$ and~$H^2(E)=0$. Its nonzero cyclic image is pure, hence is the structure sheaf of a component or of~$D$. Indeed the reduced ideal of the image cycle kills it generically by multiplicity one and hence everywhere by purity. The resulting surjection from the structure sheaf of that cycle has zero-dimensional kernel, necessarily zero. A single component would have slope one, greater than~$1/2$. For~$D$ the Euler characteristic is one by the exact sequence for the union, so the section gives~$E\simeq\OO_D$. Conversely a subsheaf supported on one component lies in the kernel of restriction to the other, a line bundle of degree~$-1$ on the first component. Its slope is at most zero. A proper subsheaf of full cycle has smaller Euler characteristic. This proves stability.

The support determines the fiber, so over~$\F_Q$ it is a fiber over a rational point. The automorphisms of~$\OO_D$ are the nonzero constants since the components meet. Thus~$m_u(Q)=(Q+1)/(Q-1)$. Here~$C(u)=0$, $k(u)=1$ and~$L_{\rm ord}=1$. Already~$Q=4>b_4(1)=3$ gives~$Z=5$ in~\eqref{eq:integer}, recovering~$G_u(x)=1+x$. Hence
\begin{equation*}
 \Omega_{S,A}(u;y)=\Om_{S,A}(u;y)=\epsilon(y)\frac{y^2+1}{y^2-1}=-(y+y^{-1})\,.
\end{equation*}
In this example the condition on integral Euler characteristics is essential to the vanishing argument along~$B$.

\subsection{Reconstruction from several fields}\label{sub:algintro}\label{sec:small}\label{sub:smallrec}
Keep the marking and polarization of Section~\ref{sub:general} and fix $u\in\Gamma_{A,p}$. In positive rank require $K\cdot A<0$. For curves require~\eqref{eq:curvecondition} on every realization compared. Call a prime power $Q$ admissible if a split model over $\F_Q$ with the prescribed marking, ample class and sign conditions is supplied. Distinct sizes may use different models.

We process the finite lists of Sections~\ref{sub:general} and~\ref{sub:ordered} in increasing size, retaining the weights as rational functions. The required proper summands are the entries of the potentially contributing decompositions $u=v_1+\cdots+v_j$ on these lists with $j\ge2$ and $v_i\in\Gamma_{A,p}$. For $\rho=\rk\Lambda$ and $R=2+\rho$ recall $b_R(j)=p_R(j)-p_R(j-1)$ from Section~\ref{sub:bound}, with $b_R(j)=0$ for $j<0$. Put
\[
 g=\max\{h\in\Z_{>0}:h\mid u\},\qquad D=g-C(u),\qquad m=\lfloor D/2\rfloor .
\]
\begin{prop}[Small-field reconstruction]\label{prop:vsmall}
Under the preceding assumptions suppose the weights of the required proper summands are known. For $D<0$ they determine $P(\M(u);y)$ without a further count. For $D\ge0$, suppose we have the masses $m_u(Q_i)$ at $s\ge1$ distinct admissible field sizes. We can recover $P(\M(u);y)$ exactly if either of the following inequalities holds.
\begin{align}
 \prod_{i=1}^s Q_i &> b_R(m-s),\label{eq:smallresidue}\\
 \prod_{i=1}^s(Q_i-1)^2 &> B,\qquad B=\sum_{j=0}^{g-1} b_R(m-j).\label{eq:smallcyclic}
\end{align}
The sizes need not be pairwise coprime. Applied successively, including to the required divisors, the reconstruction determines $\Om_{X,A}(u;y)$ and $\Omega_{X,A}(u;y)$.
\end{prop}
Duality on the pair spaces of Definition~\ref{def:pair} reverses the ordered product. After the known contributions are removed, one needs only the first half of a reciprocal integer polynomial. The second bound comes from explicit inversion in a cyclic polynomial ring.

The field sizes of Theorems~\ref{thm:main} and~\ref{thm:rational} suffice for recovering one stack weight in isolation. Once the smaller types are known, a duality of the logarithm reduces the number of unknown coefficients. We use this fact to prove Proposition~\ref{prop:vsmall} and then give a direct calculation for plane cubics.

\paragraph{Reciprocity of the ordered logarithm.}
Fix a reduced polynomial~$p$ in either split setting and use the same cutoff and ordered decompositions as in Sections~\ref{sec:local} and~\ref{sub:ordered}. Process types in increasing order of the size~$s(u)$ in~\eqref{eq:types}. For curves impose~\eqref{eq:curvecondition} on every realization used in Theorem~\ref{thm:rational}. When the effective cones differ, the argument in Section~\ref{sub:findsplit} allows us to discard a decomposition missing on any one model. Indeed its missing summand has zero generic weight. This also applies to a decomposition of a divisor of the type by repeating its summands.

Keep $t=-y$, $q=y^2$ and $x=q^{-1}$. Recall $M_u(q)=P(\M(u);y)$ and $F_u(x)=q^{C(u)}M_u(q)$. Let $g=\max\{h\in\Z_{>0}:h\mid u\}$ be the divisibility in the numerical lattice and put $D=g-C(u)$. Write
\begin{equation}\label{eq:smallH}
 H_u(x)=(1-x^g)t^{C(u)}[z^u]\log_\star I_p .
\end{equation}

\begin{prop}\label{prop:smallreciprocity}
We have $H_u\in\Q[x,x^{-1}]$ and $H_u(x)=x^D H_u(x^{-1})$.
\end{prop}
\begin{proof}
For series $A_1,A_2$ use the involution
\[
 \left(\sum_v a_v(y)z^v\right)^*=\sum_v a_v(y^{-1})z^v,\qquad
 (A_1\star A_2)^*=A_2^*\star A_1^*.
\]
The second identity follows from skew symmetry in~\eqref{eq:star}. Recall the source~$T$, $N(v)=\chi(T,v)$ and $\sigma_N(z^v)=q^{N(v)}z^v$ from Section~\ref{sec:local}. Pair duality $B_{T,v}(q^{-1})=q^{C(v)-N(v)}B_{T,v}(q)$ gives $J_T^*=\sigma_{-N}(J_T)$. Applying $*$ and then $\sigma_N$ to $\sigma_N(I_p)=J_T\star I_p$ in~\eqref{eq:bch} yields
\begin{equation*}
 I_p^*=\sigma_N(I_p^*)\star J_T,\qquad
 \sigma_N(I_p^*\star I_p)= I_p^*\star I_p .
\end{equation*}
Since $N$ is positive on every contributing nonzero type, the last identity gives $I_p^*\star I_p=1$. Thus $(\log_\star I_p)^*=-\log_\star I_p$ by the ordinary power-series identity in a single element at the finite cutoff.

In $t^{C(u)}[z^u]\log_\star I_p$ the exponents of $t$ are even. Indeed for an ordered list $v_1+\cdots+v_l=u$ the exponent before substituting the $M_{v_i}$ is
\begin{equation*}
 C(u)+\sum_i C(v_i)+\sum_{i<j}\omega(v_i,v_j)
 =2\sum_i C(v_i)+2\sum_{i<j}\chi(v_i,v_j).
\end{equation*}
By Section~\ref{sec:local} and Proposition~\ref{prop:vwall}, nonzero finite poles are simple and satisfy $q^g=1$. Multiplication by $1-x^g$ removes them. Under $*$ the factor $t^{C(u)}[z^u]\log_\star I_p$ is multiplied by $-x^{C(u)}$, while $1-x^g$ is multiplied by $-x^{-g}$. This gives the claimed reciprocity.
\end{proof}

Assume that the $F_v$ are known for the proper summands needed at $u$. Expanding the logarithm using the preceding exponent gives
\begin{align}
 K_u(x)&=(1-x^g)\sum_{\substack{l\ge2,\ v_1+\cdots+v_l=u\\v_i\in\Gamma}}
 \frac{(-1)^{l-1}}{l}\,x^{-\sum_{i<j}\chi(v_i,v_j)}
 \prod_{i=1}^l F_{v_i}(x),\label{eq:smallK}\\
 H_u(x)&=K_u(x)+(1-x^g)F_u(x).\notag
\end{align}
The sums retain only the required types. We use Laurent expansions at $x=0$ when extracting coefficients. In particular the subobject occurs first in $\chi(v_i,v_j)$ in~\eqref{eq:smallK}. Set $R=\rho+2$ and
\begin{equation*}
 a_j=[x^j]\big((1-x)F_u(x)\big),\qquad
 f_j=[x^j](H_u-K_u)=\sum_{i=0}^{g-1}a_{j-i}.
\end{equation*}
By~\eqref{eq:bounds}, $a_j$ is an integer with $0\le a_j\le b_R(j)$, taking both $a_j$ and $b_R(j)$ to be zero for $j<0$. If $D<0$, then $[x^j]H_u=[x^j]K_u$ for $j<0$. For every $j\ge0$ reciprocity gives $[x^j]H_u=[x^{D-j}]K_u$, completing the reconstruction.

Suppose $D\ge0$ and put $m=\lfloor D/2\rfloor$. With $\mathbf 1_P$ equal to one for a true assertion $P$ and zero otherwise, reflect the Laurent coefficients of $K_u$ through index $m$ by defining
\begin{equation*}
 K_u^{\rm ref}(x)=\sum_{j\le m}([x^j]K_u)\big(x^j+\mathbf 1_{2j<D}x^{D-j}\big).
\end{equation*}
This finite sum includes the principal part. By Proposition~\ref{prop:smallreciprocity} the unknown part and its observations are
\begin{align}
 S_u(x)&=H_u(x)-K_u^{\rm ref}(x)
   =\sum_{j=0}^D f_{\min(j,D-j)}x^j,\label{eq:smallS}\\
 S_u(Q)&=Q^D\left(K_u(1/Q)+(1-Q^{-g})Q^{C(u)}m_u(Q)\right)-K_u^{\rm ref}(Q).\notag
\end{align}
The second line uses $H_u(Q)=Q^D H_u(1/Q)$ and~\eqref{eq:both}. The first line proves that this expression is an integer. Knowing $S_u$ recovers $H_u$ and then $F_u$. After the corresponding steps for divisors, equations~\eqref{eq:orderedDT} and~\eqref{eq:cover} give the refined invariants.

\subsection{Two reconstruction algorithms}\label{sub:smallalg}\label{sub:smallscale}\label{sub:smallmodels}
\begin{proof}[Proof of Proposition~\ref{prop:vsmall}]
The case $D<0$ was settled above. For $D\ge0$ let $Q_1,\ldots,Q_s$ be the distinct admissible sizes. We prove that each of~\eqref{eq:smallresidue} and~\eqref{eq:smallcyclic} suffices without a coprimality condition. For comparison, see the single-evaluation separation estimate of Huang and Gao~\cite[Theorem 2.1]{HG}.

\emph{Residues.}
A polynomial $T$ is reciprocal of formal degree $r$ if $T(x)=x^rT(x^{-1})$ with $\deg T\le r$. A difference of two integral reciprocal interpolants of formal degree $D$ is divisible in $\Z[x]$ by
\begin{equation*}
 V(x)=\prod_{i=1}^s (x-Q_i)(1-Q_i x)
\end{equation*}
by the $2s$ distinct roots and Gauss's lemma. If the first nonzero coefficient of the difference has index $j$, its last has index $D-j$. Thus $j\le m-s$. For two candidates in~\eqref{eq:smallS}, this first difference equals the difference in their $a_j$, since the preceding $a_i$ agree by triangularity. Its absolute value is at most $b_R(m-s)$ by monotonicity, and it is a nonzero multiple of $\prod_i Q_i$. This contradicts~\eqref{eq:smallresidue}.

To compute the coefficients, start with the values of $T=S_u$ and $r=D$. Interpolate the values at $Q_i$ by a polynomial of degree below $s$. This is the remainder modulo the monic $\prod_i(x-Q_i)$, so its constant term determines $T(0)$ modulo $\prod_iQ_i$. While $r\ge2s$, at step $j=(D-r)/2$ the exact constant term is $a_j+\sum_{i=1}^{g-1}a_{j-i}$. The residue and~\eqref{eq:smallresidue} determine $a_j$ uniquely. Replace $T$ by $(T-T(0)(1+x^r))/x$ at the given arguments and decrease $r$ by two. Once $r<2s$, solve the linear equations for the remaining reciprocal coefficients over $\Q$. The kernel vanishes by the distinct roots.

\emph{Cyclic inversion.}
First construct any integral reciprocal interpolant $T$ of formal degree $D$. The same procedure works with an arbitrary representative of each constant-term residue. Indeed, given one integral solution of formal degree $r\ge2s$, adding a multiple of $V(x)(1+x^{r-2s})$ for $r>2s$, or of $V$ for $r=2s$, changes its constant term by any prescribed multiple of $\prod_iQ_i$. Thus the remaining system always has an integral solution, starting from the existence of $S_u$.

In $\Q[x]/(x^{D+1}-1)$ use representatives of degree at most $D$ and put
\begin{equation*}
 W(x)=\prod_{i=1}^s(Q_i-x)(Q_i-x^{-1})=x^{-s}V(x).
\end{equation*}
By divisibility by $V$, the quotient $(T-S_u)/W=x^s(T-S_u)/V$ is already an integer polynomial of degree at most $D$. The inverse of $Q-x$ in the cyclic ring is
\begin{equation*}
 \frac{Q^D+Q^{D-1}x+\cdots+x^D}{Q^{D+1}-1},
\end{equation*}
and replacing $x$ by $x^{-1}$ gives the other inverse. Thus $W^{-1}$ has nonnegative coefficients summing to $1/W(1)$. By~\eqref{eq:smallS} and monotonicity the coefficients of $S_u$ lie in $[0,B]$ for $B=\sum_{j=0}^{g-1} b_R(m-j)$. Therefore the coefficients of $S_u/W$ lie in $[0,B/W(1)]\subset[0,1)$ under~\eqref{eq:smallcyclic}. Taking floors coefficientwise gives the reconstruction
\begin{equation*}
 S_u=T-W\lfloor T/W\rfloor \pmod{x^{D+1}-1}.\qedhere
\end{equation*}
\end{proof}

\paragraph{Certificates from smaller samples.}
Even when both bounds fail, the residue procedure permits a finite search. At each step enumerate all representatives for $a_j$ in $[0,b_R(j)]$. Reject nonintegral solutions to the final system and check the forced coefficients through index $D$ by
\begin{equation}\label{eq:smallcheck}
 a_j=[x^j](S_u+K_u^{\rm ref}-K_u)-\sum_{i=1}^{g-1} a_{j-i}
 \ \in\ \{0,\ldots,b_R(j)\}.
\end{equation}
A single survivor of an exhaustive search certifies recovery. Multiple numerical candidates need not all be geometrically realizable.

We can sharpen the test using the geometry of the pairs. Choose a single framing large enough for~\eqref{eq:difference} to hold throughout the finite range in question. In the cohomology ring modulo the ample class, halve all degrees and replace the degree-one generators by a basis of size $a_1$. In higher degrees the generators from Section~\ref{sec:diagonal} number at most $R$ per degree. Counting monomials yields
\begin{equation}\label{eq:smallgeom}
 a_j\le [x^j]\bigg((1-x)^{-a_1}\prod_{i\ge2}(1-x^i)^{-R}\bigg),
 \qquad a_2\le \binom{a_1+1}{2}+R.
\end{equation}

\paragraph{The scale of the largest field.}
We next give a sharp benchmark for a numerical interpolation problem. Its lower bound concerns the specified coefficient class alone. Write $m=\lfloor D/2\rfloor$. Fix $R\ge3$ and take reciprocal polynomials of degree $D$ with constant coefficient one, integral coefficients $0\le c_j\le b_R(j)$ for $j\le m$, and $c_0\le\cdots\le c_m$. This models part of the information available when $g=1$. Define $M_D$ as the least cutoff such that the values at all prime powers up to that cutoff distinguish this numerical class.

\begin{prop}\label{prop:smallscale}
As $D\to\infty$, putting $\kappa_R=\pi\sqrt{R/3}$, one has
\begin{equation*}
 M_D\sim \tfrac12 \kappa_R\sqrt D.
\end{equation*}
If only the extensions $Q_0^j$ of one fixed base field are permitted and the analogous cutoff is $M_D^{(0)}$, then
\begin{equation*}
 \log M_D^{(0)}\sim\sqrt{\kappa_R\log Q_0}\,D^{1/4}.
\end{equation*}
\end{prop}
\begin{proof}
First $\log b_R(n)\sim \pi\sqrt{2Rn/3}$. Indeed, the number of unrestricted $R$-colored partitions is the convolution of $R$ ordinary partition sequences. The Hardy--Ramanujan estimate \cite[\S27.14]{DLMF}, Cauchy--Schwarz and a polynomial number of compositions give the upper bound. A balanced composition gives the lower bound. The unrestricted count is $\sum_{i=0}^n b_R(i)$, between $b_R(n)$ and $(n+1)b_R(n)$.

For an upper bound apply the cyclic inversion argument with $B=b_R(m)$, which bounds all coefficients here. For a lower bound let $s<m$ be the number of available sizes. With $V(x)=\prod_{i=1}^s(x-Q_i)(1-Q_i x)$ as above, form
\begin{equation*}
 L(x)=x^{m-s}V(x)(1+x)^{D-2m}.
\end{equation*}
It is reciprocal of formal degree $D$ with zero constant term. Write $\ell_i=[x^i]L$. Starting both coefficient lists at one, at step $i=1,\ldots,m$ increase the first by $(\ell_i-\ell_{i-1})_+$ and the second by $(\ell_{i-1}-\ell_i)_+$, where $a_+=\max(a,0)$. Reflect the two lists. Their difference is $L$. Each total increase is at most $\sum_{i=0}^m|\ell_i|\le\prod_i(Q_i+1)^2$, since the sum of the absolute coefficients of $V$ is at most $\prod_i(Q_i+1)^2$ and symmetry absorbs the extra factor of two when $D$ is odd. Hence both satisfy all the bounds if
\begin{equation*}
 1+\prod_i(Q_i+1)^2\le b_R(m-s).
\end{equation*}
Indeed the first possible increase is at $m-s$. The two lists differ since $L\ne0$, but their polynomials agree at each $Q_i$.

For all prime powers $Q_i\le M$, the prime number theorem \cite[\S27.2]{DLMF} and partial summation give $\sum_i\log(Q_i\pm1)\sim M$. Higher powers contribute $O(\sqrt M\log^2 M)$. For the first $s$ extensions of $Q_0$, the sum is $\frac12 s(s+1)\log Q_0+O(1)$. At the stated scales $s=o(D)$, so $\log b_R(m-s)\sim \kappa_R\sqrt D$. Using cutoffs a fixed relative amount below and above the stated scales gives the two limits.
\end{proof}

For split del Pezzo surfaces, omitting the finitely many primes below $47$ does not change the first upper asymptotic. The centers $[1:i:i^3]$, $1\le i\le 8$, work at every prime at least $47$ by the root test of Section~\ref{sub:model} as explained below. The estimate only controls field size for a reconstruction step. It gives no bound on the cost of obtaining masses.

\paragraph{Example of a field schedule.}
For the plane type $d(0,l,1)$ with $l$ the line class, $D=d^2+d$ and $g=d$. The shortest prefix of increasing prime powers passing either~\eqref{eq:smallresidue} or~\eqref{eq:smallcyclic} works also for all lower multiples by monotonicity. For the binary schedule we use consecutive extensions starting at degree one. The second column counts the decimal digits of the single-field bound $W_{dv}=b_3(d^2+d(d+1)/2)$ from~\eqref{eq:limits}, with $v=(0,l,1)$. The next two columns concern the unrestricted prefix. These bounds apply before any masses have been calculated.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$d$& Digits of $W_{dv}$& Fields used & Largest $Q$ & Largest $Q$ (binary)\\
\midrule
5&9&6&8&16\\
10&19&9&13&64\\
20&42&14&25&512\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Small split models.}
The argument of Section~\ref{sub:model} only requires that certain sums of parameters do not vanish. For eight centers over $\F_{16}$ take the eight elements $a$ satisfying $\lambda(a)=1$ for a nonzero $\F_2$-linear form $\lambda$ on $\F_{16}$. Blow up the points $[1:a:a^3]$ or any subset. The sum of all eight parameters is zero, since in coordinates adapted to $\lambda$ each varying coordinate occurs four times. Three cannot sum to zero by applying $\lambda$. Six cannot sum to zero since the complementary pair is distinct. The sum of all eight with one repeated equals the nonzero repeated element. These are the three possible multiplicity patterns in Section~\ref{sub:model}, proving ampleness. The same argument works for parameters $1,\ldots,8$ in prime characteristic at least $47$, since the largest possible sum is $44$.

The following table revisits the calculations of Section~\ref{sec:examples}. The second column gives the size used there, the third uses the two sufficient bounds and the last uses the actual data. For the conic we include the smaller line type.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Example & Section~\ref{sec:examples} & Sufficient $Q$ & Verified $Q$\\
\midrule
Degree five, Hilbert square &353&7&2\\
Degree five, rank two &32&2&2\\
Degree one, rank two &2048&16&16\\
Plane conic, $2j+2$ &211&7&2\\
\bottomrule
\end{tabular}
\end{center}
The first three types in the table have $k(u)=g=1$ and no proper equal-polynomial splitting. Thus $S_u=(1-x)F_u$ and $S_u(Q)=(Q-1)m_u(Q)$. At $Q=2$ the projective frame of four rational points gives a split surface of degree five. For $u=(1,0,-1)$ the sample $161$ gives two coefficient lists for $S_u$ within the basic bounds,
\begin{equation*}
 (1,6,21,6,1),\qquad (1,4,26,4,1).
\end{equation*}
The second violates~\eqref{eq:smallgeom} since $26>\binom{5}{2}+7$. For the rank-two type $(2,E_1,1)$ the sample $13$ gives $(1,4,1)$. On the degree-one model the rank-two type $(2,H,1)$ gives $114065$ at $Q=16$, yielding $(1,9,45,9,1)$. Indeed the surface has $401$ points and its Hilbert square has $120737$. Subtracting $16(401+16)$ in~\eqref{eq:rankcount} gives the sample.

\subsection{A direct count for plane cubics}\label{sub:smallcubic}
On $\PP^2$ take $A=l$ the line class, $v=(0,l,1)$ and write $m_d=m_{dv}$. For $3v$, equations~\eqref{eq:onebound} and~\eqref{eq:finiteW} give regularity twist $1$, six sections and nine linear relations. Writing $\Gr(a,b)$ for the Grassmannian of $a$-planes in a $b$-dimensional vector space, the initial search space is $\Gr(9,18)$, with
\begin{equation*}
 \prod_{i=0}^8\frac{2^{18}-2^i}{2^9-2^i}
 =8\,339\,787\,869\,494\,479\,328\,087\,443
\end{equation*}
binary points. We can compute the mass directly. For the classical complex description of the two strata see Dr\'ezet--Maican \cite[pp.~2--3]{DM}.

Let $E$ be semistable of type $3v$ and $F=E(-1)$, so $e(F)=0$. The image of a nonzero section of $F$ is the structure sheaf of a divisor. Indeed the quotient of the divisorial hull of the kernel ideal by that ideal would be a finite-length subsheaf of $F$. Degrees one and two have Euler characteristic one and destabilize. A degree-three image exhausts $F$ by length.

Conversely, every cubic structure sheaf is stable. Any proper quotient of positive multiplicity by a nonzero subsheaf has pure part the structure sheaf of a divisor of degree at most two, and hence has positive Euler characteristic. A nonzero finite quotient also has positive Euler characteristic. This argument includes nonreduced cubics. Each contributes the reciprocal of $Q-1$ since its only automorphisms are scalars.

If $H^0(F)=0$, then $H^1(F)=0$ and $E$ is $0$-regular with three sections. Its evaluation kernel $\mathcal K$ satisfies $H^1(\mathcal K)=H^2(\mathcal K(-1))=0$. Thus $\mathcal K(1)$ is generated by its $9-6=3$ sections. It is torsion-free of rank three, so the evaluation surjection from $\OO^3$ is an isomorphism. Hence
\begin{equation*}
 0\longrightarrow\OO(-1)^3\xrightarrow{B}\OO^3\longrightarrow E\longrightarrow0,
 \qquad \det B\not\equiv0.
\end{equation*}
Conversely, a matrix with nonzero determinant polynomial gives an injection with one-dimensional cokernel. Its resolution gives depth at least one at every closed point of the support, hence purity. Twisting by $-1$ gives $H^0(F)=0$. A destabilizing subsheaf of $F$ would have positive Euler characteristic and hence a section. Both frames are functorial up to bases, so we divide by two general linear groups. The determinant is tested as a polynomial even over $\F_2$.

\begin{prop}\label{prop:smallcubics}
Put $L=1+Q+Q^2$, $G=|\GL_3(\F_Q)|$, $(c_0,c_1,c_2,c_3)=(1,-L,QL,-Q^3)$ and
\begin{equation*}
 N=\sum_{i,j=0}^3 c_i c_j Q^{3(3-i)(3-j)},\qquad
 R_2=\frac{L(Q^3-1)(Q^3-Q)}{Q-1}.
\end{equation*}
For all prime powers $Q$, with $N_2=R_2(Q^3-1)^2 Q^3(Q^3-Q)$ and $N_3=G^2/(Q-1)$, one has
\begin{equation*}
 m_3(Q)=\frac{N-N_2-N_3}{G^2}+\frac{Q^{10}-1}{(Q-1)^2}.
\end{equation*}
\end{prop}
\begin{proof}
The second term counts projective cubics with scalar stabilizers. Write $B=x_0B_0+x_1B_1+x_2B_2$. Subspace inclusion-exclusion for the common right and left kernels gives $N$ triples with both kernels zero. For a fixed kernel of dimension $k\le3$, summing $(-1)^jQ^{\binom j2}$ over its subspaces of dimension $j$ and all $j$ gives $\mathbf1_{k=0}$ by direct substitution.

Call a triple singular if $\det B$ is the zero polynomial. Such a triple among those counted by $N$ has rank two over $\F_Q(x_0,x_1,x_2)$. Otherwise its span has rank at most one. Two nonzero members with distinct images and distinct kernels would have rank-two sum. Thus either all images lie in one line or all kernels contain a common plane, both impossible. The rank-one adjugate factors as $u w^\top$ over the polynomial ring by taking a nonzero column and dividing by the greatest common divisor of its entries. Primitivity ensures that all other columns are polynomial multiples. The factors are homogeneous of degrees adding to two. A constant factor would give a constant kernel on the corresponding side, so both are linear. The projective right kernel vector $u$ is unique. Its coefficient matrix has rank two or three.

There are $R_2$ projective rank-two choices. There are $L$ image planes, $(Q^3-1)(Q^3-Q)$ surjections onto each and $Q-1$ scalar representatives per class. In coordinates with $u=(x_0,x_1,0)^\top$, the columns of $B$ are $(x_1 c,-x_0 c,d)$ with $c\ne0$ constant. The coefficient map of the linear column $d$ to $\F_Q^3/\langle c\rangle$ must be onto to exclude a constant left kernel. It has $(Q^3-1)(Q^3-Q)$ choices and $Q^3$ lifts. This excludes a constant right kernel too. Including the $Q^3-1$ choices of $c$ gives $N_2$. For rank three there are $G/(Q-1)$ choices. For each, change the constant basis so that $u=(x_0,x_1,x_2)^\top$. The rows are a basis of the three-dimensional space of linear Koszul syzygies of the coordinates, since they are independent over the ground field. Such a basis has no common right kernel, giving $N_3$.
\end{proof}

\paragraph{The observations.}
For $d=1,2,3$, let $F_d=F_{dv}$ in this section. Here $C(dv)=-d^2$, $g=d$, $D=d^2+d$, $R=3$. Only multiples of $v$ occur at this reduced polynomial. Equations~\eqref{eq:smallH}--\eqref{eq:smallK} give
\begin{equation*}
 \begin{aligned}
 H_v&=(1-x)F_1,\\
 H_{2v}&=(1-x^2)(F_2-xF_1^2/2),\\
 H_{3v}&=(1-x^3)(F_3-x^2F_1F_2+x^3F_1^3/3).
 \end{aligned}
\end{equation*}
The line mass is $(1+Q+Q^2)/(Q-1)$ and the conic mass is~\eqref{eq:conicmass}. The cubic formula gives the third row.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
$d$&$m_d(2)$&$m_d(3)$& $B$ in \eqref{eq:smallcyclic}\\
\midrule
1&7&$13/2$&2\\
2&105&$3653/16$&19\\
3&$39411/7$&$31247089/416$&199\\
\bottomrule
\end{tabular}
\end{center}
For $Q=2$ the cubic formula leaves $130\,032\,000$ regular matrices. As an independent check, identify a column of three linear forms with its nine coefficients. Enumerate the $788035$ three-planes in $\F_2^9$ in reduced row echelon form and use the three basis vectors of each as columns. This gives $774000$ planes with nonzero determinant polynomial. Each has $168$ ordered bases. Testing at $(1,X,X^4)$ is exact since the ten cubic monomials give distinct powers. The cubic structure sheaves add mass $1023$.

\paragraph{Recovery certificate.}
For the cubic the bound in~\eqref{eq:limits} is $b_3(15)=13738$. Equation~\eqref{eq:smallresidue} uses $Q>57$ or the sizes $2,3,4$ together. Equation~\eqref{eq:smallcyclic} uses $(Q-1)^2>199$, allowing $16$. Smaller data can be certified separately. For the conic at $Q=2$, the residue search with~\eqref{eq:smallcheck} through degree six gives exactly one candidate. Its first four digits are $(1,1,3,3)$. The only competing prefix within the first four bounds is $(1,1,1,10)$, forcing $a_4=-3$.

For the cubic use~\eqref{eq:smallS} with $D=12$. The coefficient of $a_i$ in $S_{3v}(Q)$ is $\sum Q^j$ over $0\le j\le12$ with $i\le\min(j,12-j)<i+3$. Removing the known terms, the observations at $2,3$ give two linear equations for $(a_0,\ldots,a_6)$ with augmented rows
\begin{equation*}
 \begin{array}{rrrrrrr|r}
 7175&3598&1820&952&496&224&64&36019\\
 767650&255918&85410&28782&9801&3159&729&1937674 .
 \end{array}
\end{equation*}
The bounds through index six are $(1,2,6,13,29,57,113)$. Enumerate the first five entries within these bounds, solve for the last two and discard any nonintegral solution or one outside the bounds. Testing~\eqref{eq:smallcheck} through index twelve leaves just $(1,2,4,6,9,13,20)$, followed by $(24,32,36,39,42,49)$. Solving the analogous one-equation problem at $7$ alone also gives a unique solution. The finite search at $2$ alone leaves $2840$ numerical candidates with the lower types fixed.

\paragraph{The invariant.}
For $j\ge1$ put $[j]_q=\sum_{i=0}^{j-1}q^i$. Set $a(y)=-M_v(q)/y$, $b(y)=M_{2v}(q)/y^4$ and $c(y)=-M_{3v}(q)/y^9$. The logarithm and cover inversion yield
\begin{equation*}
 \Omega_{X,A}(3v;y)=\epsilon(y)\big(c(y)-a(y)b(y)+a(y)^3/3-a(y^3)/3\big)
 =y^{-10}[3]_q[9]_q .
\end{equation*}
This follows by clearing denominators in the mass formulas. The value at $y=1$ is $27$. The polynomial agrees after normalization with Bousseau \cite[Proposition 6.6]{Bou}.

\subsection{Sections and fibers on ruled surfaces}\label{sub:ruledintro}\label{sec:ruledextra}\label{sub:ruledtorsion}\label{sub:ruledeval}
For a smooth projective complex surface $S$ write $\operatorname{Div}_\beta(S)$ for the scheme of effective Cartier divisors of numerical class $\beta$. Let $\rho:S=\PP_G(\mathcal V)\to G$ be the bundle of one-dimensional quotients of a rank-two vector bundle on a smooth connected projective complex curve $G$ of genus $g$. Write $f$ for the fiber class, $\xi=c_1(\OO_\rho(1))$ for the tautological class and $\mathfrak T_j(G)$ for the stack of length-$j$ sheaves on $G$. The horizontal degree of a cycle $\beta$ is $\beta\cdot f$.

\begin{prop}[Sections and fibers]\label{prop:vruledfamily}
Let $u=(0,\beta,e)$ on this ruled surface, with $\beta$ effective and nonzero, $e\in\Z$ and $A$ any integral ample divisor.
\begin{enumerate}
\item If $\beta\cdot f=1$, then
\begin{equation}\label{eq:ruledsection}
 \Om_{X,A}(u;y)=\Omega_{X,A}(u;y)
 =t^{-\beta^2-1}P(\operatorname{Div}_\beta(S);y)(1-y)^{2g}.
\end{equation}
\item If $\beta=jf$ with $j\ge1$, then $\M_A(u)$ is empty for $j\nmid e$. For $j\mid e$,
\[
 P(\M_A(u);y)=P(\mathfrak T_j(G);y),\qquad
 \Om_{X,A}(u;y)=\frac{\epsilon(y)P(G;y^j)}{j(q^j-1)}.
\]
For every $e$ one has
\[
 \Omega_{X,A}(u;y)=
 \begin{cases}
 -P(G;y)/y & j=1,\\
 0 & j>1.
 \end{cases}
\]
\end{enumerate}
\end{prop}
We prove these formulas by evaluating sections along the ruling. For horizontal degree one a repeated subcycle must be vertical, so the comparison with $X$ applies even when $H$ has negative intersection with the section. On a split Hirzebruch surface, Proposition~\ref{prop:ruledmass} also gives the mass over each finite field, including the correction at a slope tie.

\paragraph{A divisor criterion at Euler characteristic one.}
First let $S$ be any smooth projective complex surface as in Section~\ref{sub:common}. For a nonzero effective cycle class $\gamma$ put
\[
 b(\gamma)=-\gamma\cdot(\gamma+K)/2.
\]
By adjunction this is $e(\OO_Z)$ for every effective divisor $Z$ of class $\gamma$.

\begin{prop}\label{prop:ruleddiv}
Let $u=(0,\beta,1)$ with $\beta>0$. Suppose $b(\gamma)\ge1$ for every $0<\gamma\le\beta$. Then $\M_A(u)$ is empty unless $b(\beta)=1$. In the latter case
\[
 P(\M_A(u);y)=\frac{P(\operatorname{Div}_\beta(S);y)}{q-1}.
\]
If also \eqref{eq:double} holds and $b(\beta)=1$, both local invariants in~\eqref{eq:localDT} equal $t^{-\beta^2-1}P(\operatorname{Div}_\beta(S);y)$.
\end{prop}
\begin{proof}
A semistable $F$ has a section since $H^2(F)=0$. The image is a pure quotient of $\OO_S$, hence $\OO_Z$ for an effective Cartier divisor $Z$. Indeed any discrepancy between the kernel ideal and its double dual would give punctual torsion in this quotient. For $\gamma=c_1(\OO_Z)$ the slope test gives
\[
 \frac1{A\cdot\gamma}\le\frac{b(\gamma)}{A\cdot\gamma}
 \le\frac1{A\cdot\beta}.
\]
Thus $\gamma=\beta$, $b(\beta)=1$ and the cokernel has length zero. Conversely every proper positive-dimensional quotient of $\OO_Z$ has, after removing punctual torsion, the structure sheaf of a divisor of smaller degree. Its slope is strictly larger. Thus $\OO_Z$ is stable. The annihilator recovers $Z$, and the automorphisms are scalars.

The universal divisor, allowing a scalar line on the parameter space, gives a representable morphism from $\operatorname{Div}_\beta(S)\times B\GL_1$ to the stack, where $B\GL_1$ classifies line bundles. It is bijective on geometric isomorphism classes and preserves stabilizers. Pulling back a frame atlas gives a map bijective on geometric points, hence a piecewise isomorphism after reduction in characteristic zero as in Lemma~\ref{lem:section}. Dividing by the frame group proves the weight formula. Euler characteristic one excludes proper slope ties and nontrivial covers. Now use Proposition~\ref{prop:vinverse} and $\epsilon(y)/(q-1)=1/t$.
\end{proof}

\paragraph{The torsion series on a curve.}
Keep the notation of Proposition~\ref{prop:vruledfamily}. Put $F_j=P(\mathfrak T_j(G);y)$ with $F_0=1$, and $F(z)=\sum_{j\ge0}F_jz^j$ in a formal variable $z$.

\begin{lem}\label{lem:ruledtorsion}
The logarithm of the torsion series is
\begin{equation}\label{eq:ruledtorsion}
 \log F(z)=\sum_{j\ge1}\frac{P(G;y^j)}{j(q^j-1)}z^j .
\end{equation}
\end{lem}
\begin{proof}
Stratify a length-$j$ sheaf with a section by the length $i$ of the image. The image with its generator is the structure sheaf of an effective divisor of degree $i$, parametrized by the symmetric power $\operatorname{Sym}^iG$. The quotient has length $j-i$. The extension contributes weight one by the argument of Lemma~\ref{lem:section}, since the Euler pairing of torsion sheaves on a smooth curve is zero and second extensions vanish. Including the zero section gives
\[
 q^jF_j=\sum_{i=0}^j P(\operatorname{Sym}^iG;y) F_{j-i}.
\]
The rational cohomology of the finite symmetric quotient is the invariant part of the tensor cohomology. The even classes contribute symmetric powers and the odd classes exterior powers. Thus
\[
 \frac{F(qz)}{F(z)}
 =\sum_{i\ge0}P(\operatorname{Sym}^iG;y)z^i
 =\frac{(1-yz)^{2g}}{(1-z)(1-qz)} .
\]
Taking logarithms gives \eqref{eq:ruledtorsion} since $P(G;y)=1-2gy+q$.
\end{proof}

\paragraph{The evaluation map along the ruling.}
\begin{proof}[Proof of Proposition~\ref{prop:vruledfamily}]
Use the ruling $\rho:S\to G$. For~$x\in G$ we also use~$f$ for the fiber~$\rho^{-1}(x)\simeq\PP^1$ when the point is clear, and write~$\OO_f(k)=\OO_\rho(1)^{\otimes k}|_f$. A cycle supported on fibers will be called vertical. In either case of Proposition~\ref{prop:vruledfamily}, a class $\gamma$ with $0<2\gamma\le\beta$ is vertical. Indeed $0\le 2\gamma\cdot f\le1$ by nefness, so $\gamma\cdot f=0$ by integrality. Each component then maps to a point. Thus $H\cdot f=2$ gives~\eqref{eq:double}. We may work with the surface logarithm by Proposition~\ref{prop:vinverse}.

\emph{Fiber classes.}
Let $\beta=jf$. Every stable factor has vertical support. Its support is connected by simplicity, hence lies over one point of $G$. A local parameter at that point acts nilpotently, so by simplicity it acts by zero. The factor is a stable vector bundle on the reduced fiber $\PP^1$, hence a line bundle $\OO_f(k)$ by splitting. Equal slopes force $k=e/j-1$. Thus $j\mid e$ is necessary.

Suppose henceforth that~$j\mid e$. For this integer $k$, tensoring by $\OO_\rho(-k)$ identifies the extension closure of these factors with the pullbacks of length sheaves on $G$. In fact $\mathbf R\rho_*\OO_S=\OO_G$, so flat pullback is fully faithful on $\Hom$ and $\Ext^1$ by adjunction and the projection formula. The simple factors are the pullbacks of skyscraper sheaves. For each object in the extension closure, the first higher direct image vanishes and the adjunction map from the pullback of the direct image is an isomorphism by induction on length. These assertions identify the stacks as well. In a flat family, the derived direct image commutes with base change and has fibers concentrated in degree zero, hence is a flat family of sheaves by the fiberwise flatness criterion. The adjunction isomorphism can then be checked on fibers. Equivalently, for weights one can stratify the frame atlas by flattening the direct images. Over a finite field the same equivalence on geometric objects descends because both functors and the adjunction are defined over the field.

Consequently the weight is $F_j$. All subcycles have square zero, and at the given slope their types are multiples of $(0,f,k+1)$. Formula~\eqref{eq:ruledtorsion} therefore gives the claimed rational invariant. In~\eqref{eq:cover} its common prefactor is multiplied by $\sum_{h\mid j}\mu_{\rm ar}(h)$, giving zero for $j>1$ and $-P(G;y)/y$ for $j=1$. If $j\nmid e$, the same failure of divisibility holds after dividing $j,e$ by any common divisor, so all terms vanish.

\emph{Horizontal degree one.}
Suppose $\beta\cdot f=1$. Use a rational $D\in\mathcal D_u$ from Section~\ref{sub:curvechange} with
\[
 D\cdot\beta=e,\qquad 0<\lambda=D\cdot f<1.
\]
For example take $D=\lambda\beta+(e-\lambda\beta^2)f$, using $f^2=0$ and $\beta\cdot f=1$. We include $\lambda=0$ in the argument for the finite-field calculation below. For a $D$-semistable sheaf $F$ of type $u$, the generic fiber has length one and $L=\rho_*F$ is torsion free. Indeed a torsion section killed by a local base parameter would give a nonzero map $\OO_f\to F$ on that fiber, injective by purity and forbidden since $1>\lambda$. Thus $L$ is a line bundle. On every fiber the torsion-free quotient of $F|_f$ splits into line bundles of degrees at least $-1$, since a summand of smaller degree would be a quotient of negative $\sigma_D$. Indeed a summand of degree~$k$ is a quotient and satisfies $k+1\ge\lambda$. If $\lambda>0$ the degrees must be nonnegative.

It follows that $H^1(F|_f)=0$ even at a fiber contained in the support. For a local base parameter $v$, both maps
\[
 R^1\rho_*F\longrightarrow R^1\rho_*(vF)
 \longrightarrow R^1\rho_*F
\]
are surjective, the first by relative dimension one and the second by the fiber vanishing. Their composite is multiplication by $v$, so both sheaves vanish by Nakayama's lemma. In particular $R^1\rho_*(vF)=0$ near the chosen point. The sequence $0\to vF\to F\to F|_f\to0$ shows that sections lift to the fiber. For $\lambda>0$ the fiber restrictions are generated, giving a surjection $\rho^*L\to F$.

In either case the evaluation image $J$ is a pure quotient of $\rho^*L$, hence $J=\OO_Z\otimes\rho^*L$ for a divisor $Z$ of horizontal degree one. We have $R^1\rho_*J=0$ since $J$ is a quotient of the pullback. The composite $L\to\rho_*J\to L$ is the identity with injective second arrow. Thus $T=F/J$ has both direct images zero, is vertical and pure if nonzero, and $\deg L=e+g-1$. Indeed a punctual subsheaf of $T$ would have nonzero direct image. For $\lambda=0$, both $J$ and any nonzero $T$ have slope zero and are $D$-semistable.

Conversely, such a divisor $Z$ is the sum of a section $\Sigma$ and a vertical divisor $W$. The unique horizontal component maps finitely with degree one to the smooth curve $G$, hence is isomorphic to it. The kernel of $\OO_Z\to\OO_\Sigma$ is $\OO_W(-\Sigma)$, filtered by copies of $\OO_f(-1)$ on the respective fibers. Thus $\rho_*\OO_Z=\OO_G$ and $R^1\rho_*\OO_Z=0$. A vertical subsheaf of $J$ lies in the twisted kernel and has Euler characteristic at most zero. A vertical quotient of cycle $lf$ has Euler characteristic at least $l$, since its pure part is the structure sheaf of a vertical subdivisor up to the base twist. Together with the full-cycle subsheaf test this gives $D$-semistability, and stability when $\lambda>0$, provided $D\cdot c_1(J)=e(J)=e$.

Write $\Pic^l(G)$ for the variety of line bundles of degree $l$. Take $0<\lambda<1$. No nonlinear term contributes to $[z^u]\log I_D^0$ since all the sheaves of type $u$ at this test are stable. The annihilator and pushforward recover $(Z,L)$. As in Proposition~\ref{prop:ruleddiv}, use frames with the universal divisor and a Poincar\'e bundle on $G\times\Pic^{e+g-1}(G)$. The scalar stabilizer and the weight of the Picard variety give
\[
 P(\M_D^0(\beta);y)=\frac{P(\operatorname{Div}_\beta(S);y)(1-y)^{2g}}{q-1}.
\]
Now Proposition~\ref{prop:wall} and the primitivity of $u$ give \eqref{eq:ruledsection}.
\end{proof}

\subsection{A finite-field formula on every Hirzebruch surface}\label{sub:ruledfinite}
Use the split surface $\Sigma_n$ and section $B$ of square $-n$ from Section~\ref{sub:general}. For $i\ge0$ put $\beta_i=B+if$ and $b_i=i+1+\max(i-n+1,0)$. The projective bundle formula gives $\operatorname{Div}_{\beta_i}(\Sigma_n)=\PP^{b_i-1}$. Let $a_l(Q)$ be the mass of the stack $\mathfrak T_l(\PP^1)$ over $\F_Q$, with $a_0(Q)=1$.

\begin{prop}\label{prop:ruledmass}
For $u=(0,\beta_j,e)$ with $j\ge0$ and any integral ample $A$, put $\lambda=e(A\cdot f)/(A\cdot\beta_j)$. Then
\begin{equation}\label{eq:ruledmass}
 m_u(Q)=\sum_{l=0}^{J_*}Q^l a_l(Q)\frac{Q^{b_{j-l}}-1}{(Q-1)^2},
 \qquad J_*=\begin{cases}j&\lambda\in\Z,\\0&\lambda\notin\Z.\end{cases}
\end{equation}
\end{prop}
\begin{proof}
Start with $D=eA/(A\cdot\beta_j)$ and twist both the test and the sheaf by $-\lfloor\lambda\rfloor B$, reducing the fiber value to $[0,1)$. Write $e'$ for the Euler characteristic after twisting. The evaluation argument of Section~\ref{sub:ruledeval} applies over the algebraic closure. In the integral case the image $J$ has cycle $\beta_{j-l}$ for some $0\le l\le j$, and the quotient $T$ has type $(0,lf,0)$. Conversely every extension of such a semistable quotient by such an evaluation image is semistable. The image is intrinsic since $\rho_*T=0$. In the nonintegral case the quotient is zero.

The image has only scalar automorphisms by the surjection from $\rho^*L$ and adjunction. The line bundle of degree $e'-1$ on the base $\PP^1$ is unique. For fixed ends,
\[
 \Ext^2(T,J)^\vee=\Hom(J,T(K))\subseteq\Hom(\rho^*L,T(K))=0
\]
by the filtration of $T$ with factors $\OO_f(-1)$. Thus the extension factor is $Q^{-\chi(T,J)}=Q^l$ by~\eqref{eq:euler}. The canonical evaluation image, the divisor and the line bundle descend to the ground field by their constructions. Counting rational divisors, dividing by the scalar group and using the mass $a_l(Q)$ for the quotient proves~\eqref{eq:ruledmass}.
\end{proof}

The section recurrence of Lemma~\ref{lem:ruledtorsion} holds over finite fields, with $\#(\operatorname{Sym}^i\PP^1)(\F_Q)=\#\PP^i(\F_Q)$. For $U(z)=\sum_{l\ge0}a_l(Q)z^l$ it gives
\[
 U(z/Q)=(1-z)(1-z/Q)U(z).
\]
Put $W_l=\prod_{i=1}^l(Q^i-1)=(-1)^lD_l(Q)$ and $g_l=W_la_l(Q)$ for $l\ge0$, with $W_0=1$. Set $g_{-1}=0$. Equating coefficients gives $g_0=1$ and
\[
 g_l=Q^{l-1}\big((Q+1)g_{l-1}-(Q^{l-1}-1)g_{l-2}\big)\qquad(l\ge1).
\]
After the integrality test, formula~\eqref{eq:ruledmass} takes $O(j+1)$ integer operations for fixed $n$ using the common denominator $(Q-1)^2W_{J_*}$. The integers have $O((j+1)^2\log Q)$ bits by the recurrence and product formula.

\paragraph{A check at a reducible member.}
For $\Sigma_0$, $\beta_1$ and $e=0$ the two numerators over $(Q-1)^2$ are $Q^4-1$ and $Q(Q+1)^2$. To verify this geometrically, a divisor of bidegree $(1,1)$ is given by a nonzero two-by-two matrix up to scalars. The rank-one locus has $(Q+1)^2$ members, each the union of two rulings. The remaining $Q^3-Q$ divisors are smooth rational curves. A pure sheaf of this bidegree has generic rank one on each component and is annihilated by the divisor ideal by purity. On a smooth member there is one line bundle for each prescribed Euler characteristic.

On a reducible member, take the torsion-free restrictions to the two branches. At the node the module injects into the sum of the two normalization modules and contains the conductor times their sum. Indeed both branch projections are surjective, and multiplication by the branch parameters gives this inclusion. Modulo the conductor, the image is a subspace of a two-dimensional space projecting onto both coordinates. A line gives a gluing isomorphism, unique up to branch scalars. The full space gives the direct sum. For a glued bundle of multidegree $(a_1,a_2)$, the largest subsheaf on either branch has Euler characteristic $a_i$, and the total is $a_1+a_2+1$. At $e=0$ semistability gives precisely $(0,-1)$ and $(-1,0)$. The direct sum must have both Euler characteristics zero. Thus the mass over this divisor is $2/(Q-1)+1/(Q-1)^2$. At $e=1$ each branch has degree strictly between zero and the total polarization degree. This excludes a direct sum by the slope test and forces $a_i\le0$ for a glued bundle. Since $a_1+a_2=0$, only the structure sheaf remains. These two counts give independent checks of~\eqref{eq:ruledmass}.

\section{Plane curve sheaves and wall crossing}\label{sec:plane}
Reconstruction estimates control the number of observations needed. To bound the total cost we must also produce each observation. On the plane, a wall-crossing calculation reduces this step to the positive-rank recursion of Section~\ref{sec:reduction}.
Bit complexity counts elementary operations on binary strings. We measure an integer $e$ by $O(\log(2+|e|))$ bits and allow exact rational functions to be output as quotients of polynomials after clearing denominators. A polynomial bound in a curve degree uses the degree itself. Let $S=\PP^2$, let $l$ denote the line class, and take $A=l$. In the plane calculation $d$ denotes curve degree, so $u=(0,dl,e)$ has Hilbert polynomial $dj+e$.
\begin{thm}[Plane curves]\label{thm:plane}
Given $d\ge1$, $e\in\Z$ and a prime power $Q$, the mass $m_u(Q)$ is computable exactly in bit complexity polynomial in
\[
 d+\log(2+|e|)+\log Q.
\]
The calculation uses positive ranks at most $d$ and reduces them to rank one. The full rational functions $P(\M(u);y)$, $\Om_{X,A}(u;y)$ and $\Omega_{X,A}(u;y)$ can be computed in bit complexity polynomial in $d+\log(2+|e|)$.
\end{thm}
Bousseau~\cite{Bou} computes plane invariants by a scattering diagram. Guo and Wu~\cite{GW} obtain Poincar\'e polynomials by Gromov--Witten theory. Here we bound the number of intermediate classes, the filtration sums and the arithmetic needed to evaluate stack masses. The calculation through degree ten gives an independent check against Table~1 of Guo and Wu. Section~\ref{sec:quartic} also counts quartic sheaves directly over finite fields.

Since $H=3l$, the two polarizations $A=l$ and $H$ give the same stability conditions. Put
\[
 u_{d,e}=(0,dl,e),\qquad m_{d,e}(Q)=m_{u_{d,e}}(Q),
 \qquad M_v(q)=P(\M_A(v);y),\quad q=y^2 .
\]
For the complex Gieseker stacks the specialization $M_v(Q)=m_v(Q)$ follows from \eqref{eq:both}. We perform both wall calculations over $\C$ and apply this comparison at the plane Gieseker endpoint. No comparison for moduli of complexes in positive characteristic is required.

For each curve degree and Euler residue we use one path of stability conditions with a fixed heart. One end has empty moduli stack. The other gives the required mass after specialization. Along the path the correction terms involve smaller curve degrees and positive ranks at most $d$. We evaluate the latter by the rank reduction of Section~\ref{sec:reduction} and its plane construction in Section~\ref{sub:planestart}.

\subsection{The vertical path}\label{sub:vertical}
Tensoring by $\OO(j)=\OO_{\PP^2}(jl)$ changes $e$ to $e+jd$ and preserves semistability and stabilizers. Put
\[
 e_0=d+(e\bmod d),\qquad v_0=u_{d,e_0},\qquad
 \beta=e_0/d-3/2,\qquad \eta_0=(1-|\beta|)^2,
\]
where $e\bmod d$ is the unique integer in $[0,d)$ congruent to $e$ modulo $d$. Thus $-1/2\le\beta<1/2$ and $\eta_0\ge1/4$. Write $D^b(S)$ for the bounded derived category of coherent sheaves and $\mathcal H^i$ for its cohomology sheaves in the ordinary sheaf category. Our conventions for type, shift and extension groups are
\[
 [F]=\sum_i(-1)^i[\mathcal H^i(F)],\qquad
 \mathcal H^i(F[j])=\mathcal H^{i+j}(F),\qquad
 \Ext^j(U,V)=\Hom_{D^b(S)}(U,V[j]).
\] For any class $v=(r,hl,e_v)$, including negative ranks, put
\begin{equation}\label{eq:tiltdata}
 \begin{aligned}
 a(v)&=e_v-r-3h/2,& n_\beta(v)&=h-\beta r,\\
 a_\beta(v)&=a(v)-\beta h+\beta^2r/2,&
 \Delta(v)&=h^2-2ra(v)=n_\beta(v)^2-2ra_\beta(v).
 \end{aligned}
\end{equation}
These functions except $\Delta$ are additive. We abbreviate $n_\beta(v),a_\beta(v)$ to $n,a_\beta$ when the type is clear.

The tilt uses two classes of sheaves, each containing zero. Set $E_{\rm tf}=E/\operatorname{tors}(E)$ and define
\[
 \begin{aligned}
 \mathcal F_\beta&=\{E:E\text{ torsion free},\ E=0\text{ or }\mu_{\max}(E)\le\beta\},\\
 \mathcal T_\beta&=\{E:E_{\rm tf}=0\text{ or }\mu_{\min}(E_{\rm tf})>\beta\}.
 \end{aligned}
\]
The tilted heart $\mathcal A_\beta$ is the full subcategory of $D^b(S)$ defined by
\[
 \mathcal H^{-1}(F)\in\mathcal F_\beta,\quad
 \mathcal H^0(F)\in\mathcal T_\beta,\quad
 \mathcal H^i(F)=0\ \ (i\ne -1,0).
\]
It is abelian. A short exact sequence in it is a triangle whose three terms lie in this heart. In particular $\mathcal H^{-1}(F)[1]$ is a subobject of $F$ with quotient $\mathcal H^0(F)$. For $\eta=\alpha^2>0$ let
\[
 Z_\eta(v)=\eta r/2-a_\beta(v)+\mathrm i\alpha n_\beta(v),
 \qquad \alpha>0,\quad \mathrm i^2=-1.
\]
For an object $F$ we abbreviate $n_F=n_\beta([F])$, $r_F=r_{[F]}$ and $Z_\eta(F)=Z_\eta([F])$. The phase of a nonzero object is $\arg Z_\eta/\pi\in(0,1]$. Semistability means $\arg Z_\eta(U)\le\arg Z_\eta(F)$ for all $0\ne U\subsetneq F$ in $\mathcal A_\beta$. Stability uses strict inequality. For $n>0$ set
\begin{equation}\label{eq:tiltratio}
 \sigma(v)=r/n,\qquad \nu_\eta(v)=a_\beta/n-\eta\sigma(v)/2 .
\end{equation}
We also write $\sigma(F)=\sigma([F])$ and $\nu_\eta(F)=\nu_\eta([F])$. The phase increases strictly with $\nu_\eta$. Nonzero objects with $n=0$ have phase one. We use geometric stability on the plane, nonnegativity of $\Delta$ for semistables, semistability of line bundles or their shifts in this heart, and finite type of the moduli stacks~\cite[Section~6]{TiltMS}, \cite[Section~2.3]{Bou}.

\begin{lem}\label{lem:tiltempty}
There are no semistable objects of class $v_0$ for $0<\eta<\eta_0$.
\end{lem}
\begin{proof}
Here $n=d$ and $a_\beta=r=0$. Suppose first that $\beta\ge0$. The object $\OO(1)$ has positive $\nu_\eta$, hence cannot map nontrivially to a semistable object $F$ of this class. By Serre duality and the slope condition on $\mathcal H^0(F)$,
\[
 \Ext^2(\OO(1),F)^\vee=\Hom(F,\OO(-2))
 =\Hom(\mathcal H^0(F),\OO(-2))=0 .
\]
Negative extensions vanish in the heart and $\Ext^i(\OO(1),F)=0$ for $i>2$ by the two cohomology degrees of $F$ and the dimension of $S$. This contradicts $\chi(\OO(1),F)=e_0-d>0$. For $\beta<0$ the object $B=\OO(-1)[1]$ has negative $\nu_\eta$, so $\Hom(F,B)=0$. Also
\[
 \Ext^2(F,B)^\vee=\Hom(\OO(-1),\mathcal H^{-1}(F)(-3))=0 .
\]
For $i>2$ the group $\Ext^i(F,B)=\Ext^{i+1}(F,\OO(-1))$ vanishes since $\mathcal H^{-1}(F)$ contributes only through degree three on the right. Now $\chi(F,B)=2d-e_0>0$ gives the contradiction.
\end{proof}

\paragraph{The large-volume endpoint.}
For $n>0$ write $M_\infty(v)$ for the weight of the semistable stack at sufficiently large $\eta$. It is given by
\begin{equation}\label{eq:tiltlarge}
 M_\infty(v)=
 \begin{cases}
 M_v(q) & r\ge0,\\
 M_{(-r,hl,3h-e_v)}(q) & r<0.
 \end{cases}
\end{equation}
Here $M_v$ is zero when the given type has no pure sheaf. For $r\ge0$ see \cite[Lemma 6.1]{Bou}. To explain the stack comparison, after the last wall an object semistable in the final chamber has $\mathcal H^{-1}=0$, since otherwise $\mathcal H^{-1}[1]$ would have phase one or eventually larger $\nu_\eta$. We give the finite wall list below. The same argument excludes torsion in positive rank and punctual torsion in rank zero. In positive rank, the first ordinary slope factor is a subobject in the tilt heart. Comparing the leading terms in $\eta$ gives slope semistability. An equal-slope subsheaf is then also a subobject in the heart and the constant terms give the Gieseker comparison. For a pure curve sheaf use ordinary subsheaves and their reduced polynomials.

Conversely, a Gieseker semistable sheaf $F$ with $n_F=n_\beta([F])>0$ lies in the heart. Its first tilt destabilizer $U$ would be a sheaf whose map to $F$ has kernel with all slopes at most $\beta$. Here $n_U>0$, since otherwise $U$ would be punctual with zero kernel, contradicting purity. For $\rk U>0$ the image in $F$ and the kernel inequality give $\sigma(U)\ge\sigma(F)$, with equality only for an ordinary slope tie with zero kernel. Indeed the kernel contributes nonpositive $n_\beta$, while the image in a positive-rank $F$ has slope at most $\mu(F)$. For strict inequality the integral determinant $r_U h_F-r_F h_U$ and $\Delta(U)\ge0$ give
\[
 \sigma(U)-\sigma(F)\ge 1/n_F^2,\qquad
 a_\beta(U)/n_U\le n_F/2 .
\]
This excludes destabilization uniformly for large $\eta$. A rank-zero $U$ must be an ordinary subsheaf because the kernel in sheaves is torsion free. The remaining tests are Gieseker inequalities. A perfect family with derived fibers concentrated in degree zero is a flat family of sheaves by the local flatness criterion~\stag{00ME}, applied to the successive cokernels in a local vector bundle resolution.

For $r<0$ use the shifted dual $\mathbf R\mathcal H\!om(-,\OO)[1]$, where $\OO=\OO_{\PP^2}$. It takes $(r,h,e_v,\beta)$ to $(-r,h,3h-e_v,-\beta)$ and reverses phase order for $n>0$ by \cite[Lemma 21]{Martinez} after removing the canonical twist. Relative duality commutes with base change on perfect families. Taking inverse duals of isomorphisms and using biduality gives the equivalence of groupoids and the second line of \eqref{eq:tiltlarge}.

\paragraph{The weight of a jump.}
At a wall parameter $\eta$ write $M_{\eta+}(v),M_{\eta-}(v)$ for the adjacent stack weights at slightly larger and smaller parameter respectively. For a sign $+$ or $-$ sum over lists $v=\sum_{i=1}^k v_i$ with $k\ge2$, all $n_i=n_\beta(v_i)>0$, $\Delta(v_i)\ge0$, $\nu_\eta(v_i)=\nu_\eta(v)$, and
\[
 \sigma(v_1)<\cdots<\sigma(v_k)\quad(+),\qquad
 \sigma(v_1)>\cdots>\sigma(v_k)\quad(-).
\]
Define
\begin{equation}\label{eq:tiltjump}
 J_\eta^\pm(v)=\sum q^{-\sum_{i<j}\chi(v_j,v_i)}
                  \prod_{i=1}^k M_{\eta\pm}(v_i),
 \qquad A_\eta(v)=J_\eta^+(v)-J_\eta^-(v).
\end{equation}
The Euler form is \eqref{eq:euler}, extended by bilinearity. The wall stack has weight $M_{\eta\pm}(v)+J_\eta^\pm(v)$ on either decomposition. Indeed the two orders follow from the derivative $-\sigma(v_i)/2$ in \eqref{eq:tiltratio}. For a narrow sector about the given ray apply the filtration argument of \cite[Proposition 3.12 and Lemma 3.13]{Bou}. Continuity puts the neighboring Harder--Narasimhan factors of a wall-semistable object in this sector. Projection onto its middle ray bounds the sum of their central charge lengths. The support property, bounding the norms of semistable classes by a uniform multiple of the charge length locally, gives a finite list of lattice classes. Local finiteness of walls permits a simultaneous perturbation for these classes. The neighboring factors are semistable on the common ray at the wall. Conversely, their ordered extensions give the unique filtrations required.

On this ray $\Ext^2$ vanishes by \cite[Lemma 2.9]{LZ} and \cite[Section~2.3]{Bou}, first on stable factors and then on extensions. The dual of $\Ext^3(U,V)$ is $\Hom(\mathcal H^0(V),\mathcal H^{-1}(U)(-3))=0$. Thus for a subobject $U$ and quotient $V$ the extension weight on strata of constant ranks is
\[
 q^{\dim\Ext^1(V,U)-\dim\Hom(V,U)}=q^{-\chi(V,U)}.
\]
Iteration gives \eqref{eq:tiltjump}. Consequently $M_{\eta-}=M_{\eta+}+A_\eta$. Start with \eqref{eq:tiltlarge} and add the jumps at all larger parameters, including the current jump precisely on the lower side. At the root Lemma~\ref{lem:tiltempty} gives
\begin{equation}\label{eq:tiltanswer}
 m_{d,e}(Q)=\left.-\sum_{\eta\ge\eta_0}A_\eta(v_0)\right|_{q=Q}.
\end{equation}
Every factor has smaller $n$. If a proper factor has rank zero, its large-volume degree equals $n<d$. Restart at that degree with its own Euler residue. In particular \eqref{eq:tiltanswer} never calls its own large-volume value.

\subsection{Bounds on the classes and the wall list}\label{sub:tiltbounds}
In one vertical calculation $n\in(2d)^{-1}\Z$. At a common phase $\nu_\eta$ consider the quadratic
\[
 f(z)=1-2\nu_\eta z-\eta z^2,\qquad
 f(\sigma(v_i))=\Delta(v_i)/n_i^2 .
\]
Since $\sigma(v)=\sum_i(n_i/n)\sigma(v_i)$, concavity gives
\begin{equation}\label{eq:tiltbudget}
 \sum_i\frac{\Delta(v_i)}{n_i}\le\frac{\Delta(v)}n\le d .
\end{equation}
The last inequality follows inductively from the root. Every partial sum of a common-phase list has nonnegative discriminant by the same argument. Consequently $\Delta(v_i)\le d n_i$ and, if $r_i\ne0$,
\[
 |a_\beta(v_i)|=\frac{|n_i^2-\Delta(v_i)|}{2|r_i|}\le d^2/2 .
\]
For a rank-zero part in a nonzero-rank parent, subtract the complementary class to get $|a_\beta(v_i)|\le d^2$. In a rank-zero parent its ratio $a_\beta(v_i)/n_i$ equals the parent's ratio.

While following a fixed class $v$ towards larger $\eta$, an increase by $h'>0$ changes $f(z)$ by $-h'z(z-\sigma(v))$. Outside the old interval $\{f\ge0\}$, which contains $0$ and $\sigma(v)$, this change is negative. The intervals therefore nest along every recursive path. At the root $\nu_\eta=0$ and $\eta_0\ge1/4$, so the initial interval lies in $[-2,2]$. Thus $|r_i|\le2n_i$ for each descendant. The complementary groups along its path from the root have total rank $-r_i$ and total size $d-n_i$. This gives the stronger bound
\begin{equation}\label{eq:tiltbound}
 |r_i|\le 2\min(n_i,d-n_i)\le d.
\end{equation}
At every restart apply this estimate with the smaller degree.

\paragraph{Enumerating the walls.}
A list in \eqref{eq:tiltjump} has a nonproportional binary split. Group the largest-$\sigma$ term $u=(i,jl,e_u)$ against the rest. With $N=j-\beta i$ the slope equality forces
\[
 b=in-rN>0,\qquad
 \eta=2\big(a_\beta(u)n-a_\beta(v)N\big)/b .
\]
Enumerate $i,j$ satisfying \eqref{eq:tiltbound} with $0<N<n$ and $b>0$. Requiring $\eta\ge\eta_0$ and both discriminants nonnegative gives a finite interval for $a_\beta(u)$. The restriction on $\eta$ gives a lower bound because $b>0$. Either $i>0$ gives an upper bound from $u$, or $r-i<0$ gives one from $v-u$. As $e_u$ varies, $a_\beta(u)$ has step one. Retain only parameters at or above the requested endpoint, which is at least the parameter of the preceding split.

Collect both terms of all binary splits at each parameter and include positive proper proportional parts of $v$. This covers every factor, by grouping its complement and interchanging the parts if necessary. Proportional parts alone give no jump. For fixed wall, parent and side, sum the flags in strict order, storing each tail weight by its residual class and the last order index. Given a first term $u$ and remaining sum $w$, multiply by $q^{-\chi(w,u)}$ and keep the strict bound imposed by $\sigma(u)$. A completed tail of class zero has weight one. Discard nonempty tails with nonpositive size or negative discriminant. This generates each list exactly once.

\paragraph{The first jump.}
For $d=1$ the root is $(0,l,1)$, with $\beta=-1/2$. Each term in a nontrivial flag has $n=1/2$. Integrality and \eqref{eq:tiltbound} force ranks $1,-1$. At the wall $\nu_\eta(v_i)=0$, so $a_\beta(v_i)=\eta r_i/2$ and the discriminants give $\eta\le1/4$. Equality is the only possibility. The terms $u=[\OO]$ and $w=[\OO(-1)[1]]$ have weight $1/(q-1)$ each, since no smaller positive $n$ occurs. The upper order is $(w,u)$ and the lower order is $(u,w)$. As $\chi(u,w)=0$ and $\chi(w,u)=-3$, equation~\eqref{eq:tiltanswer} gives
\[
 m_{1,1}(Q)=\frac{Q^3-1}{(Q-1)^2}=\frac{1+Q+Q^2}{Q-1}.
\]
This counts a line with its scalar stabilizer.

\subsection{Positive-rank weights in the plane recursion}\label{sub:planeranks}\label{sub:planecost}\label{sub:planedata}\label{sub:planeodd}
For the cost estimate we make the plane reduction of Section~\ref{sub:planestart} explicit in the unnormalized stack weights. On the blowup at one point use the pullback line $L$ and exceptional curve $E$. Here and in the cost estimate below use tuples $(r,h,m,b)$ with first class $hL+mE$ and $b=2a(v)$. The plane has $m=0$. Write
\[
 D=h^2-m^2-rb,\qquad \mu_{L-\xi E}=(h+\xi m)/r,\quad 0\le\xi<1 .
\]
Thus $D$ is the discriminant. Tensoring by a line bundle preserves $D$ and slope semistability, so $h,m$ may be reduced modulo $r$, adjusting $b$ to keep $D$ fixed. On the plane this also preserves Gieseker semistability. The plane rank-one weight from Section~\ref{sec:reduction} is
\[
 \frac1{q-1}[z^{D/2}]\prod_{i\ge1}\prod_{j=0}^2(1-q^{i-1+j}z^i)^{-1},
\]
where $z$ is an independent series variable. Negative discriminant gives zero at all slope endpoints used here.

Let $U(r,h,m,b)$ denote the pullback slope weight at $\xi=0$ upstairs and $T(r,h,b)$ the plane slope weight. For $0\le m<r$ the formula~\eqref{eq:blow} becomes
\begin{align}
 U(r,h,m,b)&=\sum_{j\ge0} B_j T(r,h,b+m+2j),\label{eq:planeU}\\
 \sum_{j\ge0}B_j z^j
 &=q^{-\binom m2}\prod_{k\ge1}(1-q^{rk}z^k)^{-r}
 \sum_{\substack{\ell\in\Z^r\\\sum_i\ell_i=m}}
 \prod_{i=1}^r q^{r b_i+(r-i)\ell_i}z^{b_i},\notag
\end{align}
where $b_i=\ell_i(\ell_i-1)/2$ in the theta sum only. Indeed the discriminant increases by $m(r-m)+2rj$, so only increments at most $D$ contribute. Adding this increase to the exponent $\sum_{i<k}(\ell_i-\ell_k)$ of $y$ in the normalized theta factor gives the displayed powers of $q$. For $m=0,1$ the respective leading coefficients are $1$ and $[r]_q=\sum_{i=0}^{r-1}q^i$.

\paragraph{Computing an endpoint weight.}
For a plane request of rank $r>1$ take $m=0$ if $r\nmid h$ and $m=1$ otherwise. At $(r,h,m,b-m)$ the chamber near $\xi=1$ is empty, since $r\nmid h+m$, the degree on a fiber. This is the uniform chamber statement of Section~\ref{sub:fiberstart}.

Write $K_\xi^\pm$ for the weights of nontrivial equal-wall-slope flags with strictly decreasing values of $\pm m_i/r_i$, using adjacent slope weights as in \eqref{eq:tiltjump}. For a first factor $v$ of rank $i$ and tail $w$ of rank $j=r-i$, the extension exponent is the negative of
\[
 \chi(w,v)=ij-h_wh_v+m_wm_v+
 \tfrac12\{j(b_v+3h_v+m_v)+i(b_w-3h_w-m_w)\}.
\]
The canonical degree $-3+\xi$ is negative, and the one-sided formula holds also at the pullback by Section~\ref{sub:blow}. Moving back from the empty chamber gives
\[
 U(r,h,m,b-m)=K_0^++\sum_{0<\xi<1}(K_\xi^+-K_\xi^-)
\]
for this tuple. Each adjacent factor of smaller rank starts at its own pullback via \eqref{eq:planeU}, subtracts $K_0^+$ and adds $K_\xi^--K_\xi^+$ at the intervening walls. Include the target wall exactly on the upper side. Subtracting the $j>0$ terms of \eqref{eq:planeU} and dividing by $B_0$ determines $T(r,h,b)$. Each such term of the same rank has strictly smaller plane discriminant. Finally subtract the nontrivial flags of equal plane slope with strictly decreasing $b_{v_i}/r_{v_i}$, where $b_{v_i}=2a(v_i)$ for a factor of type $v_i$. Use the smaller-rank Gieseker weights in these flags. At fixed slope this is exactly the comparison of Euler characteristics divided by rank.

\paragraph{Enumerating the slope flags.}
For a first break as above put $X_1=rh_v-ih$ and $X_2=rm_v-im$. At the wall $X_1+\xi X_2=0$. A direct expansion gives
\[
 D/r=D_v/i+D_w/j+(X_2^2-X_1^2)/(ijr).
\]
All terms on the right are nonnegative, including the tail discriminant by iteration. For a strict break $0<X_2^2-X_1^2\le ijD$. Enumerate positive integers $|X_2|-|X_1|$ and $|X_2|+|X_1|$ of the same parity within this product bound, and the signs compatible with $\xi$ and the order. Check integrality, $b_v\equiv h_v+m_v\bmod 2$, and both discriminants. For Gieseker refinement $X_1=X_2=0$ and the discriminant tests again bound $b_v$. In both cases retain the tail tuple and the last strict order bound, as in Section~\ref{sub:tiltbounds}. This treats simultaneous walls and slope ties without listing all compositions.

\subsection{Cost and recovery of the invariants}
\paragraph{Number of subproblems.}
In one vertical slice, \eqref{eq:tiltbudget} and \eqref{eq:tiltbound} give $O(d)$ possibilities for each of $r,h$ and $O(d^2)$ for $e_v$. Every wall parameter is specified by a pair of classes. Partial flag sums satisfy the same bounds by grouping. Storing each adjacent value and each ordered tail therefore takes polynomially many states and transitions. Every recursive factor uses smaller $n$. Even if the list includes candidate parameters below the preceding split before filtering, their complementary ranks are bounded by $2d$ and \eqref{eq:tiltbudget} still controls the discriminants. Reusing the result for each smaller degree and residue adds at most $\sum_{j=1}^d j$ distinct starting types.

The positive-rank requests enter with rank at most $d$ and discriminant at most $d^2$. An auxiliary blowup in a reverse calculation adds at most $r-1$ before the next rank drop. Same-rank division instead reduces the original discriminant by $2rj$ for $j>0$. Hence all discriminants are at most $d^2+d(d-1)/2$. The bound on strict slope breaks gives $|X_1|,|X_2|\le ijD$. In unreduced flag tails each absolute divisor coordinate increases by at most $ijD/r$ per step for fewer than $r$ steps before twisting again. The discriminant then bounds $b$. Thus all coordinates, rational parameters and order cutoffs have polynomially many possibilities. To truncate the theta sum in \eqref{eq:planeU} at order $N$, accumulate by position $i$, running sum of $\ell_i$ and running sum of $b_i$. Only $|\ell_i|\le1+\sqrt{2N}$ can occur.

\paragraph{Bit lengths.}
For the size estimate alone expand each summand into a tree. Assign a vertical factor size $2n$ and a positive-rank factor size $r$, including flag tails. At a product the sizes add. At a rank-zero restart the size is unchanged, and at a positive-rank call it can only decrease by \eqref{eq:tiltbound}. An inversion of the blowup formula has just one dependent factor per summand, of the same rank. Each leaf has size at least $1/d$. A tree has at most $2d^2$ leaves and polynomial depth by the acyclic state count. It has polynomial size even with unary steps. Hilbert and blowup coefficients are precomputed scalars. Their bit lengths are polynomial because the bounded theta entries and truncated product multiplicities have polynomial-length descriptions and all exponents are polynomially bounded.

For some polynomially bounded integer $P$ all denominators at $q=Q$ in the mass calculation divide
\[
 \left(Q(Q-1)\prod_{r=2}^d [r]_Q\right)^P.
\]
This follows termwise from the extension exponents and the two possible leading divisors in \eqref{eq:planeU}. The number of expanded terms has polynomial logarithm since each node selects among polynomially many summands. Clearing the common denominator bounds every numerator, including intermediate partial sums, by a number of polynomial bit length. Reduced rational arithmetic proves the mass bound of Theorem~\ref{thm:plane}, including the initial reduction of $e$ at its input bit cost.

\paragraph{Recovering the full functions.}
Put $g=\gcd(d,e)$, $(d_*,e_*)=(d/g,e/g)$, $d_i=i d_*$, $e_i=i e_*$ and $u_i=u_{d_i,e_i}$ for $1\le i\le g$. On the plane these give the entire list at the prescribed reduced polynomial up to degree $d$. Since $k(u_i)=i$ and $C(u_i)=-d_i^2$, Theorem~\ref{thm:main} gives, at $x=q^{-1}$,
\[
 F_{u_i}(x)=q^{-d_i^2}M_{u_i}(q),\qquad
 G_{u_i}(x)=D_i(x)F_{u_i}(x)\in\Z[x],\qquad
 \deg G_{u_i}\le d_i^2+i(i+1)/2 .
\]
Interpolate $G_{u_i}$ at $x=2^{-j}$ for consecutive $j$ starting at one, using one more sample than this degree bound. All nodes and values have polynomial bit lengths. Clearing denominators and using the determinant bound for linear systems gives polynomial bit cost.

Identify $z^{u_i}$ with $z^i$ on this ray, and put
\[
 I(z;y)=1+\sum_{i=1}^g t^{-d_i^2} M_{u_i}(q)z^i
 \pmod {z^{g+1}},\qquad \lambda_i(y)=[z^i]\log I(z;y).
\]
Since the Euler form is symmetric on curve classes, the logarithm is ordinary. Compute it using $I'=I(\log I)'$ with derivative in $z$. For $X=\Tot_{\PP^2}\OO(-3)$, Proposition~\ref{prop:vlocal} and \eqref{eq:cover} give
\begin{align*}
 \Om_{X,A}(u_g;y)&=\Om_{S,A}(u_g;y)=\epsilon(y)\lambda_g(y),\\
 \Omega_{X,A}(u_g;y)&=\Omega_{S,A}(u_g;y)
   =\epsilon(y)\sum_{k\mid g}\frac{\mu_{\rm ar}(k)}{k}\lambda_{g/k}(y^k).
\end{align*}
Here $t=-y$ and the substitution in $\lambda_{g/k}$ takes $t$ to $-y^k$. For the logarithm one can use the product of the recovered denominators raised to power $g$ and a factor $g!$. Take the product of their substitutions over the divisors for cover inversion, including the integer factors $k$. Clearing Laurent powers costs polynomial degree. These products contain polynomially many polynomial-size factors and the number of expanded terms has polynomial logarithm. The coefficient bits therefore remain polynomial. This proves Theorem~\ref{thm:plane}.\hfill$\square$

\paragraph{Computations in curve degrees one through ten.}
We used Proposition~\ref{prop:vsmall} in place of dense interpolation. For the ray $e=d$ one has $g=d$ and $d_i=i$. Put $L_i=t^{-i^2}\lambda_i(y)$, $H_i=(1-x^i)L_i$. The logarithmic derivative gives
\[
 F_{u_i}=L_i+\sum_{j=1}^{i-1}\frac ji x^{j(i-j)}L_j F_{u_{i-j}} .
\]
This determines the lower correction $H_i-(1-x^i)F_{u_i}$ by induction. Section~\ref{sec:small} then recovers $H_i$ using either \eqref{eq:smallresidue} or \eqref{eq:smallcyclic}, with $R=3$, $D=i^2+i$ and divisibility $i$.

Set $P_d(q)=(-1)^{d+1}y^{d^2+1}\Omega_{X,A}(u_{d,d};y)$. The implementation first obtains $x^{d^2+1}P_d(x^{-1})$. An exact coefficient check shows that this is $P_d(x)$ in the reported degrees. The field column counts a prefix of the increasing list of prime powers. The calculation includes the lower types.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$d$ & Fields & Largest $Q$ & $\Omega_{X,A}(u_{d,d};1)$ & Largest coefficient of $P_d$\\
\midrule
1&1&2&3&1\\
2&2&3&$-6$&1\\
3&3&4&27&3\\
4&4&5&$-192$&16\\
5&6&8&1\,695&113\\
6&6&8&$-17\,064$&945\\
7&7&9&188\,454&8\,916\\
8&8&11&$-2\,228\,160$&91\,841\\
9&8&11&27\,748\,899&1\,012\,761\\
10&9&13&$-360\,012\,150$&11\,772\,936\\
\bottomrule
\end{tabular}
\end{center}
For $d=10$ the nine sizes were $2,3,4,5,7,8,9,11,13$. At $Q=2$ the calculation gives
\[
 m_{10,10}(2)=
 \frac{4237573978258167242945367558190088537515713}{81637116253}.
\]
This single mass involved 33 degree and residue requests and 448 distinct positive-rank triples before reduction by twists. The file \texttt{refined.csv} in the separate computational supplement gives all 405 signed Laurent coefficients for the ten rows. For each row, division of $P_d$ by $[3d]_q$ gives the polynomial in \cite[Table~1]{GW} after identifying their polynomial variable with $q$. In degrees six and nine their table displays an additional factor $1+q+q^2$ separately.

We tested the remaining 45 Euler residues at $Q=2$ by reversing the cover transform and logarithm. Separately we ran the complete reconstruction for $1\le d\le10$ and $0\le e<d$ using each residue's own masses. All 55 polynomials agree coefficientwise with their respective rows. The computation assumes no independence of the Euler characteristic. For the corresponding theorem on intersection cohomology see~\cite{MaS}. Section~\ref{sec:quartic} gives an independent finite-field count including the strictly semistable quartic strata.

\paragraph{A faster rank-two calculation.}
Set $v_n=(2,l,4-n)$ so that $c_2=n$, and let $R_n(q)=(q-1)M_{v_n}(q)$. No equal-slope splitting is possible and $C(v_n)=5-4n$, so
\[
 \Om_{X,A}(v_n;y)=\Omega_{X,A}(v_n;y)=y^{4-4n}R_n(q).
\]
For the classical Betti numbers see~\cite[Theorem~0.1]{Yplane}. Tensoring with $\OO(-1)$ takes $l$ to $-l$ and preserves $n$ in this family.

Write $\langle h\rangle_y=(y^h-y^{-h})/(y-y^{-1})$ for each $h\in\Z$. For integers $0<a<b$ with $a$ odd and $b$ even put $j=(b^2-a^2+1)/4$. Define
\[
 W(q,z)=\sum_{\substack{0<a<b\\ a\ \mathrm{odd},\,b\ \mathrm{even}}}
       q^{2j-2}\langle3a-b\rangle_y z^j,\qquad
 \Theta(q,z)=\sum_{c\in\Z}q^{2c^2+c}z^{c^2}.
\]
Then
\begin{equation}\label{eq:planeodd}
 \sum_{n\ge1}R_n(q)z^n=
 \frac{W(q,z)}{\Theta(q,z)}
 \prod_{i\ge1}\prod_{h=-1}^1(1-q^{2i+h}z^i)^{-2}.
\end{equation}

Indeed the wall differences upstairs have the form $aL-bE$ with the stated parities by reduction modulo two. Orient the difference to have positive $L$-degree. Its wall at $\xi=a/b$ is interior exactly when $0<a<b$. The two rank-one classes have first Chern classes $(L\pm(aL-bE))/2$ with intersection $j$, so the two residual point lengths $k,k'$ sum to $n-j$. Let $h_k$ be the weight of the Hilbert scheme of $k$ points on this blowup. The rank-one formula and \eqref{eq:blow} give
\[
 \mathcal H(w)=\sum_{k\ge0}h_k w^k
 =\prod_{i\ge1}\big((1-q^{i-1}w^i)(1-q^iw^i)^2(1-q^{i+1}w^i)\big)^{-1}.
\]
On the side nearer the fiber the subobject has the minus sign in the first class. The exponent of $y$ in the normalized product of Section~\ref{sub:blow} is $3a-b$ since $K\cdot(aL-bE)=b-3a$. Subtracting the opposite order gives a contribution to the normalized pullback weight $y^{5-4n}U(2,1,0,1-2n)$ of
\[
 (y^{3a-b}-y^{b-3a})\,y^{2-2k-2k'}h_k h_{k'}/(q-1)^2 .
\]
All nontrivial flags have two terms. Multiplying by $(q-1)y^{4n-5}$ gives $q^{n+j-2}\langle3a-b\rangle_y h_kh_{k'}$. Summation gives $W(q,z)\mathcal H(qz)^2$ upstairs. By \eqref{eq:planeU} one divides this by
$\Theta(q,z)\prod_{i\ge1}(1-q^{2i}z^i)^{-2}$ to obtain the plane series. Cancellation gives \eqref{eq:planeodd}.

To truncate at $n=N$, set $u=b-a$ and $v=b+a$. Then $0<u<v$ are odd, $u+v\equiv0\bmod4$, $uv=4j-1$ and $3a-b=v-2u$. There are $O(N\log(2N))$ possible pairs by summing over $u$. Each contributes a signed consecutive block of powers of $q$, evaluated by geometric sums at fixed $q$ with a table of powers. The inequality $|v-2u|\le uv-2$ puts the block between exponents zero and $4j-4$. All subsequent shifts of $z$-degree $i$ have $q$-degree at most $4i$. Thus the row at degree $n$ uses at most $4n-3$ slots. Multiplying by the inverse linear factors successively in increasing $z$-degree and solving the triangular equation for $\Theta$ takes $O(N^2)$ arithmetic operations at fixed $q$, or $O(N^3)$ additions and subtractions for the polynomial rows.

At $n=100$ the 397 coefficients recovered by \eqref{eq:smallcyclic} from the first thirteen prime powers through 23 agree with symbolic expansion, and
\[
 R_{100}(1)=35\,351\,134\,194\,515\,928\,843\,168 .
\]
This tests reconstruction against independent polynomial arithmetic. Both calculations use the rank-one formula for the inputs.

\subsection{A direct count for plane quartics}\label{sec:quartic}\label{sub:qmatrix}

We check Theorem~\ref{thm:plane} by computing the masses of quartic sheaves directly over every finite field. This also tests the contribution of strictly semistable sheaves before the logarithm and the cover correction. Take $S=\PP^2$, $A=l$ the class of a line, $k=\F_Q$, and write $F(j)=F(jl)$. For $e\in\Z$ and $n\ge1$ use
\begin{equation*}
 w_e=u_{4,e}=(0,4l,e),\qquad m_{w_e}(Q)=\sum_{[F]\in\M(w_e)(k)/\simeq}|\Aut_k F|^{-1},
 \qquad [n]_Q=\frac{Q^n-1}{Q-1}.
\end{equation*}
Thus $P_{w_e}(j)=4j+e$. Tensoring by $\OO(1)$ replaces $e$ by $e+4$. We first take $e=0$ and stratify by $h^0(F)$. The geometric description of the open stratum over $\C$ is given by Dr\'ezet and Maican \cite[Theorem 5.1.1]{DM}, after twisting by $\OO(1)$. We give the argument over $k$ and count the presentations with both changes of basis.

\paragraph{The three contributions in Euler characteristic zero.}
Let $R=k[X_0,X_1,X_2]$ and let $R_1$ be its space of linear forms. Set
\begin{equation*}
 N(Q)=\#\{B\in\operatorname{Mat}_{4\times4}(R_1):\det B\ne0\text{ in }R\},
 \qquad G_i=|\GL_i(k)|.
\end{equation*}
The determinant count below evaluates $N(Q)$. The mass is
\begin{equation}\label{eq:quartic-mass}
 m_{w_4}(Q)=m_{w_0}(Q)=\frac{N(Q)}{G_4^2}
 +\frac{Q^3[10]_Q[3]_Q}{(Q-1)^2}
 +\frac{[3]_Q^2[13]_Q}{Q-1}.
\end{equation}

\paragraph{Sheaves without sections.}
If $h^0(F)=0$, then $h^1(F)=0$. As in the proof of~\eqref{eq:conic}, $F(1)$ is $0$-regular with four sections. Its evaluation kernel twisted by one is $0$-regular of rank four with $12-8=4$ sections, hence trivial. This gives
\begin{equation*}
 0\longrightarrow\OO(-1)^4\xrightarrow{B}\OO^4\longrightarrow F(1)\longrightarrow0.
\end{equation*}
Conversely a nonzero determinant polynomial makes this map injective. The cokernel is pure by depth and $H^0(F)=0$. Any destabilizing subsheaf of $F$ over $\bar k$ would have positive Euler characteristic and hence a section. The two bases are bases of intrinsic spaces of sections, so every isomorphism lifts uniquely. This proves the first term of~\eqref{eq:quartic-mass}.

\paragraph{Cubic image.}
A nonzero section has pure cyclic image $\OO_D$ for a plane divisor $D$. Indeed any discrepancy of the kernel ideal from its divisorial hull would inject into $F$ as a finite-length subsheaf. For $b=\deg D$ write $p_b=e(\OO_D)=b(3-b)/2$. If $U\subset\OO_D$ has degree $0<a<b$, the pure quotient of $\OO_D/U$ is cyclic of degree $b-a$. Hence
\begin{equation}\label{eq:qcyclic}
 e(U)\le p_b-p_{b-a}.
\end{equation}
These tests hold after base change. The image cannot have degree one or two since $p_1=p_2=1$. For $b=3$ the quotient by $\OO_D$ is pure, as the preimage of a nonzero finite-length subsheaf would destabilize. A pure sheaf of degree one is a line bundle on its line $L$ since the line equation kills it generically and hence everywhere. Thus we have
\begin{equation*}
 0\longrightarrow\OO_D\longrightarrow F\longrightarrow\OO_L(-1)\longrightarrow0.
\end{equation*}
Both ends are stable of slope zero by~\eqref{eq:qcyclic}. Every extension is semistable with $h^0(F)=1$. From the quotient to the subobject both $\Hom$ and $\Ext^2$ vanish by stability and Serre duality, even for $L\subset D$, so $\dim\Ext^1=3$ by~\eqref{eq:euler}. The unique line of sections recovers the filtration. There are $[10]_Q[3]_Q$ choices of $(D,L)$, and dividing the $Q^3$ classes by the two scalar groups gives the second term.

\paragraph{Quartic image.}
Suppose the image is $\OO_C$ with $\deg C=4$. Its equation kills $F$ since its action has finite-length image. With the section specified, the pairs are parametrized by
\begin{equation*}
 Z\subset C,\qquad \operatorname{length}Z=2,\qquad
 F=\mathcal{H}om_C(\mathcal I_{Z,C},\OO_C).
\end{equation*}
Indeed dualizing the inclusion $\OO_C\hookrightarrow F$ on $C$ gives the ideal of $Z$. Here and below the same argument works for any quotient length and any divisor degree $b$. For a sheaf $U$ on such a divisor $C$, the divisor resolution and adjunction give
\begin{equation*}
 \mathcal{E}xt_C^i(U,\OO_C)\simeq\mathcal{E}xt_S^{i+1}(U,\OO_S(-b))
 \qquad (i\ge0)
\end{equation*}
with pushforward understood. A pure curve sheaf admits a length-one resolution by vector bundles locally on $S$, by the depth formula. Dualizing this resolution proves purity of the curve dual and biduality, with no higher sheaf extensions on $C$. For a finite-length sheaf only degree one on $C$ survives and preserves length by the Koszul resolution at a point and a composition series. The constructions commute with field extension. The stabilizer of a specified section here is trivial since the difference from the identity factors through a finite-length quotient into a pure sheaf.

A subsheaf of degree $1,2,3$ meets $\OO_C$ in the same degree with Euler characteristic at most $-2,-3,-3$, respectively, by~\eqref{eq:qcyclic}. It gains at most two from the finite quotient, so every resulting sheaf is semistable. By Serre duality and $\omega_C=\OO_C(1)$,
\begin{equation*}
 h^0(F)=h^1(F)=h^0(\mathcal I_{Z,C}(1))=1.
\end{equation*}
Indeed two distinct points or a double point with its tangent direction span a unique line, which descends to $k$. Each of the $[3]_Q$ lines has $[3]_Q$ degree-two divisors. Restriction to the line shows that $Z$ imposes two independent conditions on quartics, leaving $[13]_Q$ choices of $C$. Forgetting the section divides the pair mass by $Q-1$. This proves~\eqref{eq:quartic-mass}, including reducible and nonreduced supports.

\paragraph{The determinant count.}
We take matrix ranks over the fraction field of $R$ unless another field is indicated. For $0\le r\le n$ define
\begin{equation*}
 P(n,r)=\prod_{i=0}^{r-1}(Q^n-Q^i),\quad
 \genfrac{[}{]}{0pt}{}{n}{r}_Q=\frac{P(n,r)}{P(r,r)},\quad
 \eta_r=(-1)^r Q^{r(r-1)/2}.
\end{equation*}
The first two numbers count surjections $k^n\to k^r$ and $r$-planes in $k^n$, respectively. Empty products are one. The last is the subspace M\"obius coefficient. In particular $G_r=P(r,r)$. Write
\begin{align*}
 N_{mn}&=\sum_{i=0}^m\sum_{j=0}^n \genfrac{[}{]}{0pt}{}{m}{i}_Q\genfrac{[}{]}{0pt}{}{n}{j}_Q
              \eta_i\eta_j Q^{3(m-i)(n-j)},&
 L_r&=\genfrac{[}{]}{0pt}{}{4}{r}_Q P(3,r)/(Q-1)\quad(r=2,3).
\end{align*}
Then $N_{mn}$ counts $m\times n$ matrices of linear forms with no nonzero constant vector in either kernel. Prescribing constant left and right kernel spaces of dimensions $i,j$ leaves $3(m-i)(n-j)$ scalar coordinates. Now sum using $\sum_i\genfrac{[}{]}{0pt}{}{a}{i}_Q\eta_i=\prod_{h=0}^{a-1}(1-Q^h)$, which vanishes for $a>0$ by the finite binomial identity. The number $L_r$ counts projective classes of columns in $R_1^4$ of coefficient rank $r$, the rank of the matrix of coefficients over $k$.

Among the $N_{44}$ matrices let $T$ count those of rank two, $U$ those of rank three with a linear right kernel vector, and $V$ those of rank three with linear vectors on both sides. We claim
\begin{align}
 N(Q)&=N_{44}-T-2U+V,\label{eq:quartdet}\\
 T&=\genfrac{[}{]}{0pt}{}{4}{1}_Q^2G_3^2Q^3,\notag\\
 U&=L_2(Q^4-1)Q^6N_{32}
       +L_3\sum_{r=2}^3(Q-1)L_r Q^{3r}P(3,4-r),\notag\\
 V&=L_2^2(Q^2-1)^2Q^9(Q^3-1)
 +2L_2L_3(Q-1)P(3,2)Q^6+L_3^2(Q-1)Q^6(Q^3-1).\notag
\end{align}
A rank-one matrix with homogeneous entries of degree $b$ factors as $h u v^{\mathsf T}$, with $u,v$ primitive homogeneous columns, meaning their entries have gcd one. Divide a nonzero column by its gcd. Primitivity clears the denominators in all column multipliers, and extracting their gcd gives $h$. The three degrees sum to $b$. In particular a rank-one linear matrix has a constant column or row direction. This excludes ranks zero and one from $N_{44}$.

\paragraph{Rank two.}
Apply the factorization to $\bigwedge^2 B$. The two primitive factors give the Pl\"ucker coordinates of the moving column and row planes. A constant factor would give a fixed plane and hence a constant kernel. Thus both are linear. In the column case all bivectors in the span of the coefficients are decomposable by the polynomial Pl\"ucker identity. Any two independent ones represent planes meeting in a line, by polarizing the Pl\"ucker quadric, also in characteristic two. Take two such planes with intersection $c$ and span $W$. Any other plane in the family contains $c$ or lies in $W$. If one lies in $W$ without containing $c$, no plane through $c$ can leave $W$ since the two would be disjoint as projective lines. Containment of all planes in $W$ gives a constant kernel, so the column planes share the unique line $c$. The row planes share a line as well.

Choose first basis vectors on these lines. Modulo the lines the remaining directions have primitive linear coordinates of coefficient rank three, since a smaller span would give a common hyperplane. A nonzero lower right $3\times3$ block would have both these nonconstant primitive factors, impossible in degree one. Thus
\begin{equation*}
 B=\begin{pmatrix}f&b^{\mathsf T}\\ d&0\end{pmatrix}
\end{equation*}
where $b,d$ each consist of three independent linear forms and $f\in R_1$ is arbitrary. Conversely these are precisely the matrices for the chosen lines. This gives $T$.

\paragraph{Rank three.}
Factor the adjugate of $B$. The primitive kernel vectors have positive degrees with sum at most three. At least one is linear and its projective class on that side is unique. This proves the inclusion-exclusion in~\eqref{eq:quartdet} by transposition.

For a right vector of coefficient rank two choose coordinates giving $(X_0,X_1,0,0)^{\mathsf T}$. Then $B=(X_1 c,-X_0 c,D)$ with $0\ne c\in k^4$ and $D$ a pair of columns. Modulo $c$ the pair must have rank two and no constant left kernel. This is equivalent to membership in $N_{32}$ by the rank-one factorization. There are $Q^6$ lifts.

For coefficient rank three write $p=(X_0,X_1,X_2)^{\mathsf T}$ and take the right vector $(p,0)^{\mathsf T}$ in block notation. Use the matrix
\[
 J=\begin{pmatrix}
 0&-X_2&X_1\\X_2&0&-X_0\\-X_1&X_0&0
 \end{pmatrix},\qquad Jp=0 .
\] Comparing quadratic coefficients shows that its rows form a basis of the linear syzygies of $p$. Thus $B=(CJ,f)$ with $C$ a constant $4\times3$ matrix. If $r=\rk_k C\ge2$, the block $CJ$ has rank two because $\operatorname{im}J=\ker p^{\mathsf T}$ contains no nonzero constant vector. Smaller $r$ is impossible. The coefficients of $CJ$ span $\operatorname{im}_k C$, so $f$ must have coefficient rank $4-r$ modulo this space. This also guarantees generic rank three. The choices of $C$, the projected $f$ and its lift number $(Q-1)L_r$, $P(3,4-r)$ and $Q^{3r}$, respectively. This gives $U$.

\paragraph{The intersection.}
For prescribed right and left vectors of coefficient ranks $i,j$, the multiplicity is $L_iL_j$. On either side a rank-three vector can be put in the form above by constant basis changes alone. For a rank-two vector whose first two entries are independent forms $a_0,a_1$ and whose other entries vanish, use the perpendicular column $(a_1,-a_0)^{\mathsf T}$. Denote these columns by $w$ on the right and $h$ on the left. The two pencils need not coincide.

For $(i,j)=(2,2)$ the upper left block is zero by the rank-one factorization. Thus $B$ has blocks
$\left(\begin{smallmatrix}0&h a^{\mathsf T}\\ c w^{\mathsf T}&D\end{smallmatrix}\right)$
with $a,c\in k^2$ nonzero. Rank three requires exactly that $D$ induce a nonzero entry from $\ker a^{\mathsf T}$ to $k^2/kc$. The other three entries in adapted bases are free. This gives $(Q^2-1)^2Q^9(Q^3-1)$ choices.

For $(2,3)$ the upper left block is again zero since $p$ has no constant syzygy. The blocks are
$\left(\begin{smallmatrix}0&JC\\ c w^{\mathsf T}&f\end{smallmatrix}\right)$
with $c\in k^\times$, $C$ a constant $3\times2$ matrix of rank two and $f$ an arbitrary row of two linear forms. The generic line spanned by $p$ misses every fixed two-plane, so $JC$ has rank two. This gives $(Q-1)P(3,2)Q^6$ choices and the transpose gives as many.

For $(3,3)$ the upper left block $CJ$ satisfies $p^{\mathsf T}CJ=0$. Primitivity implies $C^{\mathsf T}p=\lambda p$ for some $\lambda\in k$. Thus the blocks are
$\left(\begin{smallmatrix}\lambda J&Ja\\ b^{\mathsf T}J&f\end{smallmatrix}\right)$
with $a,b\in k^3$ and $f\in R_1$. The rank is three exactly when $\lambda\ne0$ and $f-\lambda^{-1}b^{\mathsf T}Ja\ne0$ by row subtraction. This gives $(Q-1)Q^6(Q^3-1)$ choices, proving the formula for $V$.

\paragraph{An independent binary check.}
Write $B=\sum_{i=0}^2 X_i B_i$. The program \texttt{matrix.py} puts $B_0$ in rank normal form $\operatorname{diag}(I_r,0)$ with multiplicity $\genfrac{[}{]}{0pt}{}{4}{r}_2P(4,r)$ at $Q=2$. Partition all $2^{16}$ choices of $B_1$ under row additions from zero rows of the normal form, column additions from its zero columns and simultaneous inverse elementary changes in its identity block. These operations preserve $B_0$ and biject the choices of $B_2$. It suffices to test all $2^{16}$ third matrices for each representative. With $T$ an indeterminate, substitution $(1,T,T^5)$ sends $X_0^{4-i-j}X_1^iX_2^j$ to $T^{i+5j}$. Distinct pairs give distinct exponents since $0\le i\le4$. This tests the determinant as a polynomial even over $\F_2$. The computation accounts for $2^{48}$ triples.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$r$&0&1&2&3&4\\
\midrule
Representatives&5&17&43&59&34\\
\bottomrule
\end{tabular}
\end{center}
The total $N(2)=278812350996480$ agrees with~\eqref{eq:quartdet}. The three terms of~\eqref{eq:quartic-mass} at $Q=2$ are $3430054/5$, $57288$ and $401359$, giving $m_{w_4}(2)=5723289/5$.

\paragraph{The other Euler residues.}
For $e=1,2$ every $F$ has $h=h^0(F)\ge e$ since $h^2(F)=0$. Count pairs $(F,s)$ with $s\ne0$ and divide each contribution by $Q^h-1$. Orbit counting gives the unpointed mass even when sections of one sheaf have different image degrees. To shorten the formulas in this subsection write $[i]=[i]_Q$ and set
\begin{equation*}
 B_0'=[3][10],\qquad B_1'=[3]^2[9],\qquad T'=[3](Q^2[4]+Q[2][3]),\qquad
 h_n=\#S^{[n]}(k).
\end{equation*}
The resulting masses are
\begin{align*}
 m_{w_1}(Q)&=\frac{B_0'(Q^2+1)}{Q-1}
 +\frac{(h_3-[3][4])[12]}{Q-1}+\frac{[3][4]([12]-[10])}{Q^2-1},\\
 m_{w_2}(Q)&=\frac{Q^4[6]^2}{(Q-1)(Q^2-1)}
 +\frac{B_0'(Q^3-Q)-(Q-1)[3][2][9]}{(Q-1)(Q^2-1)}
 +\frac{B_0'}{Q^3-1}\\
 &\quad+\frac{B_1'(Q^3-1)}{(Q-1)(Q^2-1)}
 +\frac{(h_4-[3][5])[11]-T'[9]}{Q^2-1}
 +\frac{[3][5]([11]-[10])}{Q^3-1}.
\end{align*}

\paragraph{Conic image.}
By slopes, the only possible image of degree below three is a conic for $e=2$. The semistable quotient of polynomial $2j+1$ has a section, whose image must be a conic and exhausts the quotient. Every conic structure sheaf is stable by~\eqref{eq:qcyclic}. All extensions have $h=2$ and $\dim\Ext^1-\dim\Hom=4$ from quotient to image, including identical conics. The section fixes the subobject, so division by the quotient scalars and by $Q^2-1$ gives the first term of $m_{w_2}$.

\paragraph{Cubic image.}
For image $\OO_D$ let $G/\OO_D$ be the largest finite-length subsheaf of $F/\OO_D$, of length $a$. We have $a\le3e/4$ and $F/G=J=\OO_L(e-a-1)$. If $a=1$, necessarily $e=2$. Curve duality as above identifies $(G,s)$ with a point on $D$. Here $G$ is stable by~\eqref{eq:qcyclic}, and $h^1(G)=0$ by duality since $\omega_D=\OO_D$. If $a=0$ we have $G=\OO_D$ and $h^1(G)=1$.

Stability and duality give $\Hom(J,G)=\Ext^2(J,G)=0$, hence $\dim\Ext^1(J,G)=3$. There are $Q^3$ classes, and only the quotient contributes a scalar group for the pair. A proper subsheaf of degree at most three mapping nontrivially to $J$ and meeting $G$ nontrivially has Euler characteristic at most $(a-1)+(e-a)=e-1$ by~\eqref{eq:qcyclic}. Its degree is at least two, so $(e-1)/2\le e/4$ rules out destabilization. A subsheaf contained in $G$ already satisfies the required inequality by the semistability of $G$. We must therefore exclude precisely the lifts of line subsheaves of $J$ of positive Euler characteristic.

For $J=\OO_L$ only the split class is excluded. At $e=1$ the connecting homomorphism $H^0(J)\to H^1(G)$ ranges over all scalars by the line resolution and $H^1(\OO_D(1))=0$. Thus $Q^3-Q^2$ classes have $h=1$ and $Q^2-1$ nonsplit classes have $h=2$, for each of $B_0'$ choices. At $e=2$, $a=1$ all $Q^3-1$ nonsplit classes have $h=2$. There are $B_1'$ choices, since a fixed point lies on $[9]$ cubics.

For $J=\OO_L(1)$ we have $e=2$, $a=0$. The image of $\Ext^1(J,\OO_D)$ in $H^1(\OO_D(-1))$ is the kernel of multiplication by the equation of $L$, by the line resolution. Duality on $D$ identifies this kernel with $H^0(J)^*$, and pullback gives the connecting functional. Hence $Q^3-Q$ classes have $h=2$ and $Q$ have $h=3$, including the split class.

Over $\bar k$ a lift of $\OO_L\hookrightarrow J$ vanishing at $p\in L$ requires the extension class to lie in the image of $\Ext^1(k(p),\OO_D)$, which injects since $\Hom(\OO_L,\OO_D)=0$. This space is zero off $D$ and one-dimensional on $D$ by Serre duality and the divisor sequence. A nonsplit point extension is pure since a punctual subsheaf would split it, so it has one section by the case $a=1$. Thus for a nonzero class in this image the connecting functional has kernel precisely the sections vanishing at $p$. Such a bad class has $h=2$ and determines $p$ uniquely, so a rational bad class gives a rational point. There are $[3][2][9]$ triples $(L,p,D)$. Remove $Q-1$ classes per triple and the split class for each $(L,D)$. This gives the two terms with $B_0'$ in $m_{w_2}$.

\paragraph{Quartic image.}
Now $Z\subset C$ has length $n=e+2$ and $h=e+h^0(\mathcal I_{Z,C}(1))$, hence $h=e+1$ for collinear schemes and $e$ otherwise. As before, subsheaves of degrees two and three have Euler characteristic at most $e-1$. For a line component $L$ of $C$ put $b=\operatorname{length}(Z\cap L)$. The maximal subsheaf killed by the line equation is
\begin{equation*}
 \mathcal{H}om_C(\OO_L,F)
 \simeq \mathcal{H}om_C(\mathcal I_{Z,C}\otimes\OO_L,\OO_C)
 \simeq \mathcal{H}om_C(\OO_L(-b),\OO_C)\simeq\OO_L(b-3).
\end{equation*}
The map $\mathcal I_{Z,C}\otimes\OO_L\to\OO_L$ has image $\OO_L(-b)$ with finite-length kernel. Factoring the quartic equation gives the last isomorphism even for repeated components. Thus a line destabilizes exactly when $b\ge3$. Two distinct lines have intersection lengths with $Z$ summing to at most $n+1$, by the sequence for the sum and intersection of their ideals on $Z$. A destabilizing line is therefore unique and descends to $k$.

Every $Z$ imposes $n$ conditions on quartics. On an affine chart containing $Z$ after base change, restrictions of polynomials grow strictly in dimension from the constants until they span its algebra, since equality in two consecutive degrees implies closure under multiplication by both coordinates. There are $[15-n]$ quartics through $Z$. For each of the $[3][n+1]$ collinear schemes exclude the $[10]$ multiples of its line.

For a noncollinear length-four scheme with $Z'=Z\cap L$ of length three, the ideal of $Z$ is the kernel of a quotient $\mathcal I_{Z',S}\to k(p)$ nonzero on the line equation, modulo scalars. This condition expresses $\mathcal I_Z+\mathcal I_L=\mathcal I_{Z'}$. Off $L$ the quotient is unique, giving $Q^2[4]$ choices per line. On $L$ one needs $p\in Z'$, giving $[2][3]$ choices for $(p,Z')$ and $Q$ quotients since the ideal of $Z'$ has two local generators, one the line equation. This yields $T'$ schemes. A quartic $L+D$ contains $Z$ exactly when $p\in D$, so each excludes $[9]$ choices.

For completeness,
\begin{equation*}
 h_n=[z^n]\prod_{i=1}^4\prod_{j=0}^2(1-Q^{i-1+j}z^i)^{-1},\qquad 1\le n\le4.
\end{equation*}
Over a residue field of size $w$ the punctual counts are $1,1+w,1+w+w^2,1+w+2w^2+w^3$. Indeed curvilinear quotients of length $b\ge2$ have $w+1$ tangent directions and $b-2$ higher graph coefficients. In length three add the quotient by the square of the maximal ideal and in length four the quotients of Hilbert function $(1,2,1)$ given by a hyperplane in the quadratic terms. Thus the punctual series agrees through degree four with $\prod_{i=1}^4(1-w^{i-1}z^i)^{-1}$. Multiplying over closed points with $z$ replaced by $z^{\deg p}$ and using the zeta function of $\PP^2$ gives the formula.

\paragraph{Comparison after removing covers.}
Pass to $q=y^2$ by Theorem~\ref{thm:main}. Put $v=(0,l,1)$, $f_j(q)=M_{jv}(q)$ for $1\le j\le4$ and $b(q)=[6]_q/(q-1)$, the weight for polynomial $2j+1$. Here $[i]_q=\sum_{a=0}^{i-1}q^a$. Define
\begin{equation*}
 \mathcal P_4(q)=[12]_q(1+q+4q^2+4q^3+4q^4+q^5+q^6).
\end{equation*}
For the first three $f_j$ use the line and conic counts in Section~\ref{sec:examples} and the cubic count in Section~\ref{sec:small}. Substitution into the formulas above gives
\begin{align*}
 \frac{\mathcal P_4(q)}{q-1}
 &= f_4(q)-q^3f_1(q)f_3(q)-\frac{q^4}{2}f_2(q)^2
     +q^5f_1(q)^2 f_2(q)-\frac{q^6}{4}f_1(q)^4\\
 &\hspace{1.5em} -\frac{q^4}{2} f_2(q^2)+\frac{q^6}{4}f_1(q^2)^2\\
 &=M_{w_1}(q)=M_{w_2}(q)-\frac{q^4}{2}\big(b(q)^2+b(q^2)\big).
\end{align*}
One can check these identities by multiplying through by $4\prod_{i=0}^3(q^4-q^i)^2$. All denominators cancel and the resulting polynomials have degree at most 48, since each displayed mass expression after the indicated shifts grows at most as $q^{16}$. Exact substitution at the integers $2$ through $99$ gives equality. For instance $m_{w_1}(2)=864045$ and $m_{w_2}(2)=899437$.

For the first two lines put
\begin{equation*}
 \lambda_i(y)=[z^i]\log\left(1+\sum_{j=1}^4(-y)^{-j^2}f_j(q)z^j\right)
 \qquad (i=2,4).
\end{equation*}
The first line gives $y^{16}\lambda_4(y)$ and the second subtracts $y^{16}\lambda_2(y^2)/2$. The last equality separates the corresponding square and double-cover terms for $w_2$. Twisting and the duality $F\mapsto\mathcal{E}xt_S^1(F,\OO_S(-3))$ cover all residues, since this duality reverses the Euler characteristic and preserves semistability by the reversed inequalities on pure quotients. Thus~\eqref{eq:orderedDT} and~\eqref{eq:cover} give
\begin{equation*}
 \Omega_{X,A}(w_e;y)=\Omega_{S,A}(w_e;y)=-y^{-17}\mathcal P_4(y^2),\qquad
 \Omega_{X,A}(w_e;1)=-192\qquad(e\in\Z).
\end{equation*}
Thus $\mathcal P_4$ equals the polynomial $P_4$ of Section~\ref{sec:plane}. This agrees with \cite[Proposition 6.7]{Bou} after normalization. For the ray $jv$ with $1\le j\le4$, the observed masses at $Q=3,4$ alone also recover the polynomial. The program \texttt{quartic.py} uses the residue search of Section~\ref{sec:small} below the sufficient bounds of Proposition~\ref{prop:vsmall}. Testing the coefficients through degree $j^2+j$ leaves a unique candidate at each step.

\section{Curve counts on weak del Pezzo surfaces}\label{sec:aux}
On the plane a single change of stability connects the desired curve stack to an empty chamber. On a surface with several divisor classes that chamber can be absent. We introduce copies of the structure sheaf and recover the curve term from a calculation in positive rank.

\subsection{Reduction to classes of anticanonical degree zero}\label{sub:allintro}\label{sub:auxlog}
A weak del Pezzo surface is a smooth projective rational surface with $H$ nef and $H^2>0$. Its degree is $H^2$. For a curve type $u=(0,\beta,e)$ use
\[
 d=A\cdot\beta,\qquad m=H\cdot\beta.
\]
Thus $d$ is the degree of the cycle for the given polarization. Fix the marking of Section~\ref{sub:general}, the integral ample class $A$ and the finite list of effective classes $\gamma$ satisfying $H\cdot\gamma=0$ and $\gamma^2=-2$. This last list is empty when $H$ is ample.

We prove Theorem~\ref{thm:allweak}. Its finite-field assertion uses the comparison condition~\eqref{eq:curvecondition} on both realizations. As in Theorem~\ref{thm:plane}, the degree enters by value. This is a bound on the arithmetic needed to produce the functions, including the contributions from strictly semistable sheaves.

\begin{prop}[Reduction to anticanonical degree zero]\label{prop:vaux}
Let $S$ be a smooth projective complex rational surface with $H$ nef and numerically nonzero. Fix $A$ and the resolution data of Theorem~\ref{thm:reduce}. For $u=(0,\beta,e)$ with $\beta$ nonzero effective, $e\in\Z$ and $m=H\cdot\beta>0$, put $d=A\cdot\beta$. The functions $\big(P(\M_A(u);y),\Om_{X,A}(u;y),\Omega_{X,A}(u;y)\big)$ reduce by finite arithmetic to curve invariants with $H\cdot\gamma=0$ and $0<A\cdot\gamma<d$. The number of numerical types in the calculations along the stability paths of Section~\ref{sec:aux} is polynomial in $d$ for fixed surface data. In the calculation starting at $(\beta,e)$, before any restart, the positive ranks passed to the surface calculation are at most $34(d+m+1)^3$.
\end{prop}
Here is the mechanism. Twist by a multiple of $A$ to replace $e$ by $e_0$ with $-d<e_0\le0$. Instead of requiring an empty chamber for the curve type itself, start from the auxiliary type
\[
 (0,\beta,e_0)+(1-e_0)[\OO_S].
\]
Its Euler characteristic is one. At one end of a vertical path every semistable object of this type would have a section forbidden by stability. At the other end its weight is a positive-rank calculation. The curve weight we seek occurs in between. We show that it is the only unknown weight of degree $d$ and compute its nonzero coefficient at a single wall.

If $H^2>0$, the Hodge index theorem makes $H^\perp$ negative definite, so the root calculation in Proposition~\ref{prop:null} supplies all remaining inputs. Section~\ref{sec:auxcost} proves Theorem~\ref{thm:allweak}. Section~\ref{sub:auxexamples} computes both anticanonical examples of small surface degree.

We prove Proposition~\ref{prop:vaux}. Here $S$ is rational with $H$ nef and $H\cdot A>0$. We indicate which estimates hold on arbitrary smooth projective complex surfaces.

\paragraph{The curve coefficient.}
For a nonzero effective class $\beta$, set $u=(0,\beta,e)$ and take $D\in\mathcal D_u$, so $D\cdot\beta=e$. Recall from Section~\ref{sec:curves} that the zero-slope test on a pure sheaf $F$ of type $u$ is
\[
 e(G)-D\cdot c_1(G)\le0\qquad (0\ne G\subset F).
\]
Write
\[
 M_D(\beta)=P(\M_D^0(\beta);y),\qquad
 L(\beta,e)=[z^{(0,\beta,e)}]\log I_D^0 .
\]
Proposition~\ref{prop:wall} makes $L(\beta,e)$ independent of $D$. By Proposition~\ref{prop:vinverse}, $\epsilon(y)L(\beta,e)$ is the rational local invariant. Exponentiating gives
\begin{equation}\label{eq:auxlog}
 t^{-\beta^2}M_D(\beta)=
 [z^{(0,\beta,e)}]\exp\left(
 \sum_{\substack{0<\gamma\le\beta\\ D\cdot\gamma\in\Z}}
 L(\gamma,D\cdot\gamma) z^{(0,\gamma,D\cdot\gamma)}
 \right).
\end{equation}
The linear term contributes $L(\beta,e)$. We extend both $M_D(\beta)$ and $L(\beta,e)$ by zero to ineffective numerical classes. Every other term uses strictly smaller $A$-degrees. We may therefore compute the logarithm at one test and recover the stack weight at another, including the ordinary test $D=eA/d$, where $d=A\cdot\beta$. Individual stack weights can change.

Tensoring by a line bundle of class $J$ takes $D$ to $D+J$ and changes the Euler characteristic by $J\cdot\beta$, identifying the series after this change of variables. We take $-d<e\le0$ by a twist along $A$. Below $e$ denotes this representative and $m=H\cdot\beta>0$.

\subsection{The auxiliary class and its empty chamber}\label{sub:auxroot}
For the vertical calculation write a class $w$ in Chern characters $(r,c,s_w)$, with $s_w=\deg\ch_2(w)$. To evaluate the Euler form in these coordinates use
\[
 \iota(w)=(r,c,r\chi_0+H\cdot c/2+s_w),\qquad
 \chi(w,w')=\chi(\iota(w),\iota(w')),
\]
where the right side uses~\eqref{eq:euler}. Put
\begin{equation}\label{eq:auxroot}
 \begin{aligned}
 a&=A^2,& s&=e-m/2,& R&=1-e,& N&=d+m+1,\\
 o&=\ch(\OO_S)=(1,0,0),& v&=(0,\beta,s),&
 u_j&=v+jo\quad(0\le j\le R).
 \end{aligned}
\end{equation}
The letter $a$ without an argument denotes the square of $A$. We have $s<0$ and $1\le R\le d$. Set
\begin{equation}\label{eq:auxdelta}
 \delta=\frac1{128N^3},\qquad B=-\frac{\delta}a A,\qquad
 T_0=\frac{\delta}{2d},\qquad T_*=-\frac{2\delta s}{d}-\frac{\delta^2}{a}.
\end{equation}
Since $1\le-2s<2N$, we have $T_0<T_*<2\delta N/d<1/R$.

For the general formulas allow any rational divisor $B$. For $w=(r,c,s_w)$ put
\[
 c_B=c-rB,\qquad n=A\cdot c_B,\qquad
 b=s_w-B\cdot c+rB^2/2 .
\]
Use the heart $\mathcal A_{A\cdot B}$ defined by the two cohomology conditions of Section~\ref{sub:vertical}, now with $\mu(F)=A\cdot c_1(F)/\rk F$. Thus the two cutoffs for nonzero sheaves in the respective tests are
\[
 \mu_{\max}(\mathcal H^{-1}(F))\le A\cdot B,\qquad
 \mu_{\min}(\mathcal H^0(F)_{\rm tf})>A\cdot B.
\]
The first sheaf must be torsion free. We write $n(w),b(w)$ for the quantities above, or $n_F,b_F,r_F$ for an object with character $w$. For $\alpha>0$ use
\begin{equation}\label{eq:auxphase}
 T=a\alpha^2,\qquad Z_T=Tr/2-b+\mathrm i\alpha n,\qquad
 \sigma(w)=r/n,\qquad \nu_T=(b-Tr/2)/n\quad(n>0).
\end{equation}
The phase is $\phi_T(w)=\arg Z_T(w)/\pi\in(0,1]$. We use $\sigma_F=\sigma(\ch F)$ whenever $n_F>0$. The order of phases agrees with that of $\nu_T$, taking phase one at $n=0$. A semistable object has no subobject of larger phase. We use surface stability, its support inequalities and finite-type moduli from \cite[Section 6]{TiltMS}.

For our $B$, $n=A\cdot c+\delta r$ and $b=s_w+\delta A\cdot c/a+\delta^2r/(2a)$. In particular $n(u_j)=d+j\delta<d+1$. The equality $\nu_T(o)=\nu_T(v)$ holds precisely at $T=T_*$.

\begin{lem}\label{lem:auxempty}
There is no semistable object of class $u_R$ for $0<T<T_*$.
\end{lem}
\begin{proof}
The line bundle $\OO_S$ is stable by the vanishing of its projected discriminant~\cite[Lemma 6.28]{TiltMS}. Below $T_*$,
\[
 \nu_T(o)=\delta/(2a)-T/(2\delta)>\nu_T(v)=s/d+\delta/a.
\]
Thus $\nu_T(o)>\nu_T(u_R)$ by the weighted average identity. If $F$ were semistable of class $u_R$, then $\Hom(\OO_S,F)=0$. Also
\[
 \Ext^2(\OO_S,F)^\vee=\Hom(F,\OO_S(K))
 =\Hom(\mathcal H^0(F),\OO_S(K))=0
\]
by the torsion pair, since $K\cdot A\le-1<-\delta$. Negative extensions vanish in the heart, and the amplitude excludes degrees above two for this source. This contradicts $\chi(o,u_R)=R+e=1$, since $\chi_0=1$.
\end{proof}

\paragraph{Two discriminants and a variance identity.}
Here $S$ may be any smooth projective complex surface. Fix $\kappa\ge0$ with $D^2+\kappa(A\cdot D)^2\ge0$ for effective divisors. Such a rational constant exists. Indeed, for a lattice basis $L_j$, choose $u$ so large that $uA\pm L_j$ are ample. Then $|L_j\cdot D|\le uA\cdot D$, bounding all coordinates by nondegeneracy of intersection. Use
\[
 P_0(w)=n^2/a-2rb,\qquad
 P_1(w)=c^2-2rs_w+\kappa n^2
\]
for $w=(r,c,s_w)$. Both are nonnegative on semistable objects by \cite[Theorem 6.13]{TiltMS}, taking the constant for $\alpha A$ to be $\kappa/\alpha^2$. The two inequalities give different information. With the norm $\|x\|^2=-x^2$ on $A^\perp$,
\begin{equation}\label{eq:auxtrans}
 \|c_B-nA/a\|^2=P_0(w)-P_1(w)+\kappa n^2 .
\end{equation}
In particular the uncorrected full discriminant need not be nonnegative.

If $H$ is nef, $\kappa=2$ suffices. Indeed adjunction gives $D^2\ge-2$ on each integral curve. The condition on effective sums follows by applying the triangle inequality to $D-(A\cdot D)A/a$ in $A^\perp$.

\begin{prop}\label{prop:auxbox}
Starting from any $u_j$ of \eqref{eq:auxroot}, split repeatedly into positive sizes at a common phase at each step, always at $T\ge T_0$ and subject to $P_0,P_1\ge0$. Each part $w$, including any group at a single split, satisfies
\begin{equation}\label{eq:auxbox}
 \frac{P_0(w)}n\le4N,\qquad
 \frac{r^2}n\le\frac{9dN}{\delta},\qquad
 |r|\le34N^3,\qquad c=O(N),\quad |s_w|=O(N^2).
\end{equation}
The constants in the coordinate bounds depend only on the fixed surface data. The same holds if $\beta$ is merely numerical with $\beta^2\ge-\kappa d^2$ and $d,m>0$.
\end{prop}
\begin{proof}
At common slope $\nu$ the quantity $P_0/n^2$ is $1/a-2\nu\sigma-T\sigma^2$. For $P_1/n^2$ add $\kappa$ and subtract the squared norm in \eqref{eq:auxtrans} divided by $n^2$. Both expressions are concave in the normalized coordinates, so grouping preserves the two tests. At a split $w=\sum w_i$, write $r_i=\rk w_i$, $n_i=n(w_i)$ and $\sigma_i=\sigma(w_i)$. Expansion gives
\begin{equation}\label{eq:auxvariance}
 \frac{P_0(w)}n-\sum_i\frac{P_0(w_i)}{n_i}
 =T\sum_i n_i(\sigma_i-\sigma(w))^2.
\end{equation}
At the initial class $P_0(u_j)=d^2/a-2js\le4dN$. This gives the first estimate by induction. Sum \eqref{eq:auxvariance} over a finite tree of splittings, stopping at the desired part and leaving the other branches unsplit. Replacing each $T$ on the right by $T_0$ gives a lower bound. The variances telescope, so for the resulting leaves
\[
 \sum_i r_i^2/n_i\le\frac{j^2}{d+j\delta}
       +\frac{P_0(u_j)}{(d+j\delta)T_0}\le 9dN/\delta.
\]
In particular $n\le d+R\delta<N$ gives the asserted rank bound. Use \eqref{eq:auxtrans} for the transverse coordinates and $A\cdot c=n-\delta r$ for the remaining one. When $r\ne0$, the equality $2rb=n^2/a-P_0$ bounds $|b|$ by $2N^2$. For a rank-zero part in a nonzero-rank parent subtract the complementary group, obtaining $|b|\le4N^2$. Otherwise a rank-zero part inherits the ratio $b/n$ of its rank-zero parent. At $v$ the bound follows from $|s|<N$. The formula for $b$ now bounds $|s_w|$.
\end{proof}

\subsection{Strict flags and the recursion}\label{sub:auxjump}\label{sub:auxupper}
Suppose now that $H$ is nef. For a general character $w=(r,c,s_w)$ with $n>0$ write $M_{T\pm}(w)$ for the weight of the stack semistable immediately above or below $T$ and $M_\infty(w)$ for the eventual value. The stabilizers of these objects are unit groups of finite-dimensional endomorphism algebras, hence affine. We evaluate $P$ on strata presented as quotients by general linear groups, using the stack relations of~\cite[Proposition 3.5 and Lemma 3.9]{BriHall}. Use the Euler pairing of \eqref{eq:euler}.
At a candidate wall sum over lists $w=\sum_{i=1}^k w_i$ of length $k\ge2$ with $\sigma_i=\sigma(w_i)$, $n_i>0$, $\nu_T(w_i)=\nu_T(w)$, and strictly increasing $\sigma_i$ on the plus side or strictly decreasing $\sigma_i$ on the minus side. Put
\begin{equation}\label{eq:auxjump}
 J_T^\pm(w)=\sum q^{-\sum_{i<j}\chi(w_j,w_i)}
                  \prod_i M_{T\pm}(w_i),\qquad
 M_{T-}(w)=M_{T+}(w)+J_T^+(w)-J_T^-(w).
\end{equation}

To justify this identity, decompose the wall stack by the neighboring Harder--Narasimhan filtrations \cite[Proposition 3.12 and Lemma 3.13]{Bou}. The local argument uses continuity of the phases, the support property and local finiteness. Indeed in a short sector projection along the middle ray bounds the sum of the charge lengths, hence the possible classes. A sufficiently small perturbation works simultaneously for this finite list. Each factor returns to the common ray at the wall, and the ordered extensions give the converse. The derivative of $\nu_T$ is $-\sigma/2$. Permanent ties remain in one block, even for distinct classes with identical $(\sigma,b/n)$.

The essential vanishing holds on the \emph{adjacent} side. Let $\phi$ denote $\phi_{T\pm h}$ for sufficiently small $h>0$ on the chosen side. An earlier semistable block $U$ and a later one $V$ satisfy $\phi(U)>\phi(V)$. The stability condition~\eqref{eq:auxphase} is the geometric condition of \cite{MozWC} with parameters $(B,\alpha A)$. Its global dimension bound \cite[Theorem 7.7]{MozWC} gives $\Hom(V,U[j])=0$ for $j\ge2$ since $\phi(U)+j-\phi(V)>2$. The same vanishing holds for the whole earlier filtered object by exact sequences. On strata of constant relative ranks the extension groupoid with ends fixed therefore contributes
\[
 q^{\dim\Ext^1(V,U)-\dim\Hom(V,U)}=q^{-\chi(V,U)} .
\]
After removing the self-pairing normalization this is the factor used in the wall crossing of~\cite[(203), Theorem 7.10]{MozWC}. No vanishing between factors of the same adjacent phase is required. Decomposing the same wall stack in both orders proves \eqref{eq:auxjump}.

The list is finite and effective. For a strict break, grouping the largest $\sigma_i$ against its complement gives a part $u$ with $r_u n-rn_u>0$, hence
\[
 T=\frac{2(b_u n-b n_u)}{r_u n-rn_u}.
\]
Enumerate the boxes in \eqref{eq:auxbox}, with $r\in\Z$, $c\in\Lambda$, $s_w-c^2/2\in\Z$ and $n$ on $\delta\Z$, retaining the two discriminant tests and $T\ge T_0$. For instance one may take $|b|\le4N^2$ and use \eqref{eq:auxtrans} for the divisor box. For each such parameter include \emph{all} common-phase parts in the box. Partial sums obey the same tests. To sum the lists store the remaining class and the last strict order bound. Removing a first part $u$ with remainder $w'$ contributes the factor $q^{-\chi(w',u)}$ times the weight of $u$ and the stored tail. The empty tail has weight one. This sums flags without enumerating compositions. The number of states and transitions is polynomial for fixed $\Lambda$. One only needs descendants at parameters at least that of the preceding split.

Start each requested class from infinity and add the jumps at larger parameters, including the current one only when computing its lower side. The sizes decrease strictly in every nontrivial flag. For the auxiliary class, Lemma~\ref{lem:auxempty} gives the equation
\begin{equation}\label{eq:auxzero}
 0=M_\infty(u_R)+\sum_{T>T_0}\left(J_T^+(u_R)-J_T^-(u_R)\right).
\end{equation}
The lower endpoint lies in an open interval of emptiness. We shall solve this equation for a weight occurring inside the sum.

\paragraph{The large-volume comparison.}
Write $s_w$ for the second character of the class being tested. For $r\ge0$ a semistable object at the upper end must be a sheaf. Otherwise $\mathcal H^{-1}[1]$ has phase one or eventually greater slope. Torsion in positive rank and punctual torsion in rank zero are likewise excluded. Comparing the leading terms in $T$ gives ordinary slope semistability in positive rank. Among slope ties the test is $s_w/r$, since $B$ is proportional to $A$. In rank zero it is $s_w/(A\cdot c)$.

Here these tests also suffice. A first tilt destabilizer of a sheaf $F$ satisfying them is a sheaf $U$ whose map to $F$ has torsion-free kernel of slopes at most $A\cdot B$. Size zero would force a punctual subobject. For $r_U>0$ the image slope bound and the kernel give $\sigma_U\ge \sigma_F$, writing $\sigma_G=\sigma(\ch G)$ for a sheaf $G$. In the strict case
\[
 \sigma_U-\sigma_F\ge 1/n_F^2,\qquad b_U/n_U\le n_F/(2a),
\]
by integrality of $r_U A\cdot c_F-r_F A\cdot c_U$ and $P_0(U)\ge0$. This excludes destabilization uniformly for large $T$. Equality forces a slope tie with zero kernel. Rank-zero subobjects are ordinary subsheaves. In the necessity argument one can follow each fixed semistable object throughout the final chamber, since \eqref{eq:auxbox} excludes further walls for a requested class along its path. The family comparison uses the flatness criterion for perfect families concentrated fiberwise in degree zero as in Section~\ref{sub:vertical}. For $r<0$ apply $\mathbf R\mathcal H\!om(-,\OO_S)[1]$, which takes $(r,c,s_w,B)$ to $(-r,c,-s_w,-B)$ by \cite[Lemma 21]{Martinez} after removing the canonical twist. Relative duality and biduality give the comparison on stacks.

In positive rank put $e_w=r\chi_0+H\cdot c/2+s_w$. The two secondary tests at a common slope are
\[
 \frac{e_w}{r}=\chi_0+\frac{H\cdot c}{2r}+\frac{s_w}{r}
 \quad\text{(Gieseker)},\qquad
 \frac{s_w}{r}\quad\text{(large volume)} .
\]
Recover the slope stack from the Gieseker stacks by strictly decreasing $e_w/r$ refinements at fixed slope, then subtract the nontrivial refinements ordered by $s_w/r$. Both filtrations exist by maximization on saturated slope ties as in Proposition~\ref{prop:transport}. Indeed for a saturated slope tie with factors of ranks $r_i$ and first classes $c_i$, put $x_i=c_i/r_i$ and $x=c/r$. If $\Delta_i$ and $\Delta$ denote the respective discriminants, expansion gives $\Delta/r=\sum_i\Delta_i/r_i-\sum_i r_i(x_i-x)^2$. Each $x_i-x$ lies in $A^\perp$ and $\Delta_i\ge0$ by Bogomolov. Thus both the classes $c_i$ and the secondary numerators range over finite sets. Saturation at fixed slope adds at most a punctual quotient and increases either numerator. All the extension factors are Euler powers since $K\cdot A<0$. Recursion for the second refinement uses smaller ranks.

For rank zero of degree $d'=A\cdot c$, Euler characteristic $e'$ and $m'=H\cdot c$, the upper end is $M_D(c)$ with
\begin{equation}\label{eq:auxD}
 D=H/2+\frac{e'-m'/2}{d'}A .
\end{equation}
This follows by substituting $s_w=e'-m'/2$. The endpoint generally differs from the original Gieseker test. Use \eqref{eq:auxlog} at this $D$. A rank-zero term has integral size $d'\le d$, since $n(u_R)<d+1$. The issue is precisely the possible equality.

\subsection{Isolating the weight of degree \texorpdfstring{$d$}{d}}\label{sub:auxsolve}
Regard all rank-zero upper-end weights of degree $d$ as indeterminates in the expansion of \eqref{eq:auxzero}, keeping the other upper-end weights fixed. Addition of sizes implies that a product contains at most one of these indeterminates, since $2d>d+R\delta$.

\begin{lem}\label{lem:auxsmall}
In the expansion starting at any $u_j$ with $0\le j\le R$, a term involving a degree-$d$ indeterminate can contribute only if that indeterminate is $M_\infty(v)$. Along the path to it, each split occurs at $T_*$ and consists of the next class $u_{l-i}$ and a single block $io$, where $u_l$ is the current class and $1\le i\le l$. The latter block has weight
\[
 a_i=\frac{1}{P(\GL_i;y)}=\frac{q^{-\binom i2}}{\prod_{k=1}^i(q^k-1)}.
\]
\end{lem}
\begin{proof}
First consider any part with $0<n\le R\delta$. Equation~\eqref{eq:auxbox} gives $|r|\le3d\sqrt N$, so $|A\cdot c|=|n-\delta r|<1$. Integrality gives $A\cdot c=0$, $n=\delta r$ and $1\le r\le R$. Thus $\sigma=1/\delta$ and $P_0=-2rs_w\ge0$ gives $s_w\le0$. This part has no strict wall contribution, since all its subparts have the same $\sigma$. Its weight equals its upper-end weight.

Trace the path from $u_j$ to a rank-zero upper endpoint of degree $d$. All blocks off this path at successive splittings have total size $j\delta$. At any one split only one such block can occur, since they would all have $\sigma=1/\delta$ and the order is strict. Each of these blocks has positive rank and nonpositive second character. Consequently at that split the parent has $A$-degree $d$, some rank $l\le j$ and second character $s_p\ge s$. If the other block has rank $i$ and second character $s_i$, equality of the phases gives
\[
 T=\frac{2s_i}{i}\left(1+\frac{\delta l}{d}\right)
       -\frac{2\delta s_p}{d}-\frac{\delta^2}{a}
 \le T_*+\frac{2s_i}{i}.
\]
As $2s_i$ is integral and $T_*<1/R$, a negative $s_i$ would give $T<0$. All these second characters are therefore zero.

A nonempty upper endpoint of such a block is slope semistable. Its first class $c_i$ has $A\cdot c_i=0$ and $c_i^2\ge0$ by Bogomolov, so $c_i=0$ by Hodge index. Its sheaf $G$ has $e(G)=i$ and $H^2(S,G)=0$ by $K\cdot A<0$. A nonzero section embeds $\OO_S$ into $G$. The image is saturated, since a divisorial enlargement would increase slope and a punctual enlargement would raise the secondary invariant $s_w/r$ above zero. The quotient, when nonzero, has the same slope and secondary invariant and is semistable by the inverse image test. Induction and $H^1(S,\OO_S)=0$ give $G\simeq\OO_S^{\oplus i}$. Its framed locus after reduction is a single orbit with stabilizer $\GL_i$, giving $a_i$.

Subtracting these blocks retains the first and second characters of $v$, and every equality occurs at $T_*$. The rank-zero endpoint must be $v$.
\end{proof}

\begin{prop}[The coefficient at the auxiliary wall]\label{prop:auxcoef}
Put $a_0=1$. In this calculation $b_R$ denotes a scalar, distinct from the coefficient function $b_R(j)$ of Section~\ref{sub:algintro}. Define $b_R$ to be the right side of \eqref{eq:auxzero} evaluated by setting every rank-zero upper-end weight of degree $d$ to zero. Then
\begin{equation}\label{eq:auxcoef}
 M_\infty(v)=-b_R/x_R,\qquad
 x_R=(-1)^R q^{-eR-\binom R2}
       \prod_{i=1}^R\frac{q^{m+i-1}-1}{q^i-1}.
\end{equation}
In particular $x_R$ is nonzero, including at every real $q>1$.
\end{prop}
\begin{proof}
For $0\le j\le R$ let $x_j$ and $y_j$ be the coefficients of $M_\infty(v)$ in $M_{T_*-}(u_j)$ and $M_{T_*+}(u_j)$, respectively. We have $x_0=y_0=1$, and $y_j=0$ for $j>0$ by Lemma~\ref{lem:auxsmall}. The same lemma shows that $x_R$ is unchanged on the way down to $T_0$. At the wall the two possible orders for a contributing split are $(io,u_j)$ below and $(u_j,io)$ above, since $\sigma(io)>\sigma(u_j)$. Using $\chi(v,o)=e-m$ and $\chi(o,v)=e$, equality of the two expressions for the wall stack gives, for $0\le l\le R$,
\begin{equation}\label{eq:auxlinear}
 \sum_{i+j=l} q^{-i(e-m+j)} a_i x_j
 =\sum_{i+j=l} q^{-i(e+j)} a_i y_j
 =q^{-le}a_l .
\end{equation}
The term $i=0$ on each side represents the adjacent semistable stack itself.

Multiply by $q^{\binom l2}$. With a formal variable $z$ set
\[
 B_0(z)=\sum_{i\ge0}\frac{z^i}{\prod_{k=1}^i(q^k-1)}.
\]
Then $B_0(qz)=(1+z)B_0(z)$ by comparison of coefficients. Thus modulo $z^{R+1}$,
\[
 \sum_{j=0}^R q^{\binom j2}x_j z^j
 =\frac{B_0(q^{-e}z)}{B_0(q^{m-e}z)}
 =\prod_{h=0}^{m-1}(1+q^{h-e}z)^{-1}.
\]
After extracting $(-q^{-e})^R$, the coefficient of degree $R$ in the product is the sum of $q^{h_1+\cdots+h_R}$ over $0\le h_1\le\cdots\le h_R<m$. Denote this sum by $G(m,R)$. It is the Gaussian binomial in \eqref{eq:auxcoef}. Indeed separating the tuples ending in $m-1$ gives the recursion $G(m,R)=G(m-1,R)+q^{m-1}G(m,R-1)$, which the displayed product of quotients satisfies with $G(1,R)=G(m,0)=1$. Lemma~\ref{lem:auxsmall} now turns \eqref{eq:auxzero} into $0=b_R+x_R M_\infty(v)$.
\end{proof}

\paragraph{Completing the reduction.}
Compute $b_R$ in one pass using the ordered sums of Section~\ref{sub:auxjump}. Positive ranks at infinity, including those obtained by duality, use Section~\ref{sub:auxupper} and the rank reduction of Theorem~\ref{thm:reduce}. Since $K\cdot A<0$, the field vanishes on Gieseker semistable pushforwards. Undoing the normalization therefore gives their surface weights. To obtain the weights at the upper end, first sum the filtrations ordered by $e_w/r$ to recover the slope stack, then subtract the nontrivial filtrations ordered by $s_w/r$, as in Section~\ref{sub:auxupper}. All remaining rank-zero requests have strictly smaller $A$-degree. For each use \eqref{eq:auxD} and \eqref{eq:auxlog}, restarting with its own Euler residue whenever the anticanonical degree is positive. Once \eqref{eq:auxcoef} has given $M_\infty(v)$, extract $L(\beta,e)$ from \eqref{eq:auxlog} at the upper-end test. Return to the ordinary test by the same formula. The logarithms and the divisor sum \eqref{eq:cover} give the two local functions. This proves Proposition~\ref{prop:vaux}.

\subsection{Bit cost on a fixed weak del Pezzo surface}\label{sec:auxcost}
We complete the proof of Theorem~\ref{thm:allweak}. The argument uses the positive-rank construction of Sections~\ref{sec:move} and~\ref{sub:planeranks}. We give the bounds needed when the divisor lattice has rank greater than one.

\paragraph{Curve requests.}
Use $\kappa=2$ as in Section~\ref{sub:auxroot}, and recall that $a=A^2$ and $\|x\|^2=-x^2$ on $A^\perp$. For each $1\le j\le d$ retain the numerical list
\[
 \mathcal C_j=\{c\in\Lambda:A\cdot c=j,\ c^2\ge-\kappa j^2\}.
\]
It contains every effective class of degree $j$. The bound $\|c-jA/a\|^2\le(\kappa+1/a)j^2$ gives $O(j)$ for every coordinate. The number of lattice points is therefore polynomial since the lattice is fixed. One may use this superset without an effectivity oracle. For $H\cdot c<0$ the answer is zero. For $H\cdot c=0$ use the finite root list and Proposition~\ref{prop:null}. More explicitly, set $\Omega_{X,A}((0,c,e);y)=-y$ if $c$ belongs to the given list of effective roots and set it to zero otherwise. Indeed an ineffective class gives zero, while for an effective class every nonzero subcycle lies in $H^\perp$ and has negative square, so~\eqref{eq:root} applies. The inverse of \eqref{eq:cover} reads $L(c,e)=\sum_{i\mid(0,c,e)}\Omega_{X,A}((0,c/i,e/i);y^i)/(i\epsilon(y^i))$, by the divisor sum of the arithmetic M\"obius function. For $H\cdot c>0$ the auxiliary calculation also returns zero on an ineffective class. Indeed the rank-zero sheaf stack of that class is empty, and no sum of effective cycles equals the class. In this argument the auxiliary positive-rank stack need not be empty at infinity. Equation~\eqref{eq:auxcoef} still determines the absent curve weight as zero. Retain $e$ modulo $j$ by tensoring with $A$. This operation also preserves ordinary Gieseker semistability on curves. For the original ordinary stack first reduce the Euler characteristic this way, before forming its zero-slope series.

Using \eqref{eq:auxD} and \eqref{eq:auxlog} involves only polynomially many lattice entries. Powers in a truncated logarithm or exponential are computed by convolution, recording total class and length. In a convolution one may retain the entire list at each degree, since $\mathcal C_i+\mathcal C_j\subseteq\mathcal C_{i+j}$ for $i+j\le d$ by the triangle inequality on $A^\perp$. Let $N_*$ be the maximum of $j+H\cdot c+1$ over this list with $H\cdot c>0$, including $d+1$ in the maximum. Then $N_*=O(d)$ for fixed surface data. This maximum allows a restart at a class which need not be a subcycle of the original class. Proposition~\ref{prop:auxbox} gives polynomially many types at each restart, with rational wall parameters of polynomially bounded numerator and denominator. They can be sorted by cross multiplication. In nonzero rank the full discriminant $\Delta=c^2-2rs_w$ is at most $P_0\le4N_*^2$ by Hodge index. Negative $\Delta$ gives zero at the positive-rank endpoint by Bogomolov. Dualization preserves $\Delta$.

\paragraph{Positive ranks.}
Take the common rank bound $R_*=34N_*^3$. A weak del Pezzo surface is a plane blowup or one of $\Sigma_0,\Sigma_2$ by \cite[Lemma 2.7]{MartSt}. Use the plane calculation in Section~\ref{sub:planeranks} followed by a fixed chain of blowups. For $\Sigma_0$ and $\Sigma_2$ first blow up a point off the chosen section and contract the strict ruling fiber. This gives $\Sigma_1$, so the common surface is a two-point blowup of the plane. Invert the final blowup with exceptional coefficient zero. All required changes of slope polarization can be taken on fixed segments from a pullback to an ample class, or via an ample interior class between pullbacks. The segments stay in the positive cone with negative canonical degree. For plane blowups this follows also by contracting from the weak del Pezzo surface, since nefness of the anticanonical class descends. In the auxiliary ruled construction choose the interior class close to a pullback. The one-sided calculation at a pullback is justified in Section~\ref{sub:blow}.

Consider a filtration with slope-semistable factors of the same slope. Write $w_i=(r_i,c_i,s_{w_i})$ for their characters, with $r_i>0$ and sum $w=(r,c,s_w)$. Set $x_i=c_i/r_i$, $x=c/r$ and $\Delta_i=c_i^2-2r_i s_{w_i}$. The identity
\begin{equation}\label{eq:auxslopebound}
 \frac{\Delta}{r}=\sum_i\frac{\Delta_i}{r_i}
                +\sum_i r_i\big(-(x_i-x)^2\big)
\end{equation}
follows by expansion. Every term is nonnegative. On the orthogonals to the fixed compact segments the negative intersection form bounds a fixed Euclidean norm squared from below by a positive multiple. This follows by compactness on the unit sphere. Thus if $c_{\min}>0$ is the uniform lower bound on the negative intersection form on those unit spheres, then
\[
 \lvert x_i-x\rvert_{\rm Eucl}^2\le \frac{\Delta}{c_{\min}rr_i},
 \qquad \Delta_i\le (r_i/r)\Delta.
\]
These inequalities hold for each binary split, including a split separating a flag tail. This applies to both secondary refinements too. A strict slope wall is determined by its binary split. Store the last order bound and the residual type in every flag sum as in \eqref{eq:auxjump}.

For slope weights one may reduce $c$ modulo $r\Lambda$ by tensoring. Keep the actual $c$ for the two secondary refinements. Along their trees and along unreduced flag tails there are fewer than $R_*$ strict rank drops. Thus \eqref{eq:auxslopebound} bounds all coordinates polynomially once the discriminants are bounded. The blowup series \eqref{eq:blow} in the form of Section~\ref{sub:planeranks} with exceptional residue $0\le l<r$ has increments $l(r-l)+2ri$ for $i\ge0$ from downstairs to upstairs. Hence downward requests never increase $\Delta$. Inversion at $l=0$ has leading coefficient one and other same-rank requests decrease $\Delta$. The auxiliary plane step adds at most $r-1$ before the next rank drop, with other same-rank calls decreasing the plane discriminant. In particular $4N_*^2+R_*(R_*-1)/2$ suffices. For the plane segment approaching the isotropic fiber use the separate integer estimate of Section~\ref{sub:planeranks}. For a rank-$i$ part of first class $c_i$, let $(X_1,X_2)$ be the line and exceptional coordinates of $rc_i-ic$. At a strict break they satisfy
\[
 0<X_2^2-X_1^2\le i(r-i)\Delta.
\]
Both factors $|X_2|\pm|X_1|$ are positive integers, so the product bound controls both coordinates. This covers the only noncompact slope calculation.

The number of rank requests is therefore polynomial. Indeed a fixed number of lattice coordinates and the rank and discriminant each range over a polynomially bounded interval. A wall on a fixed segment is specified by two such classes, and a strict order bound by one class at that wall. The truncated blowup coefficients are those of the same universal series used in Section~\ref{sub:planeranks}. In its theta sum of order $N$ store the position, the running sum of the integers $\ell_i$ and the running sum of $\ell_i(\ell_i-1)/2$. The bound $|\ell_i|\le1+\sqrt{2N}$ is sufficient. Truncated products for rank one and the blowup series use ordinary polynomial convolutions. Their exponents, truncation orders and coefficient bit lengths are polynomial, since each choice of indices has a polynomial-length description. These coefficients may be precomputed.

\paragraph{Arithmetic sizes.}
The preceding construction is acyclic. A strict vertical flag decreases size, a curve restart decreases degree, and the rank procedure uses the fixed sequence of surfaces, smaller ranks or smaller discriminants in each inversion. Expand a single term formally into a tree, treating precomputed scalars as coefficients. Give positive-rank endpoint factors size $r$. Give curve factors of degree $j$ size $Lj$ and vertical factors size $Ln$, with the integer scale $L=384N_*^4$. Here $L$ is a scalar and $L(c,e)$ denotes the curve logarithm. For any vertical calculation,
\[
 |r|/n\le 3\sqrt{d'N'}/\delta'\le L
\]
by \eqref{eq:auxbox} and $n\ge\delta'$, where $d',N',\delta'$ are the current parameters. Thus passing to rank weights does not increase size. Sizes add at products of dependent weights, including the ordered tails. The one possible increase is at a restart of degree $j$, since $j$ is replaced by $j+R'\delta'\le j(1+1/(128j^3))$ with $R'\le j$. Along any branch the restart degrees strictly decrease, by the zero substitution defining $b_R$ in Proposition~\ref{prop:auxcoef}. Hence the sum of the leaf sizes is bounded by the initial size times
\[
 \prod_{j=1}^d (1+1/(128j^3))\le
 \exp\left(\sum_{j\ge1}1/(128j^3)\right)<2.
\]
Each leaf has size at least one. The product bound follows by induction up the tree, taking the largest remaining inflation factor among the children at a product. Thus $2L(d+1)$ bounds the leaf count. Each branch has length at most one plus the number of states, so the total number of nodes in one expanded term is polynomial. The logarithm of the number of terms is polynomial as well, since a node chooses among polynomially many summands.

Before the final substitutions $y\mapsto y^j$, a common denominator can be built from powers of $y$, $d!$, $1-y^{2i}$ and $1+q+\cdots+q^{i-1}$ for $1\le i\le R_*$. These account for the exponential and logarithm, the root formulas, rank one, the extension exponents and the two possible leading coefficients in the plane inversion. The inverse of $x_R$ in \eqref{eq:auxcoef} introduces only monomials and factors $1-q^i$ with $i\le m+R-1\le N_*$ at each restart. Bound the exponent of each factor by the largest local requirement times $2L(d+1)$ times one plus the number of states along all dependencies. The product over the substitutions $y\mapsto y^j$ for $1\le j\le d$ handles \eqref{eq:cover}, including its explicit prefactors by increasing the bound. It has polynomial degree and polynomial coefficient bit length. After clearing it, the same bounds hold for every numerator by the tree estimate and the product inequality for the sum of absolute coefficients. An explicit degree bound is the denominator degree plus the tree size bound times the largest absolute local exponent or coefficient degree, increased by a factor $d$ for substitutions.

One can evaluate at consecutive integers $y\ge2$ through one more than this degree bound and interpolate the cleared polynomial. Each evaluation uses rational numbers of polynomial bit length by the same denominator and tree bounds. Integer interpolation has polynomial bit cost, for instance by the determinant bound on the Vandermonde system. For an admissible field evaluate the surface mass at $q=Q$ by Theorem~\ref{thm:rational}. Equivalently do the computation in $\Q(\sqrt Q)$ with $y=\sqrt Q$, using rational arithmetic if $Q$ is a square. The same bounds acquire the additional factor $1+\log Q$ in the evaluation lengths. This proves Theorem~\ref{thm:allweak}.

\subsection{The direct curve calculation in small anticanonical degree}\label{sub:lowgeom}\label{sub:auxexamples}
Let $S$ be a smooth del Pezzo surface. We explain when the curve class itself suffices as the starting class of the vertical calculation. This gives shorter formulas in two families and identifies precisely where the auxiliary rank enters in degrees one and two.

Fix a nonzero effective class $\beta$ and $e\in\Z$. Write $\beta=kV$ with $k\ge1$ and $V$ primitive in $\Lambda$, and retain $m=H\cdot\beta$, $d=A\cdot\beta$ and $a=A^2$. The marked intersection lattice is unimodular, so $\{J\cdot\beta:J\in\Lambda\}=k\Z$. Tensoring with $\OO_S(J)$ replaces the test $D$ by $D+J$ and $e$ by $e+J\cdot\beta$. Duality $F\mapsto\mathcal{E}xt^1_S(F,\OO_S(K))$ replaces $(D,e)$ by $(-D,-e)$. Indeed pure curve sheaves have local resolutions of length one, giving exact biduality on pure short exact sequences and compatibility with base change in flat families. Serre duality negates the Euler characteristic. The subobject and quotient tests interchange since it suffices to test saturated subsheaves. These operations preserve the self-pairing and identify the terms of the corresponding series in Section~\ref{sub:curvechange}. By Proposition~\ref{prop:wall},
\[
 L(\beta,e)=L(\beta,e+k)=L(\beta,-e).
\]

Set
\[
 e'=\min\{b\in\Z_{>0}: b\equiv e\text{ or }b\equiv-e\pmod{k}\}.
\]
In particular $e'=k$ for $k\mid e$ and $e'\le k/2$ otherwise. If $2e'<m$, start directly with the rank-zero character $(0,\beta,e'-m/2)$. With the parameters of Section~\ref{sec:aux}, the slope of this class at $T_0$ is
\[
 \frac{e'-m/2}{d}+\frac{\delta}{a}
 <\frac{\delta}{2a}-\frac{T_0}{2\delta}
 =\nu_{T_0}(\OO_S),
\]
since $T_0=\delta/(2d)$ and $\delta/a<1/(2d)$. A semistable object $F$ of this class would have $\Hom(\OO_S,F)=0$. Also $\Ext^2(\OO_S,F)=0$ by the slope bound on the degree-zero cohomology sheaf. These vanishings contradict $\chi(\OO_S,F)=e'>0$. The discriminant bounds apply with rank zero at the root since $|e'-m/2|\le m/2$. Every proper rank-zero part has degree less than $d$, so the two comparisons of Section~\ref{sub:auxjump} now give $L(\beta,e')$ from lower degrees and positive ranks.

The inequality fails precisely when
\[
 H\cdot V=1,\quad k\mid2e
 \qquad\text{or}\qquad
 H\cdot V=2,\quad k\mid e .
\]
To classify the possible contributions, take a general $D$ as in Section~\ref{sub:curvechange}. Every stable factor $G$ has cycle $jV$ for some positive integer $j$. Ampleness of $H$ excludes maps $G\to G(K)$ by the quotient and subsheaf inequalities. Thus $-j^2V^2=\chi(G,G)\le1$. If a contribution is possible, then
\[
 -1\le V^2\le (H\cdot V)^2/H^2,\qquad V^2\equiv H\cdot V\pmod 2 .
\]
The upper bound is Hodge index, and parity follows from Riemann--Roch.

\paragraph{Exceptional curves.}
If $(H\cdot V,V^2)=(1,-1)$, Riemann--Roch gives effectivity since $H\cdot(K-V)<0$. Ampleness, negative square and adjunction give a unique smooth rational curve $E$ in this class. Every stable factor must have cycle $V$, so $L(kV,e)=0$ unless $k\mid e$. A pure sheaf of cycle $V$ is annihilated by the ideal of $E$ since this holds generically. Thus at $e=kb$ the only stable factor is $\OO_E(b-1)$. Its first self-extension group is zero by Riemann--Roch, so all semistables are direct sums. With $w$ a formal variable, including their stabilizers gives
\[
 L(kV,kb)=[w^k]\log\left(1+\sum_{i=1}^k
      \frac{t^{i^2}}{P(\GL_i;y)}w^i\right).
\]

\paragraph{Conic pencils.}
Suppose $(H\cdot V,V^2)=(2,0)$. Riemann--Roch gives at least two sections. A fixed part would leave a moving system of $H$-degree one. Its square would be nonnegative, hence by parity and Hodge index necessarily $H^2=1$ and its class would equal $H$. The complementary class $W$ would have $H$-degree one and be represented by an integral curve, so $W^2\ge-1$ by adjunction. This contradicts $(H+W)^2=3+W^2>0$.

Two general members therefore have no common component and are disjoint. Their pencil defines a flat morphism $p:S\to\PP^1$. By adjunction an integral fiber is a smooth rational curve. A double fiber contradicts primitivity. In a reducible fiber both components have $H$-degree one and square $-1$, since a component of square one would again give a positive square for the sum. The two components meet transversely once. Thus $\mathbf Rp_*\OO_S=\OO_{\PP^1}$ by cohomology and base change.

For the case $k\mid e$, take $e'=k$ by twisting and use ordinary slope $1/(A\cdot V)$. Every fiber $Y$ gives a stable $\OO_Y$. On a reducible fiber a proper pure quotient of smaller cycle is the structure sheaf of a component and has strictly larger slope. Every stable factor of a decomposition of cycle $kV$ has vertical support since $V$ is nef and $V\cdot kV=0$. Simplicity forces the support onto one scheme fiber, as a local base parameter acts nilpotently and hence by zero. Positive Euler characteristic gives a section and therefore an isomorphism from $\OO_Y$ by stability at the same slope.

Flat pullback from $\PP^1$ preserves $\Hom$ and $\Ext^1$ by the projection formula, so finite-length sheaves on the base give precisely this extension closure. The inverse is $p_*$, since higher direct images vanish and the counit is an isomorphism by induction on length. The same holds in families by base change. All cycles here have square zero. Set $F(z)=1+\sum_{i\ge1}P(\mathfrak T_i(\PP^1);y)z^i$ for the length-sheaf stacks of Section~\ref{sub:ruledintro}. The extension equivalence identifies $L(kV,e)$ with $[z^k]\log F(z)$. Applying Lemma~\ref{lem:ruledtorsion}, proved in Section~\ref{sec:ruledextra} by counting sections on the base, gives
\[
 L(kV,e)=\frac{1+q^k}{k(q^k-1)}\qquad(k\mid e).
\]

\paragraph{Positive squares.}
The remaining directions occur only for $H^2\le2$. If $H^2=2$, equality in Hodge index forces $V=H$. If $H^2=1$, equality gives $H$ or $2H$, the latter excluded by primitivity. The only further possibility is $H\cdot V=V^2=2$. Then $E=V-H$ has $H$-degree one and square $-1$, so it is an exceptional curve. In particular all these primitive classes have arithmetic genus one. Up to the preceding symmetries the inputs for which the direct calculation needs a replacement are
\[
\begin{array}{c|l}
 H^2 &(\beta,e),\quad l\ge1\\ \hline
 2 &(lH,0)\\
 1 &(lH,0),\quad(2lH,l),\quad(l(H+E),0).
\end{array}
\]
The auxiliary calculation of Section~\ref{sec:aux} applies to every entry. The last family can also be transferred to degree two by contracting $E$, since $H+E$ is the pullback of the anticanonical class downstairs.

\begin{prop}[Pullback of curve classes]\label{prop:lowpull}
Let $\pi:S\to Y$ be the blowup at a point $p$ of a smooth projective surface, with exceptional curve $E$. Assume both anticanonical classes are nef. For every nonzero effective class $\gamma$ on $Y$ and every $e\in\Z$, the logarithms on the indicated surfaces satisfy
\[
 L_S(\pi^*\gamma,e)=L_Y(\gamma,e).
\]
Here $L_S(\beta,e)$ and $L_Y(\gamma,e)$ denote the coefficients of the ordinary logarithm of the respective zero-slope series, as defined in Section~\ref{sub:auxlog}. The same identity holds for both refined local invariants.
\end{prop}
\begin{proof}
Choose $D\cdot\gamma=e$ downstairs and put $D_0=\pi^*D$, $D_\eta=D_0-\eta E$ for small rational $\eta>0$. Finiteness of subcycles and discreteness of Euler characteristics ensure that strict comparisons with zero at $D_0$ persist, and ties at $D_\eta$ occur only for pullback classes tied at $D_0$. The effective pullback subcycles correspond exactly to effective subcycles downstairs by pushforward and pullback.

Let $G$ be a pure curve sheaf downstairs. Its local square resolutions of length one remain injective on the left after pullback by the generically nonzero determinant. Thus $F=\pi^*G$ is pure and coincides with the derived pullback. The projection formula gives $\mathbf R\pi_*F=G$.

Suppose $G$ is $D$-semistable of slope zero. For $U\subset F$, one has $\pi_*U\subset G$ and $e(U)\le e(\pi_*U)$ since $R^1\pi_*U$ has finite length. Since $D_0\cdot c_1(U)=D\cdot c_1(\pi_*U)$ by the projection formula for cycles, this proves $D_0$-semistability. In case of equality in the slope test, $J=\pi_*U$ is zero, all of $G$, or a saturated tied subsheaf. Indeed any punctual torsion in $G/J$ would raise the numerator upon saturation. Pulling back $J\subset G$ remains injective since the quotient is pure or zero. By adjunction $\pi^*J\subset U$, with quotient supported on $E$. Hence $c_1(U)=\pi^*c_1(J)+lE$ with $l\ge0$, and $e(U)-D_\eta\cdot c_1(U)=-\eta l\le0$.

Conversely take $F$ semistable at $D_\eta$ of slope zero and pullback cycle. It is $D_0$-semistable. There is no nonzero map $F\to\OO_E(-1)$ since its image would have negative $D_\eta$-slope. Thus the torsion-free part of $F|_E$ splits in nonnegative degrees, and $F|_E$ is generated. For $I=\OO_S(-E)$ the layers $I^jF/I^{j+1}F$ are quotients of $(F|_E)(j)$ for $j\ge0$ and have zero first cohomology. By induction the finite quotients $F/I^nF$ and $IF/I^nF$ thus have vanishing first cohomology for all $n\ge1$. Since $I=\mathfrak m_p\OO_S$ for the maximal ideal of $p$, the theorem on formal functions gives $R^1\pi_*F=R^1\pi_*(IF)=0$. Sections lift to $E$, so $\pi^*\pi_*F\to F$ is surjective by Nakayama.

Punctual torsion in $G=\pi_*F$ at $p$ would give a nonzero section supported above $p$. Its pure cyclic image would be $\OO_{lE}$ for $l>0$ by taking the divisorial hull of its annihilator, violating the $D_0$ test since $e(\OO_{lE})=l(l+1)/2$. Thus $G$ is pure. Now $\pi^*G\to F$ is an isomorphism by equality of cycles and purity. A saturated destabilizer of $G$ would pull back to one at $D_0$.

These inverse constructions commute with change of parameter base by the fiberwise flatness criterion for the pulled-back resolutions and derived base change for the proper pushforward concentrated fiberwise in degree zero. The equivalence on each tied type preserves the self-pairing, giving the identity by Proposition~\ref{prop:wall}. Since the pullback lattice is a primitive summand, divisibility is unchanged, proving the local assertions by \eqref{eq:cover}.
\end{proof}

\paragraph{Two anticanonical calculations.}
Take a smooth del Pezzo surface with $A=H$, $a=H^2\in\{1,2\}$. We compute the type $(0,H,0)$, including all the flags at its auxiliary wall. For the other families just considered the same coefficient formula \eqref{eq:auxcoef} works at arbitrary multiplicity. For example, for $(\beta,e)=(2lH,l)$ with $l\ge1$ in degree one, twisting by $-H$ gives $e=-l$ and $R=l+1$. The coefficient becomes
\[
 (-1)^{l+1}q^{l(l+1)/2}\prod_{i=1}^{l+1}\frac{q^{2l+i-1}-1}{q^i-1}.
\]

\begin{prop}\label{prop:auxexamples}
For $u=(0,H,0)$ one has
\begin{equation}\label{eq:auxexamples}
 \Om_{X,H}(u;y)=\Omega_{X,H}(u;y)=
 \begin{cases}
 t^{-2}(1+10q+q^2)&a=1,\\
 t^{-3}(1+9q+9q^2+q^3)&a=2 .
 \end{cases}
\end{equation}
\end{prop}
\begin{proof}
In Chern characters set $u_j=(j,H,-a/2)$, now allowing $j=-1,0,1$. Put $X_j=M_{T_*-}(u_j)$ and $Y_j=M_{T_*+}(u_j)$, where $T_*=\delta-\delta^2/a$. Thus $X_1=0$ by Lemma~\ref{lem:auxempty}. These are the full adjacent weights.

\paragraph{Stable factors.}
For a stable factor of character $(r,W,s')$ at the phase of $u_j$ and $T\ge T_*$ put $b'=H\cdot W$ and $\lambda=(T-T_*)/(a+j\delta)$. The first relation below is obtained by cross multiplication in $\nu_T(r,W,s')=\nu_T(u_j)$. For the second, use $\chi(w,w)=r^2+2rs'-W^2\le1$ with $w=(r,W,s')$ and substitute the first relation. This gives
\[
 2s'=-b'+(ar-b'j)\lambda,\qquad
 r^2-1\le W^2+b'r-r(ar-b'j)\lambda .
\]
Indeed the phase is strictly between zero and one, so \cite[Theorem 7.8]{MozWC} gives vanishing of self-extensions of degree at least two. The stable object has only scalar endomorphisms. If $b'<0$, then $b'+\delta r>0$ gives $ar-b'j>0$ and $W^2+b'r\le (b')^2/a+b'r<0$, impossible. If $b'=0$, the inequalities force $r=1$, $W=0$, $s'=0$ and $\lambda=0$. The factor has size $\delta$, the least positive size in this calculation. It therefore has no strict wall and remains semistable up to the upper end. There its rank is one, its first class is zero and its second Chern number is zero, so it is $\OO_S$.

For $a=2$ and $b'=1$, parity and index give $W^2\le-1$, whence
\[
 r(r-1)\le-r(2r-j)\lambda .
\]
Above $T_*$ this forces $r=0$. At $T_*$ it allows only $r=0,1$, with $W^2=-1$ and $s'=-1/2$. Thus no strict split is possible above $T_*$ in either surface degree. Indeed the only split into two smaller positive degrees would use two permanently tied blocks of rank zero. We conclude
\[
 Y_j=M_\infty(u_j),\qquad
 Y_{-1}=\frac1{q-1},\qquad Y_1=\frac{P(S^{[a]};y)}{q-1}.
\]
The negative endpoint is dual to $\OO_S(H)$, the positive one consists of sheaves $\mathcal I_Z(H)$ with $\operatorname{length}Z=a$, and $Y_0$ is the ordinary stack weight since \eqref{eq:auxD} gives $D=0$.

\paragraph{Ordered splittings in degree two.}
A block of degree one at the wall has nonnegative rank by stable refinement, including any factors of degree zero. If its rank is positive, the section argument of Lemma~\ref{lem:auxempty} excludes it below the wall since its Euler characteristic equals its rank. Above the wall only ranks zero and one can occur in a split into two positive degrees, by the total rank bound $j\le1$. For their upper values, the stable-factor calculation above replaces $ar-b'j$ by $r-b'j$ and $a+j\delta$ by $1+j\delta$, for $j=0,1$. The same exclusion of negative and zero degrees above the wall leaves no higher split. The two sheaves at infinity are $\OO_E(-1)$ and $\OO_S(E)$ for an exceptional curve $E$, each of weight $1/(q-1)$.

There are 56 such curves. In a plane marking write $E=lL-\sum_{i=1}^7 b_i E_i$, where $L$ is the pullback of a line and $E_i$ are the total exceptional classes. Then $\sum b_i=3l-1$ and $\sum b_i^2=l^2+1$ imply $0\le l\le3$ by Cauchy--Schwarz. The nonzero entries up to permutation are respectively $(-1)$, $(1,1)$, five ones, or one two and six ones. Conversely each such class is effective by Riemann--Roch, since $e(\OO_S(E))=1$ and $H\cdot(K-E)<0$. Its degree one forces integrality, its negative square gives uniqueness, and adjunction makes it a smooth rational curve. This gives $7+21+21+7=56$. The involution $E\mapsto H-E$ has no fixed point, since $H^2=2$ rules out $H=2E$. The only extra strict flags with two separate positive-degree blocks occur for $j=1$ in the upper order
\[
 \big((0,E,-1/2),(1,H-E,-1/2)\big).
\]
Their reverse Euler pairing is $-E\cdot(H-E)=-2$. Two rank-zero blocks would be tied and must be counted together.

\paragraph{The wall identity.}
All other strict flags consist of copies of $\OO_S$ in a single block and a block of class $u_{j-i}$. Here $i$ is the number of copies and $P_0(u_{j-i})=a(1+j-i)$ forces $j-i\ge-1$. The calculation of \eqref{eq:auxlinear}, with $B_0$ as in its proof, now gives the following Laurent identity through order one.
\[
 B_0(q^az)\sum_{j=-1}^1 q^{j(j-1)/2}X_jz^j
 =B_0(z)\sum_{j=-1}^1 q^{j(j-1)/2}Y_jz^j
 +\mathbf 1_{a=2}\frac{56q^2}{(q-1)^2}z\pmod{z^2}.
\]
Divide by $B_0(q^az)$ and extract $[z]$. Since $X_1=0$, we obtain
\begin{align*}
 a=1\qquad &0=Y_1-Y_0+qY_{-1},\\
 a=2\qquad &0=Y_1-(1+q)Y_0+q(1+q+q^2)Y_{-1}+56q^2/(q-1)^2 .
\end{align*}
In degree one $P(S;y)=1+9q+q^2$, so $Y_0=(1+10q+q^2)/(q-1)$ and $L(H,0)=t^{-1}Y_0$. In degree two $P(S;y)=1+8q+q^2$. The Hilbert--Chow morphism replaces the diagonal in the symmetric square by a projective line bundle, giving
\[
 P(S^{[2]};y)=\tfrac12(P(S;y)^2+P(S;y^2))+qP(S;y)
 =1+9q+45q^2+9q^3+q^4 .
\]
The logarithm subtracts the 28 unordered decompositions into two exceptional curves. Each curve contributes $t/(q-1)$ to the series. Hence
\[
 L(H,0)=q^{-1}Y_0-\frac{28q}{(q-1)^2}
       =\frac{1+9q+9q^2+q^3}{q(q-1)} .
\]
Multiplication by $\epsilon(y)$ gives \eqref{eq:auxexamples} since $H$ is primitive in both cases.
\end{proof}

\section{Limits of wall crossing and reconstruction}\label{sec:limits}
The wall calculation uses a particular starting chamber and a vanishing result for ordered extensions. The arithmetic calculation uses a good reduction and an extension selected from numerical bounds. We give examples showing why each of these choices matters.

\subsection{Two obstructions to the wall calculation}\label{sec:auxlimits}
We use the tilted heart of Section~\ref{sub:auxroot}, allowing a real divisor class $B$ and $\alpha>0$. For $w=\ch(E)=(r,c,s_w)$ recall the notation
\[
 \begin{gathered}
 a=A^2,\qquad T=a\alpha^2,\qquad n=A\cdot(c-rB),\qquad
 b=s_w-B\cdot c+rB^2/2,\\
 \phi(E)=\arg(Tr/2-b+\mathrm i\alpha n)/\pi,\qquad
 \nu_T(E)=(b-Tr/2)/n\quad(n>0).
 \end{gathered}
\]
We index numerical data by the object, for example $n_E=n$. The projected inequality $P_0(w)=n^2/a-2rb\ge0$ holds for semistable objects by~\cite[Theorem 6.13]{TiltMS}. In the Hirzebruch surface examples $B_0$ is the negative section of $\Sigma_n$ and $f$ a ruling fiber. The first example explains why requiring the curve class itself to have an empty chamber would limit the method. The second tests the ordered extension rule.
\paragraph{A class with no empty chamber in the scalar slice.}
Suppose a pure curve sheaf $E$ has Chern character $(0,C,0)$ and $A\cdot C=1$. It is stable at every $\alpha>0$, $B=\beta A$ with $\beta\in\mathbb R$. Indeed a size-zero tilt subobject would be a punctual sheaf, impossible by purity. If stability failed, take the first subobject $U$ and last quotient $V$ in a Harder--Narasimhan filtration refined by stable factors. In a nontrivial filtration the first factor has positive size by the preceding observation. As phase one corresponds to size zero, all factors have positive size. Thus $0<n_U,n_V<1$. The cohomology sequence gives $U$ a sheaf and $\mathcal H^0(V)$ torsion. Their ranks are respectively positive and negative since a rank-zero size is integral. The projected bounds imply
\[
 \nu_T(U)<\frac{n_U}{2ar_U},\qquad
 \nu_T(V)>-\frac{n_V}{2a|r_V|},\qquad
 \nu_T(U)\ge-\beta\ge\nu_T(V).
\]
If $\beta\le0$, then $n_U/2<A\cdot c_U=n_U+\beta ar_U\le n_U<1$. If $\beta\ge0$, use $V$ to obtain $n_V/2<A\cdot c_V\le n_V<1$. Both contradict integrality. For instance on $\Sigma_2$ take $A=B_0+3f$ and $E=\OO_{B_0}(-1)$. Here $H$ is nef. On any product of two smooth curves, the structure sheaf of a ruling fiber gives another example with $A$ the sum of the two fiber classes.

\paragraph{An incorrect extension factor on a rank-zero wall.}
On $\Sigma_4$ take $A=B_0+5f$ and $B=K/2=-B_0-3f$. Then $a=6$, $K\cdot A=-8$ and $K\cdot B_0=2$. The objects $U=\OO_S$ and $V=\OO_S(K)[1]$ have sizes four, twisted second characters $1,-1$ and ranks $1,-1$. Their sum has type $(0,-K,0)$. At $T=2$ both slopes vanish.

To check stability of $U$, a semistable proper subobject is a sheaf of positive rank $r$ and integral size $0<n\le4$. Indeed its kernel in sheaves is torsion free and the image lies in $\OO_S$. For $r\ge2$ or $n\le3$ the slope is at most $n/(12r)-r/n<0$. For $r=1,n=4$ the kernel vanishes and the image is an ideal of a nonempty finite subscheme, again of negative slope. The canonical shifted dual $E\mapsto\mathbf R\mathcal{H}om(E,\OO_S(K))[1]$ takes $U$ to $V$ and $B$ to $K-B=B$. Since $\phi(U)=1/2$ at the wall, \cite[Lemma 21(d)]{Martinez} gives stability of $V$. Just below the wall $U$ precedes $V$. Yet
\[
 \Hom(V,U)=0,\qquad
 \dim\Ext^1(V,U)=h^0(-K)=10,\qquad
 \dim\Ext^2(V,U)=h^1(-K)=1.
\]
Indeed the ruling pushforward of $\OO_S(-K)$ has summands of degrees $6,2,-2$, with no higher direct image. Thus the fixed-end extension factor is $q^{10}$, while the Euler prescription gives $q^9$. Nonzero extension classes are the cones of nonzero maps $\OO_S(K)\to\OO_S$, hence the sheaves $\OO_Y$ for $Y\in|-K|$. In particular $K\cdot A<0$ does not suffice for \eqref{eq:auxjump}.

\begin{prop}\label{prop:strictcriterion}
For any fixed geometric condition \eqref{eq:auxphase}, vanishing of $\Ext^2(V,U)$ for all semistable objects of the heart with $\phi(U)>\phi(V)$ is equivalent to nefness of $H$.
\end{prop}
\begin{proof}
The forward implication follows by testing a single integral curve $Y$ with $K\cdot Y>0$ if one exists. Let $V=\OO_Y(lA)$ and $U=V(K)$. Both are stable for $l$ sufficiently large. Indeed their slopes tend to infinity with fixed size $n=A\cdot Y$. A first semistable destabilizing subobject must be a sheaf. Size zero is excluded by purity, and a positive-rank subobject of rank $r$ has slope at most $n/(2ar)$ by $P_0\ge0$. A rank-zero subobject is an ordinary subsheaf since the kernel in sheaves is torsion free. Integrality of $Y$ forces a proper such subsheaf to lose length. Now $U$ has strictly larger phase while $\Ext^2(V,U)^\vee=\operatorname{End}(U)\ne0$, a contradiction. The converse is the application of \cite[Theorem 7.7]{MozWC} in Section~\ref{sec:aux}.
\end{proof}

\subsection{Identical smooth reductions with different complex invariants}\label{sub:fermat}
A smooth model of the polarized surface alone need not preserve the parameter-space weights required in Section~\ref{sec:frames}. Fix any odd prime $p$. On the smooth projective plane quartic $G$ given in affine coordinates by $x^4+y^4=1$, take
\[
 P=(1,0),\quad P'=(-1,0),\quad R=(0,1),\quad R'=(p,b),
 \qquad b^4=1-p^4.
\]
Choose $b\in\Q_p$ with $b\equiv1\pmod p$ by Hensel's lemma. This fixes an algebraic number with a place over $p$. Work over the resulting number field with a complex embedding. Put
\[
 L_0=\OO_G(P+P'),\qquad L_1=L_0(R-R'),\qquad
 N_i=K_G\otimes L_i^{-1}\quad(i=0,1).
\]
The plane embedding is canonical and $g=3$. There is exactly one line through $P,P'$ and none through $P,P',R$. Riemann--Roch gives $h^0(L_0)=1$ and $h^0(L_0(R))=1$. Since $R'$ is outside the unique divisor $P+P'+R$, we have $h^0(L_1)=0$.

Let $\pi_i:S_i=\PP_G(\OO_G\oplus N_i)\to G$ be the quotient projective bundle, let $f$ be its fiber class, set $\xi_i=c_1(\OO_{\pi_i}(1))$ and take the polarization and target class $A_i=C_i=\xi_i+2f$, using the pullback of $L_0$ for $2f$. The class $\xi_i$ is nef since the summands have nonnegative degrees, and $A_i$ is ample by the surface criterion. Since $\xi_i^2=\deg N_i=2$ and $K_{S_i}\equiv-2\xi_i+6f$, one has $C_i^2=6$ and $K_{S_i}\cdot A_i=-2$. The polarized surfaces have isomorphic smooth reductions at the specified place because $R$ and $R'$ coincide there. The same holds after every finite residue field extension.

Over $T\in\operatorname{Pic}^2G$, divisors of class $C_i$ form the projective space of sections of $\OO_{\pi_i}(1)\otimes\pi_i^*T$. Its vector space of sections has dimension
\[
 h^0(T)+h^0(T\otimes N_i)=h^0(T)+2+\mathbf 1_{T=L_i}.
\]
On the strata of constant dimension the spaces are projective bundles by base change. At $T=L_0$ the difference of their weights is $q^3$ and at $T=L_1$ it is $-q^2$. By \eqref{eq:ruledsection}, writing $\Omega_i$ for $\Omega_{X_i,A_i}((0,C_i,1);y)$ with $X_i=\Tot_{S_i}(K_{S_i})$, we obtain
\[
 \Omega_0-\Omega_1=t^{-7}(1-y)^6(q^3-q^2)\ne0 .
\]
Even the full sequence of extension counts at this smooth reduction cannot distinguish the two lifts. The lifts depend on $p$. This does not assert infinitely many exceptional places for a single pair or contradict recovery after the required shrinking of the base in~Proposition~\ref{prop:vframes}.

In this example the failure can be located already in the surface count. For $e=1$ the fiber parameter $\lambda=e(A_i\cdot f)/(A_i\cdot C_i)=1/6$ belongs to the open interval used in the proof of Proposition~\ref{prop:vruledfamily}. The sheaf itself is therefore recovered from a divisor and a degree-three line bundle on $G$. The exceptional point of the projective bundle calculation moves from the effective locus in $\operatorname{Pic}^2G$ to its complement in characteristic zero, but both points specialize to the same point. Counting over a larger extension of that residue field cannot detect this change.

\subsection{Equal counts over arbitrarily large fields}\label{sec:failure}
\begin{prop}[An obstruction over arbitrarily large fields]\label{prop:vfailure}
There exist two blow-ups $S_1,S_2$ of the plane at ten distinct points with the same marked lattice, canonical class and ample class $A$. In the marking by the pullback $l$ of a line and the exceptional divisors $E_j$, these classes satisfy
\[
 K_S=-3l+\sum_{j=1}^{10} E_j,\qquad
 A=11l-\sum_{j=1}^{10} E_j,\qquad K_S\cdot A=-23.
\] The surfaces have split reductions over every~$\F_Q$ with~$Q=19^{2a+1}$, $a\ge0$, on which the masses of semistable pure sheaves with Hilbert polynomial~$23j+1$ agree type by type. For~$u=(0,-K_S,1)$ and~$X_i=\Tot_{S_i}(K_{S_i})$, the complex local invariants of~\eqref{eq:localDT} satisfy
\begin{equation*}
 \Om_{X_i,A}(u;y)=\Omega_{X_i,A}(u;y)=
 \begin{cases}
 (1-y)^2 & i=1,\\
 1+y^2 & i=2\,.
 \end{cases}
\end{equation*}
Over~$\F_{19^2}$ the masses at~$u$ are respectively~$400/360$ and~$362/360$.
\end{prop}

The reduced polynomial is~$p(j)=j+1/23$, so integrality of the Euler characteristic forces the leading coefficient to be a multiple of~$23$. The marked numerical data and the full list of masses at the smallest positive size for $p$ therefore fail to determine the answer over arbitrarily large fields. Choosing the extension in advance, as in Proposition~\ref{prop:vsingle}, resolves this ambiguity. For these two curves degree two already suffices.

To prove Proposition~\ref{prop:vfailure}, we choose a smooth and a cuspidal cubic with equal point counts over the indicated odd-degree extensions. On each blow-up every sheaf in the count is supported on the chosen cubic. The cohomology of the two cubics distinguishes the local invariants.

\paragraph{Two plane cubics.}
Use the projective closures of the affine curves
\begin{equation*}
 T_1:\ y^2=x^3-x,\qquad T_2:\ y^2=x^3\,.
\end{equation*}
Here~$x,y$ denote affine coordinates on the plane. The first curve is smooth of genus one and the second is a rational cuspidal curve. For each curve, blow up the plane at ten distinct points in its smooth locus. Write~$S_i$ for the resulting surface and still write~$T_i$ for the strict transform, isomorphic to the original curve since the centers are Cartier on it.

We specify simultaneous models in characteristic zero and characteristic~$19$. On the first curve take both square roots above each of~$x=2,3,5,6,9$. The corresponding values of~$x^3-x$ modulo~$19$ are~$6,5,6,1,17$, with square roots~$5,9,5,1,6$, respectively. The roots lift by Hensel's lemma to algebraic numbers in the~$19$-adic field. Use the number field they generate, with its induced place of residue field~$\F_{19}$ and any complex embedding. On the cuspidal cubic take~$(b^2,b^3)$ for integers~$1\le b\le10$. The blow-ups along the disjoint sections over the local ring at that place are smooth and give split reductions.

On both surfaces take
\begin{equation*}
 A=11l-\sum_{i=1}^{10} E_i,\qquad
 \beta=3l-\sum_{i=1}^{10}E_i=H,\qquad u=(0,\beta,1)\,.
\end{equation*}
The divisor~$A$ is ample. Its square is~$111$, it meets each exceptional curve in one, and on a plane curve of degree~$d$ each multiplicity is at most~$d$, giving intersection at least~$d$ on the strict transform. We have~$A\cdot\beta=23$ and~$\beta^2=-1$. In particular~$K_S\cdot A=-23$ while~$H\cdot\beta=-1$. Any effective divisor of class~$\beta$ contains the strict transform by negative intersection, and ampleness leaves no residual cycle.

\paragraph{The entire first list.}
For $p(j)=j+1/23$ write the list at the smallest positive size as
\[
 \big(m_{(0,c,1)}(Q)\big)_{c\in\Lambda,\ A\cdot c=23}.
\] We show that the only possible cycle of a semistable sheaf of polynomial~$23j+1$ is~$T_i$, in both characteristics. Work over an algebraic closure on either surface and write~$T$ for that curve.

Let~$F$ be such a sheaf with cycle class~$c=d l-\sum_i n_iE_i$. For any exceptional curve~$E_i$ write~$\OO_{E_i}(a)$ for the degree~$a$ line bundle on it, regarded as a surface sheaf. The slopes of~$\OO_{E_i}(-1),F,\OO_{E_i}$ are respectively~$0,1/23,1$. The two line bundles are stable on their integral support. Since $K_S|_{E_i}$ has degree $-1$, the slope inequalities and Serre duality give
\begin{equation*}
 \Hom(F,\OO_{E_i}(-1))=0,\qquad
 \Ext^2(F,\OO_{E_i}(-1))=\Hom(\OO_{E_i},F)^\vee=0\,.
\end{equation*}
Since~$c\cdot E_i=n_i$, the Euler pairing~\eqref{eq:euler} gives~$-n_i=\chi(F,\OO_{E_i}(-1))=-\dim\Ext^1(F,\OO_{E_i}(-1))\le0$. It follows that
\begin{equation*}
 11d=23+\sum_i n_i\ge23,\qquad T\cdot c=23-8d<0\,,
\end{equation*}
since~$d\ge3$. The cycle must contain~$T$, which already accounts for its entire degree. This argument uses no a priori bound on~$C(u)$.

\paragraph{The weight of the stack.}
For these integral cubics the Abel map identifies the curve with a fine compactified Jacobian~\cite[Fact 7.2]{MRV}. We give a direct count with the stabilizers included. A pure sheaf with cycle~$T$ is annihilated by the ideal of~$T$. The ideal kills it generically by multiplicity one, and its image cannot be a nonzero zero-dimensional subsheaf. Thus it is a torsion-free rank-one sheaf~$J$ on the integral curve, automatically stable since every proper nonzero subsheaf has a nonempty finite quotient. Adjunction gives~$\omega_T=\OO_T$ and~$e(\OO_T)=0$. Here~$e(J)=1$. Duality gives~$h^1(J)=0$ since a nonzero map~$J\to\OO_T$ would be injective, contradicting Euler characteristics. Consequently~$h^0(J)=1$ and any nonzero section gives
\begin{equation}\label{eq:cubicsection}
 0\longrightarrow\OO_T\longrightarrow J\longrightarrow k(p)\longrightarrow0
\end{equation}
for a unique rational point~$p$ over the field of definition, with residue sheaf~$k(p)$. The extension cannot split. Conversely~$\Ext_T^1(k(p),\OO_T)$ has dimension one by Gorenstein duality, even at the cusp. Every nonzero extension is torsion free, since a torsion subsheaf would map isomorphically onto~$k(p)$ and split it. Hence each~$p$ gives a unique pair up to isomorphism. An automorphism acts by a scalar on the unique line of sections. Subtracting this scalar multiple of the identity gives a map factoring through~$k(p)$, hence zero by purity.

Over~$\C$ the same argument computes the weight without any smoothness assumption on a moduli space. Since~$h^0(J)=1$ and~$h^1(J)=0$, cohomology and base change make the stack of sheaves with a nonzero section the complement of the zero section in a line bundle over the sheaf stack. Over the smooth locus of~$T$ the pairs~$(\OO_T(p),1)$ form a family, obtained from the graph of the varying smooth point. At the cusp add the single nonsplit pair. These families account for the pair weight~$P(T;y)$. To see this with a scheme presentation, pull the frame bundle of a sufficiently large twist back to the two strata. Their total frame spaces map bijectively on geometric points to the framed locus of pairs, by~\eqref{eq:cubicsection} and triviality of pair automorphisms. Apply the piecewise isomorphism argument of Lemma~\ref{lem:section} and divide by the frame group. We obtain
\begin{equation}\label{eq:cubicweights}
 P(\M(u);y)=\frac{P(T;y)}{y^2-1},\qquad
 m_u(Q)=\frac{\#T(\F_Q)}{Q-1}\,.
\end{equation}

For~$Q=19^{2a+1}$ the element~$-1$ is a nonsquare. If~$\eta$ is the quadratic character of~$\F_Q^\times$ extended by~$\eta(0)=0$, the substitution~$x\mapsto-x$ gives
\begin{equation*}
 \#T_1(\F_Q)=Q+1+\sum_{x\in\F_Q}\eta(x^3-x)=Q+1\,.
\end{equation*}
The normalization~$\PP^1\to T_2$ is bijective on rational points, giving the same count. Thus the only nonzero mass on the first list equals~$(Q+1)/(Q-1)$ on both surfaces.

\paragraph{The local invariant.}
The pushforward of a pure local sheaf of type $u$ is pure. Its cycle has class $\beta$, so the negative intersection argument forces that cycle to equal $T$. The preceding classification therefore proves stability even before imposing the field condition. Conversely any field on such a surface sheaf gives a stable local sheaf. Thus the semistable open upstairs is the full inverse image of the surface open, as can be tested on geometric points. This time nonzero fields do occur. The line bundle $K_S|_T$ has degree one and its inverse has no sections. Duality and Riemann--Roch give $h^0(K_S|_T)=1$. Multiplication by a nonzero section defines a field $J\to J(K_S)$ which is nonzero at the generic point.

By Lemma~\ref{lem:fullfiber}, $J_A(u;y)=tP(\M(u);y)$ since~$C(u)=-\beta^2=1$. The minimal size~$23$ excludes smaller equal-polynomial summands, and~$e=1$ excludes nontrivial covers. Thus~\eqref{eq:localDT} and~\eqref{eq:dt} give the same two coefficients. The factor~$\epsilon(y)t=y^2-1$ cancels the denominator in~\eqref{eq:cubicweights}, giving
\begin{equation*}
 \Omega_{X_i,A}(u;y)=\Om_{X_i,A}(u;y)=P(T_i;y)
 =\begin{cases}
 1-2y+y^2 & i=1,\\
 1+y^2 & i=2\,.
 \end{cases}
\end{equation*}
Indeed $\dim H^1(T_1,\Q)=2$ on the complex elliptic curve, while the cusp is the disjoint union of its smooth locus, isomorphic to the affine line, and one point. At~$y=1$ the values are zero and two. 
\paragraph{Choosing a separating degree.}
Both supporting curves have~$20$ points over~$\F_{19}$. To choose one extension that separates their weights, allow the first curve to be any elliptic curve~$E$ over~$\F_{19}$. Write~$a_E=20-\#E(\F_{19})$. Its two Frobenius eigenvalues on first cohomology have sum~$a_E$ and product~$19$. Hence
\begin{equation*}
 \#E(\F_{19^2})=19^2+1-(a_E^2-38)=400-a_E^2,\qquad
 \#T_2(\F_{19^2})=362\,.
\end{equation*}
These counts are always different because~$38$ is not an integer square. In our example~$a_E=0$, so~\eqref{eq:cubicweights} gives the two masses~$400/360$ and~$362/360$. This proves Proposition~\ref{prop:vfailure}.\hfill$\square$

The calculation uses the restricted set of possible curves to choose degree two without observing the first count. Proposition~\ref{prop:vsingle} replaces that geometric information by bounds for the zeta functions. The split-model theorems use still more geometry to give a threshold valid for every sufficiently large split field in their range.

\subsection{The remaining rank-reduction problem}\label{sec:outlook}
Theorem~\ref{thm:geo} reduces positive rank on any smooth projective complex surface to weights of loci inside stacks of pure curve sheaves. Even in rank two one must control the kernel of the multiplication map in~\eqref{eq:mult} as the line bundle varies. The ordinary invariant in~\eqref{eq:localDT} records a logarithm of whole semistable stacks. Recovering the weights of the required loci from these logarithms is a further problem.

The bielliptic example of Proposition~\ref{prop:vbi} rules out a formula using only the indicated numerical data and rank-one functions. Its curve invariants already distinguish the two surfaces. It therefore leaves open whether the ordinary rank-zero and rank-one functions together suffice in general. Theorem~\ref{thm:ell} answers this question for the stated elliptic fibrations by matching bounded intervals of slopes before taking logarithms.

Theorem~\ref{thm:reconstruction} separates the arithmetic problem into choosing a good reduction, computing its masses and recovering the weight. The extension bound addresses the last step. The stronger cost estimate of Theorem~\ref{thm:allweak} uses the fixed geometry of a weak del Pezzo surface and concerns curve types. A uniform efficient algorithm for the incidence conditions in~\eqref{eq:test} on arbitrary surfaces would require additional control of the variation of the section maps.

\clearpage
\phantomsection
\section*{Notation and conventions}
\addcontentsline{toc}{section}{Notation and conventions}
The last column links to the definition or the formula in which the convention is used. Parentheses indicate equation numbers. Letters reused in a particular calculation are listed under that calculation.
\begingroup
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.4}
\newcommand{\nhead}[1]{\par\medskip\noindent{\normalsize\bfseries #1}\par\smallskip}
\newcommand{\nrow}[3]{\raggedright $#1$ & \raggedright #2 & #3\\[3pt]}
\newcommand{\nsec}[1]{\S\ref{#1}}
\newcommand{\nbar}[1]{\multicolumn{3}{@{}l}{\itshape #1}\\[1pt]}
\newenvironment{nlist}{\par\noindent\begin{tabular}{@{}p{.216\linewidth}p{.628\linewidth}r@{}}
\toprule
\textbf{Symbol}&\textbf{Convention}&\textbf{Location}\\
\midrule}{\bottomrule\end{tabular}\par}
\nhead{Surface classes, stability and weights}
\begin{nlist}
\nbar{Geometry and numerical types}
\nrow{S,\ K,\ H,\ A}{A smooth projective surface, $K=K_S$, $H=-K$ and an integral ample divisor $A$.}{\nsec{sub:common}}
\nrow{\Lambda,\ \equiv}{Divisors on $S_{\bar k}$ modulo numerical equivalence. $D^2=D\cdot D$.}{\nsec{sub:common}}
\nrow{F(D),\ h^i(F)}{$F\otimes\OO_S(D)$ and $\dim_k H^i(S,F)$.}{\nsec{sub:common}}
\nrow{e(F),\ \chi_0}{$\sum_i(-1)^i h^i(F)$ and $e(\OO_S)$.}{\nsec{sub:common}}
\nrow{\mathcal N,\ [F]}{$\mathcal N=\Z\oplus\Lambda\oplus\Z$ and $[F]=(\rk F,c_1(F),e(F))$.}{\nsec{sub:common}}
\nrow{u=(r,c,e)}{The coordinates are also written $r_u,c_u,e_u$. On curves $r=0$ and $c$ records the cycle with multiplicities.}{\nsec{sub:common}}
\nrow{a(u),\ c_2}{$a(u)=e-r\chi_0-H\cdot c/2=\deg\ch_2(F)$ and $c_2=c^2/2-a(u)$.}{\nsec{sub:common}}
\nrow{\Delta(u),\ C(u)}{$\Delta=c^2-2ra$ in positive rank. The self-pairing $C(u)=r^2\chi_0+2ra-c^2$ also applies to curves.}{\eqref{eq:euler}}
\nrow{\chi(u,v)}{Surface Euler pairing $\sum_i(-1)^i\dim\Ext^i_S(F,G)$ for $[F]=u$, $[G]=v$.}{\eqref{eq:euler}}
\midrule
\nbar{Stability and moduli}
\nrow{P_u,\ p_u}{$P_u(j)=e(F(jA))$, $p_u=P_u/\operatorname{lc}(P_u)$. Compare reduced polynomials for $j\gg0$.}{\eqref{eq:hilb}}
\nrow{d,\ \mathcal N_d}{Support dimension and admissible numerical types. A pure sheaf has no nonzero subsheaf of smaller dimension.}{\eqref{eq:types}}
\nrow{s(u),\ \lambda(u)}{For $d=2$ use $r$ and $\mu=A\cdot c/r$. For $d=1$ use $A\cdot c$ and $\tau=e/(A\cdot c)$.}{\eqref{eq:types}}
\nrow{\Gamma=\Gamma_{A,p}}{$\{v\in\mathcal N_d:p_v=p\}$, including unrealized types.}{\eqref{eq:types}}
\nrow{\M(u)}{Stack of Gieseker semistable sheaves on $S$ of type $u$ for $A$. Only the numerical first class is fixed.}{\nsec{sub:common}}
\midrule
\nbar{Two measures}
\nrow{P(Y;y)}{$\sum_{i,j}(-1)^i y^j\dim\Gr^W_jH_c^i(Y,\Q)$ over $\C$. For $[Y/\GL_h]$ divide by $P(\GL_h;y)$.}{\nsec{sub:common}}
\nrow{\Gr_j^W,\ [Y/\GL_h]}{$\Gr^W_j=W_j/W_{j-1}$ for the weight filtration. Brackets around the quotient denote a stack.}{\nsec{sub:common}}
\nrow{m_u(Q)}{Mass of $\M(u)$ over $\F_Q$, with each isomorphism class weighted by $1/|\Aut_{\F_Q}(F)|$.}{\eqref{eq:massdef}}
\nrow{y,\ t,\ q,\ \epsilon(y)}{$y$ is formal, $t=-y$, $q=y^2$, $\epsilon=t-t^{-1}$. Capital $Q$ denotes a field size.}{\nsec{sub:local}}
\end{nlist}

\clearpage
\nhead{Local sheaves, ordered products and the filtration}
\begin{nlist}
\nbar{Sheaves with proper support}
\nrow{X,\ \pi,\ E}{$\pi:X=\Tot_S(K)\to S$. For a local sheaf $E$ set $[E]=[\pi_*E]$. Its rank is measured on $S$.}{\eqref{eq:field}}
\nrow{F,\ \phi}{$F=\pi_*E$ and $\phi:F\to F(K)$. Test subsheaves $G\subset F$ satisfying $\phi(G)\subseteq G(K)$.}{\eqref{eq:field}}
\nrow{\mathfrak X_A(u)}{Local Gieseker semistable stack of type $u$ for $A$.}{\nsec{sub:local}}
\nrow{\varpi,\ \varphi}{$\varpi$ forgets the field. The coefficient complex $\varphi$ uses the cotangent orientation.}{\nsec{sub:local}}
\nrow{w_y,\ \mathbb L^{1/2}}{Monodromic weight character, with one extra factor of $y$ off generalized eigenvalue one. $w_y(\mathbb L^{1/2})=t$.}{\eqref{eq:monwt}}
\nrow{\nu(U)}{$w_{y^{-1}}(H^*(U,i^!\varphi))$ for a locally closed inclusion $i$. Extend by additivity.}{\eqref{eq:nu}}
\nrow{J_A(u;y),\ J_{A,p}}{$\nu(\mathfrak X_A(u))$ and $1+\sum_{v\in\Gamma}J_A(v;y)z^v$.}{\eqref{eq:intrinsic}}
\midrule
\nbar{Order, logarithms and covers}
\nrow{\omega(u,v),\ \star}{$\omega(u,v)=\chi(u,v)-\chi(v,u)$. In $z^u\star z^v=t^{\omega(u,v)}z^{u+v}$ the subobject comes first.}{\eqref{eq:star}}
\nrow{[z^u],\ \log_\star}{Coefficient extraction and the ordinary logarithm series with multiplication $\star$. Use $p=p_u$.}{\nsec{sub:local}}
\nrow{h\mid u,\ \mu_{\rm ar}}{$u/h\in\mathcal N$ for $h\ge1$. The arithmetic M\"obius function satisfies $\sum_{j\mid h}\mu_{\rm ar}(j)=\mathbf1_{h=1}$.}{\nsec{sub:local}}
\nrow{\ell_h(y)}{$\epsilon(y)/(h\epsilon(y^h))$. Substitute $t\mapsto-y^h$ after taking the logarithm.}{\eqref{eq:localDT}}
\nrow{\Om_{X,A},\ \Omega_{X,A}}{On $X$, $\Om_{X,A}(u;y)=\epsilon(y)[z^u]\log_\star J_{A,p}$. Removing multiple covers gives $\Omega_{X,A}$.}{\eqref{eq:localDT}}
\nrow{I_p,\ \Om_{S,A},\ \Omega_{S,A}}{On $S$, $\Om_{S,A}(u;y)=\epsilon(y)[z^u]\log_\star I_p$. Apply the same cover inversion to obtain $\Omega_{S,A}$.}{\eqref{eq:orderedDT}}
\nrow{\log,\ \Log}{When $\omega$ vanishes, $\log_\star=\log$ gives the rational invariant and $\Log$ removes covers, both with the factor $\epsilon(y)$.}{\eqref{eq:dt}}
\midrule
\nbar{A single cut}
\nrow{\ell,\ R,\ b}{Twist bound, target size $R=s(u)$ and a fixed cutoff $b\le\lambda(u)-(R-1)\ell/2$.}{\eqref{eq:bcut}}
\nrow{\lambda_{\min}(F)}{Last slope of the Harder--Narasimhan filtration on $S$.}{\nsec{sub:cut}}
\nrow{\cU_b(v),\ m_{b,v}}{Surface stack with $\lambda_{\min}\ge b$ and its finite-field mass.}{\eqref{eq:cutstack}}
\nrow{D_b(v),\ \mathcal T}{$D_b(v)=t^{C(v)}P(\cU_b(v);y)$. The list $\mathcal T$ contains all realized summands with a realized complement.}{\nsec{sub:finitecut}}
\nrow{\mathcal E(a,v)}{Exact sequences $0\to U\to E\to V\to0$, with $\mathrm{ev}$ recording $E$ and $\mathrm{gr}$ recording $(U,V)$.}{\eqref{eq:extint}}
\nrow{D,\ H_>,\ L_\le}{$D=H_>\star L_\le$. Cut after the local factors with reduced polynomial strictly greater than $p$.}{\eqref{eq:onestep}}
\end{nlist}

\clearpage
\nhead{Positive rank and change of polarization}
\begin{nlist}
\nbar{Unstable pushforwards}
\nrow{b,\ N,\ j}{In the rank-two test, $b=K-D$, $N=(\Delta+b^2)/4$, $j=(c-K)\cdot b/2$ for an effective divisor $D$ or zero.}{\eqref{eq:twotest}}
\nrow{\mathcal B(u)}{Ordered pairs of rank-one types with the destabilizing term first and the degree bound of the rank-two test.}{\eqref{eq:arrows}}
\nrow{\mathfrak N(a,v)}{Triples $(G,T,\psi)$ of types $a,v$ with $0\ne\psi:G\to T(K)$.}{\eqref{eq:arrows}}
\nrow{\mathcal B_{\boldsymbol a},\ w(\boldsymbol a)}{$\prod_i\M(a_i)$ and the surface extension weight $q^{-\sum_{i<j}\chi(a_j,a_i)}$.}{\nsec{sub:three}}
\nrow{\mathcal N_{ij},\ \mathcal A_{123}}{Over the full tuple of factors, one nonzero map $G_i\to G_j(K)$ or both adjacent nonzero maps.}{\nsec{sub:three}}
\nrow{\mathcal L_{13}}{A nonzero $h:G_1\to G_3(K)$ and an arbitrary map $G_2\to\operatorname{coker}h$ over the triple.}{\nsec{sub:three}}
\midrule
\nbar{Discriminant and incidence conditions}
\nrow{h,\ m_r}{$h=\inf_B (B\cdot K)_+^2/B^2$ over rational ample $B$, $x_+=\max(x,0)$ and $m_r=r^2(r^2-1)/12$.}{\eqref{eq:edge}}
\nrow{\delta(u),\ P_0,\ E_0}{$\delta(u)=\Delta(u)+m_r h$. Under $K=P_0+E_0$ as in~\eqref{eq:nefpart}, $h=P_0^2$.}{\eqref{eq:edge}}
\nrow{I_Z,\ S^{[j]},\ \Pic^\tau(S)}{Ideal sheaf of $Z$, Hilbert scheme of $j$ points and scheme of numerically trivial line bundles.}{\nsec{sub:common}}
\nrow{n_i,\ N,\ \alpha_i}{$n_i=\operatorname{length} Z_i$, $N=\sum_i n_i$, $\alpha_i=[D_i]$.}{\eqref{eq:incidence}}
\nrow{b_i,\ b_{ij}}{$b_i=K-\alpha_i$ and $b_{ij}=\sum_{k=i}^{j-1}b_k$.}{\nsec{sub:edge}}
\nrow{Y_{\boldsymbol n,\boldsymbol\alpha}}{Incidence locus defined by $I_{Z_i}(-D_i)\subseteq I_{Z_{i+1}}$.}{\eqref{eq:incidence}}
\midrule
\nbar{Starting weights and recursion}
\nrow{\mu_B,\ J^\mu_B}{$\mu_B(u)=B\cdot c/r$. $J^\mu_B$ uses slope semistability, $J_B$ Gieseker semistability.}{\nsec{sec:move}}
\nrow{\M^\mu_B(u)}{Slope-semistable torsion-free sheaves on $S$ with no field in the data.}{\eqref{eq:surface}}
\nrow{Z_{S,D}(r,c;x)}{Surface series at fixed $r,c$, with summands $y^{C(u)}P(\M^\mu_D(u);y)x^{-a(u)}$.}{\nsec{sub:seed}}
\nrow{B_{r,m}(x)}{Blowup factor for exceptional coefficient $m$.}{\eqref{eq:blow}}
\nrow{C_g,\ s,\ f}{On $C_g\times\PP^1$, $s$ is a constant section and $f$ a ruling fiber. The genus is $g=1-\chi_0$.}{\nsec{sec:reduction}}
\nrow{F(r,d,n),\ M(r,d,n)}{Weights for $\mu_f$ and $(\mu_f,\mu_B)$ at $c=df$, $a=-n$. Here $F(r,d,n)=[w^n]\mathcal F_{g,r}(w)$.}{\eqref{eq:HN}}
\nrow{U(y),\ Z_g(x)}{$U(y)=t^{-g}(1-y)^{2g}$ and $Z_g(x)=(1-yx)^{2g}/((1-x)(1-qx))$.}{\eqref{eq:F}}
\nrow{R_j,\ z_j}{Partial ranks $R_j=\sum_{i\le j} r_i$ and integer differences $z_j=l_j-l_{j+1}$ for the degree sum.}{\eqref{eq:gaps}}
\nrow{[d]_t}{$(t^d-t^{-d})/(t-t^{-1})$.}{\eqref{eq:pencil}}
\end{nlist}

\clearpage
\nhead{Rank reduction by sections and by a relative transform}
\begin{nlist}
\nbar{A bounded stack and its curve locus}
\nrow{\mathcal B_p(T)}{Zero and the semistable sheaves of reduced polynomial $p$ on $T=S,X$ with all sheaf maps.}{\nsec{sec:integration}}
\nrow{v,\ b,\ \mu}{Here $v=(r,c,e)$ with $r>0$ and $b\le\mu=A\cdot c/r$.}{\nsec{sub:geolocus}}
\nrow{M,\ B}{$M=r\mu-(r-1)b$. The integer $B$ bounds the length of $F^{\vee\vee}/F$ on $\cU_b(v)$ over $\C$.}{\eqref{eq:defect}}
\nrow{x_1,\ldots,x_{n_*}}{Distinct points, in testing order. The first point of local freeness determines the stratum.}{\eqref{eq:mark}}
\nrow{E,\ b',\ \beta}{$E=F(mA)$, $b'=b+mA^2$, $\beta=c+rmA$.}{\eqref{eq:twists}}
\nrow{a_m,\ N}{$a_m=\deg\ch_2(E)$ and $N=P_v(m)=h^0(E)$.}{\eqref{eq:twists}}
\nrow{U,\ V,\ Z}{$[U]=(0,\beta,H\cdot\beta/2-a_m)$, $V=H^0(S,U)$ and $Z=\coker(\mathrm{ev}_U)$ for evaluation on $S$.}{\eqref{eq:curve}}
\nrow{\kk,\ D,\ R}{$\kk=\ker(\mathrm{ev}_U)$ on $S$, $\OO_S(-D)=\Fitt_0(U)$ and $R=\ker(V\otimes\OO_D\to U)$ on $D$.}{\nsec{sec:geocurve}}
\nrow{d(L),\ \Theta_{k,L}}{$d(L)=A\cdot c_1(L)$. Wedging with the relations on $D$ tests sections of $\bigwedge^k\kk\otimes L$.}{\eqref{eq:wedge}}
\nrow{\B_m(v,b)}{Pure curve sheaves satisfying the evaluation, point and injectivity conditions.}{\eqref{eq:geoinput}}
\nrow{T^\dagger,\ W}{$T^\dagger=\EE^1_S(T,\OO_S)$ for a pure curve sheaf. The subspace $W$ of sections of $E$ has dual $V$.}{\eqref{eq:dual}}
\nrow{\B_m^{\rm dec}}{The finite-field variant tests generically decomposable witnesses over the algebraic closure.}{\eqref{eq:geomass}}
\nbar{Elliptic fibrations}
\nrow{f,\ f',\ \Sigma}{Fiber classes of $S,Y$ and the section on $S$. Here $K_S\equiv\kappa f$ and $K_Y\equiv\kappa f'$.}{\nsec{sec:ell}}
\nrow{p_f,\ r_0,\ d_0}{$p_f=f\cdot c/r=d_0/r_0$ in lowest terms with $r_0>0$.}{\eqref{eq:trans}}
\nrow{\cP,\ \Phi,\ \Psi}{Universal sheaf on $S\times Y$, transform from $Y$ and shifted dual transform from $S$, respectively.}{\eqref{eq:trans}}
\nrow{u',\ Q_x}{$u'=\Psi u=(0,\gamma,e')$ and $\Psi(\OO_x)=Q_x[1]$.}{\eqref{eq:fmrank}}
\nrow{B_1,\ A_n}{$B_1\cdot f=1$ and $A_n=B_1+nf$ on $S$.}{\eqref{eq:ell}}
\nrow{D_m,\ A'_T,\ \sigma}{Twist and polarization on $Y$. For type $(0,\delta,e')$ the slope is $(e'-D_m\cdot\delta)/(A'_T\cdot\delta)$.}{\eqref{eq:sigma}}
\nrow{\cU^\lambda_I(v)}{All slopes of the surface filtration lie in $I$. The radii on $S$ and $Y$ are $L$ and $L/T$.}{\eqref{eq:L}}
\end{nlist}

\clearpage
\nhead{Finite fields, bounds for split models and curve classes}
\begin{nlist}
\nbar{Reduction and recovery}
\nrow{q_0,\ L,\ n,\ Q}{Base field size, common power, separating degree $n$ divisible by $L$, and counting field size $Q=q_0^n$.}{Prop.~\ref{prop:vsingle}}
\nrow{Y_m,\ Z_Y(T)}{$Y_m=Y\times_{\F_{q_0}}\F_{q_0^m}$ and $Z_Y(T)=\prod_\alpha(1-\alpha T)^{-c_\alpha}$ after cancellation.}{\eqref{eq:zeta}}
\nrow{c_\alpha,\ \wt(\alpha)}{Signed multiplicity, positive for a pole, and weight given by $|\alpha|=q_0^{\wt(\alpha)/2}$ at every complex embedding.}{\nsec{sub:arith}}
\nrow{b(Y),\ B,\ w}{$b(Y)=\sum_\alpha|c_\alpha|\le B$ and $\wt(\alpha)\le w$.}{\nsec{sub:arith}}
\nrow{Y_u,\ h}{Scheme of framed semistable sheaves and frame size $h=P_u(j)$ for twist $jA$.}{Prop.~\ref{prop:vframes}}
\nrow{P(Y;y)\text{ over }\F_{q_0}}{$\sum_\alpha c_\alpha y^{\wt(\alpha)}$. Comparison at a good reduction is required for the chosen frames.}{\eqref{eq:good}}
\nrow{s_\alpha}{Normalized Frobenius slope $\nu_{p_0}(\alpha)/\nu_{p_0}(Q)$ in residue characteristic $p_0$.}{\nsec{sub:hodge}}
\nrow{m,\ m_{\rm test}}{Twists for the presentation and the instability test in the embedding by $aA$, with $P(j)=P_u(aj)$.}{Prop.~\ref{prop:vfinite}}
\midrule
\nbar{Marked surfaces and pairs}
\nrow{\rho,\ c_\perp}{$\rho=\rk\Lambda$ and $c_\perp=c-(A\cdot c/A^2)A$.}{\eqref{eq:lambda}}
\nrow{g_p,\ k(u)}{$g_p=\gcd_{v\in\Gamma}s(v)$ and $k(u)=s(u)/g_p$.}{\nsec{sub:data}}
\nrow{\Gamma_b}{$\{u\in\Gamma:k(u)\le b,\ C(u)\le k(u)^2\}$.}{\eqref{eq:list}}
\nrow{p_R(j),\ b_R(j)}{Partitions of $j$ with $R$ colors and the difference $p_R(j)-p_R(j-1)$.}{\nsec{sub:bound}}
\nrow{F_u,\ D_k,\ G_u}{$F_u(y^{-2})=y^{2C(u)}P(\M(u);y)$, $D_k(x)=\prod_{i=1}^k(1-x^i)$ and $G_u=D_kF_u$.}{\eqref{eq:both}}
\nrow{L(u),\ W_u}{Degree bound for $G_u$ and threshold $W_u=b_{\rho+2}(L(u))$ in the del Pezzo case.}{\eqref{eq:limits}}
\nrow{T,\ N(u),\ \cP_T(u)}{For the pair spaces, $T=\OO_S(-nA-D)$ and $N(u)=\chi([T],u)$. The pairs have source $T$.}{Def.~\ref{def:pair}}
\nrow{B_{T,u}(q)}{Polynomial of even Betti numbers of the pair space.}{\eqref{eq:poly}}
\nrow{L_{\rm ord}(u)}{Degree bound for general rational surfaces under the hypotheses of Theorem~\ref{thm:rational}.}{\eqref{eq:orderedbound}}
\midrule
\nbar{Curves and poles}
\nrow{0<\gamma\le\beta}{$\gamma$ is effective and nonzero, and $\beta-\gamma$ is effective or zero.}{\nsec{sec:ordered}}
\nrow{\mathcal D_u,\ \sigma_D}{$D\in\Lambda_\Q$ with $D\cdot\beta=e$. Use $\sigma_D(G)=(e(G)-D\cdot c_1(G))/(A\cdot c_1(G))$.}{\nsec{sub:curvesmain}}
\nrow{I_D^0,\ J_D^0}{Series at $\sigma_D=0$ for surface and local sheaves respectively, truncated at cycle $\beta$.}{\nsec{sec:intrinsic}}
\nrow{d(u)}{$\gcd(r,e,\{c\cdot D:D\in\Lambda\})$. A nonzero pole of the local logarithm satisfies $y^{2d(u)}=1$.}{Prop.~\ref{prop:vlocalpoles}}
\end{nlist}

\clearpage
\nhead{Small fields and plane sheaves}
\begin{nlist}
\nbar{Counting and reconstruction}
\nrow{Q_n,\ N_n^{\rm fr},\ N_n}{$Q_n=q_0^n$. The frame count is $N_n^{\rm fr}=\#Y(\F_{Q_n})$. The normalized count is $N_n=Q_n^b D_k(Q_n^{-1})m_n$ for the mass $m_n$.}{Prop.~\ref{prop:traces}}
\nrow{R,\ g,\ D,\ m}{$R=2+\rk\Lambda$, $g=\max\{h:h\mid u\}$, $D=g-C(u)$ and $m=\lfloor D/2\rfloor$.}{\nsec{sub:algintro}}
\nrow{Q_1,\ldots,Q_s}{Distinct sizes of admissible split models. Here $s$ counts samples, independently of the size function $s(u)$.}{Prop.~\ref{prop:vsmall}}
\nrow{H_u,\ K_u}{Reciprocal logarithmic coefficient and correction from ordered products of proper summands.}{\nsec{sec:small}}
\nrow{B}{Upper bound $\sum_{j=0}^{g-1}b_R(m-j)$ for the folded coefficients.}{\eqref{eq:smallcyclic}}
\midrule
\nbar{The vertical path on the plane}
\nrow{l,\ d,\ e_0}{$l$ is a line class, $A=l$. The plane curve degree is $d$ and $e_0=d+(e\bmod d)$.}{\nsec{sec:plane}}
\nrow{\beta,\ \eta,\ \eta_0}{$\beta=e_0/d-3/2$, $\eta=\alpha^2$ for $\alpha>0$ and $\eta_0=(1-|\beta|)^2$.}{\nsec{sub:vertical}}
\nrow{n_\beta(v),\ a_\beta(v)}{For $v=(r,hl,e_v)$ use $h-\beta r$ and $a(v)-\beta h+\beta^2r/2$, respectively.}{\nsec{sub:vertical}}
\nrow{\sigma(v),\ \nu_\eta(v)}{For $n_\beta(v)>0$ the ratios are $r/n_\beta(v)$ and $(a_\beta(v)-\eta r/2)/n_\beta(v)$.}{\nsec{sub:vertical}}
\nrow{M_{\eta\pm}(v)}{The stack weight just above or below the wall parameter $\eta$.}{\nsec{sec:plane}}
\nrow{J_\eta^\pm,\ A_\eta}{Nontrivial filtration contributions on the indicated side and their difference $J_\eta^+-J_\eta^-$.}{\nsec{sec:plane}}
\nrow{w_e,\ [n]_Q}{In the quartic count $w_e=(0,4l,e)$ and $[n]_Q=(Q^n-1)/(Q-1)$.}{\nsec{sec:quartic}}
\end{nlist}
\clearpage
\nhead{Curve counts in arbitrary Picard rank}
\begin{nlist}
\nbar{Auxiliary classes}
\nrow{d,\ m,\ a}{$d=A\cdot\beta$ is the cycle degree, $m=H\cdot\beta$ is its anticanonical degree and $a=A^2$.}{\nsec{sub:allintro}}
\nrow{M_D(\beta),\ L(\beta,e)}{Surface weight at the zero-slope test $D\cdot\beta=e$ and coefficient of the logarithm of $I_D^0$.}{\eqref{eq:auxlog}}
\nrow{w=(r,c,s_w)}{Chern character coordinates with $s_w=\deg\ch_2(w)$. The Euler characteristic is $r\chi_0+H\cdot c/2+s_w$.}{\nsec{sub:auxroot}}
\nrow{o,\ v,\ u_j}{$o=\ch(\OO_S)$, $v=(0,\beta,e-m/2)$ and $u_j=v+jo$.}{\eqref{eq:auxroot}}
\nrow{e,\ R,\ N}{Here $-d<e\le0$, $R=1-e$ and $N=d+m+1$ at the current degree.}{\eqref{eq:auxroot}}
\nrow{\delta,\ B,\ T_0,\ T_*}{$\delta=1/(128N^3)$, $B=-\delta A/a$. The lower endpoint $T_0$ precedes the wall $T_*$ of $o$ and $v$.}{\eqref{eq:auxdelta}}
\nrow{n,\ b,\ T}{$n=A\cdot(c-rB)$, $b=s_w-B\cdot c+rB^2/2$ and $T=a\alpha^2$.}{\nsec{sub:auxroot}}
\nrow{\sigma,\ \nu_T}{Rank divided by $n$ and the tilt slope $(b-Tr/2)/n$.}{\eqref{eq:auxphase}}
\nrow{P_0,\ P_1}{Projected and corrected full discriminants for the tilted heart.}{Prop.~\ref{prop:auxbox}}
\nrow{M_{T\pm},\ J_T^\pm}{Adjacent weights and ordered sums over strict flags, with the plus sign on the larger-$T$ side.}{\eqref{eq:auxjump}}
\nrow{a_i,\ x_R,\ b_R}{$a_i=1/P(\GL_i;y)$. At the empty end the linear equation for the unknown is $b_R+x_RM_\infty(v)=0$.}{\eqref{eq:auxcoef}}
\nrow{X_j,\ Y_j}{The full lower and upper weights at $T_*$ for the anticanonical examples, including $j=-1$.}{\nsec{sub:auxexamples}}
\midrule
\nbar{Ruled surfaces}
\nrow{\rho,\ G,\ g,\ f,\ \xi}{The ruling over the genus-$g$ curve $G$, the fiber class and $c_1(\OO_\rho(1))$. Projective bundles parametrize quotients.}{\nsec{sub:ruledintro}}
\nrow{\operatorname{Div}_\beta(S)}{Scheme of effective Cartier divisors of numerical class $\beta$.}{\eqref{eq:ruledsection}}
\nrow{\mathfrak T_j(G),\ F_j}{Stack of length-$j$ sheaves on $G$ and its signed weight.}{\eqref{eq:ruledtorsion}}
\nrow{\Sigma_n,\ B,\ \beta_j}{Hirzebruch surface, section with $B^2=-n$ and curve class $B+jf$.}{\nsec{sub:ruledfinite}}
\nrow{a_l(Q),\ J_*}{Torsion mass on the projective line and upper limit of the sum over vertical quotients.}{\eqref{eq:ruledmass}}
\end{nlist}
\endgroup

\clearpage
\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup\normalsize\raggedright

\endgroup

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}